\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introproposition}[introtheorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\tor}{\mathrm{tors}}
\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\PP}{\mathcal P}

\newcommand{\HH}{\mathrm H}

\title[Precision of elliptic Tate tensors]{Sharp precision for integral Tate tensors on powers and products of elliptic curves}
\subjclass[2020]{Primary 11G05, 11G18. Secondary 14C25, 20G05, 05B30}
\keywords{Integral Tate classes, elliptic curves, Smith form, subset incidence, congruence subgroups}
\hypersetup{pdftitle={Sharp precision for integral Tate tensors on powers and products of elliptic curves},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
We study how many digits an invariant modulo a prime power can
lose on lifting to an integral invariant. For tensor powers of
a plane over the integers of an unramified local extension,
including products over the embeddings with unequal degrees,
we compute every Smith multiplicity for the special linear action
and its determinant-corrected general linear counterpart at every
principal level. Cutting a cyclic carry rule gives an algorithm
polynomial in the sum of the degrees, the number of embeddings
and the bit lengths of the prime and depth. Two integer Smith
lists determine all first cohomology torsion for integral algebraic
representations at principal special linear levels. For standard
tensor powers in every rank we determine the limiting distributions
of both lists along degree progressions. We give an explicit
exponential error for each fixed precision by lifting an integral
of a finite group scheme. The relative asymptotic is uniform in
the prime when the square of the modulus divided by the tensor
degree tends to zero. We obtain the leading logarithmic
term at the critical exponential moment and the growth order
above it on the allowed progressions. At the critical exponential
weight the valuation divided by half the base-\(p\) logarithm of
the degree tends in distribution to the uniform law on the unit
interval in every fixed rank. We locate the complex zeros of the
perturbed moment near a growing number of multiples of
\(2\pi\mathrm i\). Their first displacement is governed by
the centered critical moment. For a single plane a
binomial formula gives an explicit transition law at quadratic
scale. The bounded correction at the critical exponent and
the leading factor at every supercritical exponent both
have least positive period one in \(\tfrac12\log_p d\) on
the allowed degree progressions.
The transition also admits a
multivariate form at fixed prime for unequal degrees. At the first
degree of each progression we count all finite derivative
valuations reaching the prescribed precision,
up to one column in an exceptional family. We also obtain sharp positive-depth
thresholds for classical groups under specified lattice hypotheses
and bounds for integral cycle classes on products of powers of
pairwise geometrically non-isogenous non-CM elliptic curves.
For these products a simultaneous determinant test gives the
exact Galois loss after adjoining sufficiently deep torsion.
For a saturated elliptic summand in odd cohomology we compute the
loss and the index of the transported pairing classes separately,
including primes dividing the index of the correspondence.
For powers of restrictions of scalars with prescribed principal
image over the splitting field we compute the exponent of the transfer quotient at odd
primes, give exact loss over the ground field in coprime
codimensions when the odd prime divides the extension degree,
and obtain a transition law uniform in the extension degree.
Cyclic or dihedral Sylow subgroups of the label stabilizers give
integral algebraicity over the ground field. At two we give
a finite test for the exponent for every finite Galois group
and a subgroup rule if the smaller of codimension and complementary
codimension is below sixteen. In this range orbit sums of matching
products can leave an explicit elementary abelian defect.
For multiquadratic restrictions of any non-CM elliptic
curve we prove integral algebraicity in this range at all
primes. Six saturated abelian kernels fill the six missing
directions for the elementary abelian group of order sixteen.
For four other groups of that order we prove that even orbits
of arbitrary translated abelian subvarieties are insufficient.
Even ordinary intersections of invariant divisor classes on
stable kernels leave the same defect. Two curve tests reduce
to one parity obstruction on each dual quotient. In every
elementary abelian rank at least four, a polynomial lower
bound counts algebraic directions beyond matching sums,
including forty on thirty-two slots. Under an explicit analytic hypothesis we
also obtain class-weighted mixed Frobenius moments with
square-root error up to logarithms.
\end{abstract}
\maketitle
\enlargethispage{10pt}\tableofcontents

\section{Introduction}
Let \(p\) be a prime, \(R=\Z_p\), \(V=Re\oplus Rf\) and \(T_d=V^{\otimes d}\). In degree \(d=2r\) we also use
\[
 W_d=T_d\otimes(\det V)^{-r}.
\]
We distinguish the integral invariant lattice from the classes fixed at one finite level. Given a set \(S\) of integral automorphisms of a finite free \(R\)-module \(T\), write \(I=T^S\). Define \(\eta(T,S)\) as the least nonnegative integer \(c\) such that for every \(n\ge1\)
\begin{equation}\label{precision}
 (g-1)x\in p^n T\quad(g\in S)
 \quad\Longrightarrow\quad x\in I+p^{(n-c)_+}T,\qquad x\in T,
\end{equation}
where \(t_+=\max(t,0)\). The same condition holds for the closed subgroup generated by \(S\), since all the maps are integral automorphisms. The image of \(I\) in \(T/p^nT\) consists of classes that lift at every level. Indeed a compatible lift gives a fixed point by completeness, and lifts of arbitrarily large level admit a compatible subsequence by compactness.

For example, consider the two unipotent substitutions \(f\mapsto f+2e\) and \(e\mapsto e+8f\) on a plane over \(\Z_2\), each fixing the other basis vector. The loss on its tensor powers jumps from three in degree two to four in degree four, then stays at four in degree six (Corollary~\ref{unequal}). Lemma~\ref{smith} identifies this loss with the largest finite Smith valuation of the simultaneous difference map. Discussions with A. Quintero V\'elez helped motivate questions about local tensor precision. The finite lists in \cite{cycles} concern recognition and generation, while the integral minors of \cite{mirror} distinguish saturation from the perfectness of a pairing. The quotient studied in \cite{dwork} measures the index of specified products of classes. In the present paper the quotient is instead the group of finite-level invariants modulo reductions of the entire integral target. Consequently even a saturated list of generators does not by itself give a zero precision loss. The discrepancy can persist for the full group of integral points.

The incidence operators in our proof are classical. Wilson's diagonal form \cite{wilson} and the integral bases associated with Bier \cite{bier} describe a single inclusion map. We give the required consecutive-level case directly. We must also control the two opposite maps simultaneously on the central weight. There the commutation relation with divided powers gives a stronger bound than either single diagonal form. In defining characteristic, Campbell, Shank and Wehlau \cite[Section 8]{csw} study vector invariants of the finite special linear group. Deng \cite[Section 5]{deng} studies coinvariants of the polynomial module for \(\SL_2(\Z)\) at prime powers for \(p>3\). Duality there leads to invariants of divided powers, the sublattice of tensors invariant under permutations of the positions. At unit depth we instead need lifts in the entire tensor power. Section~\ref{unit} proves that restricting the lift to permutation invariants misses the first obstruction at every precision \(h\ge2\) at odd primes. We make no priority claim for the underlying finite-field invariant theory or for the Stirling identities used below.

For elliptic curves, the relevant integral Hodge generation also appears in the account of lelong\_ridge \cite[Theorem 3.1]{lh}. We give the lattice calculation for repeated copies of pairwise geometrically non-isogenous non-CM curves. We use the open image theorems of Serre \cite{serre} and Lombardo \cite[Theorem 1.1]{lom}. The arithmetic conclusions concern finite precision and its variation under base extension. We do not assert new cases of the rational Hodge or Tate conjectures.

\subsection{Main results}
Use column vectors and put
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\quad
 L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\quad
 S_a=\{U(p^a),L(p^a)\}.
\]
Depth zero means the full group when discussing principal
subgroups. For \(a\ge1\) denote the kernels of reduction modulo \(p^a\) in \(\SL_2(R)\) and \(\GL_2(R)\) by \(K_a^1\) and \(K_a\), respectively. Define
\[
 \lambda_p(d)=\max\big(\{0\}\cup\{h\ge1:d\ge B_p(d,h)\}\big),
\quad
 B_p(d,h)=
 \begin{cases}
 4p^h-2 & d\text{ even},\ p>2,\\
 3p^h-2 & d\text{ even},\ p=2,\\
 3p^h-2 & d\text{ odd},\ p>2,\\
 +\infty &d\text{ odd},\ p=2 .
 \end{cases}
\]
The positive variable \(h\) in every maximum is integral.

\begin{introtheorem}[Deep unipotents]\label{A}
For \(d\ge1\), \(a\ge1\), the exact losses on the tensor power of the standard lattice satisfy
\[
 \eta(T_d,S_a)=\eta(T_d,K_a^1)=a+\lambda_p(d).
\]
The invariant lattice is zero for odd \(d\). In even degree it has an integral basis indexed by noncrossing pairings. The same conclusions hold for \(W_d\) in even degree.
\abcproof{deep}
\end{introtheorem}

\begin{introtheorem}[Determinant correction]\label{B}
For even \(d\ge2\) and \(a\ge1\), the full principal subgroup acting on \(W_d\) has loss
\[
 \eta(W_d,K_a)=a+
 \max\big(\{0\}\cup\{h\ge1:d\ge C_{p,a}(h)\}\big)
 =:\gamma_{p,a}(d),
\]
where
\[
 C_{p,a}(h)=
 \begin{cases}
 6 & (p,a,h)=(2,1,1),\\
 3\cdot 2^h-2 & (p,a)=(2,1),\ h\ge2,\\
 4p^h-2 & \text{otherwise}.
 \end{cases}
\]
The integral target is the same pairing lattice as in Theorem~\ref{A}.
\abcproof{det}
\end{introtheorem}

For \(h\ge1\) write \(Q=p^{h-1}\) and define
\[
 J_p(h)=(3p-1)Q-2,\qquad
 G_p(h)=
 \begin{cases}
 5Q-2 & p=2,\ h\ge3,\\
 (4p-2)Q-2 &\text{otherwise}.
 \end{cases}
\]
\begin{introtheorem}[Unit parameters]\label{C}
For \(d\ge1\) the tests \(S_0\) and \(\SL_2(R)\) have equal loss on \(T_d\). For every \(h\ge1\),
\[
 \eta(T_d,S_0)\ge h
 \quad\Longleftrightarrow\quad
 d\ge J_p(h)\quad\text{and}\quad
 \big(d\text{ even or }(p,h)=(2,1)\big).
\]
In even degree,
\[
 \eta(W_d,\GL_2(R))\ge h\quad\Longleftrightarrow\quad d\ge G_p(h).
\]
In particular the first positive loss for the special linear tests occurs at \(3(p-1)\).
\abcproof{unit}
\end{introtheorem}
At \(p=3\) the two unit tests have loss one in every even degree from six through twenty and loss two from twenty-two through sixty-eight. The full determinant-corrected group first reaches loss two in degree twenty-eight. At two the corresponding degrees for loss two are eight and ten. Corollary~\ref{unequal} handles a single unit parameter paired with one at positive depth.

In the arithmetic statements a point class is the class of the origin.
A corrected diagonal on two copies of \(E\) means the diagonal class
minus the classes of \(E\times\{0\}\) and \(\{0\}\times E\).
Write \(G_F=\operatorname{Gal}(\bar F/F)\) for the absolute Galois
group of a field \(F\) of characteristic zero, and \(T_pE\) for the
inverse limit of \(E[p^n](\bar F)\) under multiplication by \(p\).
The arithmetic base field \(k\) is local to these statements and
Section~\ref{arith}. Elsewhere \(k\) can be an integer index.

\begin{introtheorem}[Elliptic powers]\label{D}
Let \(E/k\) be a non-CM elliptic curve over a number field. Fix a prime \(p\) and an integer \(a\ge1\) such that the image on \(T_pE\) contains \(K_a\). Set \(F=k(E[p^a])\). For \(0\le c\le m\) put
\[
 T=\HH_{\mathrm{\acute et}}^{2c}((E^m)_{\bar k},\Z_p(c)),\qquad
 D=2\min(c,m-c).
\]
For the action of the absolute Galois group \(G_F\) the exact loss is
\[
 \eta(T,G_F)=
 \begin{cases}
 0&D=0,\\
 \gamma_{p,a}(D)&D>0.
 \end{cases}
\]
The invariant lattice is spanned over \(\Z_p\) by products of point classes and corrected diagonals defined over \(k\). For every fixed \(p\) the image hypothesis holds for all sufficiently large \(a\).
\abcproof{arith}
\end{introtheorem}

\begin{introcorollary}[Products and varying bases]\label{E}
Let \(E_i/k\), \(1\le i\le s\), be pairwise geometrically non-isogenous non-CM elliptic curves over a number field. Let \(J\) be the index of the joint adelic image in the group of tuples with common determinant. Take \(X=\prod_i E_i^{m_i}\), \(m_i\ge1\), and a finite extension \(F/k\) whose normal closure has Galois group of exponent dividing \(b\). Write \(M=\sum_i m_i\), \(0\le c\le M\), \(A_p=v_p(b)+\min\{\lfloor\log_p J\rfloor,1+v_p(J)\}\) and \(D_i=\min\{m_i,2c,2(M-c)\}\). Define
\[
 B_i=
 \begin{cases}
 0&D_i=0,\\
 \max(\{0\}\cup\{h\ge1:J_p(h)\le D_i\})&D_i>0,\ A_p=0,\\
 A_p+\max_{1\le d\le D_i}\lambda_p(d)&D_i>0,\ A_p>0.
 \end{cases}
\]
Then
\[
 \eta\big(\HH_{\mathrm{\acute et}}^{2c}(X_{\bar k},\Z_p(c)),G_F\big)
 \le\max_i B_i .
\]
The target is spanned by products of point classes and corrected diagonals within each isomorphism block. In particular the bound vanishes away from a finite set of primes for fixed \(X,k,b\).
\abcproof{arith}
\end{introcorollary}

\subsection{The dimension as a parameter}
Write \(T_{n,d}=(R^n)^{\otimes d}\), \(n\ge2\). Let \(S_{n,a}\) comprise all \(1+p^a e_{ij}\), \(i\ne j\), where \(e_{ij}\) denotes a matrix unit. Write \(K^1_{n,a},K_{n,a}\) for the principal subgroups in \(\SL_n,\GL_n\). For \(h\ge1\), put \(P=p^h\) and
\[
 b_{n,d}(P)=\min\{b\ge1:bP\equiv d\pmod n\},
 \qquad\min\varnothing=+\infty.
\]
Thus the congruence is solvable exactly when \(\gcd(n,P)\mid d\), and one need only try \(b\le n/\gcd(n,P)\).

\begin{introtheorem}[Arbitrary rank]\label{rankn}
Let \(d,a\ge1\). For either \(S_{n,a}\) or \(K^1_{n,a}\) on \(T_{n,d}\), the loss is at least \(a\), and for every \(h\ge1\),
\[
 \eta\ge a+h\quad\Longleftrightarrow\quad
 d\ge n(P-1)+P b_{n,d}(P).
\]
If \(d=nm\), put \(W_{n,d}=T_{n,d}\otimes(\det R^n)^{-m}\). On this lattice the loss for \(K_{n,a}\) is at least \(a\) and
\[
 \eta\ge a+h\quad\Longleftrightarrow\quad
 m\ge
 \begin{cases}
 3P/2-1 & p=2,\ a=1,\ h\ge2,\ n\text{ even},\\
 2P-1 &\text{otherwise}.
 \end{cases}
\]
The integral target vanishes for \(n\nmid d\). Otherwise it is spanned by products of alternating tensors on disjoint blocks of \(n\) positions, with the indicated twist in the general linear case.
\abcproof{many}
\end{introtheorem}
For instance, in rank three at two the first excess over the depth occurs in degree five for the elementary tests. On degrees divisible by three the first excess occurs in degree nine for both principal groups. In rank four at two, degree twenty reaches loss three for the determinant-corrected group at depth one, while degree sixteen does not.

At depth zero our general-rank substitute for a closed formula is
Proposition~\ref{unithigh}. For each required precision it reduces
all degrees and twists to at most \(n\) first occurrences with explicit
endpoints. In particular the first degree with positive loss is
\((n+1)(p-1)\) for \(\SL_n(R)\) and \(2n(p-1)\) for the corrected
\(\GL_n(R)\). Proposition~\ref{spwindow} treats symplectic similitudes
at all depths. Corollary~\ref{spstable} gives the sharp first threshold at every prime and all thresholds at positive depth. Both upper bounds at depth zero use a finite-group sum whose crucial
coefficient survives reduction even when the group order is divisible
by \(p\).

\begin{introcorollary}[First degrees at precision two]\label{introsecond}
At depth zero, on standard tensor powers over \(\Z_p\) in the special groups and on their weight-zero corrections in the full groups, the first degrees with loss at least two are
\[
\begin{array}{ll}
\SL_n:\ n(p^2-1)+p(p-1),&\GL_n:\ n(p^2-1)+np(p-1),\\
\mathrm{Sp}_{2g}:\ 2g(p^2-1)+p(p-1),&
\mathrm{GSp}_{2g}:\ 2g(p^2-1)+2p(p-1).
\end{array}
\]
Here \(n\ge2,\ g\ge1\), and the corrections are by \(\det^{-d/n}\) and the multiplier to power \(-d/2\) in the degrees where these powers are integral. In rank three at two the first degrees with loss at least three are 25 and 33 for the special and corrected general linear actions.
\abcproof{lineproof}
\end{introcorollary}
\subsection{Orthogonal tensors and the exterior image}
For an odd prime \(p\) consider a unimodular symmetric lattice \(L\) of rank \(n\ge3\). Write \(J_a=\ker(\mathrm{SO}(L)\to\mathrm{SO}(L/p^aL))\) for \(a>0\) and \(J_0=\mathrm{SO}(L)\).
\begin{introtheorem}[Orthogonal precision]\label{orthmain}
Write \(m=n-2\), \(P=p^h\), and \(d,h\ge1\). For \(a>0\),
\[
 \eta(L^{\otimes d},J_a)\ge a+h
 \quad\Longleftrightarrow\quad
 d\ge m(P-1)+P+
 \begin{cases}
 0&d\text{ odd},\\
 P&d,n\text{ even},\\
 \min(P,m)&d\text{ even},\ n\text{ odd}.
 \end{cases}
\]
At depth zero, for \(h=1,2\), set \(B_h^{\rm orth}=m(P-1)+(p-1)p^{h-1}\). Then
\[
 \eta(L^{\otimes d},J_0)\ge h
 \quad\Longleftrightarrow\quad
 \begin{cases}
 d\ge B_h^{\rm orth}&d\text{ even},\\
 n\text{ odd and }d\ge B_h^{\rm orth}+m&d\text{ odd}.
 \end{cases}
\]
For \(H=D\perp L\) unimodular with \(D\) fixed pointwise, allow arbitrary
\(J_a\)-fixed inputs modulo \(p^N\) on \(H\) of arity at most \(n\).
Under tensor products, permutations, pair contractions and final passage
to the top exterior power, the coefficient ideal at every depth is
\[
 (n!,p^{(N-a)_+})\subset R/p^N R .
\]
\abcproof{ortho}
\end{introtheorem}
Proposition~\ref{orthfinite} bounds the higher thresholds at depth zero
in every rank and determines them in ranks three and four.
The lower bound uses contractions at the first degree of each parity. Corollary~\ref{orthvolume} relates the measured
precision to the integral exterior image in \cite{xvii}.

For unramified coefficients we use \eqref{precision} with
\(\mathcal O\) in place of \(R\), retaining \(p\) as uniformizer.
The norm in this setting is the product over the embeddings.
Superscripts on Frobenius index the embeddings, independently of
tensor positions.
\begin{introtheorem}[Unramified tensor induction]\label{weil7}
Let \(\mathcal O/R\) be unramified of degree \(l\ge1\), with
Frobenius \(\sigma\) and norm \(N\). Write \(V_i=\mathcal O^2\)
with action \(g\mapsto\sigma^i(g)\), and put
\[
 \mathcal T_d=\bigotimes_{i=0}^{l-1}V_i^{\otimes d},\qquad
 \mathcal W_d=\mathcal T_d\otimes(N\circ\det)^{-d/2}
 \quad(d\ \text{even for the twist}).
\]
All products here are over \(\mathcal O\). For positive even degree
the losses are independent of \(l\). More precisely,
\[
 \eta(\mathcal T_d,\SL_2(\mathcal O))=\eta(T_d,\SL_2(R)),\qquad
 \eta(\mathcal W_d,\GL_2(\mathcal O))=\eta(W_d,\GL_2(R)).
\]
Thus Theorem~\ref{C} applies with the degree per embedding, even if
\(p\mid l\). For odd \(d\) the special linear equality still
holds if \(p=2\) or \(l\) is odd. For odd \(d,p\) and even \(l\)
a necessary and sufficient condition for loss at least \(h\) is
\(d\ge 3p^h-2\).
\abcproof{induct7}
\end{introtheorem}
The actions in these equalities use a single matrix with all its
conjugates. In particular there is no independence assumption on
the factors. The restriction to unramified extensions is used in
separating the infinitesimal operators and the residual weights.

Allow the degree to depend on the embedding. Denote the resulting
tensor by \(\mathcal T_{\mathbf d}\), with \(d_i\ge0\), and in
even block degrees put
\[
 \mathcal W_{\mathbf d}=\mathcal T_{\mathbf d}\otimes
 \prod_{i=0}^{l-1}(\sigma^i\circ\det)^{-d_i/2}.
\]
For \(h\ge1\) put \(Q=p^{h-1}\), \(k=p^h-1\), \(M=(p-1)Q\).

\begin{introtheorem}[Unequal degrees]\label{profile8}
Suppose all \(d_i\) are even and at least \(2k\). Consider either
\(\mathcal W_{\mathbf d}\) for \(\GL_2(\mathcal O)\) at odd \(p\),
with \(s=2\), or \(\mathcal T_{\mathbf d}\) for \(\SL_2(\mathcal O)\)
at \(p=2,\ h\ge2\), with \(s=1\). Then loss at least \(h\)
is equivalent to
\[
 \min_i d_i\ge 2k+sM
 \quad\text{or}\quad
 \max_i d_i\ge 2k+spQ.
\]
At odd \(p\), if at least half of these even degrees are strictly
below \(2k+M\), the special linear action also has loss at least
\(h\) exactly when \(\max_i d_i\ge 2k+2pQ\).

Finally let \(p\) be odd and consider the special linear action with
exactly two odd degrees. Assume
\[
 2k-Q\le d_i\le 2k+pQ\quad(d_i\text{ odd}),\qquad
 2k\le d_i\le 2k+pQ\quad(d_i\text{ even}).
\]
On each of the two cyclic arcs between odd indices, if the
\(m\) intermediate degrees include any below \(2k+M\), assume
one such degree lies among the first \(\lceil m/2\rceil\).
Loss at least \(h\) occurs exactly when at least one odd degree is
\(2k+pQ\) and every intermediate degree going forward cyclically
from that index to the next odd index is at least \(2k+M\).
\abcproof{profileproof8}
\end{introtheorem}
Thus even for two embeddings neither the minimum nor the maximum
alone determines the loss. The thresholds concern integral lifts
in the full tensor product with conjugate actions. The polynomial
coinvariants in \cite{deng} and vector invariants in \cite{csw}
provide comparisons for different coefficient or precision
problems. No novelty is asserted for cyclic carries or transfer
as such.

For instance at \(p=3\) and \(l=2\), the first odd degree
with positive loss is seven, whereas for \(l=1\) no odd degree
has positive loss.

For context, the twisted tensor decompositions of Doty and Henke
\cite{dh7} concern simple modules for the algebraic group in
positive characteristic. The quadratic case of tensor induction
also occurs in Asai representations, for example in
\cite{hl7} on local factors. Here we study the restriction to
the matrix group, without adjoining an operator permuting the
blocks. The issue is the exact lifting threshold over all
prime powers. No novelty is claimed for the tensor induction
construction, the Hermitian model in Proposition~\ref{orthfinite},
or the theory of simple modules in the residue field.

\subsection{Rotation of the weight order}
Set \(s=1\) for the special linear action and \(s=2\) for the
corrected action at odd \(p\), the latter requiring even degrees.
Indices are cyclic modulo \(l\). Call \(u\) admissible if it has
nonnegative entries in \(s\Z\), is not identically zero, and with
\(v_i=pu_i-u_{i-1}\) satisfies
\[
 Qv_i\equiv d_i\pmod2,\quad Q|v_i|\le d_i,\quad
 d_i\ge 2k+Qv_i\quad(v_i>0).
\]
The basic weight argument in Proposition~\ref{carry8} only gives
positive total sum.

\begin{introtheorem}[Nonnegative carries and sharp profile tests]\label{rotate9}
An admissible vector is necessary for loss at least \(h\).
An admissible vector with \(\max_i u_i\le p-1\) suffices if
\(h=1\), or if \(d_i\ge 2k-Q u_{i-1}\) whenever \(u_i=0\).
Consequently for \(\max_i d_i<2k+pM\) admissibility gives an
equivalence at \(h=1\) without any lower bounds, and at every
\(h\) when \(d_i\ge2k\) for even degrees and \(d_i\ge 2k-Q\)
for odd degrees.

At odd \(p\) for the special linear group, if all degrees are even
and at least \(2k\), loss at least \(h\) is equivalent to
\[
 \min_i d_i\ge 2k+M\qquad\text{or}\qquad
 \max_i d_i\ge 2k+2pQ .
\]
There is no upper bound on the degrees in this assertion.
\abcproof{rotateproof9}
\end{introtheorem}

Proposition~\ref{gap9} proves that the two original tests in
Proposition~\ref{carry8} are inequivalent. We also remove the arc
hypothesis of Theorem~\ref{profile8} in Section~\ref{rotateproof9}.

\subsection{Reduction to one residual calculation}
Here we allow both actions of Theorem~\ref{weil7} at every prime.
Put \(q=p^l,\ Q=p^{h-1},\ r=Q-1\). For any list
\(\mathbf b=(b_0,\ldots,b_{l-1})\) of nonnegative integers,
write \(S(\mathbf b)\) for the following finite test.
On the tensor of degrees \(b_i\) over \(\F_q\), with matrices
raised entrywise to \(p^i\) in block \(i\), take the fixed space
of \(\SL_2(\F_q)\). Test whether some fixed tensor has a nonzero
coefficient on a word with unequal letter counts in at least one
block. For the corrected action at odd \(p\) use even \(b_i\)
and the determinant-corrected \(\GL_2(\F_q)\) instead. At two
the test always uses the special group. One can perform this
test by ordinary linear elimination.

Call \(\mathbf b\) feasible at \(\mathbf d,h\) if for every \(i\)
\[
 d_i\ \ge\ 2r+Qb_i,\qquad d_i\equiv 2r+Qb_i\pmod2.
\]
For the corrected action require also that all \(b_i\) be even,
except that at \(p=2,\ h\ge3\) one may alternatively take all
\(b_i\) odd. Recall that the corrected action always requires
even \(d_i\).

\begin{introtheorem}[Normalization of lifting precision]\label{reduce10}
Suppose \(d_i\ge 2r\) for every \(i\). At any precision \(h\ge1\),
loss at least \(h\) is equivalent to \(S(\mathbf b)\) for some
feasible \(\mathbf b\). One need only try the coordinatewise
maximal feasible list in each parity pattern. There is at most one
pattern at odd primes and at most two for the corrected action
at two. Furthermore one can replace
each entry of such a list by the largest integer of the same
parity at most \(\min(b_i,4(q-1)+1)\).
\abcproof{shiftproof10}
\end{introtheorem}

In particular a single finite table over \(\F_q\), independent
of the precision, handles arbitrarily large carries in this region.
The threshold \(2r=2p^{h-1}-2\) allows blocks much shorter than
\(2k=2p^h-2\). For shorter blocks still, Proposition~\ref{finite10}
gives a finite test by smaller integral modules and
Corollary~\ref{single10} gives the closed single-block answer.
The proof passes through an explicit chain of contractions and
a lifting argument on the indecomposable summand of highest weight.
We use standard tilting theory \cite{tilt10} for its structure.

\subsection{Removing the lower bounds on the degrees}
A block with \(d_i<2r\) will be called short for precision \(h\).
Extend the definition of feasibility as follows. At short blocks
require \(d_i\) even and \(b_i=0\), in place of the two size
and parity tests involving \(2r+Qb_i\). Keep the corrected parity
condition on the \emph{entire} list, including these zeros.

\begin{introtheorem}[Arbitrary profiles at arbitrary precision]\label{sparse11}
For every \(p,l,h\) and all nonnegative degrees \(\mathbf d\), loss
at least \(h\) is equivalent to \(S(\mathbf b)\) for some list
feasible in this extended sense. Maximal lists by parity and
the cutoff \(4(q-1)+1\) in Theorem~\ref{reduce10} suffice.
In particular changing any number of short even degrees to zero
preserves the answer at this precision.
\abcproof{sparseproof11}
\end{introtheorem}

This reduction is uniform in \(h\) at fixed \(p,l\). Missing
blocks prevent the projectivity argument of Lemma~\ref{lift10}
from applying directly. The needed vanishing of first cohomology
still holds for the earlier layers. Its proof uses the digit
formula for tilting modules and interpolation of cocycles on the
finite upper triangular group. Corollary~\ref{sharp11} gives an
exact example with two occupied embeddings and arbitrarily many
empty ones.

\subsection{Counting every Smith multiplicity}
We now replace the residual fixed-space calculation by integer
operations. We also count all invariant directions at every precision,
including those in summands that are not minimal witnesses.

Use the unramified ring and the two actions of Theorem~\ref{weil7},
with arbitrary degrees as in Theorem~\ref{sparse11}. For either
acting group let \(G_a\) be its principal subgroup of depth \(a\ge1\),
and \(G_0\) the whole group, in this subsection and
Section~\ref{allproof12} only. The corrected action requires all
degrees even. The following rules define nonnegative integers.

Write \(D_b(X)=X^b+X^{b-2}+\cdots+X^{-b}\) for \(b\ge0\). For
\(n+1=c p^k+\sum_{j<k}c_jp^j\) in base \(p\), \(c>0\), put
\[
 C_n(X)=\sum_{\epsilon}D_{c p^k+\sum_{j<k}\epsilon_jc_jp^j-1}(X).
\]
Choose signs independently at the nonzero lower digits only. Let
\(A_d(n)\) be the coefficient of \(C_n\) in \((X+X^{-1})^d\).
In this and every subsequent expansion in the \(C_n\), subtract
the multiple with the current highest exponent first.

For a list \(\mathbf m\) of nonnegative indices define a weighted
count \(J(\mathbf m)\). Start with weight one and a bit initially
zero. While some index \(x\ge2p-1\) occurs at position \(i\), put
\[
 u=p-1+((x+1)\bmod p),\qquad v=(x-u)/p.
\]
Replace \(x\) by \(u\) and send \(v\) to position \(i+1\bmod l\).
If that position now has index \(y\), branch to index \(z\) with
multiplier the coefficient of \(C_z\) in \(C_y C_v\). For \(l=1\)
use \(y=u\). In the corrected action at odd primes add \(v\bmod2\)
to the bit on each transmission from \(l-1\) to zero. At termination
sum the branch weights for which
\[
        x_i\in\{0,2p-2\}\quad\text{at every position},\qquad
        \text{bit}=0 .
\]

Write \(B_h\) for the number of Smith valuations at least \(h\)
of the differences on our tensor for \(G_a\), assigning valuation
\(+\infty\) to each zero column in Smith form. For \(h>a\) set
\(t=h-\max(a,1)\), \(P=p^t\). Reduce an index \(n\) by the rule
\[
 R_t(n)=
 \begin{cases}
 m& n=2(P-1)+Pm,\quad m\ge0,\\
 0& n=2(p^j-1),\quad 0\le j<t,\\
 \text{rejected}&\text{otherwise}.
 \end{cases}
\]
Retain a tuple \(\mathbf n\) only when all \(m_i=R_t(n_i)\) exist.
In the corrected action at two require all \(m_i\) even, allowing
also all odd exactly when \(a\le1,\ t\ge2\).

\begin{introtheorem}[All elementary divisors in rank two]\label{tails12}
For arbitrary \(p,l,\mathbf d,a\) as above,
\(B_h=2^{\sum_i d_i}\) for \(0\le h\le a\). For \(h>a\),
\[
 B_h=\sum_{\mathbf n\ \mathrm{retained}}
 \left(\prod_i A_{d_i}(n_i)\right)
 \begin{cases}
 J(\mathbf m)& a=0,\\
 \prod_i C_{m_i}(1)& a>0.
 \end{cases}
\]
It suffices to take \(0\le n_i\le d_i\) with \(n_i\equiv d_i\bmod2\).
The multiplicity of \(h\ge0\) is \(B_h-B_{h+1}\). The multiplicity
of infinity is \(B_\infty=\prod_i c(d_i)\), where
\(c(2s)=\binom{2s}{s}/(s+1)\) and \(c(2s+1)=0\).
The count is independent of the order of transmissions.
\abcproof{allproof12}
\end{introtheorem}

In particular \(B_h>B_\infty\) tests for loss at least \(h\ge1\).
For the residual test alone Corollary~\ref{letters12} gives
a carry rule on at most \(2(2p-1)^l\) states, with no character
expansions. In degree eight with \(p=2,l=1,a=0\), the special
linear action has \(28\) entries of valuation one and one of
valuation two. The corrected action has \(29\) entries of valuation
one and none of valuation two. Both have fourteen infinite entries.

The character formula and tensor decompositions come from
\cite[Propositions 3.3 and 3.4]{tilt10}. Related finite-group
tensor walks appear in \cite[Sections 3--4]{bdlt12} and
\cite{mcd12}. We keep projective contributions, and the branch
weights record fixed directions. The additional integral problem
is to determine precisely which directions survive each successive
level. Corollary~\ref{group12} gives the full primary decomposition
for the modular group with tensor coefficients.
Proposition~\ref{levels12} uses two level-independent integer matrices
for first cohomology with arbitrary algebraic coefficients over
\(\Z\) in every special linear rank.
Corollary~\ref{joint12} permits arbitrary linked determinant
subgroups at different depths with a continuous character twist.

\subsection{Computing the multiplicities in higher rank}
Here are three alternatives to the digit rule in rank two.
They apply to a stack \(\Phi\) of \(s\ge1\) endomorphisms of
\(T_{n,d}\) commuting with place permutations, with \(d\ge1\).
For example they apply to differences of tensor actions and to
the two matrices in Proposition~\ref{levels12} on tensor powers.
The stack of tests \(A_1,\ldots,A_s\) is the single map
\(x\mapsto (A_1 x,\ldots,A_s x)\) into \(T_{n,d}^{\oplus s}\).
For \(h\ge0\) write \(B_h(\Phi)\) for the number of Smith
valuations at least \(h\), with a zero column counted as infinite.
A query for one such number specifies a finite \(h\).
An entry can be supplied by its two word indices and the test
number, to the precision requested.

\begin{introtheorem}[Three computations of the Smith tails]\label{compress13}
The following statements hold in every rank \(n\ge2\).
\begin{enumerate}
\item Put \(b=\min(d,p-1)\), \(t=\lceil d/b\rceil\).
There is a signed formula using at most \((b+1)^{nt}\) stacks
on tensor products of symmetric powers, each of rank at most
\((b+1)^{n(n-1)t}\). Here rank refers to the source.
The coefficients depend only on \(n,d,b\).
For the two integral stacks of Proposition~\ref{levels12} on
\(T_{n,d}\), each tail is computable in polynomial time in
\(d,1+h,\log(2p)\) for fixed \(n\) and any fixed lower bound
\(p/d\ge\epsilon>0\).
\item At every prime one can instead use \(k+1\) stacks of ranks
at most
\[
 n^{d-qk}\left(\frac{n^q+(q-1)n}{q}\right)^k,\qquad
 q=\begin{cases}2&p\ne2,\\3&p=2,\end{cases}
 \quad k=\lfloor d/q\rfloor .
\]
This reduces the exponential base at fixed \(n\).
\item For all primes, with or without permutation symmetry, the
tail can be found by a deterministic recurrence on individual
entries using working space polynomial in
\(d\log(2n),\log(2s),1+h,\log(2p)\), in addition to the space
for one entry query. In particular for the two integral stacks
all local multiplicities, including the infinite multiplicity,
are computable in polynomial space in \(d,\log(2n),\log(2p)\).
\end{enumerate}
\abcproof{compressproof13}
\end{introtheorem}
The first rule also gives subexponential dependence on \(d\)
when \(p\to\infty\) at fixed rank, apart from polynomial factors
in precision and bit lengths. The last rule avoids storing any
exponentially wide matrix. Its running time can be large. We do
not claim polynomial running time at fixed small primes in higher
rank. Section~\ref{compressproof13} gives the coefficients and
explains the distinction between commuting on words and having an
efficient description of the induced endomorphisms.

\subsection{A polynomial calculation and a distribution law}
There is a different way to process the cyclic rule in rank two.
Instead of retaining one index at every embedding, we keep only
the number of transmissions across a cut. The local paths have to
be counted with their multiplicities.

\begin{introtheorem}[A trace formula of polynomial size]\label{ptrace14}
In Theorem~\ref{tails12} put \(D=\sum_i d_i\). All Smith
multiplicities, including the one at infinity, can be returned
as a list of distinct values with binary multiplicities in
deterministic time polynomial in
\[
                 1+D,\quad l,\quad\log(2p),\quad\log(2+a).
\]
Both the special and the corrected actions are included, with
their original parity conditions. At depth zero each positive-precision tail is a
sum of at most two traces of products of \(l\) integer matrices of size \(D+1\),
with a parity filter in odd characteristic when corrected, as specified
in Lemma~\ref{traffic14}. In particular the two stacks of
Proposition~\ref{levels12} on standard tensor powers of rank two
can be treated in polynomial time uniformly in the prime.
\abcproof{traceproof14}
\end{introtheorem}
The dependence on \(D\) is polynomial in the sum of the degrees,
not their binary length. Each embedding is supplied explicitly,
including empty ones.

In arbitrary rank \(n\ge2\) consider the two stacks on \(T_{n,d}\)
formed from all ordered elementary additions minus the identity
at parameter one (\(\mathcal U\)) or their derivatives at zero
(\(\mathcal D\)). For \(h\ge1\) set \(m=n^2-1\) and define
\[
\begin{array}{c|cc}
 \Phi & a_h & z_h \\ \hline
 \mathcal D & p^{hm} & \gcd(n,p^h)\\
 \mathcal U & |\SL_n(\F_p)|p^{(h-1)m} &\gcd(n,(p-1)p^{h-1}).
\end{array}
\]
Here \(|\SL_n(\F_p)|=\big(\prod_{j=0}^{n-1}(p^n-p^j)\big)/(p-1)\).
Write \(b=(n^2+2n)p^h\).

\begin{introtheorem}[Proportions of liftable columns]\label{law14}
For either stack the tail \(B_h(\Phi)\) is zero if \(z_h\nmid d\).
In all cases
\[
 \left|\frac{B_h(\Phi)}{n^d}
       -{\bf1}_{z_h\mid d}\frac{z_h}{a_h}\right|
 \le \exp\!\left(-\lfloor d/b\rfloor n^{-2b}\right).
\]
For fixed \(n,p,h\) the error is exponentially small in \(d\).
Choose one of the \(n^d\) Smith entries uniformly, including zeros.
Along any residue class of \(d\) modulo \(n\) the resulting valuations,
with infinite entries replaced by zero, converge in distribution
to the law on nonnegative integers with the displayed main terms
as its positive tails. Their moments of all real orders
\(s>0\) converge to those of that law, as do the exponential
moments of parameter \(0<\theta<\tfrac{n-1}{2}\log p\).
\abcproof{lawproof14}
\end{introtheorem}
This estimate uses no bound on the dimensions of tilting modules
along the walls. The concern about such bounds already appears
in \cite[Remark 2D.1]{cot14} in connection with \cite{lw14}. In the finite
group case a substantial literature studies projective summands
of tensor powers and the size of the complementary part,
including \cite{bs14,cot14}. Here an integral lifting step is
needed to apply that idea to every precision. At fixed small
primes this distribution estimate leaves open exact polynomial
time in general rank.

A small higher-rank case illustrates a different approach for
the very first tail. Here a Sylow subgroup controls the entire
remaining computational cost after the projective contributions
have been removed.
\begin{introproposition}[The unit test in dimension three at two]\label{three14}
For \(n=3,\ p=2\), the dimension
\[
 B_1(\mathcal U)=
 \dim_{\F_2}\big((\F_2^3)^{\otimes d}\big)^{\SL_3(\F_2)}
\]
is computable deterministically in polynomial time in \(1+d\).
\abcproof{threeproof14}
\end{introproposition}

\subsection{Varying precision and saturation}
We give a uniform tail estimate, in addition to the fixed-precision
law. Continue with the two integral stacks of Theorem~\ref{law14}.
Write \(B_\infty\) for the common dimension of their rational
kernels, \(m=n^2-1\), \(P=p^h\), and put
\[
 q_{\mathcal D}=P,\qquad q_{\mathcal U}=P/p.
\]
\begin{introtheorem}[Moving precision and critical moments]\label{moving15}
For either stack \(\Phi\), every \(d,h\ge1\), and constants
\(C_n,c_n>0\) depending only on \(n\), one has
\[
 \begin{split}
 0\le\frac{B_h(\Phi)-B_\infty}{n^d}
   &\le C_n q_\Phi^{-m}\exp(-c_n q_\Phi^2/d),\\
 \left|\frac{B_h(\Phi)}{n^d}
    -\mathbf1_{z_h\mid d}\frac{z_h}{a_h}\right|
   &\le C_n\exp(-c_n d/P^{n+1}).
 \end{split}
\]
Thus at fixed rank there is relative convergence in the nonzero
central classes whenever \(P^{n+1}\log(2P)=o(d)\).
For fixed \(n,p\), replace the infinite valuations by zero as in
Theorem~\ref{law14}. Along any progression modulo \(n\) on which
\(z_h\mid d\) for every \(h\), the exponential moments with
parameter \(\theta>0\) converge to finite limits exactly for
\(\theta<m\log p\). At equality they grow as
\(\Theta_{n,p}(\log d)\), and above it they tend to infinity.
On every other progression the valuations after replacement
are bounded uniformly in the degree.
\abcproof{movingproof15}
\end{introtheorem}
The upper bound uses a count of possible values of a pairing
between two Weyl modules. For the second bound we use the
Steinberg representation, as in the tensor growth argument
of \cite[Section 2]{cot14}. The additional comparison with a
homogeneous coordinate space gives many copies of the regular
module with its central character specified. Neither estimate
requires upper bounds on dimensions of individual tilting modules.

The next application keeps track of the exact index when
a correspondence has a denominator at the test prime.
For \(a,h\ge1\) put
\[
 q_{p,a}(h)=
 \begin{cases}
  2^{\max(1,h-1)}&(p,a)=(2,1),\\
  p^h&\text{otherwise}.
 \end{cases}
\]
Let \(E/k,p,a,F\) be as in Theorem~\ref{D}, and put
\(V_E=\HH^1_{\mathrm{\acute et}}(E_{\bar k},R)\).
Let \(i:V_E\to L\) be an injective \(G_k\)-equivariant map
of free rank-two \(R\)-modules. Write \(u\le v\) for its Smith
valuations and \(\delta=v-u\). On \(L^{\otimes 2r}(r)\) let
\(I_r\) be the \(G_F\)-invariants and let \(C_r\) be the span
of the images under \(i^{\otimes 2r}\) of the corrected diagonal
products on the \(2r\) factors of \(E\), with the indicated twist.
\begin{introtheorem}[Saturated elliptic lattices]\label{satur15}
One has \(\delta\le a\). For every \(r\ge1\),
\[
 C_r=p^{r(u+v)} I_r,\qquad
 \operatorname{rank}_R I_r=\binom{2r}{r}/(r+1).
\]
The precision loss on \(L^{\otimes 2r}(r)\) over \(F\) is
\[
 a+\max\left(\{0\}\cup
 \left\{h\ge1:r\ge p^{(h-\delta)_+}-1+q_{p,a}(h)\right\}\right).
\]
If \(E[p]\) is irreducible over \(k\), then \(\delta=0\).
\abcproof{saturproof15}
\end{introtheorem}
Corollary~\ref{oddcycle15} applies the theorem to the saturation
of an elliptic summand in any odd cohomological degree. The
index is for the specified system of cycle classes. An integral
correspondence with larger image, or other cycles on the variety,
can give a smaller index.

Theorem~\ref{rankn} detects the first degree in each progression
where the derivative stack has a finite Smith valuation at least
\(h\). At this degree one can usually count all such columns.
\begin{introtheorem}[Multiplicity at the first degree]\label{edge15}
Let \(1\le \beta\le n/\gcd(n,P)\), \(P=p^h\), \(h\ge1\),
and \(d=n(P-1)+P\beta\). Then
\[
 B_h(\mathcal D)-B_\infty=\binom{n+\beta-1}{n-1}+\epsilon,
\]
where \(\epsilon=0\) unless \((n,p,\beta)=(4,3,4)\), in which case
\(0\le\epsilon\le1\) and \(\epsilon=1\) for \(h=1\). In particular there are exactly \(n\)
such columns at the smallest degree across all progressions.
\abcproof{edgeproof15}
\end{introtheorem}

\subsection{Relative convergence at quadratic scale}
Keep \(n,p,h,d,m,P,\Phi,a_h,z_h\) as in
Theorems~\ref{law14} and~\ref{moving15}. We can reach the
same scale for both inequalities and both stacks, uniformly
also in the prime.

\begin{introtheorem}[Uniform approximation of the two tails]\label{quad16}
There are constants \(c_n,C_n>0\) depending only on \(n\)
such that
\[
 \begin{aligned}
 0\le\frac{B_h(\Phi)-B_\infty}{n^d}
   &\le C_n P^{-m}\exp(-c_n P^2/d) &&(d\ge1),\\
 \left|\frac{B_h(\Phi)}{n^d}
       -\mathbf1_{z_h\mid d}\frac{z_h}{a_h}\right|
   &\le C_n P^{-m}\exp(-c_n d/P^2) &&(d\ge P^2).
 \end{aligned}
\]
In particular, for fixed \(n\) there is relative convergence
in all nonzero central classes whenever \(p^{2h}=o(d)\).
This holds also for the tail with the infinite entries removed.
\abcproof{quadproof16}
\end{introtheorem}

For the derivative stack put \(\alpha_\Phi=1\) and
\(z_\infty=p^{v_p(n)}\). For the addition stack put
\(\alpha_\Phi=|\SL_n(\F_p)|/p^m\) and
\(z_\infty=p^{v_p(n)}\gcd(n,p-1)\). Thus \(a_h=\alpha_\Phi P^m\)
and \(z_h=z_\infty\) for all sufficiently large \(h\).
Let \(X_d\) be the random valuation of Theorem~\ref{law14},
after replacing infinite values by zero.

\begin{introcorollary}[Sharp growth at and above the critical moment]\label{critical16}
For every \(d\) divisible by \(z_\infty\),
\[
 \mathbb E[p^{m X_d}]
 = \frac{(1-p^{-m})z_\infty}{2\alpha_\Phi}\log_p d
    +O_n(1).
\]
For fixed \(n,p\) and real \(s>m\), along these degrees,
\[
 \mathbb E[p^{s X_d}]\asymp_{n,p,s} d^{(s-m)/2}.
\]
\abcproof{quadproof16}
\end{introcorollary}

The change in the relative estimate comes from using one
Frobenius layer at a time. Several small simple modules can
be combined to obtain a projective summand of positive dimension
fraction uniformly in the prime. We keep filtrations of rational
modules until the last layer, since a choice of a direct summand
after restriction to a smaller kernel need not be respected
by a larger one. In the addition case, interpolation on the
whole finite grid recovers a factor of \(p\) in the scale
of the first estimate.

\subsection{A necessary condition at the exceptional rectangle}
In the exceptional case of Theorem~\ref{edge15} put
\(t=2P-1\), \(d=4t\). Write \(Z\) for the sum of all words
with each letter occurring \(t\) times, and \(C_j\) for
the reductions modulo three of balanced integral tensors
annihilated modulo \(3^j\) by the derivative stack. A cycle
\(\sigma\) of three letters acts by renaming the letters
in each word. Put \(N_\sigma=1+\sigma+\sigma^2\).

Let \(A\) be the balanced word lattice and \(B\) the direct sum
of the lattices on the corresponding target contents of the
derivative stack, with a separate summand for each ordered pair.
For a fixed \(\sigma\), choose one word per orbit. Write
\(A_0\) for their span. Define \(x_0\in A\) by coefficients
\((0,-1,-2)\) on each triple \((w,\sigma w,\sigma^2 w)\)
starting at the chosen word. Put
\[
      L_{h-1}=\mathcal D A+3^{h-1}B.
\]

\begin{introproposition}[A cyclic norm obstruction]\label{norm16}
Suppose \(h\ge2\). If \(\epsilon=1\), then
\(\bar Z\in N_\sigma C_{h-1}\) for every three-cycle.
In fact there is a balanced integral tensor \(y\) with
\(\mathcal D y\equiv0\bmod 3^{h-1}\) and
\(N_\sigma y=Z\) over the integers. Moreover an exceptional
lift cannot have all its divided images of order \(P\)
invariant under permutations of positions modulo nine.

An exact test for \(\epsilon=1\), using any one three-cycle,
is solvability in \(z\in A_0/3A_0\) of
\[
          \mathcal D N_\sigma z=-\mathcal D x_0
                       \quad\text{in } L_{h-1}/3L_{h-1}.
\]
\abcproof{normproof16}
\end{introproposition}

The first test involves one fewer digit. The second rules out
simply lifting the word sums obtained after taking the divided
images. For the exact test the image lattice is needed only
modulo \(3^{h-1}\), and the last linear system is over
\(\F_3\) with one variable per orbit. Its size still grows
exponentially with the degree.

\subsection{The transition in rank two}
For a single plane over \(\Z_p\), a binomial formula gives the
whole transition between the two estimates of Theorem~\ref{quad16}.
Use the special or corrected action of Theorem~\ref{tails12} with
one embedding, depth \(a\ge0\) and degree \(d\ge1\).
The corrected action requires even \(d\). At precision \(a+h\), \(h\ge1\), set
\[
 P=p^h,\qquad Q=\begin{cases}P/p&a=0,\\0&a>0.\end{cases}
\]
Write \(N=B_{a+h}-B_\infty\). In the special case this is
\(B_h(\mathcal U)-B_\infty\) at depth zero and
\(B_h(\mathcal D)-B_\infty\) at every positive depth by
Proposition~\ref{levels12}. For \(j\in\Z\) put
\[
 w_d(j)=\binom d{(d+j)/2},\qquad
 \Delta_d(j)=w_d(j-2)-2w_d(j)+w_d(j+2),
\]
with zero for a nonintegral or out-of-range lower argument.
Form a multiset \(\mathcal L\) by including one copy of
\[
     \lambda=2r+(1-Q/P)u+(1+Q/P)v
\]
per triple \(r\ge1,\ u,v\ge0,\ u+v>0\) of integers such that
\(P\lambda\equiv d\bmod 2\). In the corrected case impose
\(u+v\) even, except when \(p=2,\ a\le1,\ h-\mathbf1_{a=0}\ge2\).
Define for \(x>0\)
\[
 \Psi_{\mathcal L}(x)=4\sqrt{2/\pi}\,x^3
  \sum_{\lambda\in\mathcal L}
      ((\lambda x)^2-1)\exp(-(\lambda x)^2/2).
\]

\begin{introtheorem}[A binomial formula and the quadratic transition]\label{transition17}
With the preceding choices one has
\[
 N=\sum_{\lambda\in\mathcal L}\Delta_d(P\lambda),
 \qquad
 \frac{P^3 N}{2^d}=\Psi_{\mathcal L}(P/\sqrt d)
                     +O\big(d^{-1}\exp(-cP^2/d)\big)
\]
with absolute constants, \(c>0\). Only \(P\lambda\le d+2\)
is needed in the exact sum. For the two special stacks on a
fixed parity class allowed by \(z_\infty\), the multiset
stabilizes for \(h\ge2\) at fixed \(p\). Its profile is
strictly positive on \((0,\infty)\) and tends to
\(z_\infty/\alpha_\Phi\) at zero.
\abcproof{transproof17}
\end{introtheorem}

For instance, for \(\mathcal U\) at two with \(h\ge2\) and even \(d\),
the smallest \(\lambda\) is \(5/2\), attained once. The first
nonzero finite count occurs at \(d=5P/2-2\) and equals one.
As \(p\) tends to infinity the addition profile in even degree
converges locally uniformly to the derivative profile at two
in even degree. Indeed the parity condition becomes automatic
at odd primes and the three coefficients tend to \(2,1,1\).
On compact subintervals of \(x>0\) the defining sum has a
common summable majorant since \(\lambda\ge (r+u+v)/2\).

\begin{introcorollary}[Periodic terms in exponential moments]\label{period17}
Fix a prime, \(n=2\), either special stack, and a parity of \(d\)
with \(z_\infty\mid d\). Write \(\Psi\) for the stabilized
profile, \(A=z_\infty/\alpha_\Phi\) and \(t=\tfrac12\log_p d\).
There is a continuous one-periodic function \(C\) such that
\[
 \mathbb E[p^{3X_d}]
  =(1-p^{-3})A t+C(t)+O_p\big(d^{-1}\log(2d)\big).
\]
For every fixed \(s>3\),
\[
 \frac{\mathbb E[p^{sX_d}]}{d^{(s-3)/2}}
 = (1-p^{-s})\sum_{j\in\Z} p^{(s-3)(j-t)}\Psi(p^{j-t})
       +O_{p,s}\big(d^{-1}+d^{-(s-3)/2}\big).
\]
The leading function in the second formula is continuous,
positive and one-periodic. Both \(C\) and this leading function
have least positive period one. In particular neither is constant.
\abcproof{transproof17}
\end{introcorollary}

Proposition~\ref{window18} describes the critical window.
If \(t=\frac12\log_p d\), exponential reweighting of the critical
law by \(e^{u X_d/t}\) produces, for bounded real \(u\), a limiting
density proportional to \(e^{uy}\) on \(0\le y\le1\), with uniform
error \(O(1/t)\) for the distribution functions. In the complex
\(u\)-plane Corollary~\ref{zeros18} finds one simple zero near
each fixed nonzero multiple of \(2\pi\mathrm i\). For a plane,
its first displacement recovers the function \(C\) above.
Proposition~\ref{band19} treats all nonzero indices up to
a small constant times \(t\), in every fixed rank, uniformly
in the prime. The equation for these zeros is obtained by
separating two exponential terms. For a related analytic idea
in a different setting, see the two-phase equations for
partition function zeros in \cite{zeroslit19}. Here the input
is a pair of uniform estimates for Smith tails, and in rank two
Corollary~\ref{bandplane19} gives an explicit periodic
displacement even for indices of order \(t\). At any sufficiently
small nonzero limiting ratio \(k/t\) its least period is one.
Corollary~\ref{boundary19} also identifies the exponential
laws at both ends of the real critical window.

Periodic functions of the logarithm also occur in asymptotics
for the number of indecomposable summands in modular tensor
powers \cite{ceot17,lar17,ls17}. Here the statistic is a moment
of the finite elementary divisors. Its periodic term comes
from sampling the same transition at all prime-power scales.
The least periods are detected by the rational support of the
multiset in Theorem~\ref{transition17}. At the critical exponent
we first subtract the uniform part in each logarithmic interval.
Proposition~\ref{multitrans17} extends the transition law to
unequal degrees at fixed prime and any fixed number of
embeddings. Positivity there follows from minimal nonzero
coefficients and monotonicity in precision.

\subsection{From a torsion field to the original base}
There is a further arithmetic application to restrictions of
scalars. Use the torsion field \(F/k\) of Theorem~\ref{D}, put
\(J=[F:k]\) and \(X=\operatorname{Res}_{F/k}E_F\).
For \(N=bJ,\ b\ge1,\ 0<c<N\), if \(p\mid J\) and
\(p\nmid 2c\), Proposition~\ref{lossres20} gives
\[
 \eta\big(\HH^{2c}_{\mathrm{\acute et}}
             ((X^b)_{\bar k},R(c)),G_k\big)
       =\gamma_{p,a}\big(2\min(c,N-c)\big).
\]
The integral target is generated by transfers of products
of corrected diagonals and point classes. Independently of
the divisibility of \(J\) and \(2c\), Proposition~\ref{weiltrans20}
recovers the quadratic transition of the corrected plane across
the entire cohomological degree. Its scale is the square root of
\(4c(N-c)/(2N-1)\), with an explicit normalization by \(J\).
Both \(J\) and the codimension may vary.
The distinction between transfer and algebraicity can be explicit.
If \(p=2\), \(4\mid J\) and \(c\equiv2\bmod4\), all integral
Tate classes are algebraic over \(k\), while the quotient by
transfers from \(F\) has exponent four or two according as
\(\operatorname{Gal}(F/k)\) contains a Klein four subgroup or
does not. See Corollary~\ref{klein20}.

The descent problem has a further solution independent of
the precise Galois image. An elementary abelian group of
order sixteen acting on the sixteen elliptic factors has
\(155\) invariant directions on the tensor with all degrees
one. Matching orbit sums span only \(149\) after reduction
modulo two. Corollaries~\ref{low22} and~\ref{range23} with
Proposition~\ref{abelian22} apply a different construction.
For every finite multiquadratic extension \(L/k\) of number
fields, every non-CM \(E/k\), \(X=\operatorname{Res}_{L/k}E_L\)
and \(b\ge1\), they give
\[
 \operatorname{CH}^c(X^b)\otimes\Z_p\twoheadrightarrow
 \HH_{\mathrm{\acute et}}^{2c}((X^b)_{\bar k},\Z_p(c))^{G_k}
 \quad\text{if }\min(c,b[L:k]-c)<16
\]
in all codimensions \(0\le c\le b[L:k]\) satisfying this
inequality, for every prime \(p\). The two endpoints use
the whole variety and the origin. In degree sixteen this
covers every codimension already for \(b=1\).
At the next boundary, Corollary~\ref{boundary24} gives
at least forty further algebraic directions per regular
thirty-two-slot orbit. Proposition~\ref{support24} uses
restrictions to words constant on subgroup orbits to give
a lower bound growing in every elementary abelian rank.
For two other actions of order sixteen the curve tests
in Corollary~\ref{curves23} reduce by
Proposition~\ref{curveindex24} to one binary condition on
each dual quotient. Proposition~\ref{polar24} gives explicit
primitive classes on supports of dimensions eight and seven
as sufficient tests. Their ground-field representatives
are still unknown.

\section{Proof strategy and dependencies}
For the exact count in rank two, Theorem~\ref{tails12} first
separates the principal congruences from the finite group action.
There are then two ways to use the residual count. Keeping track
of the number of transmissions at one cut gives the polynomial
algorithm of Theorem~\ref{ptrace14}. Instead, taking differences
of Weyl coefficients makes successive principal layers telescope
in Lemma~\ref{extract17}. A generating function for the remaining
finite action in Lemma~\ref{residue17} gives the binomial formula
of Theorem~\ref{transition17}. Its Gaussian approximation gives
Corollary~\ref{period17} after summation over the precisions.

In higher rank the estimates use two spaces bounding the
reductions of liftable tensors. The spaces agree on regular
summands. The following diagrams separate the construction of
such summands from the estimates for the complementary part.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {A single layer\\Lemma~\ref{layer16}};
\node[block] (b) at (0,0) {All layers\\Lemma~\ref{layers16}};
\node[block] (c) at (4.65,0) {Auxiliary module\\Lemma~\ref{smooth16}};
\node[main] (d) at (0,-1.65) {Relative error\\Theorem~\ref{quad16}};
\node[main] (e) at (4.65,-1.65) {Moment growth\\Corollary~\ref{critical16}};
\draw[arr](a)--(b);\draw[arr](b)--(d);\draw[arr](c)--(d);\draw[arr](d)--(e);
\node[block] (u) at (-4.65,-3.3) {First degree\\Theorem~\ref{edge15}};
\node[main] (x) at (0,-3.3) {Cyclic norm\\Proposition~\ref{norm16}};
\draw[arr](u)--(x);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (b) at (-4.65,0) {Two Weyl modules\\Lemma~\ref{pbw15}};
\node[block] (c) at (0,0) {Tableau estimates\\Lemma~\ref{gauss15}};
\node[block] (e) at (4.65,0) {Steinberg module\\Lemma~\ref{mix15}};
\node[block] (w) at (-4.65,-1.7) {Invariant bounds\\Lemma~\ref{volume14}};
\node[main] (t) at (0,-1.7) {Moving precision\\Theorem~\ref{moving15}};
\node[block] (s) at (-4.65,-3.4) {Unequal tests\\Lemmas~\ref{linear}, \ref{highest}};
\node[main] (i) at (0,-3.4) {Saturation\\Theorem~\ref{satur15}};
\node[block] (j) at (4.65,-3.4) {Odd cohomology\\Corollary~\ref{oddcycle15}};
\draw[arr](b)--(t);\draw[arr](c)--(t);\draw[arr](c)--(e);
\draw[arr](e)--(t);\draw[arr](w)--(t);\draw[arr](s)--(i);\draw[arr](i)--(j);
\end{tikzpicture}
\end{center}
The first two branches give complementary estimates. The pairing
argument controls the finite tail past the critical scale. The
Steinberg argument and the integral of Lemma~\ref{volume14}
give a relative estimate while the precision is growing slowly.
For the separate saturation result one applies Smith form to
the correspondence before studying its tensor powers.

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Letters\\Corollary~\ref{letters12}};
\node[block] (b) at (-4.65,-1.65) {Cutting the cycle\\Lemma~\ref{traffic14}};
\node[main] (c) at (-4.65,-3.3) {Polynomial time\\Theorem~\ref{ptrace14}};
\node[block] (d) at (0,0) {Integral stacks\\Proposition~\ref{levels12}};
\node[block] (e) at (0,-1.65) {Invariant volume\\Lemma~\ref{volume14}};
\node[block] (f) at (0,-3.3) {Regular part\\Lemma~\ref{reg14}};
\node[main] (g) at (0,-4.95) {Distribution\\Theorem~\ref{law14}};
\node[main] (h) at (-4.65,-4.95) {Cutoff\\Theorem~\ref{compress13}};
\node[ext] (j) at (4.65,-3.3) {Group cohomology\\\cite[Ch.~6]{wei14}};
\node[main] (i) at (4.65,-4.95) {First tail at two\\Proposition~\ref{three14}};
\draw[arr](a)--(b);\draw[arr](b)--(c);
\draw[arr](d)--(e);\draw[arr](e)--(f);\draw[arr](f)--(g);
\draw[arr](h)--(g);\draw[arr](j)--(i);\draw[arr](f)--(i);
\end{tikzpicture}
\end{center}
Theorem~\ref{ptrace14} also uses the multiplicities in
Theorem~\ref{tails12} and the comparison of levels in
Corollary~\ref{group12} and Proposition~\ref{levels12}.
Theorem~\ref{law14} uses both inclusions of Lemma~\ref{volume14}.
The arrow into Proposition~\ref{three14} uses only the regular
tensor identity and injectivity argument.
\legendtext

\begin{center}
\begin{tikzpicture}
\node[ext] (i) at (-4.7,0) {Incidence bases\\\cite{wilson,bier}};
\node[block] (s) at (0,0) {Smith criterion\\Lemma~\ref{smith}};
\node[ext] (g) at (4.7,0) {Open image\\\cite{serre,lom}};
\node[block] (t) at (-4.7,-1.8) {Weight maps\\Lemmas~\ref{bier}, \ref{pair}};
\node[block] (l) at (0,-1.8) {Deep operators\\Lemma~\ref{linear}};
\node[block] (p) at (4.7,-1.8) {Product rule\\Proposition~\ref{product}};
\node[block] (w) at (-4.7,-3.6) {Central weight\\Lemma~\ref{central}};
\node[main] (a) at (0,-3.6) {Deep tests\\Theorem~\ref{A}};
\node[block] (u) at (4.7,-3.6) {Unit lifts\\Lemmas~\ref{conjugate}, \ref{unitlift}};
\node[main] (c) at (4.7,-5.4) {Unit tests\\Theorem~\ref{C}};
\node[main] (b) at (0,-5.4) {Determinant\\Theorem~\ref{B}};
\node[main] (x) at (4.7,-7.2) {Products\\Corollary~\ref{E}};
\node[hyp] (k) at (-4.7,-5.4) {Image contains\\\(K_a\)};
\node[main] (n) at (0,-7.2) {Arbitrary rank\\Theorem~\ref{rankn}};
\node[main] (d) at (-4.7,-7.2) {Torsion field\\Theorem~\ref{D}};
\draw[arr](i)--(t);\draw[arr](s)--(l);\draw[arr](s)--(p);
\draw[arr](t)--(w);\draw[arr](l)--(a);\draw[arr](w)--(a);
\draw[arr](b)--(n);
\draw[arr](a)--(b);\draw[arr](b)--(d);\draw[arr](k)--(d);
\draw[arr](a)--(u);\draw[arr](u)--(c);\draw[arr](c)--(x);
\draw[arr](p.east)--++(.45,0)|-(x.east);
\draw[arr](g.east)--++(.8,0)--++(0,-8.25)-|(x.south);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{rankn} uses the two-letter calculations of Lemmas~\ref{bier}--\ref{central} and the valuation formula \eqref{units} in the proof of B. Lemma~\ref{pair} supplies the integral target in rank two, including the divided equations in Theorem~\ref{C}. The unit lifts use the positive-depth factorization and the correction in Lemma~\ref{highest}. Corollary~\ref{unequal} uses A and the same correction. Lemma~\ref{normblocks} gives the upper endpoints in Proposition~\ref{unithigh} and in the unit case of Proposition~\ref{spwindow}. The latter also needs the algebraic invariant theorem \cite[Theorem 1.4]{ddh} via Lemma~\ref{spdetect}, and the extremal short-root calculation of Lemma~\ref{spextreme}. Corollary~\ref{coho} applies the Smith criterion to the exact sequence for multiplication by a prime power. Proposition~\ref{simultaneous} combines the product rule with the constructions in A and C and gives Corollary~\ref{jointfield}. Proposition~\ref{hodge} uses Lemma~\ref{pair} and the Hodge circle argument. The geometric identification in Section~\ref{arith} uses the K\"unneth decomposition and the Weil pairing for both arithmetic statements.

\subsection{Precision two and the orthogonal tests}
\begin{center}
\begin{tikzpicture}[y=9mm]
\node[ext] (j) at (-4.7,0) {Tabloids of James\\\cite{hemmer6}};
\node[block] (b) at (0,0) {Incidence basis\\Lemma~\ref{bier}};
\node[block] (n) at (4.7,0) {Shift of words\\Lemma~\ref{normblocks}};
\node[block] (l) at (-4.7,-2) {Highest lift\\Lemma~\ref{linehigh}};
\node[block] (t) at (0,-2) {Sum over lines\\Lemma~\ref{line2}};
\node[block] (w) at (4.7,-2) {Lower endpoints\\Props.~\ref{unithigh} and~\ref{spwindow}};
\node[block] (c) at (-4.7,-4) {One content\\Prop.~\ref{linetest}};
\node[main] (f) at (0,-4) {\(n=3,\ p=2,\ h=3\)\\Cor.~\ref{linethree}};
\node[main] (s) at (4.7,-4) {All ranks at \(h=2\)\\Cor.~\ref{sharph2}};
\draw[arr] (b)--(l);\draw[arr] (l)--(t);\draw[arr] (n)--(t);
\draw[arr] (l)--(c);\draw[arr] (t)--(c);\draw[arr] (c)--(f);
\draw[arr] (t)--(s);\draw[arr] (w)--(s);
\draw[arr] (w.east)--++(.35,0)--++(0,-3.35)-|(f.south);
\draw[dashed,draw=citeblue] (j)--(l);
\end{tikzpicture}
\par\smallskip{\footnotesize James' tabloid criterion is proved here in the needed case. Its connecting line records prior work. The other arrows indicate proof dependencies.\par}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Orthogonal FFT\\\cite{orthfft}};
\node[block] (b) at (0,0) {Weight detection\\Lemma~\ref{orthdetect}};
\node[block] (c) at (4.65,0) {Incidence and lifts\\\ref{bier}, \ref{linear}, \ref{conjugate}};
\node[ext] (d) at (-4.65,-1.8) {Exterior operation\\\cite{xvii}};
\node[block] (e) at (0,-1.8) {Thresholds\\Prop.~\ref{orthsharp}};
\node[block] (f) at (4.65,-1.8) {Minimal counts\\Lemma~\ref{orthword}};
\node[block] (g) at (-4.65,-3.6) {Volume ideal\\Cor.~\ref{orthvolume}};
\node[main] (h) at (0,-3.6) {Orthogonal result\\Theorem~\ref{orthmain}};
\node[block] (i) at (4.65,-3.6) {Unit tests\\Prop.~\ref{orthfinite}};
\node[main] (j) at (4.65,-5.4) {Tensor induction\\Theorem~\ref{weil7}};
\draw[arr](j)--(i);
\draw[arr](a)--(b);\draw[arr](b)--(e);\draw[arr](c)--(f);
\draw[arr](d)--(g);\draw[arr](e)--(g);\draw[arr](f)--(e);
\draw[arr](e)--(h);\draw[arr](g)--(h);\draw[arr](f)--(i);\draw[arr](i)--(h);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (t) at (0,0) {Tilting digits\\\cite{tilt10}};
\node[block] (m) at (-4.7,-1.8) {Minimality\\Lemma~\ref{minimal10}};
\node[block] (c) at (0,-1.8) {Contractions\\Lemma~\ref{chain10}};
\node[block] (v) at (4.7,0) {Cycle calculation\\Lemma~\ref{cycle11}};
\node[block] (u) at (4.7,-1.8) {Earlier layers\\Proposition~\ref{vanish11}};
\node[block] (l) at (0,-3.6) {Lifting sequence\\Lemma~\ref{lift10}};
\node[main] (b) at (-4.7,-3.6) {Full profiles\\Theorem~\ref{reduce10}};
\node[main] (a) at (4.7,-3.6) {Arbitrary profiles\\Theorem~\ref{sparse11}};
\node[block] (s) at (4.7,-5.4) {Two embeddings\\Corollary~\ref{sharp11}};
\node[block] (p) at (-4.7,-5.4) {Carry bounds\\Lemmas~\ref{maxima9}, \ref{edge9}};
\draw[arr](t)--(v);\draw[arr](t)--(c);\draw[arr](t)--(u);
\draw[arr](c)--(m);\draw[arr](c)--(l);\draw[arr](v)--(u);
\draw[arr](m)--(b);\draw[arr](l)--(b);
\draw[arr](u)--(a);\draw[arr](l)--(a);
\draw[arr](p)--(s);\draw[arr](a)--(s);
\end{tikzpicture}
\par\smallskip{\footnotesize Theorem~\ref{sparse11} also uses
Lemma~\ref{minimal10} and the cutoff argument of
Theorem~\ref{reduce10}. Proposition~\ref{pairs11} sharpens
Lemma~\ref{cycle11} independently of the lifting argument.
The cycle calculation uses the incidence basis of Lemma~\ref{bier}.
The arrows record the direction of implication.\par}
\end{center}
Theorem~\ref{reduce10} uses tilting characters and tensor products
\cite{tilt10}. Lemma~\ref{chain10} realizes the infinitesimal
kernel by contractions, Lemma~\ref{minimal10} supplies necessity
and Lemma~\ref{lift10} lifts the finite group invariants.
Theorem~\ref{sparse11} uses the same chain with the cocycle
calculation of Lemma~\ref{cycle11} and Proposition~\ref{vanish11}.
Theorem~\ref{rotate9} combines a rotated ordering in Lemma~\ref{maxima9} with the contraction construction of Lemma~\ref{edge9}. Theorem~\ref{weil7} uses the incidence, conjugation and highest
weight lemmas and supplies the nonsplit rank-four construction.
The finite threshold bounds also use Theorem~\ref{C} and
Lemmas~\ref{line2}, \ref{unitlift} and \ref{normblocks}.

\begin{center}
\begin{tikzpicture}
\node[block] (c) at (-4.65,0) {Contractions\\Lemma~\ref{chain10}};
\node[ext] (t) at (0,0) {Tilting characters\\\cite{tilt10}};
\node[block] (v) at (4.65,0) {Cohomology\\Proposition~\ref{vanish11}};
\node[block] (u) at (-4.65,-1.8) {Principal layers\\Lemma~\ref{principal12}};
\node[block] (f) at (0,-1.8) {Terminal indices\\Lemma~\ref{finite12}};
\node[block] (s) at (4.65,-1.8) {Smith coordinates\\Lemma~\ref{smith}};
\node[main] (a) at (0,-3.6) {All multiplicities\\Theorem~\ref{tails12}};
\node[block] (b) at (-4.65,-3.6) {Unit carries\\Corollary~\ref{letters12}};
\node[block] (d) at (4.65,-3.6) {Primary torsion\\Corollary~\ref{group12}};
\draw[arr](c)--(u);\draw[arr](t)--(u);\draw[arr](t)--(f);
\draw[arr](f)--(a);\draw[arr](u)--(a);\draw[arr](s)--(a);
\draw[arr](v.south west)--++(-.4,-.4)--(2.35,-1.1)--(2.35,-2.5)--(a.north east);
\draw[arr](a)--(b);\draw[arr](a)--(d);
\end{tikzpicture}
\par\smallskip{\footnotesize The principal layers also use the
pairing lattice in Lemma~\ref{pair}. The finite count uses
Lemma~\ref{chain10} for the invariant line. The last application
uses Corollary~\ref{coho}. Corollary~\ref{joint12} combines
Theorem~\ref{tails12} with Proposition~\ref{product} and the
character calculation in Lemma~\ref{finite12}.\par}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Cauchy identity\\\cite{mac13}};
\node[block] (b) at (0,0) {Liftable reductions\\Lemma~\ref{sym13}};
\node[main] (c) at (4.65,0) {All ranks\\Theorem~\ref{compress13}};
\node[ext] (d) at (-4.65,-1.8) {Rank and determinant\\\cite{mul13,ber13}};
\node[block] (e) at (0,-1.8) {Individual entries\\Lemma~\ref{rec13}};
\node[block] (f) at (4.65,-1.8) {Cutoff\\Theorem~\ref{rankn}};
\draw[arr](a)--(b);\draw[arr](b)--(c);
\draw[arr](d)--(e);\draw[arr](e)--(c);
\draw[arr](f)--(c);
\end{tikzpicture}
\par\smallskip{\footnotesize The integral stacks come from
Proposition~\ref{levels12}. The independent short-block splitting
uses swaps and three-cycles.}\par
\end{center}
For the restriction of scalars we use the cycle calculation of
Theorem~\ref{D} with the image hypothesis over the splitting
field. Proposition~\ref{induce20} gives the integral coset
comparison. On each orbit of K\"unneth summands the same argument
reduces the calculation to a stabilizer. The two branches of the
calculation meet in the distribution estimate.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Coset comparison\\Proposition~\ref{induce20}};
\node[block] (b) at (0,0) {Elliptic powers\\Theorems~\ref{B}, \ref{D}};
\node[block] (c) at (4.65,0) {Plane transition\\Theorem~\ref{transition17}};
\node[block] (d) at (-4.65,-1.65) {Stabilizers\\Proposition~\ref{lossres20}};
\node[block] (e) at (0,-1.65) {Random labels\\Lemma~\ref{free20}};
\node[main] (f) at (4.65,-1.65) {Arithmetic transition\\Proposition~\ref{weiltrans20}};
\draw[arr](a)--(d);\draw[arr](b)--(d);\draw[arr](c)--(f);
\draw[arr](e)--(f);\draw[arr](d.south)--++(0,-.35)-|(f.south);
\end{tikzpicture}
\end{center}

For arithmetic descent the rational projector must retain
its integral image. The following branch uses the saturated
kernel lattice instead of multiplying equations with an
even common determinant.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.7,0) {Open image\\\cite{serre}};
\node[block] (b) at (-4.7,-1.7) {Pairings\\Lemma~\ref{pair}};
\node[block] (c) at (0,-1.7) {Matching ranks\\Prop.~\ref{sixteen21}};
\node[block] (d) at (4.7,-1.7) {Saturation\\Lemma~\ref{minors22}};
\node[main] (e) at (4.7,-3.4) {Kernel ranks\\Prop.~\ref{abelian22}};
\node[main] (f) at (0,-3.4) {Descent\\Cor.~\ref{low22}};
\node[block] (g) at (-4.7,-3.4) {Polygon argument\\Prop.~\ref{polygon20}};
\draw[arr](a)--(b);\draw[arr](b)--(c);\draw[arr](b)--(g);
\draw[arr](d)--(e);\draw[arr](c)--(e);\draw[arr](e)--(f);
\draw[arr](g)--(f);\draw[arr](c)--(f);
\end{tikzpicture}
\end{center}
\legendtext

\section{Integral coordinates and the target lattice}\label{basics}
\begin{lemma}[A test for sharpness]\label{smith}
Let \(T,S,I\) be as in \eqref{precision}. A finite subset of the tests gives the same congruences at all levels. If \(I\ne T\), then \(\eta(T,S)\) is the largest valuation of a nonzero Smith entry of the stacked matrix of those differences. Equivalently it is the largest \(h\ge0\) for which some \(x\notin I+pT\) satisfies \((g-1)x\in p^hT\) for every \(g\in S\).
\end{lemma}
\begin{proof}
All scalar rows span a submodule of the finite free dual. Since \(R\) is Noetherian, finitely many rows span that submodule. Take the tests containing them. Integral invertible row and column operations preserve the lifting problem. In diagonal coordinates with entries \(p^{e_j}\) up to units, the coordinates outside \(I\) must be multiples of \(p^{(n-e_j)_+}\). Setting those coordinates to zero proves the upper bound, and a unit vector in a position of largest \(e_j\) proves the other statements. If \(I=T\), the loss is zero by definition.
\end{proof}

Let \(M_j\) have basis \(e_A\) indexed by \(j\)-element subsets of \([d]=\{1,\ldots,d\}\), where \(e_A\) has \(f\) at positions in \(A\) and \(e\) elsewhere. Write \(E,F\) for deletion and insertion of one index, summed over all possibilities. Here \(E,F\) denote operators only in the linear algebra sections. Let \(E^{(i)},F^{(i)}\) delete or insert \(i\) indices at once. They are integral and over \(\Q_p\) equal \(E^i/i!\) and \(F^i/i!\), since the changed positions can be ordered in \(i!\) ways. Thus
\[
 U(t)^{\otimes d}=\sum_{i=0}^d t^iE^{(i)},\qquad
 L(t)^{\otimes d}=\sum_{i=0}^d t^iF^{(i)} .
\]
We identify an operator on \(V\) with its tensor action when the degree is specified.

\begin{lemma}[Incidence coordinates]\label{bier}
Call \(A=\{a_1<\cdots<a_i\}\) standard if \(a_j\ge2j\) for every \(j\). Then
\[
 b_k(A)=\sum_{T\supseteq A,\ |T|=k}e_T,\qquad
 A\text{ standard},\quad |A|\le\min(k,d-k)
\]
form a basis of \(M_k\) over \(\Z\) before scalar extension. For \(k<d/2\) the map \(F\) is injective with diagonal entries \(k+1-|A|\) in the indicated source and target bases. In particular, if \(x\in M_k\setminus pM_k\) and \(Fx\in p^h M_{k+1}\), then \(k+1\ge p^h\).
\end{lemma}
\begin{proof}
We include the argument for the incidence basis of \cite{wilson,bier}. Induct on \(d\), with the empty tensor as initial case. First take \(k\le d/2\). Project to subsets missing \(d\). The columns with \(d\notin A\) project onto the inductive basis at level \(k\) on \(d-1\) letters. Indeed when \(d=2k\) a standard \(k\)-set must contain \(d\), so the size cutoff drops to \(k-1\). The columns containing \(d\) project to zero, and after deleting \(d\) in the complementary summand they give exactly the basis at level \(k-1\), since \(d\ge2k\). For \(k=0\) only the empty set occurs. This proves the assertion in the lower half. For \(k>d/2\), complementing the indexing subsets takes \(b_k(A)\) to
\(\sum_{B\subseteq A}(-1)^{|B|}b_{d-k}(B)\) by inclusion and exclusion. Subsets of standard sets remain standard, so the change is triangular with diagonal units. Finally each \((k+1)\)-set containing \(A\) occurs \(k+1-|A|\) times in \(F b_k(A)\). The target includes all the source indices when \(k<d/2\). A primitive coordinate must therefore correspond to a positive integer divisible by \(p^h\) and at most \(k+1\).
\end{proof}

\begin{lemma}[Pairings and divided equations]\label{pair}
The common kernel of \(E,F\) on \(T_d\) vanishes in odd degree. In even degree \(2r\) it is the saturated lattice \(\PP_d\) generated freely by placing \(e\otimes f-f\otimes e\) along the edges of each noncrossing perfect matching of \(1,\dots,2r\), with the earlier vertex first. Its rank is
\(\binom{2r}{r}-\binom{2r}{r-1}\).
On the middle weight, the equations
\[
 E^{(i)}x=0\quad(1\le i\le r)
\]
over \(R/p^n\) cut out precisely the reduction of \(\PP_d\) for every \(n\ge1\). For any pair of opposite unipotents with nonzero parameters, their common integral fixed lattice is this same kernel, independently of their depths.
\end{lemma}
\begin{proof}
The commutator \(EF-FE\) acts by \(d-2j\) on \(M_j\), since the terms changing two different slots cancel. Thus the kernel is central over characteristic zero. On \(M_r\) deletion is the transpose of insertion on \(M_{r-1}\), which has full column rank by Lemma~\ref{bier}. The rank of its kernel equals the displayed difference. Every indicated product is fixed by \(\SL_2\) and killed by \(E,F\), as one sees by varying the two parameters. With \(e\) ordered before \(f\), the first word in each expansion has \(e\) at the earlier end of each edge. These are exactly the balanced words in which no prefix has more \(f\)'s than \(e\)'s. Matching each closing letter to the last available opening letter proves uniqueness. Reflecting the initial segment up to the first violation counts the excluded words by \(\binom{2r}{r-1}\). The first-word minor is triangular with diagonal units. Hence the products form a saturated basis.

On \(M_r\), the rows of all divided deletions include the vectors \(b_r(A)\) for every standard \(A\) of size \(<r\). By Lemma~\ref{bier} they span a direct summand of the dual of rank \(\binom{2r}{r-1}\), using the basis count at level \(r-1\). Their annihilator over \(R\) is saturated of the required rank and contains the products. It is therefore \(\PP_d\) and commutes with reduction. Conversely the products solve all divided equations integrally by their polynomial invariance. Finally the powers of each nontrivial unipotent give infinitely many values of its parameter in characteristic zero. Invariance implies polynomial invariance and hence the linear equations. We set \(\PP_d=0\) in odd degree and \(\PP_0=R\).
\end{proof}

\section{Sharp loss for positive depth}\label{deep}
\begin{lemma}[Integral linearization]\label{linear}
For \(a\ge1\), the stacked differences for \(S_a\) are equivalent by invertible row operations over \(R\) to the stack of \(p^aE,p^aF\).
\end{lemma}
\begin{proof}
For the upper difference use
\[
 U(p^a)^{\otimes d}-1=
 \left(\sum_{i=1}^d\frac{p^{a(i-1)}}{i}E^{(i-1)}\right)p^a E .
\]
Indeed \(E^{(i-1)} E=i E^{(i)}\). Each coefficient is integral because \(v_p(i)\le i-1\). The factor in parentheses is identity plus an operator strictly decreasing the weight index, hence invertible by a finite geometric series. Replacing deletion by insertion gives the second identity. The integrality also holds for \(p=2,a=1\).
\end{proof}

\begin{lemma}[The central weight]\label{central}
Suppose \(d=2r>0\), \(x\in M_r\), \(x\notin\PP_d+pT_d\), and \(Ex,Fx\in p^hT_d\) with \(h\ge1\). Then \(r\ge2p^h-1\).
\end{lemma}
\begin{proof}
Lemma~\ref{pair} gives \(j\ge1\) with \(y=E^{(j)}x\notin pT_d\). From \(j y=E^{(j-1)}Ex\) we get \(p^h\mid j\). On the central weight,
\[
 Fy=E^{(j)}Fx-(j-1)E^{(j-1)}x .
\]
In fact, expanding \(E^jF-FE^j\) as the sum of \(j\) commutator terms, the intervening scalar on \(E^i x\) is \(2i\) for \(0\le i<j\). The sum is \(j(j-1)\). Division by \(j!\) gives the identity over \(\Q_p\) with both sides integral. The last term vanishes for \(j=1\), and otherwise equals \(E^{(j-2)}Ex\). Thus \(Fy\in p^h T_d\). Lemma~\ref{bier} on \(M_{r-j}\) gives \(r-j+1\ge p^h\). Adding \(j\ge p^h\) proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
By Lemmas~\ref{smith} and \ref{linear} the loss for \(S_a\) is \(a\) plus the largest \(h\) for which \(Ex,Fx\) vanish modulo \(p^h\) for some \(x\notin\PP_d+pT_d\). Both operators shift each weight by a fixed step, so a single offending weight suffices. If the weight is central, Lemma~\ref{central} implies \(d\ge4p^h-2\) when \(h>0\).

In a noncentral weight interchange \(e,f\) if necessary so that \(x\in M_k\) with \(k<d/2\). Then \(x\) is primitive, \(k+1\ge p^h\) by Lemma~\ref{bier}, and the commutator gives \(p^h\mid d-2k\). For \(p=2\) and odd \(d\) this is impossible when \(h>0\). For odd \(p\) and even \(d\) the positive difference is at least \(2p^h\), giving \(d\ge4p^h-2\). In the two other cases it is at least \(p^h\), giving \(d\ge3p^h-2\). These are precisely the required upper bounds. Since \(S_a\subset K_a^1\) with identical integral kernel, they also bound the subgroup loss.

For the lower bound \(a\), all the subgroup matrices act trivially modulo \(p^a\) and \(e^{\otimes d}\) lies outside \(\PP_d+pT_d\). Now choose \(h\ge1\) at an allowed threshold, set \(P=p^h\), \(d_0=B_p(d,h)\) and \(k=P-1\). In degree \(d_0\) set \(z_j=\sum_{|A|=j} e_A\). We have
\[
 Ez_k=(d_0-k+1)z_{k-1},\qquad Fz_k=(k+1)z_{k+1}.
\]
Both coefficients are divisible by \(P\), and the weight difference \(d_0-2k\) is \(P\) or \(2P\). Lemma~\ref{linear} handles both differences, also with arbitrary parameter in \(p^aR\) by the same factorization. For a unit \(u\in1+p^aR\), the diagonal matrix with entries \(u,u^{-1}\) acts by \(u^{d_0-2k}\equiv1\bmod p^{a+h}\). This congruence follows by \(h\) successive \(p\)-th powers of \(1+p^a t\) using the binomial theorem. A matrix in \(K_a^1\) with entries \(\alpha,\beta,\xi,\delta\) in row order factors as
\[
 L(\xi/\alpha)\operatorname{diag}(\alpha,\alpha^{-1})U(\beta/\alpha).
\]
Hence the whole subgroup fixes \(z_k\) to the claimed precision. Appending \((d-d_0)/2\) alternating pairs preserves that precision and gives a primitive tensor of nonzero weight difference, outside \(\PP_d+pT_d\). In even degree the determinant twist is trivial on this subgroup. This proves Theorem~\ref{A}.
\end{proof}

\subsection{Unequal depths and a highest weight correction}
\begin{lemma}[Integral highest-weight lift]\label{highest}
Let \(P\) be a power of \(p\), allowing \(P=1\), and let \(r=P-1\), \(d\ge2r\), \(P\mid d-r+1\). There exists \(w\in M_r\) with
\[
 w\equiv z_r\pmod p,\qquad Ew=0,\qquad Fw\equiv0\pmod P.
\]
In particular every \(U(t)\), \(t\in R\), fixes \(w\) integrally.
\end{lemma}
\begin{proof}
Fix a set \(B\) of \(r\) positions and put
\[
 w=\sum_{A\subseteq B} c_{|A|} b_r(A),\qquad
 c_s=(-1)^s\frac{\binom{d-r+1}{s}}{\binom{r}{s}}.
\]
The vectors \(b_r(A)\) here are the inclusion sums whether or not \(A\) is standard. Every denominator is a unit since \((1+X)^{P-1}\) has alternating unit coefficients modulo \(p\), by multiplying by \(1+X\). For \(1\le s\le r\), the numerator times \(s\) is divisible by \(P\), so \(c_s\in pR\) and \((P-s)c_s\in PR\). Also \(c_0=1\). This proves the reduction and the insertion assertion by the count in Lemma~\ref{bier}. Deletion gives
\[
 E b_r(A)=(d-r+1-|A|)b_{r-1}(A)
       +\sum_{i\in A} b_{r-1}(A\setminus\{i\}),
\]
by distinguishing words containing all of \(A\) from those missing one member, with an impossible inclusion interpreted as zero. For each \(A\subseteq B\) of size \(s<r\), the coefficient collected in this expansion is
\((d-r+1-s)c_s+(r-s)c_{s+1}=0\).
For \(r=0\) deletion is already zero. The divided powers of deletion then vanish over \(R\) by torsion freeness.
\end{proof}

\begin{corollary}[Tests at unequal levels]\label{unequal}
Let \(d\ge1\), \(u,v\ge0\) and \(b=\max(u,v)\ge1\). For \(S=\{U(p^u),L(p^v)\}\) one has
\[
 \eta(T_d,S)=b+\lambda_p(d).
\]
\end{corollary}
\begin{proof}
Powers of the tests contain \(S_b\), giving the upper bound. Suppose \(v=b\), exchanging letters otherwise. The tensor \(e^{\otimes d}\) gives the lower bound \(b\). At every allowed \(h\ge1\) put \(P=p^h\) and use Lemma~\ref{highest} in degree \(d_0=B_p(d,h)\). Indeed \(d_0-r+1\) is \(2P\) or \(3P\). The resulting unbalanced tensor is fixed by the first test and survives the second to precision \(b+h\) by Lemma~\ref{linear}. Alternating pairs supply the remaining degree.
\end{proof}
In particular the losses \(3,4,4\) for \(U(2),L(8)\) in degrees \(2,4,6\) follow without computing Smith forms.

\section{The determinant and the exceptional dyadic level}\label{det}
\begin{proof}[Proof of Theorem~\ref{B}]
The alternating products with determinant correction are \(\GL_2(R)\)-invariant, and \(S_a\subset K_a\). For even \(d=2r\), the diagonal matrix \(\operatorname{diag}(u,1)\) acts on weight \(k\) of \(W_d\) by \(u^{r-k}\). For any nonzero integer \(t\),
\begin{equation}\label{units}
 \min_{u\in1+p^aR} v_p(u^t-1)=
 \begin{cases}
 a+v_p(t)&p>2\text{ or }a\ge2,\\
 1&p=2,\ a=1,\ t\text{ odd},\\
 2+v_2(t)&p=2,\ a=1,\ t\text{ even}.
 \end{cases}
\end{equation}
Negative exponents give the same valuations. In the first case the lower bound follows by powering. Equality holds for \(1+p^a\) since the first binomial term has uniquely least valuation at each \(p\)-th power, and a prime-to-\(p\) power preserves valuation. In the second case take \(-1\). In the third case every odd square is \(1\bmod 8\), and taking \(u=5\) gives equality by the first case with depth two.

Suppose a tensor outside the pairing lattice modulo \(p\) survives modulo \(p^{a+h}\) with \(h\ge1\). Use a single offending weight as in Section~\ref{deep}, since the diagonal conditions preserve weights. A central weight requires \(d\ge4P-2\), \(P=p^h\), by Lemma~\ref{central}. After interchanging letters, a noncentral component has \(k<r\) and \(k\ge P-1\). In the first case of \eqref{units}, \(P\mid r-k\), hence \(d\ge4P-2\). At \(p=2,a=1\), \(r-k\) must be even and divisible by \(2^{h-1}\). Thus \(d\ge6\) if \(h=1\), and \(d\ge3P-2\) otherwise.

At the threshold \(d_0=C_{p,a}(h)\) choose the vector \(z_{P-1}\) of the preceding proof with its determinant correction. The same deletion and insertion identities hold since \(d_0=4P-2\) or \(3P-2\). In the former case \(d_0/2-(P-1)=P\), in the latter it is \(P/2\) with \(p=2,h\ge2\). Equation~\eqref{units} gives exactly the required congruence for the added diagonal matrices. These together with \(K_a^1\) generate \(K_a\) by taking determinants. Appending corrected alternating pairs again preserves the obstruction, while \(a\) itself is attained since \(K_a\) acts trivially modulo \(p^a\). This proves Theorem~\ref{B}.
\end{proof}

\begin{example}[The fourth tensor at two]\label{dyadic}
At \(p=2,d=4\) the principal special linear group has loss \(a+1\), whereas the full principal group on \(W_4\) has loss \(a\) at every depth \(a\ge1\). The weight-one obstruction is ruled out by the determinant. At \(d=6\), both groups have loss \(a+1\). At \(d=10\), the full principal loss is \(3\) at depth one and \(a+1\) for \(a\ge2\). Thus successive subgroup levels may have equal loss.
\end{example}

\section{From two letters to arbitrary rank}\label{many}
A word has content \(k=(k_1,\ldots,k_n)\) if it uses letter \(i\) exactly \(k_i\) times. A content is balanced if every \(k_i\) is equal. Write \(D_{ij}\) for the sum of all replacements of a single \(j\) by \(i\), and \(D_{ij}^{(s)}\) for simultaneous replacement at \(s\) positions. For each pair fix the positions and values of all other letters. The remaining free positions form a two-letter tensor power, called a slice below.

\begin{lemma}[Balanced contents]\label{balanced}
Over \(R\) or \(R/p^uR\), \(u\ge1\), on content \((m,\ldots,m)\) the joint kernel of the positive divided operators \(D_{i,i+1}^{(s)}\) is freely generated as follows. Order letters increasingly. For each word whose every prefix has weakly decreasing letter counts, alternate independently on the positions of the \(j\)-th occurrences of all letters, for \(1\le j\le m\).
\end{lemma}
\begin{proof}
Each block is in increasing order, and its signed sum is a determinant tensor, so all the products solve the equations by polynomial invariance. Their lexicographically first words are the given distinct words, with coefficient one. Conversely take the first nonzero word of a solution. On each adjacent two-letter slice containing the word, it is again the first nonzero word. By Lemma~\ref{pair} on the slice, the first word satisfies the two-letter prefix inequality, since the noncrossing products have distinct first words even over the quotient ring. All adjacent inequalities together are the stated condition. Subtract the corresponding product multiplied by the first coefficient. Iteration in the finite word order proves spanning as well as independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rankn}]
As in Lemma~\ref{linear}, the elementary congruences modulo \(p^{a+h}\) are equivalent to \(D_{ij}x\equiv0\pmod P\) for every ordered pair. Each condition separates by content, since the map shifts content by a fixed vector. The commutator of \(D_{ij}\) and \(D_{ji}\) acts by \(k_i-k_j\). Thus in characteristic zero only balanced content survives. On it the ordinary equations imply the divided ones over \(R\) by torsion freeness. Lemma~\ref{balanced} identifies the target, which is also fixed by the larger groups, with the twist as appropriate. The tensor of all first letters gives the lower bound \(a\) since the principal group acts trivially modulo \(p^a\).

Suppose now that a witness from Lemma~\ref{smith} reaches \(a+h\). Take a single offending content, also permissible for diagonal tests. If it is balanced, Lemma~\ref{balanced} gives an adjacent two-letter slice failing a divided equation modulo \(p\). By Lemmas~\ref{pair} and \ref{central}, \(m\ge2P-1\). This implies both asserted lower bounds on the degree, since \(b_{n,d}(P)\le n\) when \(n\mid d\).

In unbalanced content put \(s=\min_i k_i\) and choose a letter of strictly larger count. The slice for these two letters through a word of unit coefficient is primitive. Lemma~\ref{bier} applied to insertion of the less frequent letter gives \(s\ge P-1\). The commutator now implies
\[
 k_i=s+P c_i,\qquad c_i\ge0,\qquad C=\sum_i c_i>0 .
\]
Consequently \(d=ns+PC\) and \(C\ge b_{n,d}(P)\). For the corrected general linear action the independent diagonal units require \(P\mid m-s\) by \eqref{units}, except possibly for \(p=2,a=1,h\ge2\). In this case \(P/2\mid m-s\), and if \(n\) is odd then \(n(m-s)=PC\) still gives \(P\mid m-s\). As \(m>s\), the claimed bounds follow.

For sharpness let \(Z_k\) be the sum of all distinct words of content \(k\). If every count is positive then
\[
 D_{ij} Z_k=(k_i+1)Z_{k+\mathbf e_i-\mathbf e_j},
\]
by counting preimages of a word, where \(\mathbf e_i\) is a coordinate vector. Start with all counts \(P-1\) and increase just the first by \(P b_{n,d}(P)\) for the special linear assertion. All coefficients above are divisible by \(P\). A diagonal principal matrix of determinant one acts by the product of its diagonal entries to the powers \(k_i-(P-1)\), hence trivially modulo \(p^{a+h}\) by powering. For the general linear assertion at \(m_0=2P-1\) start instead with counts \(m_0-P,m_0+P,m_0,\ldots,m_0\). In the exceptional case use \(n/2\) counts \(P-1\) and \(n/2\) counts \(2P-1\), with mean \(m_0=3P/2-1\). In both constructions the counts are \(-1\bmod P\) and \eqref{units} applies to every exponent \(k_i-m_0\).

These tests suffice. Elimination of any principal matrix uses elementary parameters in \(p^aR\), since every successive pivot is one modulo \(p^a\), and leaves a diagonal principal matrix with unchanged determinant. All such elementary parameters follow by powers and closure. Append alternating blocks of size \(n\) to reach the desired degree, twisting each block once in the general linear case. The number of blocks is a nonnegative integer by the threshold and congruence. Each block has a unit coefficient and adds one to every count. Thus the tensor remains primitive and unbalanced, proving sharpness.
\end{proof}

The construction concerns the signed tensor itself. Composing the alternating inclusion with passage to the exterior quotient introduces \(n!\). In particular the calculation does not evaluate the image ideal for contractions of orthogonal invariants studied in \cite[Theorem 2.1 and Lemma 2.2]{xvii}. The separate roles of the invariant lattice, actual cycle classes and a specified set of operations are essential there.

\begin{corollary}[Positive depth with a determinant restriction]\label{manytwist}
Let \(d,a\ge1\), \(n\ge2\), \(t\in\Z\), and let \(\Delta\) be a closed subgroup of \(1+p^aR\). On \(T_{n,d}\otimes\det^{-t}\) use the subgroup of \(K_{n,a}\) with determinant in \(\Delta\). Its loss is at least \(a\). For \(h\ge1\) set \(P=p^h\) and let \(e\) be the exponent of the image of \(\Delta\) modulo \(p^{a+h}\). The loss reaches \(a+h\) precisely when at least one of the following holds.
\begin{enumerate}
\item There are integers \(s\ge P-1\), \(b\ge1\) with \(d=ns+Pb\) and \(e\mid s-t\).
\item We have \(d=nm\), the character \(u\mapsto u^{m-t}\) is nontrivial on \(\Delta\), and \(e\mid m-t\).
\end{enumerate}
\end{corollary}
\begin{proof}
By powering, \(e\mid P\). In an unbalanced witness the least letter count \(s\) satisfies the conditions of the proof of Theorem~\ref{rankn}, with the additional diagonal test \(e\mid s-t\). Conversely use initial counts \(P-1+Pb,P-1,\ldots,P-1\) and append \(s-P+1\) alternating blocks. On a principal diagonal matrix the resulting untwisted action modulo \(p^{a+h}\) is by \(\det^s\), since the remaining exponent is \(Pb\). For a balanced witness the test on a unit coefficient gives \(e\mid m-t\). If the character is nontrivial the fixed lattice is zero and the alternating blocks suffice. Otherwise Lemma~\ref{balanced} and the central bound give \(m\ge2P-1\), so the first case applies with \(s=m-P\), \(b=n\). The lower bound \(a\) follows as before.
\end{proof}

\section{Depth zero and symplectic extensions}\label{unit}
Throughout this section \(h\ge1\), \(Q=p^{h-1}\), \(M=(p-1)Q\), \(k_0=pQ-1\). The tests \(S_0\) generate \(\SL_2(R)\) topologically. Indeed powers and closure give all elementary additions, and
\[
 U(t)L(-1/t)U(t)=
 \begin{pmatrix}0&t\\-1/t&0\end{pmatrix}\qquad (t\in R^\times)
\]
yields the diagonal torus by multiplying by the corresponding matrix at \(-1\). A unimodular first column has a unit entry. After a possible row interchange with sign, elimination therefore applies.

\subsection{One unit test and the first occurring content}
Identify the word lattice with
\[
 \mathcal A=R[X_1,\ldots,X_d]/(X_1^2,\ldots,X_d^2)
\]
by sending a word to the monomial in the positions of its \(e\)'s. Thus ordinary polynomial degree \(t\) counts \(e\)'s, reversing the index on \(M_{d-t}\). Write \(Z_t=z_{d-t}\) for the sum of the monomials of degree \(t\). The operators \(E\) and \(U(1)-1\) are multiplication by \(\sum_i X_i\) and \(\prod_i(1+X_i)-1\), respectively.

\begin{lemma}[A triangular conjugation]\label{conjugate}
The algebra automorphism
\[
 C(X_i)=X_i\prod_{j<i}(1+X_j)
\]
has identity on the associated graded for the degree filtration by terms of degree at least \(t\). It satisfies \((U(1)-1)C=CE\), and for \(1\le k\le d\),
\begin{equation}\label{stirling}
 C Z_k=\sum_{t=k}^d S(t,k) Z_t,\qquad
 \sum_{t\ge k} S(t,k)X^{t-k}=\prod_{i=1}^k(1-iX)^{-1}.
\end{equation}
If \((U(1)-1)y\in p^h T_d\) and the least degree occurring in \(\bar y=y\bmod p\) is \(k<d/2\), then \(k\ge k_0\).
\end{lemma}
\begin{proof}
The substituted variables still square to zero. Triangularity gives invertibility and telescoping gives \(C(\sum_i X_i)=\prod_i(1+X_i)-1\), proving conjugacy. A monomial on a set of \(t\) positions in \(C Z_k\) is obtained by choosing \(k\) maximal elements and assigning every other position to a larger chosen element. This is exactly a partition into \(k\) nonempty blocks, each marked by its maximum. The counts \(S(t,k)\) obey
\(S(t,k)=k S(t-1,k)+S(t-1,k-1)\) by removing one element, with \(S(0,0)=1\) and zero outside the natural range, including \(S(t,0)=0\) for \(t>0\). Summing the recurrence proves \eqref{stirling}. Finally \(C^{-1}y\) has the same leading term modulo \(p\) and \(E C^{-1}y\in p^h T_d\). In degree \(k\), apply Lemma~\ref{bier} with the roles of the letters interchanged. This gives \(k+1\ge p^h\).
\end{proof}

For a tensor fixed modulo \(p^h\) by \(S_0\), the Weyl element exchanges degrees \(k\) and \(d-k\) up to sign. Thus every noncentral degree occurring modulo \(p\) lies in \([k_0,d-k_0]\). Every such degree also satisfies
\begin{equation}\label{gap}
 M\mid d-2k .
\end{equation}
At odd \(p\), apply the diagonal torus to a unit coefficient and use the order of \(\F_p^\times\) and \eqref{units} with \(a=1\). At two, the torus alone is insufficient. Use the powers \(U(p),L(p)\) and Lemma~\ref{linear} to get \(Ey,Fy\in QT_d\). Applying their commutator proves \(Q\mid d-2k\), which gives \eqref{gap} at two. When \(\bar y\) has only central content, reduction of \((U(1)-1)y\) gives every divided deletion equation separately, hence \(\bar y\in\overline{\PP_d}\) by Lemma~\ref{pair}.

\subsection{A lift with a prescribed determinant character}
The next construction is the sharpness step. Its parameter \(l\) can be any positive integer, which will also allow arbitrary determinant restrictions.
\begin{lemma}[A lift with determinant character]\label{unitlift}
In degree \(d_0=2k_0+lM\), \(l\ge1\), there exists \(y\in T_{d_0}\) with
\[
 g y\equiv(\det g)^{k_0}y\pmod{p^h}\quad(g\in\GL_2(R)),
 \qquad
 \bar y=\sum_{i=0}^l Z_{k_0+iM}.
\]
\end{lemma}
\begin{proof}
First put \(v=C Z_{k_0}\) in degree \(d_0\). Since \(E Z_{k_0}=(k_0+1)Z_{k_0+1}\), the vector \(v\) is fixed by \(U(1)\) modulo \(p^h\). Write \(a_j=S(k_0+j,k_0)\). We claim
\begin{equation}\label{powersum}
 Q\mid j a_j \qquad(j\ge0).
\end{equation}
For positive \(b\) the sum of \(b\)-th powers over all residues \(0\le i<p^h\) is divisible by \(p^{h-1}\). For \(h=1\) there is nothing to check. For \(h\ge2\) grouping by residues modulo \(p^{h-1}\) gives \(p\) times the preceding sum modulo \(p^{h-1}\), proving the assertion inductively. Applying \(X\,d/dX\) to the product in \eqref{stirling} gives
\[
 j a_j=\sum_{b=1}^j a_{j-b}\sum_{i=1}^{p^h-1}i^b .
\]
This proves \eqref{powersum}, including at two.

For \(t=k_0+j\), the coefficients of \(E Z_t\) and \(F Z_t\) in the neighboring word sums are \(t+1\) and \(d_0-t+1\), respectively, taking out-of-range sums to be zero. These coefficients are \(j,-j\) modulo \(Q\). Thus \(Ev,Fv\in QT_{d_0}\). On the twist by \(\det^{-k_0}\), a diagonal principal matrix with entries \(u_1,u_2\in1+pR\) acts in degree \(t\) by
\(u_1^j u_2^{lM-j}\).
By \eqref{powersum} and powering, multiplication by \(a_j\) makes its difference from one divisible by \(p^h\). Indeed \(v_p(u^b-1)\ge1+v_p(b)\) for nonzero integral \(b\) and \(u\in1+pR\). Together with Lemma~\ref{linear} and elimination, this proves invariance under \(K_1\) modulo \(p^h\) on the twist.

Modulo \(p\), the denominator in \eqref{stirling} is
\[
 \prod_{i=1}^{p^h-1}(1-iX)=(1-X^{p-1})^Q=1-X^M.
\]
As \(d_0-k_0=(l+1)M+Q-1\) and \(Q-1<M\), this gives
\(\bar v=\sum_{i=0}^{l+1} Z_{k_0+iM}\).
The last degree is \(d_0-(Q-1)\). Apply Lemma~\ref{highest} with \(P=Q\), \(r=Q-1\) and \(d=d_0\), since \(d_0-r+1\) is divisible by \(Q\). Its vector \(w\) reduces precisely to the last word sum. It is fixed by \(U(1)\), and by \(K_1\) modulo \(p^h\) on the twist. For the latter assertion the two ordinary operators vanish modulo \(Q\) and both diagonal exponents \((l+1)M\) and \(-M\) are multiples of \(Q\). Thus \(v-w\) has the required reduction and is fixed modulo \(p^h\) on the twist by the inverse image \(H\) of the upper unitriangular group in \(\GL_2(\F_p)\).

We check that this reduction is invariant on the twist under the full residual group. Put \(D=(l+2)(p-1)\), so \(d_0=Q(D+2)-2\). On the spans of the word sums over \(\F_p\), the assignment
\[
 Z_s\text{ in degree }D\quad\longmapsto\quad
 Z_{Q(s+1)-1}\text{ in degree }d_0
\]
intertwines both elementary additions. Indeed for the upper addition of parameter one, the coefficient at a shift \(i\) from degree \(t\) is \(\binom{t+i}{i}\). For \(t=Q(s+1)-1\) this vanishes modulo \(p\) unless \(Q\mid i\). To see this, for \(i=Qb+c\) with \(0<c<Q\) the low digits of \(t+i\) represent \(c-1\), so the coefficient of \(X^i\) in \((1+X)^{t+i}\) vanishes by \((1+X)^Q=1+X^Q\). For \(i=Qb\) the coefficient is \(\binom{s+b}{b}\) by the same identity. The lower addition follows by reversing the counts. Diagonal actions also agree since \(Q\equiv1\pmod{p-1}\).
In degree \(D\) the negative sum of \(D\)-fold powers of representatives of all lines in \(\F_p^2\) is invariant. Rescaling does not change a power. Taking the representatives \(e+tf\), \(t\in\F_p\), and \(f\), the power sums over \(\F_p\) give exactly \(\sum_{j=1}^{l+1} Z_{j(p-1)}\), including at two. Its image is the required reduction. The twist has trivial residual character because \(p-1\mid k_0\).

Finally, the index \([\GL_2(R):H]=(p-1)^2(p+1)\) is a unit in \(R\). On the twist take the sum of translates of \(v-w\) over representatives of the left cosets of \(H\), divided by the index. Replacing a representative has no effect modulo \(p^h\), so left multiplication gives the asserted invariance. Each translate has the same reduction. The average therefore retains the nonzero specified coefficients.
\end{proof}

\begin{proposition}[Determinant subgroups and arbitrary twists]\label{unitcriterion}
Let \(\Delta\subset R^\times\) be a closed subgroup, \(G_\Delta=\{g\in\GL_2(R):\det g\in\Delta\}\), and consider \(T_d\otimes\det^{-t}\) with \(t\in\Z\), \(d\ge1\). Write \(e_h\) for the exponent of the image of \(\Delta\) modulo \(p^h\). The loss is at least \(h\) if and only if one of the following holds.
\begin{enumerate}
\item There are integers \(k\ge k_0\) and \(l\ge1\) with \(d=2k+lM\) and \(e_h\mid k-t\).
\item We have \(d=2m\), the character \(u\mapsto u^{m-t}\) is nontrivial on \(\Delta\), and \(e_h\mid m-t\).
\end{enumerate}
\end{proposition}
\begin{proof}
The integral special linear target in even degree transforms by \(\det^{m-t}\). It survives entirely if that character is trivial on \(\Delta\), and otherwise its fixed lattice is zero. For a witness as in Lemma~\ref{smith}, if only a central component occurs modulo \(p\), it belongs to the pairing lattice modulo \(p\). Hence the character must be nontrivial, and the diagonal tests \(\operatorname{diag}(u,1)\) on a unit coefficient give the second case. Conversely an alternating product witnesses that case. If a noncentral component occurs, take the smallest occurring degree \(k\). Lemma~\ref{conjugate}, the Weyl element, \eqref{gap} and the same diagonal tests give the first case. Conversely take Lemma~\ref{unitlift} and append \(k-k_0\) alternating pairs. The resulting vector transforms by \(\det^k\) modulo \(p^h\) before twisting and retains a noncentral unit coefficient. This proves sufficiency.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
For \(\Delta=\{1\}\) the first case of Proposition~\ref{unitcriterion} requires at least \(2k_0+M=J_p(h)\). When \(M\) is even this is attained with \(l=1\) and extends through all larger even degrees by increasing \(k\). The only odd \(M\) occurs for \((p,h)=(2,1)\), when \(M=1\) and all \(d\ge3\) occur.

For \(\Delta=R^\times\), \(d=2m\), \(t=m\), the character on the pairing lattice is trivial. The extra requirement is \(e_h\mid lM/2\), with \(lM\) even. At odd primes \(e_h=M\) by \eqref{units} and reduction modulo \(p\). At two the exponents are \(1,2,2^{h-2}\) for \(h=1,h=2,h\ge3\), respectively, by the same valuation formula. Hence the least possible \(l\) is two except at two for \(h\ge3\), when it is one. This yields exactly \(G_p(h)\).
\end{proof}

\begin{corollary}[Why the correction is needed]\label{nosym}
Let \(p\) be odd, \(h\ge2\), \(d=J_p(h)\). No permutation-invariant tensor fixed modulo \(p^h\) by \(S_0\) can have a noncentral coefficient prime to \(p\).
\end{corollary}
\begin{proof}
Such a tensor would have smallest occurring degree \(k_0\) modulo \(p\), by the sharp degree bound and \eqref{gap}. Its reduction would vanish above \(k_0+M\) by symmetry under the Weyl element. By \eqref{stirling}, \(C\) and its inverse preserve the span of the word sums. Write \(C^{-1}y=\sum_t b_t Z_t\). For \(t<d\) the equation \(E C^{-1}y\equiv0\pmod{p^h}\) requires \(p^h\mid(t+1)b_t\). The coefficient at \(k_0\) is a unit, and coefficients below it vanish modulo \(p\). Below \(k_0+2M\) the only other possible unit coefficient is at \(k_0+p^h\). At \(k_0+2M=d-Q+1<d\) a unit is impossible because \(p\nmid3p-2\). The term at \(k_0+p^h=2p^h-1\) contributes zero modulo \(p\) to this last degree after applying \(C\), since its generating function is \((1-X^M)^{-2}\) and the shift is \((p-2)Q\), strictly between zero and \(M\). But the term at \(k_0\) contributes a unit by \((1-X^M)^{-1}\). This contradicts the vanishing above \(k_0+M\).
\end{proof}

\subsection{Unit parameters in arbitrary rank}
Put \(G_{n,\Delta}=\{g\in\GL_n(R):\det g\in\Delta\}\), with \(\Delta,e_h,t\)
as in Proposition~\ref{unitcriterion}. We give a finite interval for each
first occurrence. Its width is independent of the degree being tested.
The endpoints agree at the first precision.

\begin{lemma}[A transfer on several blocks]\label{normblocks}
For each \(b\ge1\) and \(s\ge S\), where
\[
 S=\begin{cases}
 k_0 & h=1\ \text{or}\ n=2,\\
 (n-1)k_0 &\text{otherwise},
 \end{cases}
\]
there is a tensor in \(T_{n,ns+Mb}\) transforming modulo \(p^h\)
by \(\det^s\) under \(\GL_n(R)\), with a unit coefficient of content
\((s+Mb,s,\ldots,s)\).
\end{lemma}
\begin{proof}
It suffices to work at \(s=S\), appending alternating blocks thereafter.
For \(n=2\) apply Lemma~\ref{unitlift}. For \(h=1\) sum the tensor
powers of all vectors of \(\F_p^n\) in the stated degree. The specified
coefficient is \((-1)^n\), by summing each positive power divisible by
\(p-1\). The tensor is invariant and the residual character trivial.

In the remaining case put \(S'=S+Q-1=n(Q-1)+(n-1)M\)
and use \(n\) blocks. On word sums \(Z_c\) of any
fixed degree \(D\) over \(\F_p\), the map
\[
 Z_c\longmapsto Z_{\widehat c},\qquad
 \widehat c_i=Q(c_i+1)-1
\]
intertwines \(\GL_n(\F_p)\) with its action in degree \(QD+n(Q-1)\).
Indeed for an addition from \(j\) to \(i\) the coefficient for a shift
\(u\) of letters is \(\binom{\widehat c_i+u}{u}\) times the parameter
to power \(u\), for \(0\le u\le\widehat c_j\). As in
Lemma~\ref{unitlift} only \(u=Qv\) survives, with coefficient
\(\binom{c_i+v}{v}\) times the parameter to power \(v\), and
\(v\le c_j\). Diagonal actions agree by reduction of the exponents
modulo \(p-1\). Additions and diagonals generate by elimination.

Each shifted sum, taken integrally, transforms modulo \(p^h\) under
\(K_{n,1}\) by \(\det^{Q-1}\). Indeed \(Q\mid \widehat c_i+1\)
kills the ordinary replacement operators modulo \(Q\), so
Lemma~\ref{linear} on each slice handles the principal additions.
The diagonal claim follows by powering and elimination gives the group.
For \(1\le i,j\le n\), set \(a_{ii}=0\), \(a_{ij}=p-1\) off the
diagonal and increase \(a_{12}\) by \(b(p-1)\). Put
\(D_j=\sum_i a_{ij}\). In block \(j\) take the integral shifted sum
for \(c=D_j\mathbf e_j\). The product of the blocks has
degree \(nS'+Mb\) and is fixed modulo \(p^h\) on the twist by
\(\det^{-S'}\) under \(K_{n,1}\), since \(M\mid S'-n(Q-1)\).

Sum its twisted translates over lifts of all \(g\in\GL_n(\F_p)\).
The result is invariant on the twist modulo \(p^h\). There is no
division by the group order. In reduction the twist disappears, and
by the intertwining formula the coefficient at the shifted column
contents \(\widehat{(a_{ij})_{i=1}^n}\) in the respective blocks is
\[
 \sum_{g\in\GL_n(\F_p)}\prod_{i,j}g_{ij}^{a_{ij}}
 =\sum_{g\in M_n(\F_p)}\det(g)^{p-1}\prod_{i,j}g_{ij}^{a_{ij}} .
\]
For a monomial to survive the independent sums, each diagonal
variable must occur to positive exponent divisible by \(p-1\).
This exhausts the degree of \(\det^{p-1}\), leaving only the product
of the diagonal entries to power \(p-1\), with coefficient one.
The sum is \((-1)^{n^2}\). The row totals are
\((S'+Mb,S',\ldots,S')\).

Contract \(Q-1\) disjoint \(n\)-tuples by the alternating
determinant form, using one position from each block in order.
Prescribe the output counts by subtracting \(Q-1\) from every
diagonal cell of the shifted array. Every contributing input
modulo \(p\) has all cell counts congruent to \(-1\bmod Q\)
by the intertwining calculation. The counts restored per cell
lie between zero and \(Q-1\), hence are forced to be precisely
the diagonal restorations. Every determinant then has positive
sign. The unit survives and each contraction decreases the
determinant exponent by one, giving the asserted content and
character.
\end{proof}

\begin{proposition}[Finite thresholds for determinant subgroups]\label{unithigh}
For \(1\le b\le n\) there are integers \(s_b\in[k_0,S]\) depending
only on \(n,p,h,b,\Delta\bmod p^h\) with the following property.
On \(T_{n,d}\otimes\det^{-t}\), \(d\ge1\), the loss for
\(G_{n,\Delta}\) is at least \(h\) exactly in the union of these cases.
\begin{enumerate}
\item For some \(1\le b\le n\), \(d=ns+Mb\), \(s\ge s_b\) and
\(e_h\mid s-t\).
\item \(d=nm\), \(e_h\mid m-t\) and \(u\mapsto u^{m-t}\) is
nontrivial on \(\Delta\).
\end{enumerate}
For each \(b\) the integer \(s_b\) can be determined with at most
\(\lceil\log_2(S-k_0+1)\rceil\) finite linear system tests.
\end{proposition}
\begin{proof}
For fixed \(b\), test in degree \(ns+Mb\) and twist \(t=s\)
whether some invariant modulo \(p^h\) has an unbalanced word of
unit coefficient. Work with all matrices of determinant in the
residual image of \(\Delta\) over \(R/p^hR\). All lift, by adjusting
a diagonal unit congruent to one modulo \(p^h\) after any invertible
lift. Compute a kernel by Smith operations and project its reduction
modulo \(p\) to unbalanced words. The test is increasing in \(s\),
by appending an alternating block, and succeeds at \(S\) by
Lemma~\ref{normblocks}. Define \(s_b\) by the first success on
\([k_0,S]\). Binary search gives the bound, without a claim of small
matrix size.

For a witness in Lemma~\ref{smith}, if its reduction has only
balanced content, elementary additions at one separate all positive
divided equations by the output content. Lemma~\ref{balanced}
identifies the reduction with a sum of alternating products. As in
Proposition~\ref{unitcriterion} this gives exactly the second case.
Otherwise let \(k\) be an unbalanced content of a unit coefficient.
On each two-letter slice through that word with unequal counts,
Lemma~\ref{conjugate}, the Weyl element and \eqref{gap} give
\(\min(k_i,k_j)\ge k_0\) and \(M\mid k_i-k_j\).
Thus \(d=ns'+Mb'\) for \(s'=\min_i k_i\ge k_0\), \(b'>0\).
Testing the diagonal at a minimum gives \(e_h\mid s'-t\).
Replace \(b'\) by its representative \(b\in[1,n]\) modulo \(n\),
increasing \(s'\) by a multiple of \(M\) to \(s\).
Since \(e_h\mid M\), the twist is unchanged modulo \(p^h\).
This proves the first case. Conversely such a success witnesses the
loss, since integral special linear invariants have balanced content.
\end{proof}

For example the first loss for \(\SL_n(R)\) occurs at
\((n+1)(p-1)\). In a prescribed degree it occurs precisely when
\(d\ge n(p-1)+(p-1)b_{n,d}(p-1)\), extending the congruence
notation of Theorem~\ref{rankn}. For corrected \(\GL_n(R)\)
the first loss occurs at \(m=2(p-1)\), since \(e_1=p-1\)
forces \(n\mid b\). For \(h>1\) the finite thresholds need not be
evaluated to decide degrees outside the stated intervals.

\subsection{Symplectic groups and arbitrary multiplier characters}
Let \(n=2g\), \(g\ge1\). Use a symplectic basis
\(e_1,\ldots,e_g,f_1,\ldots,f_g\), multiplier \(\mu\) and the
tensor \(\omega=\sum_i(e_i\otimes f_i-f_i\otimes e_i)\).
Write \(U_0=R^\times\), \(U_a=1+p^aR\) for \(a>0\).
For a closed subgroup \(\Delta\subseteq U_a\) let
\[
 H_a(\Delta)=\{x\in\mathrm{GSp}_{2g}(R):x\equiv1\bmod p^a,\
 \mu(x)\in\Delta\}.
\]
The congruence is vacuous at depth zero. A word has weight
\(w_i=\#e_i-\#f_i\) in coordinate \(i\). Weight here is an integral
vector, even when the coefficients are reduced.

\begin{lemma}[Detection after a change of symplectic basis]\label{spdetect}
For the symplectic principal subgroup at any depth, integral invariants
are spanned by products of copies of \(\omega\) on disjoint pairs
covering all positions. If a tensor modulo \(p\) has only weight zero
after every change of basis in \(\mathrm{Sp}_{2g}(R)\), it lies in
the reduction of this span.
\end{lemma}
\begin{proof}
Over an algebraic closure of \(\F_p\), weight zero means invariance
under the full diagonal symplectic torus. The hypothesis gives this
invariance for all its conjugates by integral symplectic matrices.
On each coordinate plane, multiplying a conjugate by \(U(1)\) of
\(\operatorname{diag}(u,u^{-1})\) by the inverse diagonal gives
\(U(1-u^2)\). These parameters and their differences exhaust the
field, also in characteristic two. Similarly we get all opposite
additions. The group generated by the conjugate tori is normalized
by integral changes of basis. It therefore contains all transvections
\(x\mapsto x+t\langle v,x\rangle v\) along a basis vector or a sum
of two basis vectors from distinct planes. Indeed such primitive
directions extend to integral symplectic bases by splitting off a
unimodular plane and iterating.

For clarity, over a field these transvections generate the full
symplectic group. For orthogonal basis directions \(v,w\), compose
the transvection along \(v+w\) with the two separate transvections
of opposite parameter. This adds
\(t(\langle v,x\rangle w+\langle w,x\rangle v)\) to \(x\).
With \(v=e_i,w=f_j\), \(i\ne j\), these are the elementary additions
on the \(e\)-space with inverse transpose on the \(f\)-space.
Plane operations first send the components of any nonzero column
to the \(e\)-space. The additions and plane scalings then send it to
\(e_1\). In a partner of pairing one, eliminate the other planes
using the displayed operations with \(v=e_1\), fixing \(e_1\).
A final plane addition gives \(f_1\), and induction finishes.

The same algebraic invariance holds in characteristic zero for
integral principal invariants by polynomial continuation of the
transvections from \(t\in p^aR\). Odd degree has no zero weight.
In degree \(2m\), self-duality identifies invariants over either
algebraic closure with the endomorphisms of the \(m\)-fold tensor
power commuting with the symplectic group. By the surjectivity
theorem of Dipper, Doty and Hu \cite[Theorem 1.4]{ddh} over infinite fields,
Brauer diagrams span these. Under self-duality they are precisely
pairing products, up to signs. Spanning of a given vector descends
by linear algebra. In particular the reduction of each integral
invariant belongs to the pairing span over \(\F_p\), since it is
fixed by the transvections with arbitrary integral parameters as
polynomial identities. Subtract a lift in the pairing span and
divide by \(p\). Iteration and completeness prove integral generation.
\end{proof}

\begin{lemma}[Extremal weights and short roots]\label{spextreme}
Put \(k=p^h-1\) and \(L=M\) for \(a=0\), \(L=p^h\) for \(a>0\).
Suppose a tensor is fixed modulo \(p^{a+h}\) by \(H_a(\{1\})\)
and has a nonzero weight in its reduction. After signed interchanges
in the coordinate planes, there is a word with a unit coefficient
whose every letter occurs at least \(k\) times and whose weights are
nonnegative multiples of \(L\), at least one positive.
\end{lemma}
\begin{proof}
For any word of unit coefficient with \(w_i\ne0\), restrict to
the coordinate plane \(i\), fixing outside positions and letters.
The two-letter argument in Proposition~\ref{unithigh} at depth
zero or the commutator and incidence argument in Theorem~\ref{A}
at positive depth give \(L\mid w_i\), with both counts at least
\(k\). The issue is to control the other planes when their weight
is zero.

Choose a coordinate \(i\) and a sign so that the maximum \(w_i\)
occurring modulo \(p\) is positive. Among unit words attaining it,
choose one minimizing the total number of letters in plane \(i\).
Signed interchanges on the other planes arrange that all its
weights are nonnegative and preserve both extremal conditions.
Write \(x\) for the resulting tensor and \(z\) for the component
of \(\bar x\) at maximal \(w_i\).

Fix \(j\ne i\). Use the symplectic addition with the two replacements
\[
 e_i\longmapsto e_j,\qquad f_j\longmapsto -f_i .
\]
More precisely the addition is identity plus the parameter times
this map, zero on the other basis vectors. Let \(D^{(t)}\) mean
the signed simultaneous replacement in \(t\) positions, \(D=D^{(1)}\).
Each change decreases \(w_i\) by one. We claim
\[
 D^{(t)}z=0\qquad(1\le t<p^h).
\]
Indeed, split the tensor positions into the two standard copies
\((e_i,e_j)\), \((f_j,-f_i)\) and the fixed letters, keeping the
copy in each position prescribed. On the moving positions we have
one two-letter operator. For \(a>0\), Lemma~\ref{linear} gives
\(Dx\equiv0\bmod p^h\). For \(a=0\) use Lemma~\ref{conjugate}
on each such summand, with the destination as the marked letter.
It gives \(D C^{-1}x\equiv0\bmod p^h\). The inverse changes terms
only by adding terms of strictly smaller \(w_i\), so its maximal
component modulo \(p\) is unchanged. In both cases take the
component at the chosen \(w_i\) before applying \(D\), which is
permitted because the weight shift is fixed. On that integral
component use \(tD^{(t)}=D^{(t-1)}D\) and \(v_p(t)<h\).
This proves the claim.

Project now to outputs whose total number of letters in plane \(i\)
is the chosen minimum minus \(t\). The only contributions are from
the minimal part of \(z\), with every change of type \(e_i\) to
\(e_j\). Indeed a change of the other type increases that total.
Fix all positions and letters outside \(e_i,e_j\) as in the chosen
word. On this slice of the minimal part we have a nonzero vector
with \(u\) copies of \(e_i\) and \(v\) copies of \(e_j\), annihilated
by all the corresponding divided insertions of \(e_j\) for
\(1\le t<p^h\). Here \(u\ge k+L\).

If \(v<k\), then for every \(t=p^\ell,\ 0\le\ell<h\), we have
\(t\le Q\le L\) and \(u-t\ge v\). Thus in the bases of
Lemma~\ref{bier} all source indices occur in the target, and
the divided insertion takes
\[
 b_v(B)\longmapsto
 \binom{v+t-|B|}{t} b_{v+t}(B)
\]
by counting intermediate subsets. Choose a nonzero source coordinate.
Since \(0\le v-|B|<p^h-1\), some digit in its first \(h\) base
\(p\) digits is less than \(p-1\). Taking \(t\) at that digit
gives a binomial coefficient nonzero modulo \(p\), by expanding
\((1+X)^{v+t-|B|}\) digit by digit. This is a contradiction.
We obtain \(v\ge k\) for every \(j\ne i\). In a zero-weight plane
this also bounds the count of \(f_j\), while the nonzero planes
were already handled. This proves the assertion.
\end{proof}

\begin{proposition}[Two thresholds for each symplectic level]\label{spwindow}
Let \(a\ge0,\ h\ge1\), and let \(e\) be the exponent of
\(\Delta\bmod p^{a+h}\). Set
\[
 (k,L,A)=
 \begin{cases}
 (k_0,M,S)&a=0,\\
 (P-1,P,P-1)&a>0,\qquad P=p^h .
 \end{cases}
\]
There are two integers \(q_1,q_2\) in \([gk,gA]\) depending on
\(g,p,a,h,\Delta\bmod p^{a+h}\). For \(d\ge1\) the loss on
\(T_{2g,d}\otimes\mu^{-t}\) under \(H_a(\Delta)\) is at least
\(a+h\) exactly in the union of the cases
\begin{enumerate}
\item \(d=2s+Lb,\ b\in\{1,2\},\ s\ge q_b,\ e\mid s-t\).
\item \(d=2m,\ e\mid m-t\), and \(\mu^{m-t}\) is nontrivial
on the group.
\end{enumerate}
Each \(q_b\) requires at most
\(\lceil\log_2(gA-gk+1)\rceil\) finite linear system tests.
The loss is always at least \(a\).
\end{proposition}
\begin{proof}
The symplectic principal subgroup is normal in \(H_a(\Delta)\)
and a product of \(m\) pairs transforms by \(\mu^m\).
Lemma~\ref{spdetect} identifies the targets. All actions are trivial
modulo \(p^a\) and the pure first letter has nonzero weight, proving
the baseline. Any change of symplectic basis normalizes the tested
group and preserves its target. If every such change leaves only
weight zero in the reduction of a witness, Lemma~\ref{spdetect}
forces a nontrivial character on the pairing span. The diagonal
scaling all \(e_i\) by the same \(u\in\Delta\) and fixing the
\(f_i\) gives \(e\mid m-t\) on a unit coefficient. Conversely a
pairing product suffices in this case.

Otherwise a change of basis gives a nonzero weight at a unit
coefficient. Lemma~\ref{spextreme} now supplies a word with
\(d=2s'+Lb'\), where \(s'\) is its total number of \(f_i\),
\(s'\ge gk\) and \(b'>0\). Scaling all \(f_i\) gives
\(e\mid s'-t\). Since \(e\mid L\), reduce \(b'\) to \(b=1\) or
\(2\) as above.

For fixed \(b\), test in degree \(2s+Lb\) and twist \(t=s\) for a
finite-level invariant with a nonzero weight coefficient which is
a unit. This is a kernel and projection test as before. All solutions
of the group equations at level \(p^{a+h}\) with multiplier in the
specified image lift. Remove a diagonal multiplier first. Lift the
resulting symplectic basis one pair at a time, rescaling the partner
to pairing one and projecting the remaining vectors to the orthogonal
complement. Each adjustment preserves the given residues. The test
is increasing by appending \(\omega\). At \(s=gA\) and \(a=0\),
Lemma~\ref{normblocks} supplies a witness since \(\det=\mu^g\)
on the similitude group, and the indicated content gives
\(w_1=Lb\). The determinant identity follows by applying the top
exterior power to the symplectic form in characteristic zero.
For \(a>0\), use the single word sum of content
\((A+Pb,A,\ldots,A)\). As in Theorem~\ref{rankn} it transforms
by \(\det^A\) modulo \(p^{a+h}\) on \(K_{2g,a}\). Thus the first
success \(q_b\) in the indicated interval exists and binary search
applies. A successful tensor witnesses the loss since all integral
invariants have weight zero. This proves the criterion.
\end{proof}

For the full symplectic group set \(\Delta=\{1\}\). For the full
similitude group with multiplier correction \(d=2m,\ t=m\) and
\(\Delta=U_a\), the required divisibility is \(2e\mid Lb\).
Thus \(b=2\) always works in the latter case, and \(b=1\) is
available precisely when \(2e\mid L\). In rank two both endpoints
of the intervals agree. In higher rank at depth zero the shift in the necessary
degree from \(2gk+Lb\) to the sufficient \(2gA+Lb\) is an explicit
uncertainty in a first occurrence, independent of the tested degree.
For these untwisted special groups and corrected full groups the
bounds also give \(\eta=a+\log_p d+O_{g,p}(1)\) in even degree,
uniformly in \(a\), by the geometric growth of the endpoints.
These are statements for the standard tensor lattice. They do not
identify cycles on higher-dimensional abelian varieties.

\begin{corollary}[Sharp symplectic thresholds]\label{spstable}
At every positive depth, and also at depth zero for \(h=1\),
Proposition~\ref{spwindow} holds with \(q_1=q_2=g(p^h-1)\).
In these cases the special group reaches loss \(a+h\) exactly
when
\[
 d\ge 2g(p^h-1)+Lb,\qquad d\equiv Lb\bmod 2
 \quad\text{for some } b\in\{1,2\}.
\]
In even degree the full multiplier-corrected group has the same
test with \(2e\mid Lb\) added, \(e\) the exponent for \(U_a\).
In particular, at depth zero the first positive loss occurs at
\((2g+1)(p-1)\) for the symplectic group and
\((2g+2)(p-1)\) for the corrected similitude group.
\end{corollary}
\begin{proof}
In these cases \(A=k\), and the two endpoints in
Proposition~\ref{spwindow} coincide. The second case of that
proposition cannot occur for either action. In the corrected case
\(s-t=-Lb/2\), giving the stated condition. For \(a=0,\ h=1\)
one has \(L=p-1\), also the exponent for \(U_0\), so the corrected
case needs \(b=2\).
\end{proof}

\subsection{Sharp second thresholds in every rank}\label{lineproof}
At precision two there is a shorter transfer. We first lift a single line in a shifted space of word sums. The lift will have a large integral stabilizer. Taking its translates requires only an index prime to \(p\) after adjoining the principal subgroup to that stabilizer. It is important that the lift be allowed to leave the space of word sums.

Identify words of a given content with row tabloids by recording the positions of each letter in its corresponding row. The divided raising kernel and the occurrence of the constant tabloid sum in it are classical results of James, as recalled in \cite[Theorems 2.1 and 2.2]{hemmer6}. Here the smaller row size is \(Q-1\), and each preceding size is \(-1\bmod Q\), exactly the divisibility in James' criterion. We give a direct argument including the change of coefficient rings. The additional issue for the transfer is compatibility with the action of the opposite principal additions.

\begin{lemma}[A highest vector for a marked line]\label{linehigh}
Let \(Q=p^{h-1},\ r=Q-1,\ D\ge1\) and
\[
 \lambda=(QD+r,r,\ldots,r),\qquad d=QD+nr .
\]
There is an integral tensor \(w\) of content \(\lambda\) with \(\bar w=Z_\lambda\bmod p\) such that
\[
 gw=(\det g)^r a^{QD}w
 \quad\text{whenever }g\in\GL_n(R),\quad g e_1=a e_1 .
\]
For every ordered pair \(i\ne j\) one has \(D_{ij}w\in pT_{n,d}\) if \(h\ge2\).
\end{lemma}
\begin{proof}
We give the lifting argument to record exactly the integral statement needed here. On a two-letter slice with \(u\) copies of the first letter and \(v\) of the second, \(u\ge v\), consider the kernel of all positive divided replacements of the second letter by the first. Over \(R\) and \(\F_p\) this kernel is spanned freely by the following tensors. Start with any word having at least as many first as second letters in each prefix, match each second letter with the last unused earlier first letter, alternate each pair, and retain the unmatched first letters. These tensors satisfy the equations, with distinct initial words of coefficient one. The reflection count in Lemma~\ref{pair} gives \(\binom{u+v}{v}-\binom{u+v}{v-1}\) such words, with the second term zero for \(v=0\). The rows of the equations include the inclusion vectors \(b_v(B)\) for all standard sets of size strictly less than \(v\). Lemma~\ref{bier} shows that their number is \(\binom{u+v}{v-1}\) and that they are part of a basis. This proves the kernel description, including over \(R\) by the unit triangular minor. The same proof works over \(R/p^jR\) for every \(j\ge1\). Indeed the independent inclusion rows cut out a free summand of the indicated rank whose reduction has the displayed basis, so the lifts with unit triangular minor are again a basis.

Apply this at each adjacent pair, fixing all other positions. The initial word of a joint solution has weakly decreasing letter counts in every prefix. Its first \(r\) occurrences of each letter can therefore be grouped into \(r\) columns, column \(j\) consisting of the positions of the \(j\)-th occurrences. Each column has its letters in increasing order. Alternate on each column and leave the remaining \(QD\) copies of \(e_1\) unchanged. The result satisfies every divided raising equation with the given initial word and coefficient one. Subtraction in word order proves spanning as in Lemma~\ref{balanced}. All the spanning tensors transform by the displayed character under the stabilizer of the line.

The reduction of \(Z_\lambda\) satisfies the required raising equations. A shift of size \(1\le t\le r\) to a letter of count \(u\) has coefficient \(\binom{u+t}{t}\). Here \(Q\mid u+1\), so \((1+X)^{u+t}=(1+X^Q)^{(u+1)/Q}(1+X)^{t-1}\) modulo \(p\) has zero coefficient in degree \(t\). Lift the coordinates in the spanning tensors just constructed. In particular the joint divided raising kernel in this content commutes with reduction modulo \(p^j\) for every \(j\), by the same subtraction in word order over that ring. Finally \(D_{ij}Z_\lambda\) has coefficient \(\lambda_i+1\) whenever the shift is possible. This vanishes modulo \(p\) for \(h\ge2\), as asserted.
\end{proof}

\begin{lemma}[Transfer over lines]\label{line2}
Take \(h=2\), so \(Q=p,\ M=p(p-1),\ k_0=p^2-1\). For every \(b\ge1\) and \(n\ge2\) there is a tensor \(y\) of degree \(nk_0+Mb\) with
\[
 gy\equiv\det(g)^{k_0}y\pmod{p^2}\quad(g\in\GL_n(R)),
 \qquad
 \bar y=(-1)^n\!\!\sum_{\substack{c_i\ge0\\\sum_i c_i=b}}
       Z_{(k_0+Mc_i)_{i=1}^n}\pmod p .
\]
\end{lemma}
\begin{proof}
Set \(D=(n+b)(p-1)\) in Lemma~\ref{linehigh}. Then \(QD+nr=nk_0+Mb\). On the twist by \(\det^{-k_0}\) the exact line stabilizer fixes \(w\bmod p^2\), since \(k_0-r=M\) and \(M\mid QD\). The principal subgroup \(K_{n,1}\) also fixes it. For each principal addition the linear term is divisible by \(p^2\) by the last assertion of Lemma~\ref{linehigh}, and every higher term already has that divisibility from the parameter. The diagonal exponents after twisting are multiples of \(p\), and elimination suffices. The inverse image of the stabilizer of \(\F_p e_1\) is generated by these two groups. Indeed its reduction has an invertible block upper triangular lift stabilizing \(R e_1\) exactly. We can thus sum twisted translates over representatives of the residue lines, obtaining the required transformation law.

Modulo \(p\) the twist disappears. By the shift intertwining in Lemma~\ref{normblocks} the reduction is the shift of the sum of \(v^{\otimes D}\) over one representative \(v\) of each residue line. Each representative can be rescaled without changing the tensor. Multiply this sum by \(p-1\) to obtain the sum over all vectors. At content \(u\) the latter coefficient is
\(\prod_i\sum_{\alpha\in\F_p}\alpha^{u_i}\), using \(\alpha^0=1\). This equals \((-1)^n\) if all \(u_i\) are positive multiples of \(p-1\), and zero otherwise. Use \(p-1\) times the sum of translates as \(y\). Writing \(u_i=(p-1)(1+c_i)\) now gives precisely the stated reduction.
\end{proof}

\begin{corollary}[Second precision]\label{sharph2}
At depth zero with \(h=2\), all the thresholds of Proposition~\ref{unithigh} equal \(k_0=p^2-1\) and both thresholds of Proposition~\ref{spwindow} equal \(gk_0\), for every allowed determinant or multiplier subgroup. The respective first degrees reaching loss two for the full groups are
\[
\begin{array}{c|c}
\SL_n& n(p^2-1)+p(p-1)\\
\text{corrected }\GL_n&n(p^2-1)+np(p-1)\\
\mathrm{Sp}_{2g}&2g(p^2-1)+p(p-1)\\
\text{corrected }\mathrm{GSp}_{2g}&2g(p^2-1)+2p(p-1).
\end{array}
\]
\end{corollary}
\begin{proof}
Take the coefficient with \(c_1=b\) and all other \(c_i=0\) in Lemma~\ref{line2}. This attains every lower endpoint for the general linear tests. In dimension \(2g\) the same coefficient has nonzero symplectic weight, and \(\det=\mu^g\) gives the required twist. For the full unit group the exponent modulo \(p^2\) is \(M\), including \(p=2\). In the corrected general linear case \(M\mid d/n-s\) forces \(n\mid b\), and in the corrected similitude case \(M\mid d/2-s\) forces \(2\mid b\). These choices give the displayed degrees. The uncorrected special groups allow \(b=1\).
\end{proof}

The distinction between the two congruence levels is substantive. At precision \(h\ge3\), applying the same argument with line stabilizers requires a lift in Lemma~\ref{linehigh} with \(D_{i1}w\equiv0\bmod p^{h-1}\) for \(i>1\). Vanishing modulo \(p\) alone does not give this. For example in two letters with \(Q=p^2\), one may add \(p\) times a product of \(r\) alternating pairs and \(QD\) first letters to any line lift. The added tensor respects the same exact character, whereas its image under \(D_{21}\) has a coefficient of valuation exactly one, obtained by changing one specified unpaired letter. Thus the exact character and the prescribed reduction alone cannot justify the higher-precision conclusion.

\subsection{Testing a single content at higher precision}\label{single6}
The transfer admits a smaller sufficient test for all higher precisions. The test uses one content, with no tensor power of dimension \(n^d\) to store. The reduction from the full group problem to this test is only in the sufficient direction.

\begin{proposition}[A line-stabilizer test]\label{linetest}
Let \(h\ge2,\ b\ge1,\ D=(n+b)(p-1)\), and use \(Q,r,\lambda\) from Lemma~\ref{linehigh}. Over \(R/QR\), seek \(w\) of content \(\lambda\) satisfying
\[
 w\equiv Z_\lambda\pmod p,\qquad
 D_{i,i+1}^{(t)}w=0\quad(1\le i<n,\ 1\le t\le r),
 \qquad D_{21}w=0.
\]
One may impose invariance under any group of permutations of the slots of order prime to \(p\) without changing solvability. A solution supplies a witness as in Lemma~\ref{line2} at level \(p^h\), with \(M=(p-1)Q,\ k_0=p^h-1\). In particular \(s_b=k_0\) for \(b\le n\) in Proposition~\ref{unithigh}, and \(q_b=gk_0\) for \(n=2g,\ b\le2\) at depth zero in Proposition~\ref{spwindow}.
\end{proposition}
\begin{proof}
The affine conditions are preserved by permutation of slots, hence by the indicated averaging. Only the divided raising equations need an integral lift. By the kernel description of Lemma~\ref{linehigh}, choose this lift without changing \(w\bmod Q\). The lifted vector transforms exactly under the stabilizer of \(R e_1\). The other \(D_{j1}\) follow from \(D_{21}\) by permutations of the last \(n-1\) letters, which act through a unit scalar. All \(D_{ij}\) with \(j\ne1,\ i\ne j\) kill the lift integrally by the stabilizer formula. Therefore principal additions act trivially modulo \(p^h\) by Lemma~\ref{linear} on slices. Principal diagonals do so on the twist since all exponents are multiples of \(Q\). On the line stabilizer the exponents \(r-k_0\) and \(QD\) are multiples of \(M\), and every unit to power \(M\) is one modulo \(p^h\). Summing as in Lemma~\ref{line2} gives the same coefficients since the reduction uses only the shift \(c_i\mapsto Q(c_i+1)-1\) and the finite-field power sums.
\end{proof}

\begin{corollary}[Third precision in rank three at two]\label{linethree}
For \(n=3,\ p=2,\ h=3\) one has \(s_1=s_2=s_3=7\) for every determinant subgroup. The first degree of loss three is \(25\) for \(\SL_3\) and \(33\) for corrected \(\GL_3\).
\end{corollary}
\begin{proof}
We give the finite computation, implemented by \texttt{sharp6.py}. Here \(Q=4,\ r=3,\ d=21+4b,\ \lambda=(d-6,3,3)\). Put \(w=Z_\lambda+2y\) with binary unknowns indexed by word orbits. Decompose the \(d\) slots into blocks of sizes indicated below. Each block of size \(3^j\) has the permutation group generated by cyclically permuting its three equal children and applying the same rule recursively in each child, stopping at size one. Use the direct product over the blocks. This is a group of odd order. The canonical representative replaces each child by its canonical representative, then takes the least cyclic rotation of the three children in lexicographic order. Indeed the three child actions are independent. To enumerate representatives at prescribed content, distribute the letter counts over the children in all possible ways, concatenate their representatives and retain distinct canonical strings. This recursion starts with the prescribed single letter at each leaf.

For each required operator \(D_{ij}^{(t)}\), including \((i,j,t)=(2,1,1)\), enumerate the output representatives \(v\) of content \(\lambda+t(\mathbf e_i-\mathbf e_j)\). For each subset \(B\) of \(t\) positions of letter \(i\) in \(v\), replace those letters by \(j\) to obtain \(v_B\). With brackets denoting the canonical representative, the row over \(\F_2\) is
\[
 \sum_B y_{[v_B]}=\tfrac12\binom{\lambda_i+t}{t}\pmod 2.
\]
This is an integer on the right by Lemma~\ref{linehigh}. Multiplicities are retained. The rows for representatives suffice by equivariance.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
\(b\)&Block sizes&Unknowns&Rows&Rank&Augmented rank\\
\midrule
1&\(9,9,3,3,1\)&5024&21120&4974&4974\\
2&\(27,1,1\)&2156&9474&2136&2136\\
3&\(27,3,3\)&3268&15012&3238&3238\\
\bottomrule
\end{tabular}
\end{center}
For reproduction, process each row by its largest nonzero variable index. If stored, add the corresponding pivot row and repeat. Otherwise store this row at the new pivot. No constant-only nonzero row occurs. The script sets the free variables to zero, back substitutes in increasing pivot order and checks the answers against the regenerated rows. Proposition~\ref{linetest} now gives all three endpoints. For the corrected general linear group \(e_3=2\), and integrality of \(d/3\) already forces \(3\mid b\) since \(M=4\). This gives the last assertion.
\end{proof}

Corollaries~\ref{sharph2} and~\ref{linethree} prove Corollary~\ref{introsecond}.

\subsection{Unramified tensor induction}\label{induct7}
\begin{proof}[Proof of Theorem~\ref{weil7}]
Write \(q=p^l\), \(Q=p^{h-1}\), \(k=p^h-1\), \(M=(p-1)Q\).
Smith operations are unchanged over the unramified ring, with
uniformizer \(p\). The columns
\((\sigma^i(t_j))_{i=0}^{l-1}\), for \(t_j\) lifting a basis of
\(\F_q/\F_p\), form an integral basis of \(\mathcal O^l\).
Indeed a residual row relation gives an additive polynomial of
degree at most \(p^{l-1}\) vanishing on the entire field.

\emph{Detection.}
Use weights \(w_i=\#f-\#e\) in each block, \(W=\sum_i w_i\).
Integral special linear invariants have all weights zero. Indeed
the simultaneous upper additions with parameter \(t\in\mathcal O\)
give polynomial identities in the \(R\)-coordinates of \(t\), since
\(R\) is infinite. The basis calculation makes the parameters
independent over the fraction field, and similarly for lower
additions. The independent special linear groups contain
all the diagonal tori.

If a residual invariant has only total weight zero, then it lifts
to an integral invariant, also for the corrected action. To see
this, fix a residual parameter \(t\) and multiply all parameters
\(t^{p^i}\) of the simultaneous upper additions by the same scalar
\(s\) in the algebraic closure. The component of total weight
\(-2j\) scales by \(s^j\), so the tensor remains fixed. The basis
calculation and composition now give arbitrary independent upper
additions. The same applies to lower additions. Applying the binary
divided equations of Lemma~\ref{pair} in one block at a time
shows that the vector is a combination of products of alternating
pairs in every block. Indeed one may expand in a basis of the other
blocks and then in the pairing basis of the block just treated.
The equations commute with field extension. These products lift
and their determinant factors cancel the indicated twist.

\emph{Torus constraints.}
Let \(x\) witness loss at least \(h\) by Lemma~\ref{smith}.
By the preceding argument and simultaneous Weyl interchange,
the maximum total weight of its reduction is positive. Let \(z\)
be the part of \(\bar x\) at this maximum and choose a word in its
support. Each \(w_i\) of this word is divisible by \(Q\). In fact
the principal additions with parameter \(pt\) imply
\[
 D(t)x\equiv 0\pmod Q,\qquad
 D(t)=\sum_i \sigma^i(t)E_i ,
\]
where \(E_i\) replaces \(f\) by \(e\) in block \(i\).
In the factorization of Lemma~\ref{linear} the multiplier of
\(pD(t)\) is
\(\sum_{j\ge1}(p^{j-1}/j)D(t)^{(j-1)}\), truncated at \(ld\)
terms, with integral divided replacements. This is identity plus
a strictly triangular matrix. Separate the \(E_i\) by the basis
calculation and repeat for the opposite additions. Their
commutators give the assertion on weights. In particular odd \(d\)
is impossible if \(p=2,\ h>1\). For odd \(p\) and odd \(ld\)
the negative identity already excludes a witness.

Testing the special diagonal on roots of unity gives
\[
 q-1\mid\sum_i p^i a_i,\qquad a_i=w_i/Q.
\]
Equivalently \(a_i=p c_i-c_{i-1}\) for cyclically indexed integers
\(c_i\). This image lies in the stated kernel by telescoping and
both have index \(p^l-1\), by the determinant and the coefficient
of \(a_0\). The positive sum gives a positive maximum \(c_i\),
so some \(w_i\ge M\). For odd \(p,d\), oddness of \(a_i\)
strengthens this to \(w_i\ge pQ\).
For the corrected group with \(p\) odd, test instead
\(\operatorname{diag}(1,u)\). The same argument with
\(a_i=w_i/(2Q)\) gives \(w_i\ge 2M\) for some \(i\). For
\(p=2,\ h=2\), take \(u=1+2t\). Reduction modulo four gives
\(\sum_i (w_i/2)t^{2^i}=0\) in \(\F_q\) for all \(t\).
Thus every \(w_i/2\) is even, so some \(w_i\ge4=2M\).
For \(p=2,\ h=1\) even degree already gives the required gap two.

\emph{Separating divided replacements.}
For every \(1\le j<p^h\) we have \(E_i^{(j)}z=0\) for all \(i\).
To prove this, label the \(ld\) positions by \(a\) and write
\(u_a=\sigma^i(t)\) in block \(i\). In the square-zero variables
of Lemma~\ref{conjugate} marking \(e\), use the substitution
\[
 C_t(X_a)=X_a\prod_{b<a}(1+u_b X_b).
\]
Telescoping conjugates multiplication by \(\sum u_aX_a\) to the
simultaneous upper addition minus identity. The component of
\(C_t^{-1}x\) in the degree corresponding to \(z\) reduces to
\(z\) and is killed by \(D(t)\) modulo \(p^h\), since this
operator is homogeneous. The divided multiplication identity
\(jD(t)^{(j)}=D(t)^{(j-1)}D(t)\) therefore gives
\(D(t)^{(j)}z=0\) in the residue field. Induct on \(j\).
Mixed terms vanish by earlier steps. For \(j=p^b\) the remaining
coefficients \(t^{p^{i+b}}\) are independent as functions on
\(\F_q\), by cyclic permutation of the basis calculation.
For other \(j\), choose a nonzero digit at \(p^b<j\). Multiplying
the divided operators of orders \(p^b\) and \(j-p^b\) gives the
desired one times the unit \(\binom j{p^b}\).

In the chosen block with \(w_i\ge M\), fix all other positions.
The resulting nonzero slice has \(v\) copies of \(e\) and
\(v+w_i\) of \(f\). For \(t=1,p,\ldots,Q\), insertion of \(t\)
copies of \(e\) takes the basis vector \(b_v(A)\) to
\(\binom{v+t-|A|}{t} b_{v+t}(A)\) by counting. All these target
indices remain basis indices by Lemma~\ref{bier}, since
\(v+w_i-t\ge v\). Choose a nonzero basis coefficient.
If \(v<k\), some digit of \(v-|A|\) among the first \(h\) is
less than \(p-1\), making the corresponding binomial a unit
by the binomial theorem in characteristic \(p\). This contradicts
the divided equations. Hence \(d\ge2k+w_i\).

\emph{Construction.}
Put \(d_0=2k+bM\), with \(b=1\) for the special group and also
for the corrected group at \(p=2,\ h\ge3\), and \(b=2\) for the
other corrected cases. For \(p=2,\ h=1\) in the special case use
\(b=d-2\) for any \(d\ge3\). Write \(r=Q-1\),
\(D=(2+b)(p-1)\), so \(d_0=2r+QD\). In each block take the
tensor of Lemma~\ref{highest} with parameter \(Q\), degree
\(d_0\) and \(r\) letters \(f\). Twist the product by
\((N\circ\det)^{-k}\). It is fixed modulo \(p^h\) by the
inverse image of the upper triangular subgroup over \(\F_q\).
Indeed the principal additions act trivially by the derivative
factorization, and the upper additions fix integrally. On
\(\operatorname{diag}(a,b')\) the character is
\(N(ab')^{r-k}N(a)^{QD}\), trivial since \(r-k=-M\) and
\(M\mid QD\). Elimination proves the assertion.

Sum the translates over the lines of \(\F_q^2\), represented by
lower additions and the Weyl element. At a fixed word with \(k\)
letters \(f\) in each block the Weyl term vanishes. The coefficient
of the sum reduces to
\[
 \sum_{t\in\F_q} t^{Q(p-1)\sum_{i=0}^{l-1}p^i}=-1 .
\]
Indeed the reduction in each block is the word sum with \(r\)
letters \(f\), and increasing their number by \(M\) contributes
\(\binom{k}{M}=1\bmod p\) by the digit expansion. The word has
nonzero weight. On the special group the twist disappears, and
for the corrected group it differs from the prescribed one by
the exponent \(bM/2\) on the norm. This exponent kills
\(R^\times\) modulo \(p^h\) by \eqref{units} and the residue
group. Appending an alternating pair in each block covers larger
degrees of the same parity in the asserted equalities.

For odd \(p,d\) and even \(l\), use the special group alone.
Take alternating block degrees
\[
 d_i=2r+QD_i,\qquad
 D_{2j}=3p-2,\qquad D_{2j+1}=2p-3 .
\]
Thus the two degrees are \(2k+pQ\) and \(2k-Q\). Apply
Lemma~\ref{highest} with \(r\) letters \(f\) in every block
as before. On \(\operatorname{diag}(a,a^{-1})\) the character
is \(\prod_i\sigma^i(a)^{QD_i}\). It is trivial modulo \(p^h\)
on principal units by powering. On roots of unity it is trivial
since
\[
 (3p-2)+p(2p-3)=2(p^2-1),\qquad
 \sum_i p^i D_i=2(q-1).
\]
This gives invariance under the inverse image of the special
upper triangular subgroup. The sum over lines has the same
coefficient \(-1\) at \(k\) letters \(f\) in every block,
since \(d_i-r>k\) in both types of block. Its individual
weights are nonzero. Pad the shorter blocks with
\((p+1)Q/2\) alternating pairs to obtain the common degree
\(3p^h-2\), and append pairs thereafter. This also proves
sufficiency in the exceptional odd case.
\end{proof}

\subsection{Unequal degrees and cyclic weights}\label{profileproof8}
The following two tests also apply outside the exact regions.
Use \(s=1\) for the special linear action at any prime and
\(s=2\) for the corrected general linear action at odd primes.
In the second case all degrees must be even. Write \(q=p^l\).

\begin{proposition}[Weight and line transfer tests]\label{carry8}
If the loss is at least \(h\), there are cyclically indexed
integers \(c_i\), of positive sum, such that \(a_i=p c_i-c_{i-1}\)
satisfy
\[
 sQa_i\equiv d_i\pmod 2,\qquad
 sQ|a_i|\le d_i,\qquad
 2k+sQa_i\le d_i\quad(a_i>0).
\]
Conversely, loss at least \(h\) follows if one can find cyclic
integers \(c_i\) of positive sum and nonnegative integers \(b_i\)
such that
\[
 \begin{gathered}
 \sum_i p^i b_i\in(q-1)\Z_{>0},\qquad
 D_i=2b_i+s a_i\ge b_i,\\
 d'_i=2(Q-1)+Q D_i\le d_i,\qquad d'_i\equiv d_i\pmod2.
 \end{gathered}
\]
In particular the constant choice \(b_i=p-1\) works whenever
\(s a_i\ge -(p-1)\) and \(2k+sQa_i\le d_i\) with matching parity.
\end{proposition}
\begin{proof}
For necessity repeat the detection, torus and divided replacement
steps of Theorem~\ref{weil7}, replacing \(ld\) by \(\sum_i d_i\).
The simultaneous scaling uses only the total weight, and the
basis of conjugate parameters has no degree restriction. In the
corrected case the character of \(\operatorname{diag}(1,u)\)
on a word is \(\prod_i\sigma^i(u)^{w_i/2}\). Thus in both cases
\(w_i=sQa_i\) with \(\sum_i p^i a_i\equiv0\bmod(q-1)\).
The cyclic determinant calculation gives the \(c_i\), and
\(\sum_i a_i=(p-1)\sum_i c_i>0\). Every positive \(w_i\)
is at least \(Q\). This suffices for the slice calculation,
since it only uses insertion orders through \(Q\). Applying it
in each such block gives \(d_i\ge2k+w_i\). The other constraints
hold for every word.

For sufficiency set \(r=Q-1\). In degree \(d'_i\) take the lift
of Lemma~\ref{highest} with \(r\) letters \(f\), and use the
prescribed twist at these smaller degrees in the corrected case.
The upper additions fix the product exactly, and principal lower
additions fix it modulo \(p^h\) by Lemma~\ref{linear}. The diagonal
character is
\[
 \prod_i \sigma^i(u)^{QD_i/s},
 \qquad u=a\ \text{on }\operatorname{diag}(a,a^{-1}),\quad
 u=a/b\ \text{on }\operatorname{diag}(a,b)
 \ \text{in the corrected case}.
\]
Here \(s\mid D_i\), so the character kills principal units modulo
\(p^h\). On roots of unity it is trivial by the congruences for
\(a_i\) and \(b_i\), since \(D_i/s=a_i+(2/s)b_i\).
This proves invariance modulo \(p^h\) under the inverse image
of the upper triangular subgroup.

Sum over the residual lines as before. Test a word with
\(r+Qb_i\) letters \(f\) in block \(i\). These counts are possible
because \(D_i\ge b_i\), and at least one inequality is strict by
positive total carry. The Weyl term therefore vanishes. The
coefficient reduces to
\[
 \prod_i\binom{r+Qb_i}{r}
 \sum_{t\in\F_q} t^{Q\sum_i p^i b_i}=-1
 \quad\text{in }\F_q
\]
by the low digits of \(r\). Its individual weights are
\(-sQa_i\), of nonzero sum. Padding block \(i\) with
\((d_i-d'_i)/2\) alternating pairs preserves a nonzero coefficient
of those weights and cancels the change of twist. Detection gives
the claimed loss.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{profile8}]
First suppose all degrees are even, with \(s,p,h\) as stated.
If \(C=\max_i c_i\ge2\), then at a maximum
\(a_i\ge (p-1)C\ge p\). If \(C=1\), either every \(c_i=1\)
or some \(1\) follows an entry at most zero, again giving
\(a_i\ge p\). This proves necessity. For the minimum condition
take all \(c_i=1\). For the maximum condition and \(l>1\)
put \(c_i=1\) at one largest degree and zero elsewhere.
The resulting entries \(a_i\) are \(p,-1\) in that cyclic order
and zero elsewhere. Since \(s\le p-1\) and \(sQ\) is even,
the constant choice in Proposition~\ref{carry8} proves sufficiency.
For \(l=1\) the maximum condition implies the minimum condition.

Consider the special linear action at odd \(p\) with all degrees
even, at least half below \(2k+M\). All carries have the same
parity since \(a_i\) is even. If their maximum \(C\) is odd
and at least three then some \(a_i\ge3(p-1)\ge2p\).
If \(C=1\), every positive carry equals one and requires
\(d_i\ge 2k+M\), while all other carries are at most \(-1\).
This contradicts positivity of the sum. For even \(C\), the
carries cannot be constant by the low degrees. At a maximum
preceded by a strictly smaller carry, \(a_i\ge(p-1)C+2\ge2p\).
Conversely the corrected construction at a maximum degree at
least \(2k+2pQ\) restricts to the special group, with the same
integral invariant lattice by detection.

Now let exactly two degrees be odd under the given bounds.
Here \(s=1\). The upper bounds exclude \(C\ge2\), since
\(2(p-1)>p\). Choose an index with \(c_i=1\). Its predecessor
must be \(0\) or \(1\), since \(p-c_{i-1}\le p\). A predecessor
equal to \(1\) forces \(d_i\) even and at least \(2k+M\).
A predecessor equal to zero forces \(d_i\) odd and equal to
\(2k+pQ\). The parity of \(c_i\) switches exactly at the two odd
indices. Thus the indices with odd \(c_i\) form one cyclic interval,
beginning at one odd degree and ending just before the other.
Tracing back from a \(1\) forces a string of ones back to its
start. Once a negative odd entry occurs, no return
to \(1\) is possible inside the interval. All even carries are
nonpositive. Since the sum of carries is positive, the initial
ones must occupy strictly more than half of the interval.
In particular they cover the start and the first
\(\lceil m/2\rceil\) intermediate positions. The assumption
on the arc then gives the required lower bound throughout.

Conversely take \(c_i=1\) from the specified start up to but
excluding the next odd index, and zero elsewhere. The \(a_i\)
are \(p\) at the start, \(p-1\) at intermediate indices,
\(-1\) at the next odd index and zero elsewhere.
Proposition~\ref{carry8} with \(b_i=p-1\) applies.
\end{proof}

For instance at \(p=3,\ h=3,\ l=2\), corrected degrees
\((52,106)\) give loss at least three, whereas \((52,104)\)
do not. In the special linear action the pair \((79,43)\)
suffices and \((77,43)\) fails. The two constructions use the
same cyclic vector \((1,0)\), with different diagonal characters.
The arc hypothesis in the mixed parity assertion is automatic when
the odd indices are adjacent in both directions.

The accompanying \texttt{check\_profiles8.py} compares the
necessary test and the constant-\(b_i\) sufficient test with
Theorem~\ref{profile8} on \(5807\) degree profiles of length at
most four. The search for the necessary test is finite because
at an index with maximal \(|c_i|\) one has
\((p-1)|c_i|\le |a_i|\). This checks the combinatorial reduction
on the chosen inputs and does not compute Smith forms.

\subsection{Rotation and contraction}\label{rotateproof9}
Use the conventions of Theorem~\ref{rotate9} and put \(q=p^l\). We rotate the
weight order to obtain simultaneous constraints without assuming
that the coordinatewise maximum occurs in a single word.

\begin{lemma}[Rotated maxima]\label{maxima9}
If the loss reaches \(h\), an admissible vector exists. Every
admissible vector satisfies \(M\max_i u_i\le\max_i d_i-2k\).
\end{lemma}
\begin{proof}
Take a witness \(x\) from Lemma~\ref{smith}. For the individual
weights \(w_i=\# f-\# e\) of any word occurring in reduction,
there are unique cyclic integers \(t_i\) with
\[
 w_i=Q(pt_i-t_{i-1}),\qquad t_i\in s\Z .
\]
Indeed the diagonal congruences and determinant argument of
Theorem~\ref{weil7} apply to every word. A nonzero weight vector
occurs by detection. Weyl interchange simultaneously negates all
the \(t_i\).

At odd \(p\) arrange that \(t_i\bmod2\) is fixed throughout the
support. This already holds for \(s=2\). For \(s=1\) project
onto one character of \(\operatorname{diag}(1,\zeta)\) for
Teichm\"uller units \(\zeta\) of \(\mathcal O\), retaining a word
of nonzero weight vector. These projectors are integral since the
order is \(q-1\). They preserve the special group congruences by
normalization, hence also Weyl invariance in reduction. The
character exponent is
\[
 \frac{\sum_i p^i d_i+Q(q-1)t_{l-1}}2\pmod{q-1}.
\]
Thus \(t_{l-1}\) has fixed parity, which propagates around the
cycle by the weight equations.

Set \(u_i=\max t_i\) over this support. Weyl symmetry gives
nonnegative entries, some positive. The congruence for \(Qv_i\)
follows by parity at odd primes. At two it follows from evenness
for \(h\ge2\) and from \(t_{i-1}\equiv d_i\bmod2\) for \(h=1\).
Evaluating on words attaining \(t_i=u_i\) and \(t_{i-1}=u_{i-1}\)
respectively proves the upper and lower bounds
\(-d_i\le Qv_i\le d_i\).

Fix \(i\) with \(v_i>0\). Write \(a(j)=i+1+j\bmod l\). Order
the support by
\[
 \sum_{j=0}^{l-1}p^jw_{a(j)}=Q(q-1)t_i .
\]
In each block \(b\) let \(E_b\) replace \(f\) by \(e\).
By principal additions and separation as in Section~\ref{induct7},
\(E_b x=0\bmod Q\). Hence \(E_b^{(n)}\bar x=0\) for \(1\le n<Q\)
by \(n E_b^{(n)}=E_b^{(n-1)}E_b\). Every positive order not
divisible by \(Q\) also kills \(\bar x\). Indeed for \(n=Qm+r\),
\(0<r<Q\), the product of divided orders \(Qm,r\) equals the
divided order \(n\) times \(\binom nr\), a unit by the digit
expansion. These equations hold separately on each weight vector
since an operator shifts all weights by a fixed vector.

Among the weight vectors attaining \(t_i=u_i\) choose one with
\(t_{i-1}\) largest. Denote its component by \(z\), of weight
\(\mathbf w\), so \(w_i\ge Qv_i>0\). We claim \(E_i^{(Q)}z=0\).
Reparametrize the simultaneous upper additions by the Frobenius
power at index \(i+1\). The parameters in blocks \(a(j)\) are
then \(t^{p^j}\) for \(t\in\F_q\). Project the difference from
identity on \(\bar x\) onto the weight obtained by reducing
\(w_i\) by \(2Q\). Every contributing term has orders
\(Qn_{a(j)}\) and power \(Q\sum_j p^j n_{a(j)}\) of \(t\).
The maximal weighted order gives
\[
 0<\sum_j p^j n_{a(j)}\le p^{l-1}.
\]
These powers are independent as functions since \(t\mapsto t^Q\)
is a permutation and \(p^{l-1}<q\). At the upper endpoint all
sources have \(t_i=u_i\). Either \(n_i=1\) with all other orders
zero or \(n_i=0\). In the latter case the source has \(i\)-th
weight \(w_i-2Q\), hence predecessor \(t_{i-1}\) larger by two,
which is excluded. The coefficient is therefore exactly
\(E_i^{(Q)}z\), proving the claim.

All insertion orders \(1,p,\ldots,Q\) now kill this component.
Fix the other positions to obtain a nonzero slice with \(a\)
letters \(e\) and \(a+w_i\) letters \(f\). In the incidence basis
of Lemma~\ref{bier} on the \(e\)-positions an index \(A\) with
nonzero coefficient maps at each such order \(n\) to the same
index with multiplier \(\binom{a+n-|A|}n\), since
\(a+w_i-n\ge a\). All these multipliers vanish modulo \(p\),
forcing the first \(h\) digits of \(a-|A|\) to equal \(p-1\).
Hence \(a\ge k\), giving \(d_i\ge2k+Qv_i\). At a maximum of any
admissible vector, \(v_i\ge(p-1)u_i\), proving the final bound.
\end{proof}

\begin{lemma}[Residual contraction around a cycle]\label{edge9}
At \(h=1\) every admissible vector with \(u_i\le p-1\)
gives an extra invariant.
\end{lemma}
\begin{proof}
Work over \(\F_q\). Write \(Z_{n,j}\) here for the sum of words
of length \(n\) with \(j\) letters \(f\), and \(\Gamma^n\) for
their span. There is a special linear equivariant injection
\[
 \Gamma^m(V^{(p)})\longrightarrow
 \Gamma^{2(p-1)+pm}(V),\qquad
 Z_{m,j}\longmapsto Z_{2(p-1)+pm,p-1+pj},
\]
where \(V\) here denotes the residue plane and the superscript
\((p)\) means entrywise Frobenius on the acting matrix. For lower
additions the coefficient at increment \(n\) on the right, apart
from the parameter, is \(\binom{p-1+pj+n}{n}\). It vanishes
unless \(p\mid n\), when it equals \(\binom{j+n/p}{n/p}\)
in the field, by the digit rule. The upper calculation interchanges
the letters. These additions generate the group, proving the claim.
This is the binary shift used in Lemma~\ref{normblocks}.

For each \(i\) with \(m=u_i>0\), take \(m\) alternating pairs in
block \(i+1\) with one position on each side. Symmetrize the first
side by averaging over the permutations, possible since \(m<p\).
The result is
\[
 \sum_{j=0}^m \frac{(-1)^j}{\binom mj}
       Z_{m,j}\otimes Z_{m,m-j}.
\]
Apply the injection to the first side, now placing its image in
block \(i\), since the next action is the Frobenius twist, including
at wraparound. Leave the second side in block \(i+1\). Multiply
these tensors over all edges, with the empty edge giving a scalar.

In block \(i\) with \(u_i>0\), contract all \(u_{i-1}\) incoming
letters against the first \(u_{i-1}\) positions of the shifted
tensor by the alternating form. This is possible since
\(u_{i-1}\le p-1\). In a block with \(u_i=0\) leave the incoming
letters untouched. The resulting degrees are
\(2(p-1)+v_i\) at positive entries and \(u_{i-1}\) elsewhere.
They are at most \(d_i\) and have the required parity.

Take the term \(j=u_i\) on every edge. All incoming letters
are \(e\), so the contracted positions must all be \(f\).
Every remaining word of that term has coefficient a unit up to
sign and weights \(v_i\). There is no cancellation. Indeed for
general edge choices \(j_i\) the weights are
\(p(2j_i-u_i)-(2j_{i-1}-u_{i-1})\), since contraction removes
one letter of each type. The cyclic difference map is injective
over the integers. The resulting tensor is special linear invariant.
In the corrected case each \(u_i\) is even and the character of
\(\operatorname{diag}(1,a)\) after twisting is trivial on every
term, by telescoping the weights divided by two modulo \(q-1\).
This gives the full group. Pad by alternating pairs in each block.
The indicated weight vector has positive sum, so detection proves
the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rotate9}]
Necessity follows from Lemma~\ref{maxima9} and the first
sufficiency assertion from Lemma~\ref{edge9}. In the second case
put \(c_i=u_i/s\) and \(b_i=p-1\) in Proposition~\ref{carry8}.
Indeed \(v_i\ge-(p-1)\), and it is positive whenever \(u_i>0\).
The displayed small-degree range forces every admissible vector
to be bounded as required. At zero entries the extra inequality
holds for even degrees by assumption and for odd degrees since
then \(u_{i-1}\ge1\).

For all even degrees at odd \(p\) in the special group, every
admissible vector has constant parity. If its maximum is at
least three then some \(v_i\ge3(p-1)\ge2p\). At maximum two,
either all entries are two or some two follows zero, giving
\(v_i=2p\). At maximum one all entries equal one. These are
exactly the two required alternatives for necessity. Conversely
use the all-ones vector or, for the large single degree, a two at
that index and zeros elsewhere. Both are bounded by \(p-1\).

For the two odd indices of Theorem~\ref{profile8}, its upper
bounds imply \(u_i\le1\), since \(2(p-1)>p\). Thus the odd
indices mark exactly the two switches between zeros and ones.
The start of the ones requires degree \(2k+pQ\), the intermediate
ones require at least \(2k+M\), and the stated lower bounds cover
the remaining positions. Conversely these conditions give the
indicated vector. This removes the arc assumption.
\end{proof}

\begin{proposition}[Strict separation of the two original tests]\label{gap9}
For odd \(p\), \(h=1\), \(l=2\) and the special group, the profile
\((3p-2,1)\) has positive loss but fails the sufficient test of
Proposition~\ref{carry8}. The profile
\((q-1+2(p-1),0)\) passes the necessary test but has loss zero.
\end{proposition}
\begin{proof}
For the first profile use \(u=(1,0)\) in Lemma~\ref{edge9}.
With the notation of the original sufficient test, \(0\le b_i\le
D_i\le d_i\), and \(D_i-b_i=b_i+a_i\). Thus both \(b\) and
\(D-b\) have weighted sum divisible by \(q-1\), and their
ordinary sums differ strictly. The first weighted sum is positive
by hypothesis and the second by positive total carry. Yet the
sum of both weighted sums is at most \(4p-2\), strictly below
\(2(q-1)\) for \(p>2\). 

For the second profile take \(c=(p,1)\), so \(a=(q-1,0)\).
If a witness existed, choose its largest first-block weight
\(w>0\), necessarily a multiple of \(q-1\). On the corresponding
component all divided upper orders \(1,\ldots,q-1\) vanish.
Indeed projection onto weight \(w-2j\) in the upper addition
equation gives powers of the parameter from one through \(j\),
with the coefficient at \(j\) coming solely from this component.
They are independent on \(\F_q\). As in Lemma~\ref{maxima9},
insertion at \(1,p,\ldots,p^{l-1}\) forces at least \(q-1\)
copies of \(e\). This requires degree at least \(3(q-1)\),
a contradiction.
\end{proof}

\subsection{Tilting summands and the normalized profile}\label{shiftproof10}
Weights below are integer differences of counts as in
Lemma~\ref{maxima9}, even over finite fields. Call a residual
invariant extra when its component at some nonzero weight vector
is nonzero. The detection argument of Section~\ref{induct7}
applies also to unequal and zero degrees. Thus extra is equivalent
to lying outside the reduction of the integral fixed lattice.

Write \(\mathsf T(n)\) for the indecomposable tilting module of
highest weight \(n\) for the split algebraic group \(\SL_2\) in
characteristic \(p\). It has filtrations by Weyl modules and by
their duals. In degree \(n\) of the tensor algebra of the natural
plane the highest such summand occurs once, since the extreme
weight line has dimension one. Other summands have indices
\(n-2i\), \(i>0\). We use the split-field tilting facts and the
character and tensor product formulas of \cite[Sections 2--3,
Propositions 3.3 and 3.4]{tilt10} at quantum parameter one.
If \(n+1=a p^c+\sum_{i<c}a_i p^i\) in base \(p\), \(a>0\), then
\[
 \dim\mathsf T(n)=a p^c\,2^{\#\{i<c:a_i\ne0\}}
 \le(n+1)^{1+\log_p 2}.
\]
Indeed the dimensions of the Weyl factors are obtained by
independently signing the nonzero lower digits. For a power
\(P\) of \(p\) and \(m\ge0\) we use
\begin{equation}\label{digit10}
 \mathsf T\big(2(P-1)+Pm\big)
 \simeq \mathsf T\big(2(P-1)\big)\otimes \mathsf T(m)^{(P)} .
\end{equation}
The superscript denotes the entrywise \(P\)-power twist on
matrices. Split off the first \(\log_p P\) factors in the
tensor product formula, all of highest weight \(2p-2\) before
twisting. These statements concern the algebraic group.

These summands lift to integral summands stable under
\(\GL_2(\mathcal O)\). By self-duality of the plane for the
special group the algebraic commutant on a tensor power is
identified with invariants in twice the degree. These lift by
Lemma~\ref{pair}, using the algebraic closure for the divided
equations. Lifts commute with the general group since over the
algebraic closure of the fraction field it is generated by
scalars and the special group. For an idempotent start with
a commuting lift \(A\) and iterate \(A\mapsto3A^2-2A^3\).
The error \(A^2-A\) squares up to an integral polynomial factor.
Pass to the limit over the complete ring, then repeat in
complementary corners. Write \(\widetilde{\mathsf T}(n)\) for
the integral highest summand.

A lower summand of index \(n-2i\) is integrally isomorphic to
the highest summand of that degree, with determinant power \(i\)
for the general group. Extend a residual isomorphism by zero,
lift the intertwiner by Lemma~\ref{pair} in the sum of the
degrees, and project back. The map between summands is invertible
by reduction. The determinant power makes the scalar weights
agree, giving equivariance as above. In the corrected problem
this determinant power cancels.

\begin{lemma}[A chain of contractions]\label{chain10}
Let \(P=p^{j-1}\), \(j\ge1\), \(a=P-1\), \(n=2a+Pm\).
In \(\mathsf T(n)\) the joint kernel of upper and lower divided
additions of orders \(1,\ldots,P-1\) is
\(\mathsf T(m)^{(P)}\). It is exactly the space of reductions
of vectors in \(\widetilde{\mathsf T}(n)\) fixed modulo \(p^j\)
by the first principal special subgroup.
\end{lemma}
\begin{proof}
In \eqref{digit10} only the first factor matters to the indicated
orders. It is a summand of \(\Gamma^a\otimes\Gamma^a\), by its
extreme line. Indeed the word-sum module \(\Gamma^a\) is a
summand of the full tensor by averaging coefficients separately
at each weight, dividing by \(\binom at\), always a unit.
This is the symmetrizer in characteristic zero before reduction.
The tensor alternating pairing restricts nondegenerately by the
same binomials. On the square the joint kernel is one-dimensional.
Identifying the square with endomorphisms gives commutation with
upper and lower additions over the truncated polynomial ring
modulo the parameter to power \(P\). This already gives every
coefficient since their degree on \(\Gamma^a\) is at most \(a\).
Only scalar operators commute. The kernel of positive upper
coefficients is the extreme line, by sending all \(f\)'s to \(e\)'s,
and opposite coefficients generate all word sums from that line.
The kernel in \(\mathsf T(2a)\) contains \(Z_{2a,a}\), since all
word sums are obtained from the extreme line by divided additions
and the required binomials vanish. This proves the first assertion.

The principal congruences imply the divided equations in reduction
by Lemma~\ref{maxima9}'s calculation. For the converse take
\(Z_{2a,a}\) when \(m=0\). Otherwise replace every letter \(e,f\)
in a word of length \(m\) by
\[
 Z_{2a+P,a},\qquad Z_{2a+P,a+P},
\]
respectively. At each of the \(m-1\) interfaces contract the last
\(a\) positions of the preceding block against the first \(a\) of
the next by the alternating form. This leaves degree \(n\).
Before contraction both choices are killed modulo \(P\) by both
first additions, since each count plus one is a multiple of \(P\).
Thus the principal additions fix them modulo \(p^j\) by
Lemma~\ref{linear}, and the principal diagonal does by powering.
Elimination gives the principal special group, also for \(m=0\).

In reduction this is an algebraic special linear map with input
twisted by \(P\), by the digit argument of Lemma~\ref{edge9}
with \(P\) replacing \(p\). The all-\(e\) input gives
\(Z_{n,a}\) up to a unit. Indeed prescribe an output word with
\(a\) surviving \(f\)'s and write \(s_t\) for their count through
block \(t\). At the following interface exactly \(a-s_t\)
of the contracted letters on the left must be \(f\)'s, by
counting all \(f\)'s before the cut. The rest on that side
are \(e\)'s. Every choice of placements supplies the required
counts in all blocks. The factor from the interface is
\(\binom a{s_t}\) times the alternating sign, a constant unit
since \(\binom a{s_t}=(-1)^{s_t}\) in the field.

Restrict the input to \(\mathsf T(m)\) and project the output
to \(\mathsf T(n)\) using the integral projection. The indicated
extreme vector survives since the highest summand contains the
divided coefficients of its extreme line. Under our identification
of the joint kernel the resulting endomorphism of the twisted
indecomposable module acts nontrivially on its one-dimensional
extreme weight. It is invertible, since its stable image and
stable kernel are complementary submodules. Now lift the input
coefficients arbitrarily before contraction.
\end{proof}

\begin{lemma}[Degrees of a minimal witness]\label{minimal10}
Take a profile minimal for loss at least \(h\) under decreases
by two in individual coordinates. Each degree is either
\(2r+Qb_i\) with \(b_i\ge0\), or \(2(p^j-1)\) with
\(0\le j<h-1\). In the latter case set \(b_i=0\).
The corrected parities in Theorem~\ref{reduce10} hold and
\(S(\mathbf b)\) is true. There is a witness in the product
of the integral highest summands.
\end{lemma}
\begin{proof}
A lower summand giving a witness would give one in smaller degrees
by the preceding comparison and the direct decomposition of
both integral and modular fixed spaces. Contracting any pair
within one block gives an invariant to the same precision in
smaller degrees, with the correct twist after removing one
determinant. Its reduction has only weight zero by minimality.
Contraction preserves the weight vector. Hence on any nonzero
weight component away from zero all these contractions vanish.
Coefficients of words related by transposing distinct letters
within a block agree. This component is therefore a multiple of
a product of word sums.

Fix one such component. Principal additions give vanishing of all
divided additions of orders \(1,\ldots,Q-1\) on it in each block,
as in Lemma~\ref{maxima9}, in both directions. For counts \(a,b\)
of the two letters, the coefficients at order \(t\) are
\(\binom{a+t}{t}\) if \(b\ge t\) and \(\binom{b+t}{t}\)
if \(a\ge t\). Suppose both counts are \(-1\bmod p^j\),
starting at \(j=0\), and put \(t=p^j<Q\). If one count equals
\(t-1\) and the other is at least \(t\), the corresponding
binomial is a unit, impossible. If both equal \(t-1\) we have
the smaller degree in the statement. Otherwise both are at least
\(t\) and vanishing at \(t\) forces the next digit of both counts
to be \(p-1\). This proves the degree alternatives by induction.

Weights on the chosen component are \(Qz_i\) with
\(z_i\equiv b_i\bmod2\). At odd \(p\) the corrected case forces
even \(b_i\). At two with \(h\ge2\) the corrected character on
\(\operatorname{diag}(1,1+2t)\) is
\(\prod_i(1+2\sigma^i t)^{2^{h-2}z_i}\).
For \(h=2\) testing modulo four gives
\(\sum_i z_i\bar t^{2^i}=0\) for every \(\bar t\in\F_q\),
so each \(z_i\) is even. For \(h\ge3\), squaring once and then
successively gives instead
\(\sum_i z_i(\bar t^{2^i}+\bar t^{2^{i+1}})=0\).
Reducing cyclically and using independence of the \(l\) functions
shows that all parities coincide. These computations show
sufficiency of the indicated parities on the principal torus too.

In each block of degree \(2r+Qb_i\) apply Lemma~\ref{chain10}
with \(P=Q\) to the product of highest summands, using separation
of the principal derivatives. On shorter blocks all weights in
reduction are zero by the same count argument on every noncentral
component. The divided tests through half the degree give the
ordinary pairing space by Lemma~\ref{pair}. Thus shorter blocks
have trivial action on these spaces, including the appropriate
correction, and can be removed by a nonzero slice. In the remaining
factors the weights are multiplied by \(Q\) under the twisted
identifications. A nonzero weight therefore survives removal of
the common \(Q\)-power twist, which just reparametrizes the finite
special group. For the odd corrected case the same conclusion
holds for \(\operatorname{diag}(1,t)\), since its exponent in
each block is half the weight. Thus \(S(\mathbf b)\) holds.
\end{proof}

\begin{lemma}[Lifting past the principal subgroup]\label{lift10}
Suppose the degrees are \(2r+Qb_i\) with the allowed parities.
Every extra fixed tensor in the product of the residual highest
summands of degrees \(b_i\), for the test \(S\), gives an extra
invariant to precision \(h\).
\end{lemma}
\begin{proof}
Let \(\mathcal M\) be the product of integral highest summands
in degrees \(2r+Qb_i\), twisted as appropriate. Let \(G\)
denote the acting group, \(G_1\) its first principal subgroup
and \(G_0=G/G_1\) the finite group. Write
\(W_j=(\mathcal M/p^j\mathcal M)^{G_1}\) and \(U_j\) for its
image modulo \(p\), with \(W_0=0\). Multiplication by \(p\)
gives an exact sequence of \(G_0\)-modules
\[
 0\longrightarrow W_{j-1}\longrightarrow W_j
 \longrightarrow U_j\longrightarrow0
\]
since an invariant divisible by \(p\) gives one at the previous
level by division. For \(1\le j\le h\) put \(P=p^{j-1}\) and
\(m_i=p^{h-j}(b_i+2)-2\). On the finite special group,
\[
 U_j\simeq\bigotimes_i \mathsf T(m_i)^{(P p^i)} .
\]
For the upper inclusion separate the principal derivatives and
apply the first part of Lemma~\ref{chain10} in each block.
For the reverse inclusion use tensor products of its integral
lifts. In the corrected case the extra principal diagonals
fix these lifts as well. The representatives have weights
\(Pz_i\) with \(z_i\equiv m_i\bmod2\), since contraction removes
opposite letters and projections commute with tori. At odd
primes all \(m_i\) are even and powering suffices. At two and
\(j<h\) all \(m_i\) are even, so again the exponents are
multiples of \(P\). At \(j=h\ge2\) use the principal torus
calculation in Lemma~\ref{minimal10}. At \(j=1\) there is
nothing to check on principal diagonals.

If \(j<h\), each \(m_i\ge2p-2\). Then \(U_j\) is projective
for the finite group. First \(\mathsf T(m_i)\) is a direct
summand of \(\Gamma^{p-1}\) tensored with \(m_i-(p-1)\)
natural factors, by the extreme line and the symmetrizer above.
On the finite upper additive subgroup the product of the \(l\)
twisted \(\Gamma^{p-1}\) is regular. In the polynomial realization,
valid by averaging in degree \(p-1\), the factors give polynomials
of degree at most \(p-1\) with translations by \(t^{P p^i}\).
Multiply after substitution of \(X^{P p^i}\) in the \(i\)-th
factor, as functions on \(\F_q\). The monomials become the
powers of \(X^P\) from zero to \(q-1\) once each by the digit
expansion. They are a basis and translation is respected.
The regular representation tensored with any representation is
free under the diagonal action by changing \(g\otimes v\) to
\(g\otimes g^{-1}v\) on its group basis. This proves projectivity
on the upper subgroup. Its index is prime to \(p\). A lift through
a surjection on that subgroup can be averaged over coset
representatives and divided by the index, proving projectivity
on either full finite group.

We need no projectivity of \(U_h\). For a finite group every
additive cocycle \(c\) with values in its regular module of
functions is a coboundary. With left translations write
\(v(x)=c(x^{-1})(1)\). Then \(c(g)(x)=v(g^{-1}x)-v(x)\).
Direct summands of free modules inherit this vanishing.
The displayed exact sequences give it inductively for \(W_{h-1}\),
since one can first subtract a coboundary lifting that in the
quotient and then solve in the kernel. Hence every fixed vector
of \(U_h\) lifts to a fixed vector of \(W_h\), by applying this
argument to the differences of an arbitrary lift.

The given extra tensor becomes fixed in \(U_h\) after reparametrizing
by \(Q\)-power Frobenius. For the odd corrected case check the
finite diagonal by the weight calculation above. At two every
finite invertible matrix is a scalar times a special one and the
corrected scalars act trivially. The lifted vector still has a
nonzero weight in reduction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{reduce10}]
For necessity minimize the degrees by decreases of two and apply
Lemma~\ref{minimal10}. At a shorter minimal block the original
degree is at least \(2r\) and even, so \(b_i=0\) is feasible.
For sufficiency choose, in a product witnessing \(S(\mathbf b)\),
a tuple of indecomposable summands carrying a nonzero weight
component. Its indices \(b'_i\le b_i\) differ by even integers.
These summands are the residual highest modules of degrees
\(b'_i\), with the appropriate corrected action. Apply
Lemma~\ref{lift10} at degrees \(2r+Qb'_i\) and append alternating
pairs up to the original degrees. Padding preserves a nonzero
weight component. Padding in the residual test itself proves
monotonicity for fixed parities.

To see the cutoff suppose \(b_t\ge4(q-1)\) and rotate the
embeddings so that \(t=0\), reparametrizing by Frobenius.
In the corrected odd case use just \(4(q-1)\) positions there.
The transfer of Proposition~\ref{carry8} in precision one with
transfer cost \(q-1\) at zero, all other costs zero and
\(D_0=4(q-1)\), all other \(D_i=0\), gives the result.
For the special test retain one position at every other odd
entry and zero at every other even entry. Write their degrees
as \(D_i\), \(i>0\), and \(B=\sum_{i>0}p^iD_i<q-1\). Set
\[
 D_0=c(q-1)-B,\qquad
 c=3\text{ at odd }p,\qquad c\in\{3,4\}\text{ at two}.
\]
At two choose the parity of \(c\) so that \(D_0\equiv b_0\bmod2\).
At odd primes odd total degree is excluded by the negative
identity. Otherwise this parity is automatic. We have
\(2(q-1)<D_0\le4(q-1)\). Use the same costs as above.
The differences \(D_i\) minus twice those costs have positive
sum and weighted sum divisible by \(q-1\), so admit the cyclic
presentation in Proposition~\ref{carry8} by the determinant
calculation in Section~\ref{induct7}. Padding finishes the
construction. All parity and size decisions are unchanged by
the stated truncation.
\end{proof}

For example in the special action at \(p=3,l=2\), the profiles
\((9Q-2,3Q-2)\) and \((14Q-2,2Q-2)\) normalize to \((7,1)\)
and \((12,0)\). By Proposition~\ref{gap9} the first has loss at
least \(h\) and the second does not, for every \(h\).
The first terminal degree is strictly below \(2k-Q\).

\begin{corollary}[Exactly one occupied embedding]\label{single10}
Let \(l>1\) and only one degree \(d\) be positive. Loss at least
\(h\) is equivalent to the existence of an integer \(b\) with
\(2r+Qb\le d,\ 2r+Qb\equiv d\bmod2\) as follows.
In the corrected case take \(b=4(q-1)\).
In the special case take \(b=3(q-1)\), allowing also
\(b=4(q-1)\) at two.
\end{corollary}
\begin{proof}
By Lemma~\ref{minimal10} an extra finite invariant occurs in one
normalized block. For its largest weight \(w>0\), the torus gives
\(q-1\mid w\), and \(2(q-1)\mid w\) for odd corrected action.
At two the corrected normalized degree is even since an empty
block is present, so again \(2(q-1)\mid w\). On this component
the upper divided orders from one to \(q-1\) vanish by the
polynomial argument of Proposition~\ref{gap9}. The insertion
argument there forces degree at least \(2(q-1)+w\). The parity
at two in precision one distinguishes the two special bounds,
and at odd primes the degree must be even.

Conversely apply the proof of the transfer in
Proposition~\ref{carry8} in the single occupied block.
Take normalized degree \(b\), transfer cost \(q-1\) and
initial number \(r\) of letters \(f\). Empty blocks are scalars.
On roots of unity the special exponent \(Qb\), or corrected
exponent \(Qb/2\), is divisible by \(q-1\). Both exponents in
their respective cases are multiples of \(Q\), sufficient also
on principal units at two. The surviving coefficient at
\(r+Q(q-1)\) letters \(f\) is \(-1\) in reduction and has
nonzero weight. Pad by pairs.
\end{proof}

\begin{proposition}[A finite integral test for arbitrary profiles]\label{finite10}
For fixed \(p,l,h\), all profiles, including shorter blocks, admit
the following finite test. Retain tuples dominated by the input
with matching coordinate parities, whose entries belong to
\[
 \{2(p^j-1):0\le j<h-1\}
 \ \cup\ \{2r+Qb:0\le b\le4(q-1)+1\}.
\]
For each such tuple \(\mathbf n\) use the product of the integral
highest summands in degrees \(n_i\), with the action under
consideration. Test for a vector fixed modulo \(p^h\) having
a nonzero weight component away from zero in reduction.
Loss at least \(h\) holds precisely if some test succeeds.
The module rank for a test is at most
\(\prod_i(n_i+1)^{1+\log_p2}\).
\end{proposition}
\begin{proof}
Passing a test suffices by padding. Conversely take a minimal
profile as in Lemma~\ref{minimal10}. We show that no entry can
exceed the cutoff. If a normalized entry is above it, use the
concentrated transfer in the proof of Theorem~\ref{reduce10}
with that entry as index zero, now in precision \(h\). For the
special action retain only other blocks whose normalized
degrees are odd and positive, with \(D_i=1\) there. At each
retained block start with \(r\) letters \(f\) in degree
\(2r+QD_i\). Omit all other blocks, which had even actual
degree. In the corrected action all original degrees are even,
so one can use Corollary~\ref{single10} alone if \(l>1\).
For \(l=1\) its sufficient construction still works. In the
special action \(D_0\) has the required parity by the same
choice as before. The special transfer exponent on roots of
unity is \(Q\sum_i p^iD_i\), a multiple of \(q-1\), and the
principal tests follow as before. The coefficient at
\(r+Q(q-1)\) copies of \(f\) in the first block and \(r\)
in each other retained block is \(-1\) in reduction. Its
first weight is nonzero since \(D_0>2(q-1)\). This decreases
the exceptional entry strictly while preserving the other
bounds, contradicting minimality. The highest summand assertion
now applies, and the rank estimate follows from the character
formula.

For clarity, the modules can be constructed successively without
forming the whole tensor power. Starting at degree zero, tensor
the preceding highest summand with one plane. In reduction find
a commuting idempotent acting identically on the extreme line
of the new degree and with rank the dimension given by the
character formula. Such an idempotent exists by the extreme
weight argument. Its image has the prescribed indecomposable
type, since the highest summand alone has that rank.
Commutation with all coefficients of both polynomial additions
gives finite linear equations, followed if necessary by a finite
search within this algebra for the idempotent. Lift the idempotent
as above. Surjectivity of reduction on this commutant holds by
projecting from the full tensor power. In a given lattice basis
one can also solve directly for a commuting lift over the
valuation ring by linear elimination. Only finite accuracy of
the lift is needed for each test. Finally impose the differences
of the group matrices modulo \(p^h\), using the finite matrix
group over \(\mathcal O/p^h\). Elimination at a unit entry of
the first column gives lifts to the integral group in either
case. Nonzero weight components can be tested using the
algebraic torus weight spaces, or by comparing the dimension
of the reduction of the solution space with the dimension of
the algebraic fixed space. Detection gives the equivalence.
The rank estimate is a space bound on the tested representation,
not a polynomial time bound for locating projectors.
\end{proof}

\subsection{First cohomology and missing embeddings}\label{sparseproof11}
We work over the residue field, extending scalars to its algebraic
closure when decomposing modules. Solvability of the coboundary
equations descends by linear elimination. In this subsection we
use the exponent of \(\operatorname{diag}(a,a^{-1})\) as weight,
so \(e\) has weight \(1\), \(f\) has weight \(-1\) and the upper
operator \(E\) raises weights by two. This reverses the earlier
count convention. The algebraic weights are integers. On the
finite torus they are read modulo \(q-1\).

\begin{lemma}[A vanishing criterion on the cycle]\label{cycle11}
Suppose \(0\le x_i\le 2p-2\) at the \(l\) cyclic indices,
some \(x_i\ge p-1\), and
\[
 x_i\le p-2\quad\Longrightarrow\quad x_{i+1}\ \text{even}.
\]
Then
\[
 H^1\left(\SL_2(\F_q),\ \bigotimes_{i=0}^{l-1}
                   \mathsf T(x_i)^{(p^i)}\right)=0.
\]
\end{lemma}
\begin{proof}
Write \(N\) for the displayed coefficient module. A cocycle gives
an affine action by \(g\cdot v=gv+c(g)\). A fixed point for a
subgroup of index prime to \(p\) gives a fixed point for the whole
group by averaging its translates over the cosets. Such a fixed
point means that \(c\) is a coboundary.

We first record properties of the upper additions on the individual
factors before twisting. For \(p-1\le x\le2p-2\), the module
\(\mathsf T(x)\) is free over the algebra
\(\F_q[E]/(E^p)\), with scalar extension understood. Indeed it is
a summand of \(\Gamma^{p-1}\) tensored with \(x-p+1\) natural
planes by the extreme line. On \(\Gamma^{p-1}\) the vectors
\(E^a f^{\otimes(p-1)}\), \(0\le a<p\), form a basis.
On the tensor product, applying the same powers of the total
operator to \(f^{\otimes(p-1)}\) times basis vectors of the other
factors gives a basis triangular in this first basis. The total
operator has \(p\)-th power zero, and summands of free modules
over this local algebra are free. For \(0\le x\le p-2\) the
module is \(\Gamma^x\) and its quotient by \(E\) consists of the
lowest line of weight \(-x\).

For every \(x\le 2p-2\), \(\ker E\) in \(\mathsf T(x)\) has
only nonnegative weights. In fact at a negative weight with \(a\)
letters \(e\) we have \(a<x/2\), so \(a+1\le p-1\).
Insertion of an \(e\) is injective there by Lemma~\ref{bier}.
Consequently \(\ker E\) is fixed by every upper addition.
The divided operators of orders below \(p\) and above zero are
ordinary powers divided by units, and the orders at least \(p\)
would raise the weight past \(x\).

If every \(x_i\ge p-1\), the product of the twisted
\(\Gamma^{p-1}\)'s gives the regular representation on the finite
upper unipotent group, as in Lemma~\ref{lift10}. Thus \(N\) is a
summand of a free module on this subgroup, which has index prime
to \(p\). This proves the result in this case.
Otherwise rotate the indices by reparametrizing by Frobenius so
that \(x_{l-1}\le p-2\). In particular \(x_0\) is even,
\(l\ge2\), \(q\ge4\), and
\[
 D=\sum_{i=0}^{l-1}p^i x_i
 \ \le\ 2(p^{l-1}-1)+(p-2)p^{l-1}=q-2 .
\]
Write the upper action on \(N\) as \(U(t)=\sum_{a=0}^D t^a D_a\),
putting \(D_a=0\) above \(D\). Its matrices are polynomial also
over the algebraic closure. It follows that the \(D_a\) commute
and \(D_aD_b=\binom{a+b}{a}D_{a+b}\).

It suffices to solve the cocycle on the upper triangular subgroup,
of index \(q+1\). Translate the origin so that the finite diagonal
torus fixes it, by averaging over that torus. On the upper
unipotent subgroup write the cocycle by interpolation as
\[
 c(t)=\sum_{b=1}^{q-1}t^b c_b .
\]
The torus action shows that \(c_b\) has weights congruent to \(2b\)
modulo \(q-1\). Compare coefficients of \(s^at^b\), \(a,b\ge1\),
in \(c(s+t)=c(s)+U(s)c(t)\). Both degrees separately are less
than \(q\), so comparison over \(\F_q^2\) is exact and gives
\[
 D_a c_b=\binom{a+b}{a} c_{a+b}
 \qquad(c_n=0\text{ for }n\ge q)
\]
for \(a,b<q\). In particular \(D_a c_b=D_b c_a\).

We remove the coefficients \(c_P\), \(P=p^i\), one at a time
in increasing order of \(i\). Suppose the earlier ones vanish.
Every \(c_b\) is then in the simultaneous kernel \(K_i\) of
\(D_{p^j}\) for \(j<i\). This kernel consists of the tensor of
the individual \(\ker E\)'s below \(i\) with all remaining
factors. Indeed those kernels are fixed by the full polynomial
upper action in their respective factors, so, inductively,
\(D_P\) on \(K_i\) acts just as the operator \(E\) in factor \(i\).
We seek \(c_P\) in \(D_P K_i\). The coefficient identities give
\(D_P^{p-1}c_P=0\), since the last step has multiplier
\(\binom{pP}{P}=0\) in the field or index \(pP\ge q\).
Freeness proves the required assertion if \(x_i\ge p-1\).

Consider \(x_i\le p-2\) and pass to \(K_i/D_PK_i\).
This keeps the earlier kernels and replaces the \(i\)-th factor
by its lowest line quotient. All \(D_{p^j}\) for \(j>i\) kill
the image of \(c_P\) there by \(D_{p^j}c_P=D_Pc_{p^j}\).
The lowest line quotient has trivial upper action. The same
successive kernel argument on the remaining factors therefore
forces their components into their individual \(\ker E\)'s.
Each possible weight \(w\) in this image has the form
\[
 w=A-Px_i+pP B,\qquad 0\le A\le2P-2,\qquad B\ge0 .
\]
Here \(A\) is the weight contributed by earlier factors, and \(B\)
is the weight of the later kernels with the first remaining twist
removed. Neither \(A\) nor \(B\) can equal one. In each nonempty
list the first degree is even, by the choices of \(x_0\) and
\(x_{i+1}\). Its kernel has even nonnegative weights, and all
further contributions are nonnegative multiples of \(p\).

We need \(w\equiv2P\bmod(q-1)\). Since \(w\le D\le q-2\) and
\(w-2P\ge-pP\ge-q\), only \(w=2P\) or \(w=2P+1-q\) can occur.
The first would require \(A+pP B=(x_i+2)P\) in the interval
\([2P,pP]\), forcing \(B=1\). The second requires \(i=l-1\)
since otherwise \(pP<q-1\). Then
\(A+(p-2-x_i)P=1\) and \(P\ge2\), forcing \(A=1\).
Both are impossible. Thus \(c_P\in D_PK_i\) also in this case.

Choose a preimage in \(K_i\) fixed by the finite torus, by
retaining its trivial character component, since \(D_P\) shifts
characters by \(2P\). Subtracting its coboundary kills \(c_P\)
without changing any earlier solved coefficient or the diagonal
restriction. After all steps, every coefficient vanishes. Indeed
if \(1\le b<q\) is not a power of \(p\), choose a nonzero digit at
\(P=p^i<b\). Then \(D_{b-P}c_P=\binom bP c_b\) has unit
multiplier. This finishes the proof.
\end{proof}

\begin{proposition}[The exceptional pairs of digits]\label{pairs11}
For \(l\ge2\) and arbitrary \(0\le x_i\le2p-2\), put
\(N=\bigotimes_i\mathsf T(x_i)^{(p^i)}\). The dimension of
\(H^1(\SL_2(\F_q),N)\) is the number of cyclic indices \(i\)
satisfying
\[
 x_i=p-2,\qquad x_{i+1}\in\{1,2p-3\},\qquad
 x_j\in\{0,2p-2\}\quad(j\notin\{i,i+1\}).
\]
\end{proposition}
\begin{proof}
We first give the upper bound. If every \(x_i\ge p-1\), use the
first case of Lemma~\ref{cycle11}. Otherwise rotate to have
\(x_{l-1}\le p-2\). We still have \(D\le q-2\), and the argument
with \(K_i\) and \(D_P\) there applies without the parity condition
until the exclusion of weight one. For clarity, filter the
cohomology of the upper triangular group by the subspaces of
classes having a torus-normalized representative with
\(c_{p^j}=0\) for \(j<i\). On such a subspace the image of
\(c_P\) in \(K_i/D_PK_i\) is well defined, since a difference
by a coboundary preserving these zeros comes from \(K_i\).
Its kernel is the next subspace by the torus projection. The
last subspace is zero by the coefficient identities.

In an individual factor \(\mathsf T(x)\), the weights of
\(\ker E\) are \(x\) alone for \(x<p\), and \(x,2p-2-x\) for
\(p\le x\le2p-2\), each once. For the second case this follows
from freeness and the character formula above: each homogeneous
free string ending at weight \(w\) contributes the weights
\(w,w-2,\ldots,w-2(p-1)\). Homogeneous generators can be chosen
by lifting a weight basis modulo \(E\). The two strings ending
at the indicated weights give the character of \(\mathsf T(x)\),
and their endpoints are unique by division of Laurent polynomials.

At \(x_i\le p-2\) a possible weight of the image has the form
\(A-Px_i+pP B\) in the preceding proof. If it equals \(2P\),
then \(B=1\), \(A=0\) and \(x_i=p-2\). If it equals \(2P+1-q\),
then \(i=l-1\), \(A=1\) and \(x_i=p-2\). Thus in either case
the next cyclic index contributes kernel weight one, and every
other index distinct from \(i\) and \(i+1\) contributes kernel
weight zero. By the individual weight list, this gives exactly
the displayed conditions and at most one dimension per index.
Restriction to the upper triangular group is injective by
affine averaging, proving the upper bound.

For the reverse inequality take a listed index \(i\).
Let \(v\) be the tensor of the lowest vector of \(\mathsf T(p-2)\)
there with kernel vectors of weights one at \(i+1\) and zero at
the remaining indices, using cyclic indices and untwisted weights.
Let \(E_i^{(a)}\) be the upper divided operator in factor \(i\)
before twisting. For \(P=p^i\) set
\[
 c(t)=\sum_{b=1}^{p-1}\frac{t^{Pb}}{b}E_i^{(b-1)}v .
\]
This is an additive-group cocycle. Indeed \(t\mapsto t^P\) is
additive, the other factors are upper fixed, and for \(a,b>0\)
the cross coefficient uses
\(\binom{a+b-1}a/b=\binom{a+b}a/(a+b)\) when \(a+b<p\).
For \(a+b\ge p\) the order \(a+b-1\) kills the entire first
vector in question. Since \(v\) has weight \(2P\bmod(q-1)\),
the coefficient at \(t^{Pb}\) has weight \(2Pb\bmod(q-1)\).
The cocycle therefore extends to the upper triangular group
\(B_0\) by setting it zero on the torus. These classes are
independent: in any nonempty linear combination take the smallest
index with a nonzero scalar. Its coefficient at \(P\) has
nonzero image in \(K_i/D_PK_i\) by the lowest line test.

Finally each of these cocycles extends to the full group in
cohomology. For representatives \(r\) of left cosets of \(B_0\)
write \(gr=r'b(g,r)\), \(b(g,r)\in B_0\). Then
\(\sum_r r'c(b(g,r))\) is a cocycle, by applying the product
rule to \(g_1g_2r\) and permuting the representatives.
Choose \(1\) and the upper additions times a Weyl element.
For \(g\in B_0\) the representative \(1\) contributes \(c(g)\).
On the other representatives \(b(g,r)\) is diagonal, by the
decomposition of \(B_0\) into its upper unipotent group and torus.
Thus these terms vanish on restriction. This proves equality.
\end{proof}

The digit phenomenon in this proposition should be compared with
the extension calculations for simple modules in
\cite[Section 4]{ajl11}, including the corrections in
\cite[Remark 9.3]{ght11}. Our calculation gives a direct proof
for the indicated tensor summands. In particular at \(p=3\),
\(l=2\), the profile \((1,1)\) contributes two indices. The
application to lifting below uses only the vanishing part.

\begin{proposition}[First cohomology with omitted factors]\label{vanish11}
Let \(I\) be any nonempty subset of the cyclic indices. For
\(i\in I\) take integers \(m_i\ge p-1\) such that
\(p-1+((m_i+1)\bmod p)\) is even, with remainders in
\(\{0,\ldots,p-1\}\). Then
\[
 H^1\left(\SL_2(\F_q),\
           \bigotimes_{i\in I}\mathsf T(m_i)^{(p^i)}\right)=0.
\]
\end{proposition}
\begin{proof}
For \(n\ge p-1\) put \(u=p-1+((n+1)\bmod p)\) and
\(v=(n-u)/p\). By \cite[Proposition 3.4(a)]{tilt10}
\[
 \mathsf T(n)\simeq\mathsf T(u)\otimes\mathsf T(v)^{(p)}.
\]
Regard this as keeping a factor of degree \(u\) at its index and
sending a factor of degree \(v\), when positive, to the next
index. We may do this cyclically since the group is finite.
Initially do this once at every \(i\in I\). The retained degrees
are even and between \(p-1\) and \(2p-2\).

Whenever several factors occur at the same index, decompose their
tensor product before twisting into indecomposable tiltings.
The tensor product is a summand of a tensor power of the plane,
so all resulting indices are bounded by the sum of the incoming
degrees. Follow each summand separately. At a degree at least
\(2p-1\) repeat the displayed splitting. Degree zero factors can
always be omitted. The procedure terminates along every branch:
each positive transmission decreases the sum of degrees by
\((p-1)v>0\), and a merger without transmission decreases the
number of factors.

Once a degree at least \(p-1\) has been retained at an index, the
degree there cannot fall below \(p-1\). Indeed its factor is free
for \(E\) in the sense of Lemma~\ref{cycle11}. Tensoring with any
further factors at this index preserves freeness by the same
triangular basis argument on each free generator. Every summand
is still free, whereas \(\mathsf T(n)\) for \(0\le n<p-1\)
has dimension \(n+1<p\). A splitting retains degree at least
\(p-1\) as well.

Write \(x_i\) for each final degree, using zero at empty indices.
If \(x_i\le p-2\), this index never sent a positive degree to
\(i+1\). The factor there is consequently absent or has exactly
its initial retained degree, which is even. Some index still has
degree at least \(p-1\) since \(I\) was nonempty. Lemma~\ref{cycle11}
applies to every summand, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sparse11}]
For necessity apply Lemma~\ref{minimal10}. At a short block the
minimal degree must be of the form \(2(p^j-1)\) with \(j<h-1\).
Hence the original short degree is even and the normalized entry
is zero. At a nonshort block that became short under minimization,
zero is still feasible, by the same parity. This proves necessity
including the corrected parity restriction.

For sufficiency choose residual highest summands of degrees
\(b'_i\le b_i\), \(b'_i\equiv b_i\bmod2\), carrying an extra
invariant as in the proof of Theorem~\ref{reduce10}. Put
\(I=\{i:b'_i>0\}\). This set is nonempty, since the invariant is
extra. We work only in these embeddings, with integral highest
summands of degrees \(2r+Qb'_i\). All omitted degrees in the
original problem are even. For the corrected action an omission
precludes the all-odd pattern, so the principal diagonal test is
unchanged.

Use \(W_j,U_j\) and the exact sequences of Lemma~\ref{lift10}
for this smaller tensor product. The principal equations and
the constructions of Lemma~\ref{chain10} were blockwise and
still give, on the finite special group,
\[
 U_j\simeq\bigotimes_{i\in I}
 \mathsf T\big(p^{h-j}(b'_i+2)-2\big)^{(p^{j-1}p^i)} .
\]
The extra invariant is fixed in \(U_h\) with the indicated
action, by the finite diagonal and scalar checks in
Lemma~\ref{lift10}. For \(j<h\), each displayed degree is at
least \(2p-2\) and congruent to \(-2\bmod p\).
Its first retained degree in Proposition~\ref{vanish11} is thus
\(2p-2\). That proposition, after reparametrization by the common
Frobenius power, gives vanishing of first cohomology for each
\(U_j\), \(j<h\). The result for the corrected general group
follows by affine averaging since the special group has index
\(q-1\). Here exactness is in additive modules for the finite group. If a cocycle in \(W_j\) becomes a coboundary in \(U_j\), subtract the coboundary of any lift of its primitive. The resulting cocycle takes values in \(W_{j-1}\). Inducting on the exact sequences gives vanishing for
\(W_{h-1}\), and the extra invariant lifts to \(W_h\) as in
Lemma~\ref{lift10}. Append alternating pairs to recover all
degrees, including the omitted ones. The residual monotonicity
and cutoff proof of Theorem~\ref{reduce10} involved no lower
bound on the entries of \(\mathbf b\), so also apply here.
\end{proof}

\begin{corollary}[Two consecutive occupied embeddings]\label{sharp11}
In the special linear action take \(l\ge3\) and \(h\ge1\).
Set \(d_0=3p^h-2\), \(d_1=3Q-2\), and let the remaining
degrees be arbitrary even integers from zero through \(2r\).
Then the loss is exactly \(h\). Decreasing either of the first
two degrees by two, when possible, drops the loss below \(h\).
\end{corollary}
\begin{proof}
The normalized profile \((3p-2,1,0,\ldots,0)\) works by
Lemma~\ref{edge9} with \(u_0=1\) and the other entries zero.
Loss \(h+1\) is excluded by Lemma~\ref{maxima9}, since even
the largest degree is below \(2(p^{h+1}-1)\).
After decreasing \(d_0\), the normalized first entry is strictly
less than \(3p-2\). Any admissible vector at precision one for
the new normalized profile must have vanishing entries at all
indices other than zero. Indeed an entry at a zero degree
satisfies \(pu_i=u_{i-1}\), and the degree at index one is at
most one, forcing \(pu_1\le u_0\). If \(u_1>0\) then \(u_0\ge p\),
contrary to \((p-1)\max_i u_i\le(3p-3)-2(p-1)=p-1\).
Thus \(u_1=0\), forcing all subsequent entries zero. The first
degree would then be at least \(2(p-1)+p=3p-2\), a contradiction.
After decreasing \(d_1\), a feasible normalized profile has at
most one nonzero entry and \(b_0\le3p-2<3(q-1)\).
Corollary~\ref{single10} at precision one excludes this case.
\end{proof}

\subsection{From individual summands to Smith multiplicities}\label{allproof12}

Return to the notation of Theorem~\ref{tails12}. For \(G_a\) the
subscript is now depth, so \(G_0\) is the integral group. We
write \(\bar G=G_0/G_1\) for its finite image. The independent
block tori used for weights are algebraic tori. We take the
weight of \(e\) to be one as in Lemma~\ref{cycle11}. We may
extend the residue field in computing kernels. The characters
of the tilting modules \(\mathsf T(n)\) are \(C_n\) by
\cite[Proposition 3.3]{tilt10}. Each leading coefficient is one.
Every expansion needed here is of a tensor product of summands
of powers of the plane. Such products are again tilting and
their multiplicities are therefore exactly the nonnegative
coefficients obtained by highest exponent subtraction. The
integral splittings at the beginning of Section~\ref{shiftproof10}
thus give \(A_d(n)\) copies of the lifted summand of index \(n\)
in degree \(d\), with the determinant adjustment described there.

\begin{lemma}[The entire principal layer]\label{principal12}
Take one product of lifted summands of indices \(\mathbf n\)
and write \(M\) for its lattice with the chosen action.
For \(a\ge1,\ h>a\), the image of \((M/p^hM)^{G_a}\) in
\(M/pM\) vanishes for a rejected tuple. For a retained tuple
it is, on the finite special group,
\[
 \bigotimes_{i=0}^{l-1}\mathsf T(m_i)^{(Pp^i)} .
\]
In this identification the individual algebraic weights in the
original blocks are \(P\) times the corresponding weights before
twisting. For corrected odd characteristic the finite general
group acts by the determinant corrections of degrees \(m_i\)
with these same Frobenius twists.
\end{lemma}
\begin{proof}
As in the detection calculation of Section~\ref{induct7}, use
both additions at \(p^a z\) with \(z\) running through lifts of
a residue basis. Replacing \(p\) by \(p^a\) in that calculation
replaces the multiplier of the divided term of order \(j-1\) by
\(p^{a(j-1)}/j\), which is integral. Thus the first operators
in every block kill a representative modulo \(p^{h-a}=P\).
The relation \(jE^{(j)}=E^{(j-1)}E\), and its lower analogue,
annihilate its reduction by all positive divided orders below
\(P\) in every block.

We compute these joint kernels without assuming minimality. For
\(0\le x\le 2p-2\) the common kernel of the two first operators
on \(\mathsf T(x)\) is one-dimensional at \(x=0,2p-2\) and zero
otherwise. Indeed the proof of Lemma~\ref{cycle11} puts the
upper kernel in nonnegative weights and the opposite kernel in
nonpositive weights. The list in Proposition~\ref{pairs11} gives
a zero weight in the former exactly at the two stated indices,
once. At \(2p-2\) the central word sum of Lemma~\ref{chain10}
belongs to the intersection. The equations of all positive orders
below \(p\) give the same kernel. Both lines are algebraically
fixed since the remaining orders raise or lower weight zero by
at least \(2p\).

For \(t>0\) consider an index \(n\ge p-1\) in a single block.
Write \(n=u+pv\) with \(p-1\le u\le 2p-2\), using the digit
rule of Proposition~\ref{vanish11}. The operators of orders below
\(p\) act only on \(\mathsf T(u)\) in
\(\mathsf T(u)\otimes\mathsf T(v)^{(p)}\).
We must have \(u=2p-2\). On the surviving line tensored with
the second factor all remaining equations through order \(P-1\)
are exactly the equations below \(P/p\) on that factor before
twisting. If \(n<p-1\), only \(n=0\) survives and that line
survives forever. Iterating gives precisely \(R_t(n)\), including
the early stops \(n=2(p^j-1)\) for \(j<t\). When \(t=0\)
there are no equations and \(R_0(n)=n\).
The individual kernels tensor together because each block is
tested separately.

For the reverse inclusion, the chain in Lemma~\ref{chain10}
gives the lifts for a full \(t\) steps, preserving each weight
up to the indicated multiplication by \(P\). Its two first
operators are divisible by \(P\) before contraction and projection,
which is sufficient at depth \(a\) by Lemma~\ref{linear}.
Principal special diagonals fix each lifted weight modulo \(p^h\)
since \((1+p^az)^P\equiv1\bmod p^{a+t}\).
The early stops also lift. Their surviving line is fixed by the
algebraic special group, so Lemma~\ref{pair} lifts it in the
ambient tensor, and projecting back gives an integral invariant.
These choices suffice for the special group by elimination of
the two off-diagonal entries with principal additions and a
principal diagonal.

For the corrected group, at an individual weight \(Pz_i\),
\(z_i\equiv m_i\bmod2\), the diagonal with entries \(1+p^aw,1\)
has combined character
\[
             \prod_i(1+p^a\sigma^i(w))^{P z_i/2}.
\]
In particular, a weight occurring in reduction with nonzero
coefficient must have trivial character modulo \(p^h\), by
looking at that unit coefficient in the original word basis.
At odd \(p\) the \(m_i\) are even, and the displayed character
is trivial at the required precision. At two with \(t=0\)
all \(m_i\) are even as well. For \(p=2,\ t\ge1\), consider
the character minus one divided by \(2^{h-1}\), reduced modulo
two. Its value is
\[
 \begin{cases}
 \sum_i z_i\bar w^{2^i}&a\ge2\text{ or }t=1,\\
 \sum_i z_i(\bar w^{2^i}+\bar w^{2^{i+1}})&a=1,\ t\ge2 .
 \end{cases}
\]
Indeed successive squaring increases the modulus exponent by one,
retaining the leading coefficient from exponent two on. The
first squaring at depth one uses
\((1+2w)^2=1+4(w+w^2)\). The \(l\) distinct Frobenius powers
are linearly independent as functions on the residue field.
This gives exactly the stated parity test and shows that failure
excludes every weight. When it passes, the same lifts work for
the corrected diagonals. Finally at odd \(p\) the special
action together with the half-weight rule on finite diagonals
gives the claimed corrected action, since multiplication of a
weight by \(P\) is the \(P\)-power twist.
\end{proof}

\begin{lemma}[Terminal indices and the finite count]\label{finite12}
On the product of the \(\mathsf T(m_i)^{(p^i)}\) over the
residue field, the finite special fixed space has dimension
\(J(\mathbf m)\) with no bit changes. For even \(m_i\) at odd
\(p\), the determinant-corrected finite general group gives the
same rule with the bit changes included.
\end{lemma}
\begin{proof}
First take terminal indices \(x_i\le2p-2\).
When some \(x_i\le p-2\), rotate it to position \(l-1\), using
the Frobenius automorphism of the finite group. The total degree
in each addition parameter is at most \(q-2\) by the estimate in
Lemma~\ref{cycle11}. Thus all the upper and lower coefficients
of positive order vanish on a fixed vector by interpolation.
At order one the first index must have a common kernel line as
described in Lemma~\ref{principal12}. This line is algebraically
fixed, so remove it and use order \(p\) on the next factor.
Successive orders \(p^i\) force each index to be zero or \(2p-2\)
and give exactly one fixed line in that case.

Suppose instead that all indices are at least \(p-1\). Put
\(b_i=x_i-(p-1)\), and denote by \(V\) the residual plane here.
Our tensor is a summand of \(S\otimes D\), with
\[
 S=\bigotimes_i (\Gamma^{p-1})^{(p^i)},\qquad
 D=\bigotimes_i (V^{\otimes b_i})^{(p^i)}.
\]
Indeed the extreme weight picks out \(\mathsf T(x_i)\) in each
factor before twisting, as in Lemma~\ref{lift10}. The invariant
pairing on each \(\Gamma^{p-1}\) is perfect, so the fixed space
of \(S\otimes D\) identifies with finite special maps from \(S\)
to \(D\). Each such map intertwines the algebraic additions too.
Both sides of the intertwining equation are polynomials of degree
at most \(q-1\), and agreement at all \(q\) parameters suffices.
They therefore intertwine the algebraic torus as well. The top
vector of \(S\) has weight \(q-1\) and generates under the lower
additions. In fact their coefficients of orders zero through
\(q-1\) give the tensor word-sum basis once each by base \(p\)
expansion. Its image must have weight \(q-1\) in \(D\), whose
largest weight is \(\sum_i b_i p^i\le q-1\), with equality
only if all \(b_i=p-1\). The top line is then one-dimensional.
This proves the upper bound. The product of the individual
algebraic fixed lines gives equality in the indicated case.
In particular every terminal fixed line comes from weight zero
separately in all its final factors.

The splitting and merger in the definition of \(J\) are actual
decompositions for the finite special group by the tilting
formula and cyclic Frobenius. Each transmission decreases the sum
of indices by at least \((p-1)v>0\), so the rule terminates.
For the corrected group at odd \(p\), follow the exponent of
\(\operatorname{diag}(z,1)\), \(z\in\F_q^\times\).
Initially it is half the sum of the special weights multiplied
by \(p^i\). This sum remains even along the computation, since
mergers preserve parity and \(q-1\) is even. An ordinary splitting
or merger preserves the weighted sum on every weight component,
by algebraic torus equivariance. When a factor of index \(v\)
crosses from position \(l-1\) to zero, its untwisted weight \(w\)
changes the old sum minus the new sum by \((q-1)w\). As
\(w\equiv v\bmod2\), the discrepancy in the half-weight character
is \(z^{(q-1)v/2}\), independent of the weight component.
Thus the bit records exactly a quadratic character. A terminal
fixed line survives precisely for bit zero. This also proves
independence of the order of operations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tails12}]
In Smith coordinates the reduction modulo \(p\) of the kernel
at precision \(h\ge1\) has dimension \(B_h\). This is the
coordinate argument of Lemma~\ref{smith}, retaining every
coordinate. For \(a\ge h\) the action is trivial to that
precision. For positive depth \(a<h\) the asserted formula
follows by applying Lemma~\ref{principal12} to the integral
direct sum, since \(C_m(1)=\dim\mathsf T(m)\).

At depth zero first use Lemma~\ref{principal12} at depth one
when \(h>1\). For \(h=1\) the principal group has no effect,
in agreement with \(R_0(n)=n\). Within a retained summand \(M\),
put \(W_j=(M/p^jM)^{G_1}\), and let \(U_j\) be its image modulo
\(p\). We must show that all \(\bar G\)-fixed vectors of
\(U_h\) lift to \(\bar G\)-fixed vectors of \(W_h\).

If every \(m_i=0\), the single line lifts integrally by the
pairing and projection argument, including the case of a full
\(t\) steps ending at zero. Otherwise for \(1\le j<h\) the
indices of \(U_j\) at the nonzero final positions are
\(p^{h-j}(m_i+2)-2\). Every other index of \(U_j\) is zero or
\(2(p^s-1)\) for some \(s\ge1\), by the early stop rule.
In particular each positive index is at least \(2p-2\) and is
congruent to \(-2\bmod p\), and some index is positive. All
earlier dyadic parity tests pass. Proposition~\ref{vanish11}
applies to the positive indices after removing the common
Frobenius twist, giving \(H^1(\bar G,U_j)=0\). Here in the
general case one first restricts to the special group and uses
its prime-to-\(p\) index. The sequences
\[
         0\longrightarrow W_{j-1}\xrightarrow{p}W_j
                       \longrightarrow U_j\longrightarrow0,
                  \qquad W_0=0,
\]
are exact as additive modules. As in Lemma~\ref{lift10}, induction
gives \(H^1(\bar G,W_{h-1})=0\) and the required surjectivity.
This argument includes \(h=1\) by the vanishing for \(W_0\).

Hence the contribution is the dimension of \(U_h^{\bar G}\).
The common \(P\)-power twist reparametrizes the finite group.
At two in the corrected action every finite invertible matrix
is a scalar times a special matrix and the scalars act trivially
on \(U_h\) by the original even-degree correction. This holds
also when all \(m_i\) are odd. Lemma~\ref{finite12} gives
exactly \(J(\mathbf m)\) in every case. Finally the independent
block calculation in Section~\ref{induct7} and Lemma~\ref{pair}
give the integral fixed rank \(\prod_i c(d_i)\) at all depths,
since the principal additions suffice over the fraction field.
Differences of successive counts separate all finite valuations.
This proves Theorem~\ref{tails12}.
\end{proof}

\begin{corollary}[A bounded carry rule for the residual test]\label{letters12}
To decide \(S(\mathbf b)\), start at the all-zero list with bit
zero. Feed \(b_i\) letters to position \(i\) in any order. For
each incoming letter replace the current entry \(x\) by one
of the following outputs, with repetitions counted:
\[
\begin{array}{c|l}
x&\text{outputs}\\ \hline
0&1\\
1\le x\le p-2&x-1,\ x+1\\
p-1&p\\
p&p-1,\ p-1,\ p+1\\
p+1\le x\le 2p-2&x-1,\ x+1 .
\end{array}
\]
An output \(2p-1\) is replaced by \(p-1\) and a single letter
is sent to the next position, with the bit rule for \(J\).
Finish each such cascade before feeding the next input letter.
Let \(F(\mathbf b)\) count the paths ending at a list of zeros
and \(2p-2\)'s with bit zero. Then
\[
             S(\mathbf b)\quad\Longleftrightarrow\quad
             F(\mathbf b)>\prod_i c(b_i).
\]
The numbers \(F\) have a rational multivariate generating function
for fixed \(p,l\), using the special count or, for the corrected
odd case, restricting to even input entries.
\end{corollary}
\begin{proof}
For \(0\le x<p\) the character is \(D_x\). For
\(p\le x\le2p-2\) it is \(D_x+D_{2p-2-x}\), and at \(2p-1\)
it is \(D_{2p-1}\). Multiplication by \(X+X^{-1}\) moves \(D_x\)
to \(D_{x+1}+D_{x-1}\) with \(D_{-1}=0\), giving the table.
Splitting \(2p-1\) is the single transmission specified above.
A carry that returns to its source encounters \(p-1\) there and
stops. The special decomposition can be performed as the letters
arrive. For corrected odd characteristic, track the weighted
special weights throughout, dividing the final discrepancy by
two only after all input letters have been added. Each crossing
changes the sum by \(q-1\) times an odd weight, justifying the
bit even if an intermediate list has odd total degree.
Lemma~\ref{finite12} thus counts the full finite fixed space.
Its subspace supported at the all-zero weight vector consists
of the independent pairing spaces by Section~\ref{induct7}.
This proves the test.

For rationality take \(M_i\) to be the transition matrix for
one input letter at \(i\) including its entire cascade, on the
at most \(2(2p-1)^l\) boundary states. For a row vector at the
initial state and a column indicator of accepting states, put
between them the ordered product of \((1-Z_i M_i)^{-1}\).
The coefficient of \(\prod_i Z_i^{b_i}\) counts the specified
paths in block order. For even inputs replace the corresponding
factor by \((1-Z_i^2 M_i^2)^{-1}\).
\end{proof}

The carry rule with Theorem~\ref{sparse11} handles arbitrary
precisions without constructing any residual group matrices.
For multiplicities one must also record the nonminimal summands,
as in Theorem~\ref{tails12}. For example, at \(p=2\), \(l=1\),
\(d=8\), one has
\[
 (X+X^{-1})^8=8C_2+14C_4+6C_6+C_8.
\]
At depth zero the four special counts \(J\), in increasing
index order, are \(1,1,3,3\) at \(h=1\) and \(1,0,1,1\)
after reduction at \(h=2\). Thus \(B_1=43\) and \(B_2=15\).
The corrected parity test at \(h=2\) removes the final term,
whose reduced index is three, and also the already vanishing
second term. For \(h\ge3\) only the indices two and six survive,
each contributing one per copy for both actions. This yields
the two distributions stated after Theorem~\ref{tails12}.

\section{Orthogonal tensors at odd primes}\label{ortho}
Let \(p>2\). Write \(L\) for a unimodular symmetric lattice of rank
\(n\ge3\) over \(R\), with form \((\, ,\,)\), and put \(m=n-2\).
Let \(J_a\) be the subgroup of \(\mathrm{SO}(L)\) congruent to
the identity modulo \(p^a\), so that \(J_0=\mathrm{SO}(L)\).
Put
\[
 \eta_a(d)=\eta(L^{\otimes d},J_a),\qquad
 P=p^h,\quad k=P-1,\quad M=(p-1)p^{h-1}\quad(h\ge1).
\]
In this section the symbol \(L\) denotes the orthogonal lattice.
Campbell, Shank and Wehlau \cite{orthcsw} describe finite
orthogonal invariants of plus type on the polynomial algebra of
the defining representation. Here one keeps all tensor positions
distinct and measures the loss of lifting to integral invariants.
The orthogonal problem has a different threshold from the
symplectic one. A hyperbolic pair can be removed by contractions
in the construction of a witness. The reverse inequality must
control all the letters outside just one such pair.

\subsection{A split plane and detection}
There is a decomposition
\[
 L=Re\oplus B\oplus Rf,\qquad
 (e,e)=(f,f)=0,\quad(e,f)=1,\qquad B\perp e,f
\]
with orthogonal basis \(z_1,\ldots,z_m\) of \(B\) of unit norms.
Indeed, diagonalize by splitting off unit norm vectors, available
by polarization. In any three diagonal coordinates modulo \(p\),
the sets of values of \(a x^2\) and \(-c-b y^2\) have size
\((p+1)/2\) for nonzero \(a,b,c\). Their intersection gives a
nonzero isotropic vector. Hensel's lemma lifts it, and a partner
of pairing one becomes isotropic by subtracting half its norm times
the first vector. A word has weight \(\#e-\#f\). The plane torus scales \(e,f\) by \(u,u^{-1}\).

\begin{lemma}[Orthogonal detection]\label{orthdetect}
At each depth the fixed lattice is generated by products on disjoint
positions of inverse-form tensors and signed volume tensors of arity
\(n\), covering the positions. If a reduction modulo \(p\) has
only weight zero after every integral orthogonal change of basis,
it belongs to the reduction of that fixed lattice.
\end{lemma}
\begin{proof}
For \(z\in B\) put \(D_z e=z,\ D_z v=-(v,z)f\) for \(v\in B\)
and \(D_z f=0\). Direct pairing shows that
\(U_z(t)=1+tD_z+t^2D_z^2/2\) is a special isometry. The maps
\(U_z(t)\) add their parameters. There are opposite maps obtained
by exchanging \(e,f\).

Work over an algebraic closure of \(\F_p\). Weight zero is
invariance under the algebraic plane torus. Its conjugates by
integral isometries generate a Zariski dense subgroup of the
special orthogonal group. Indeed, conjugating \(U_z(1)\) by the
plane torus multiplies the parameter by \(u^{-1}\), so products of
the two tori give \(U_z(u^{-1}-1)\), up to reversing sign.
Thus their closure contains the entire one-parameter groups for
the basis vectors \(z_j\), and also their opposites. To check
density, the Lie algebra of the reduced closure contains the plane
diagonal, the \(2m\) directions just obtained and their brackets.
For distinct \(z_i,z_j\), the bracket of a direction and an
opposite direction acts on \(B\), up to sign, by
\[
 v\longmapsto (v,z_i)z_j-(v,z_j)z_i
\]
and vanishes on the plane. These span the remaining skew directions.
The dimension is therefore \(1+2m+\binom m2=n(n-1)/2\), since
reduced algebraic groups over an algebraically closed field are
smooth. The special orthogonal group is connected here. For example,
reflections in nonisotropic vectors form a connected family, and
products of two reflections form a connected family containing one.
They generate the special group by successive alignment of orthogonal
bases. For two vectors of the same nonzero norm, at least one of
their sum and difference has nonzero norm. Reflection in the
difference aligns them, or use the sum followed by reflection in
the target. Continue on the complement.

The same density argument works in characteristic zero for \(J_a\),
since the torus and the two kinds of one-parameter groups have
infinitely many parameters in it. By the first fundamental theorem
for special orthogonal invariants in characteristic different from
two \cite[Theorem 6.0.8]{orthfft}, over each algebraic closure the
multilinear invariants are products of pairings and determinants.
Indeed one takes the multidegree \((1,\ldots,1)\) of the polynomial
generators, expanding Gram minors. Extra variables, if needed,
can be set to zero. Self-duality gives the stated tensors, and
linear algebra descends their span. An integral invariant reduces
to an algebraic invariant because the parameter identities for the
torus and the \(U_z\)'s hold already as polynomial or Laurent
polynomial identities over \(R\). Subtract a lift of the resulting
linear combination, divide by \(p\) and iterate by completeness.
The conjugate-torus argument proves the detection assertion.
\end{proof}

\subsection{The cost of the remaining letters}
\begin{lemma}[An extremal orthogonal word]\label{orthword}
Suppose \(x\) is fixed modulo \(p^{a+h}\) by \(J_a\) and has a
positive weight in its reduction. Let \(r>0\) be its largest
such weight and, at that weight, take a unit word with the smallest
number of plane letters. Write \(u=\#e,\ w=\#f,\ v_j=\# z_j\).
Then
\[
\begin{array}{lll}
 a>0 & P\mid r,& v_j\ge k,\\
 a=0 & M\mid r,& v_j\ge M,\quad v_j+2w\ge k .
\end{array}
\]
In the first row, the bound on the other letters holds also
over an unramified extension in a basis of hyperbolic pairs and
unit axes for \(B\).
\end{lemma}
\begin{proof}
The weight divisibilities follow from the plane torus and
\eqref{units}. For clarity we justify the divided equations needed
to distinguish the two rows. Use \(D\) for the tensor derivative of
\(D_z\), and \(D^{[t]}\) for the coefficient of \(T^t\) in
\(U_z(T)^{\otimes d}\). These integral operators lower weight by
\(t\) and \(tD^{[t]}=D^{[t-1]}D\) by differentiation.

At positive depth \(Dx\equiv0\bmod p^h\). Indeed
\[
 U_z(p^a)^{\otimes d}-1=
 \left(1+\sum_{i=2}^{2d}\frac{p^{a(i-1)}}{i}D^{[i-1]}\right)p^a D
\]
by the same identity, and the first factor is integral and
unitriangular. The equation for the derivative extends by linearity
in \(z\), even over an unramified extension. The derivative of the
torus also kills \(x\) modulo \(p^h\), since a coefficient of
valuation \(c<h\) has weight divisible by \(p^{h-c}\). This
argument works for all skew directions. In fact for any integral
skew matrix \(A\), \(\exp(p^a A)\) belongs to \(J_a\) and its
tensor action is \(\exp(p^a D_A)\) for the tensor derivative \(D_A\).
After factoring \(p^aD_A\) the remaining operator is one modulo
\(p\), since \(v_p(i!)\le(i-1)/2\) for odd \(p\). These equations
extend to the entire skew Lie algebra over an unramified extension
by scalar extension of the alternating matrices via the form.

At depth zero take \(z=z_j\). The triple \(e,z,f\) with the
one-parameter action identifies with the symmetric square of a
two-letter plane by
\[
 e\mapsto E^2,\qquad z\mapsto2EF,\qquad
 f\mapsto-2F^2/(z,z),\qquad E\mapsto E+TF .
\]
All other letters stay fixed. On each summand with prescribed
triple positions embed these symmetric squares as symmetric tensors
using \(2^{-1}\). The projector averaging each pair commutes with
the action. Lemma~\ref{conjugate}, using \(F\) as marked letter,
gives a vector killed by the derivative modulo \(p^h\) by applying
the inverse triangular operator. Project back to the symmetric
pairs. The derivative still kills the result modulo \(p^h\).
Its component of weight \(r\) modulo \(p\) is unchanged, because
each increase of the marked degree lowers the plane weight and
the projector preserves that degree. In the embedded original
word the number of marked letters is \(2w+v_j\). The weight is
positive, so the least marked degree is below half the total.
The word survives the embedding because its distinct expansions
have disjoint supports from the other triple words. Thus
Lemma~\ref{conjugate} gives \(2w+v_j\ge k\).

In either case the original component of weight \(r\) modulo \(p\)
is therefore annihilated by all \(D^{[t]}\) with \(1\le t<P\).
Indeed take the weight \(r\) part of the integral derivative
equation just obtained and use \(v_p(t)<h\). In the output with
\(u+w-t\) plane letters, only the minimal part at weight \(r\)
can contribute, and only by changing \(t\) letters \(e\) to \(z\).
A change into \(f\) would increase the plane count, and a direct
change from \(e\) to \(f\) costs two powers of the parameter
without decreasing the plane count. Fixing all other positions
gives a nonzero two-letter slice with \(u\) copies of \(e\) and
\(v\) copies of the chosen \(z\), killed by the divided insertions.

We spell out the incidence argument when \(u\) is only slightly
larger than \(v\). If \(v<u\), expand the slice in the basis
\(b_v(A)\) of Lemma~\ref{bier}. For \(t=1,p,\ldots,p^{h-1}\)
successively, every surviving index before this step satisfies
\(t\mid v-|A|+1\), initially automatic. Hence
\[
 |A|\le v-t+1\le u-t.
\]
If no such index exists the slice was zero. Otherwise the target
basis contains all surviving indices, and their separate
coefficients are multiplied by \(\binom{v+t-|A|}{t}\).
For \(t=p^j\) this binomial modulo \(p\) equals digit \(j\) of
\(v+t-|A|\), by expanding \((1+X)^{v+t-|A|}\). Its vanishing
forces the digit of \(v-|A|\) at \(j\) to be \(p-1\), giving the
induction at \(pt\). Finally \(v\ge P-1\).
If \(v\ge u\), use \(u\ge r\) and the corresponding torus step.
At positive depth the argument used no norm condition on \(z\),
so the basis of the complement can be changed as asserted.
\end{proof}
\subsection{Exact thresholds and finite tests}
\begin{proposition}[Orthogonal thresholds]\label{orthsharp}
Let \(d,h\ge1\). At positive depth \(\eta_a(d)\ge a\), and
\[
 \eta_a(d)\ge a+h
 \quad\Longleftrightarrow\quad
 d\ge mk+P+
 \begin{cases}
 0 & d\text{ odd},\\
 P & d,n\text{ even},\\
 \min(P,m)& d\text{ even},\ n\text{ odd}.
 \end{cases}
\]
At depth zero the first loss in even degree occurs at
\((n-1)(p-1)\), and every larger even degree has positive loss.
For odd \(d\) the loss is zero when \(n\) is even. For odd \(n\)
the first loss in odd degree occurs at \((n-1)(p-1)+m\), and
persists in every larger odd degree.
\end{proposition}
\begin{proof}
The normalizer contains every integral orthogonal change of basis,
so Lemmas~\ref{smith} and~\ref{orthdetect} give a witness with
a positive weight by swapping \(e,f\) if necessary. At positive
depth the baseline follows from \(e^{\otimes d}\).
Lemma~\ref{orthword} gives \(d\ge mk+P\) there. Consider an even
degree strictly below \(mk+2P\). The maximal weight is \(P\),
so the selected minimal part has odd complement degree
\(D=d-P-2w<mk+P\).

Over a finite unramified extension split \(B\) into hyperbolic
pairs with at most one unit axis, by splitting its reduction over
a sufficiently large finite field and lifting the pairs. For each
choice of the plane positions in the selected part the residual
tensor on \(B\) has only zero weight in every such hyperbolic pair.
Indeed the corresponding skew diagonal equation forces the
difference of the two counts to be divisible by \(P\) at any
unit coefficient. All counts are at least \(k\) by
Lemma~\ref{orthword}, so a nonzero difference would cost at least
\(P\) extra letters. This applies after every change of basis
on \(B\), as the derivative equations extend and the maximal weight
and minimal plane count are preserved. For even \(m\) this
contradicts odd \(D\). For odd \(m\ge3\), the conjugate-torus
argument of Lemma~\ref{orthdetect} on \(B\) makes the residual
tensor algebraically special orthogonal invariant. In an orthogonal
unit basis, changing any two signs forces all counts to have the
same parity. Thus each is odd, and each is at least \(k+1\).
For \(m=1\) this last conclusion holds directly. We obtain
\(d\ge mk+P+m\) whenever that even degree was possible.

At depth zero and \(h=1\), the plane step and the lower bound
for each other letter both equal \(p-1\). Odd degrees vanish
for even \(n\) by the central negative identity. For odd \(n\)
and \(d\), the plane count is even, and the same two-sign test
in the complement increases its cost by \(m\).

For sharpness at positive depth take the sum of distinct words of
content \((k+bP,k,\ldots,k)\), in basis order \(e,z_1,\ldots,z_m,f\),
where \(b=1,2\). It is fixed modulo \(p^{a+h}\) by \(J_a\).
Indeed each replacement into a letter has derivative coefficient
one more than that letter's count, divisible by \(P\). Lemma~\ref{linear}
on the corresponding two-letter slices gives the elementary
congruence. Diagonals act by the \(k\)-th power of the determinant
to the required precision, since the remaining exponent is a
multiple of \(P\). Elimination with unit pivots proves the claim.
Contract \(k\) disjoint pairs of positions by the given form.
The coefficient of a fixed word of content
\((bP,k,\ldots,k,0)\) in the output is \(2^k\). In each removed
pair one letter must be \(e\) and the other \(f\). This is a unit
at positive weight, proving sharpness at \(mk+bP\).

At depth zero and \(h=1\), use the sum of the \((n+1)(p-1)\)-st
tensor powers of all vectors modulo \(p\) and contract \(k=p-1\)
pairs. A word contributes only for positive multiplicities divisible
by \(k\), in which case its coefficient before contraction is
\((-1)^n\). The output word with \(k\) copies each of \(e,z_1,\ldots,z_m\)
and no \(f\) requires all \(k\) removed pairs to be \(e,f\), because
the missing \(f\) count must reach \(k\). Its coefficient is
\((-1)^n2^k\).

Two equivariant operations complete the proof. Append the
inverse-form tensor to increase the degree by two. To increase it by
\(m\), replace one letter by its contraction with a signed volume
tensor of arity \(n\). This map is split injective as a map of
lattices, since the words omitting a given basis letter pick out
its dual coordinate up to sign. It preserves weights, as does the
first operation. Neither can erase the nonzero weight modulo \(p\).
These operations realize all the indicated thresholds.
\end{proof}

For the full orthogonal group at depth zero the same even-degree
first threshold holds, since the finite-field power sum and the
form are orthogonal invariant. Odd tensor degree gives zero loss
by the negative identity. At positive depth the principal subgroups
of the two groups coincide since \(-1\not\equiv1\bmod p\).

\begin{proposition}[Higher precision at depth zero]\label{orthfinite}
Let \(D_h\) be the first even degree with \(\eta_0(d)\ge h\).
For odd \(n\) let \(D_h'\) denote the first such odd degree.
With \(S\) the bound of Lemma~\ref{normblocks},
\[
 mk+M\le D_h\le mS+M,\qquad
 mk+M+m\le D_h'\le D_h+m\quad(n\text{ odd}).
\]
For \(h=1,2\) both lower bounds are attained in every applicable rank.
Every threshold can be found by binary search on its parity
interval. In the following cases the exact formulas are
\[
 \begin{array}{lll}
 n=3 &D_h=k+M,&D_h'=k+M+1,\\
 n=4&D_h=2k+M.&
 \end{array}
\]
\end{proposition}
\begin{proof}
Existence follows from Lemma~\ref{normblocks} with \(b=1\), since
the determinant character disappears on \(J_0\) and the indicated
content has weight \(M\). The volume operation in the proof of
Proposition~\ref{orthsharp} gives \(D_h'\le D_h+m\) when \(n\)
is odd. Appending the inverse form preserves a witness in the
same parity.

Fix the first degree of either available parity. As in the proof of
Proposition~\ref{orthsharp}, take a witness \(x\) modulo \(p^h\)
and a unit word as in Lemma~\ref{orthword}. We claim \(w=0\).
Otherwise \(u>w\ge1\), so at least two copies of \(e\) occur.
Contract any two positions carrying \(e,f\). The contraction is
again fixed modulo \(p^h\). Its reduction has only weight zero,
since a nonzero weight would contradict minimality in this parity
by Lemmas~\ref{smith} and~\ref{orthdetect}.

Consider the coefficient of the word obtained by deleting these two
letters. Its weight is still \(r>0\), so this coefficient vanishes
modulo \(p\). Filling the two positions with \(z_j,z_j\) contributes
zero modulo \(p\) for every \(j\), by minimality of the plane count
at weight \(r\). The only remaining fillings are \(e,f\) and \(f,e\),
with pairing one in either order. Thus swapping these two letters
negates the original coefficient modulo \(p\). The new word is again
a unit word with the same extremal data. On three positions carrying
\(e,e,f\), move the \(f\) around the three positions by successive
swaps. Returning to the initial word negates its coefficient, which
is impossible at an odd prime.

Consequently \(u=r\ge M\) and \(v_j\ge k\) for every \(j\) by
Lemma~\ref{orthword}. In the odd case the two-sign test of
Proposition~\ref{orthsharp} forces all \(v_j\) to be odd, also
immediate for \(m=1\). Thus each is at least \(k+1\). This proves
both lower bounds. Proposition~\ref{orthsharp} gives equality for
\(h=1\).
For \(h=2\), contract \(k\) pairs in the tensor of
Lemma~\ref{line2} with \(b=1\). In the reduction each letter
has count \(k\) except for one with an additional \(M\) copies.
For the desired output of content \((M,k,\ldots,k,0)\) all \(k\)
removed pairs must again be \(e,f\), since \(f\) must occur at
least \(k\) times and pairs only with \(e\). The only contributing
input has its excess on \(e\). The coefficient is
\((-1)^n2^k\) modulo \(p\), giving equality for \(h=2\).

For \(h\ge3\) let \(Q=p^{h-1}\), and write
\(S'=S+Q-1=n(Q-1)+(n-1)M\).
Use the construction of Lemma~\ref{normblocks} with \(b=1\),
placing the extra \(p-1\) in entry \((1,1)\) instead of \((1,2)\).
Thus \(a_{ij}=p-1\) except for \(a_{ii}=0\) for \(2\le i\le n\).
Take \(D_j=\sum_i a_{ij}\) and use the shifted sum for \(D_j\mathbf e_j\)
in block \(j\). The total degree \(nS'+M\) and the principal subgroup
calculation on the twist by \(\det^{-S'}\) are unchanged. In particular
the sum of twisted translates is fixed modulo \(p^h\) by \(J_0\).

Permuting positions within a block preserves every shifted sum,
which includes every word of its content exactly once. These
permutations commute with every translate. By the shift formula in
Lemma~\ref{normblocks}, in reduction only block contents of the form
\(\widehat c_{ij}=Q(c_{ij}+1)-1\), with \(c_{ij}\ge0\) and
\(\sum_i c_{ij}=D_j\), can occur. The coefficient of each such word is
\[
 \sum_{g\in M_n(\F_p)}\det(g)^{p-1}\prod_{i,j}g_{ij}^{c_{ij}}.
\]
In each surviving monomial every entry has positive exponent divisible
by \(p-1\). Since the determinant power contributes exactly \(p-1\)
in each row, we have \(\sum_j c_{ij}\ge(n-1)(p-1)\). Hence each
letter occurs at least \(S'\) times after shifting. For \(c=a\) the
zero entries force each determinant factor to use all diagonal entries
from the second through the last, hence also the first. The coefficient
is therefore \((-1)^{n^2}\).

Use the determinant contractions of Lemma~\ref{normblocks},
now subtracting \(Q-1\) in each of the cells
\((1,n),(n,1),(2,2),\ldots,(n-1,n-1)\).
Again the restorations are forced modulo \(Q\), and the sign
is \((-1)^{Q-1}=1\). Each surviving word loses exactly \(Q-1\)
of each letter, so at least \(S\) remain per letter. Symmetry
persists in the remaining positions of each block.
In basis order \(e,z_1,\ldots,z_m,f\), the resulting target
array \(a^*\) has row totals \((S+M,S,\ldots,S)\), and in each block the
number of \(e\)'s is at least the number of \(f\)'s. In block \(j\)
contract \(a^*_{nj}\) prescribed disjoint pairs. Consider a
fixed output word with the block contents obtained from \(a^*\)
by deleting that many \(e,f\) pairs per block. There is no \(f\)
left. A contributing input must contain at least \(S\) copies of \(f\),
and each of the \(S\) contractions can remove at most one, paired
with \(e\). Thus every contributing orientation has precisely the
specified input block contents. By the symmetry just proved, the
coefficient is \((-1)^{n^2}2^S\) modulo \(p\). This is a unit at
weight \(M\) in degree \(mS+M\), as required.

The tests are finite by checking all special isometries modulo
\(p^h\) with Smith operations as in Lemma~\ref{smith}. Each such
isometry lifts. For a lift \(G\) correct an error
\(G^t A G=A+p^j E\) in Gram matrix \(A\) at level \(j\ge1\) by
right multiplication by \(1-p^j A^{-1}E/2\). The next error
vanishes modulo \(p^{j+1}\). The limiting determinant is one
by its residue.

For \(n=3\) one may identify \(L\) up to unit scaling with
\(\operatorname{Sym}^2 V\otimes(\det V)^{-1}\), endowed with the
binary quadratic discriminant form. Indeed this form has a
hyperbolic pair and a unit axis, whose norm can be matched by
scaling the form and adjusting a plane partner. The corrected
\(\GL_2(R)\) acts onto \(J_0\). To verify surjectivity, a
primitive isotropic quadratic is a unit times the square of a
primitive linear form. One of the two end coefficients is a
unit and completing the square proves the assertion. A change
of variables sends its line to the first square line. Diagonal
ratios then normalize the first vector. For a partner of pairing
one the coefficient on the opposite square is fixed, its middle
coefficient is free and its remaining coefficient is forced by
isotropy. An elementary substitution fixing the first square makes
that middle coefficient zero since two is a unit. The action on
the remaining axis is forced by determinant one.

Take \(d=k+M\). The corrected tensor power on \(2d\) binary
positions has loss at least \(h\) by Theorem~\ref{C}, since
\(2d=(4p-2)p^{h-1}-2\). Its witness has an unbalanced word of
unit coefficient, by the divided equations at central content
in Section~\ref{unit}. Some partition into pairs retains a nonzero
unbalanced component on symmetrizing every pair. Here is the
argument on coefficient functionals. If the two counts are even,
pair identical letters. If both are odd, isolate three copies of
the more frequent letter and one of the other, pairing the rest
identically. On the four remaining positions the pairwise symmetric
functionals span the four individual placements of the minority
letter. They contain all sums of two placements, and two is a unit.
Thus some projection detects the given component. The projection
commutes with the group. After the determinant correction its
unbalanced component has nonzero plane weight in rank three.
The degree increment \(m=1\) supplies the odd threshold.

For split rank four take \(L=M_2(R)\) with the determinant
quadratic form, up to a unit. The transformations
\(X\mapsto A X B^{-1}\) with \(\det A=\det B\) give all of
\(J_0\). Indeed left and right special linear operations carry
a primitive rank-one isotropic matrix to \(E_{11}\) by pivoting.
A partner then has the shape
\(\left(\begin{smallmatrix}bc&b\\ c&1\end{smallmatrix}\right)\)
in the polar form of the determinant. Elementary row and column
operations fixing \(E_{11}\) send it to \(E_{22}\). The remaining
special isometries on the complementary hyperbolic plane are
diagonal and are realized by conjugating by \(\operatorname{diag}(u,1)\).

Separate the two binary tensor powers in \(L^{\otimes d}\).
The product of the two special linear groups has the same rational
invariants as \(J_0\), since their pairing products transform on the
two sides by opposite determinant powers. Its loss bounds that of
\(J_0\) from above and equals the binary loss by
Proposition~\ref{product} for even \(d\). Theorem~\ref{C} gives
\(d\ge 2k+M\). At equality take the tensor of two copies of the
witness in Lemma~\ref{unitlift} with \(l=1\), identifying the
second binary space with its dual by the alternating form and
including the resulting determinant twist \(-d\) on the second
side. The two transformation factors give
\((\det A)^{k}(\det B)^{k-d}=1\bmod p^h\) because
\(d-2k=M\). The first factor still has a unit word of nonzero
weight for the first special linear group, proving sharpness.
For nonsplit rank four use the unramified quadratic extension
\(\mathcal O/R\) with involution denoted by a bar. Up to unit
scaling the lattice is the Hermitian matrices
\[
 X=\begin{pmatrix}x&z\\ \bar z&y\end{pmatrix},\qquad
 \det X=xy-z\bar z.
\]
Indeed the complementary anisotropic binary form diagonalizes
to a unit multiple of a norm form, and scaling can be absorbed
on the hyperbolic plane. The special isometries are precisely
\[
 X\longmapsto c A X\bar A^t,\qquad c\in R^\times,\quad
 A\in\GL_2(\mathcal O),\qquad c^2N(\det A)=1.
\]
They preserve the form and have determinant one, as is seen
after extending scalars to \(\mathcal O\), where the matrix
space becomes \(V_0\otimes V_1\) for the two embeddings. They
act transitively on primitive isotropic vectors. One diagonal
entry must be a unit, so the vector is \(c v\bar v^t\) for a
primitive column \(v\). Complete it to \(A\) with determinant
\(c^{-1}\) by scaling the second column. A partner of \(E_{11}\)
of polar pairing one has \(y=1,\ x=N(z)\), hence comes from
\(E_{22}\) by an upper addition fixing \(E_{11}\). The remaining
special isometries of the norm plane are multiplications by
norm-one units, realized by \(A=\operatorname{diag}(u,1)\).
Indeed after normalizing the image of one, determinant one
forces identity on its orthogonal complement.

At \(d=2k+M\), the scalar \(c^d\) equals
\(N(\det A)^{-d/2}\). Thus the corrected action is too large
to use directly at the special threshold. Instead take the
special-group construction of Theorem~\ref{weil7}, which
transforms modulo \(p^h\) by \(N(\det A)^k\) under the full
general linear group. The residual scalar on our subgroup is
\(c^{d-2k}=c^M\equiv1\bmod p^h\). The witness is outside
the integral target since the subgroup contains the special
linear action with \(c=1\). Scalar extension does not change
Smith exponents, proving the result over \(R\).

\end{proof}

\subsection{Finite precision and the top exterior image}
In the unimodular splitting case we can measure the effect of
finite tests on the operation considered in
\cite[Theorem 2.1 and Lemma 2.2]{xvii}. Here the tested tensors are allowed to
be arbitrary fixed classes at the specified finite level.

\begin{corollary}[A volume ideal at each level]\label{orthvolume}
Let \(H=D\perp L\) be an integral orthogonal direct sum of
unimodular lattices over \(R\), with \(J_a\) acting trivially on
\(D\). For \(N\ge1\), use as inputs the \(J_a\)-fixed classes
modulo \(p^N\) on tensor powers of \(H\) of arity at most \(n\).
Allow sums, scalar multiples, tensor products, permutations and
pair contractions. Map outputs of arity \(\rk H\) to the top
exterior power by the usual quotient. Relative to a primitive
generator the resulting ideal of \(R/p^N R\) is
\[
                 \big(n!,\,p^{(N-a)_+}\big).
\]
\end{corollary}
\begin{proof}
For arities at most \(n\), Proposition~\ref{orthsharp} gives
loss at most \(a\), since \((n-1)(p-1)>n\). This holds also on
\(H\) by the integral decomposition according to moving positions.
All inputs thus agree with integral invariants modulo
\(p^{(N-a)_+}\), and all operations preserve that congruence
regardless of the intermediate arities.

In the final arity, the top exterior projection kills every term
except those having precisely \(n\) moving positions. On those
positions Lemma~\ref{orthdetect} gives pairing products, killed
by skew projection, and the signed volume, giving \(n!\) times
a primitive exterior generator. Conversely take that volume
together with the individual basis vectors of \(D\).
For the other generator take the ordered basis word of \(L\)
multiplied by \(p^{(N-a)_+}\). It is fixed modulo \(p^N\) since
the action is trivial modulo \(p^a\), and the same fixed vectors
of \(D\) complete it. This proves both containments.
\end{proof}

Here \(n\) is the moving rank, denoted by \(m\) in
\cite{xvii}. In particular full tests at depth zero introduce no new exterior
coefficients. The example of a scaled ordered word shows exactly
what can change at positive depth. This result does not identify
the subgroup of actual algebraic cycle classes. A nonsplit integral
gluing along discriminant groups, the prime two, and images of
arithmetic monodromy smaller than the specified tests require
separate analysis.

The file \texttt{orth6.py} computes the common kernel and its
projection to nonzero weights in rank three at \(p=3\). Through
degree five, the projected dimensions in order are
\(0,0,0,1,4\) for the unit tests and \(0,0,0,0,2\) for the
derivative tests. It also evaluates the contracted finite-field
power sums for twenty-eight forms and checks the possible contents
for twelve second-level parameter pairs. These experiments do not
test arbitrary precision.

Propositions~\ref{orthsharp} and~\ref{orthfinite} and Corollary~\ref{orthvolume} complete Theorem~\ref{orthmain}.
\section{Products and simultaneous tests}\label{prod}
For a map on a rank-\(t\) lattice write its list of Smith valuations as \(e_1,\dots,e_t\), putting \(+\infty\) for a zero column in diagonal form. For a family of tests take a finite stack as in Lemma~\ref{smith}. The list is independent of the choice, since the row submodule determines the cokernel of the transpose.

\begin{proposition}[Product rule]\label{product}
For nonzero lattices \(T_i\) with separate tests \(S_i\), take on \(\bigotimes_i T_i\) the union of the tests acting in one factor at a time. If the lists are \((e_{i,j})_j\), the product list, before sorting, is
\[
 \left(\min_i e_{i,j_i}\right)_{(j_i)}.
\]
The integral target is \(\bigotimes_i I_i\), where \(I_i=T_i^{S_i}\). If every \(I_i\ne0\), the loss is the maximum of the individual losses. If some \(I_i=0\) and all lattices are nonzero, it is the minimum of the losses for the factors with zero target. For a direct sum with the same tests preserving each summand the lists concatenate.
\end{proposition}
\begin{proof}
Choose Smith bases in each source and in each stacked target. On the product, use the tensor source basis. The output block indexed by \(i\) uses its stacked target basis in slot \(i\) and the source bases elsewhere. Distinct tensor basis elements have disjoint output coordinates. Within the coordinates for a single element, the column entries are powers of \(p\), one per active slot. The ideal they generate has the minimum valuation stated. A unit pivot after dividing by this common power clears the others, and the columns with all entries zero give the claimed integral target. For every factor with nonzero invariant space one may choose an infinite entry. Maximizing the remaining finite minima gives the assertions, including the all-trivial case with loss zero. Direct sums give independent blocks after permuting rows.
\end{proof}

In particular one can recover the size of the extra invariant group at finite level from these lists. If \(H_n\subset T/p^nT\) denotes the joint kernel, then
\[
 H_n/(I/p^n I)\simeq
 \bigoplus_{e_j<\infty}\Z/p^{\min(e_j,n)}\Z.
\]
Indeed a finite diagonal entry cuts out \(p^{(n-e_j)_+}R/p^nR\). The summand \(I/p^nI\) embeds since \(I\) is saturated. This also explains why the number of independent tests is not an additive penalty in precision.

\subsection{Torsion in degree one}
Callegaro, Cohen and Salvetti \cite{ccs,ccs12} compute cohomology with symmetric power coefficients for the modular group and principal congruence subgroups. The following application concerns the full tensor lattice, including its extensions between constituents after reduction. Projection onto a symmetric power can lose information at primes dividing \(d!\).

\begin{corollary}[Tensor coefficients for the modular group]\label{coho}
Let \(n\ge2\), \(N,d\ge1\), \(\Gamma_n(N)=\ker(\SL_n(\Z)\to\SL_n(\Z/N\Z))\), and \(a=v_p(N)\). Let \(p^{\rho}\) be the exponent of the \(p\)-primary torsion of
\[
 H^1\big(\Gamma_n(N),(\Z^n)^{\otimes d}\big),
\]
using exponent one for the zero group. For \(a\ge1\) one has \(\rho=\eta(T_{n,d},K^1_{n,a})\) of Theorem~\ref{rankn}. For \(a=0\) one has \(\rho=\eta(T_{n,d},\SL_n(R))\) of Proposition~\ref{unithigh}, given in rank two by Theorem~\ref{C}. In every rank the first tensor degree with \(p\)-torsion when \(p\nmid N\) is \((n+1)(p-1)\). In particular for \(\SL_2(\Z)\) this gives every primary exponent in every tensor degree.
\end{corollary}
\begin{proof}
Let \(L=(\Z^n)^{\otimes d}\) and \(\Gamma=\Gamma_n(N)\). The exact sequence for multiplication by \(p^u\) gives
\[
 H^1(\Gamma,L)[p^u]\simeq
 (L/p^u L)^\Gamma/(L^\Gamma/p^u L^\Gamma).
\]
The integral fixed lattice commutes with extension to \(R\), since the scalar rows of all differences span a finitely generated submodule of the integral dual, and the resulting finite kernel commutes with flat extension. The finite-level quotient therefore has exponent \(p^{\min(u,\eta)}\) by the Smith description above, where \(\eta\) is the loss for the action of \(\Gamma\) on \(L\otimes R\). The closure contains every elementary addition of parameter in \(NR=p^aR\), by taking powers of the integral elementary matrices of parameter \(N\). At positive depth the closure is contained in \(K_{n,a}^1\). The two bounding groups have the same fixed lattice and loss by Theorem~\ref{rankn}. At depth zero the closure contains all elementary additions. These generate the entire special linear group by elimination, using the two-letter signed swaps and reciprocal scalings of Section~\ref{unit}. Taking the union over \(u\) proves the assertion.
\end{proof}

\begin{corollary}[All primary factors for the modular group]\label{group12}
In Corollary~\ref{coho} take \(n=2\) and let \(B_h\) be as in
Theorem~\ref{tails12} for \(l=1\), degree \(d\), the special
action and \(a=v_p(N)\). Then
\[
 H^1\big(\Gamma_2(N),(\Z^2)^{\otimes d}\big)[p^\infty]
 \simeq\bigoplus_{h\ge1}
          (\Z/p^h\Z)^{B_h-B_{h+1}} .
\]
\end{corollary}
\begin{proof}
For \(a=0\) the closure argument of Corollary~\ref{coho}
identifies the finite invariants with those for the full
group. For \(a\ge1\) that closure contains both principal
additions with every parameter in \(p^aR\). The necessity in
Lemma~\ref{principal12} for the special action used only these
additions. Its sufficiency holds for the entire principal
subgroup containing the closure. Hence every reduction dimension
\(B_h\) agrees for the closure and the full principal subgroup,
even though equality of largest valuations alone would not imply
this. The Smith description following Proposition~\ref{product}
gives the asserted group killed by \(p^u\) with each exponent
\(h\) replaced by \(\min(h,u)\). There are finitely many finite
entries, so these finite subgroups stabilize in order and hence
by inclusion once \(u\) exceeds their maximum.
\end{proof}

For example, with \(N=1,d=8\) the primary torsion at two is
\((\Z/2\Z)^{28}\oplus\Z/4\Z\). At \(v_2(N)=1\) it becomes
\((\Z/2\Z)^{192}\oplus(\Z/4\Z)^{50}\), since then \(B_1=256\),
\(B_2=64\) and \(B_3=B_\infty=14\).

\subsection{Two integer matrices for all levels}\label{alllevelsproof12}
We can keep all primary factors even outside rank two if we allow
two integral Smith calculations. The same matrices work for all
levels and all intermediate subgroups described below. This
extends the linearization argument of Lemma~\ref{linear} to an
arbitrary algebraic representation over the integers.

Fix \(n\ge2\) and a finite free \(\Z\)-module \(L\) with an
algebraic action \(\rho:\SL_{n,\Z}\to\GL(L)\) over \(\Z\).
Here the action is a morphism of group schemes, so in particular
it commutes with reduction and is polynomial on each root subgroup.
For the matrix unit \(e_{ij}\), \(i\ne j\), put
\[
 R_{ij}(z)=\rho(1+ze_{ij}),\qquad D_{ij}=R'_{ij}(0).
\]
This agrees with the earlier notation on tensors. Stack the
matrices \(R_{ij}(1)-1\) vertically to form \(\mathcal U\), and
the matrices \(D_{ij}\) to form \(\mathcal D\), using all ordered
pairs. Write \(A_i,B_i\) for their respective nonzero Smith factors
in divisibility order, including ones. For positive integers \(c,N\)
let \(c_{[N]}=\prod_{p\mid N}p^{v_p(c)}\) and
\(c^{[N]}=c/c_{[N]}\).

\begin{proposition}[Torsion at every level]\label{levels12}
The two lists have the same length \(r\). For every \(N\ge1\) and
every subgroup \(\Gamma\) with
\[
 \langle 1+Ne_{ij}:i\ne j\rangle\ \subseteq\ \Gamma\
 \subseteq\ \Gamma_n(N),
\]
one has
\[
 H^1(\Gamma,L)_{\tor}\ \simeq\
 \bigoplus_{i=1}^r\Z/\big(N A_i^{[N]} (B_i)_{[N]}\big)\Z .
\]
Here the superscript \([N]\) on \(A_i\) means the part prime to \(N\).
\end{proposition}
\begin{proof}
For one root write \(R(z)=\sum_{j=0}^m C_jz^j\), \(C_0=1\),
\(D=R'(0)\), taking \(m\ge1\) by padding. The identity
\(R(z+t)=R(z)R(t)\) gives \(j C_j=C_{j-1}D\) and \(C_mD=0\).
Thus \(D^{m+1}=0\), and over \(\Q\) the coefficients are \(D^j/j!\).
For a prime \(p\mid N\),
\[
 R(N)-1=\left(\sum_{j=1}^m\frac{N^{j-1}}{j} C_{j-1}\right)ND .
\]
The parenthesis is integral over \(\Z_p\) since \(v_p(j)\le j-1\).
It is one plus a nilpotent, hence invertible, also for \(v_2(N)=1\).
The same factorization over \(\Q\) at \(N=1\) gives equality of
the two rational kernels and hence equality of the ranks.

Fix a prime \(p\) and a precision \(u\ge1\). Put \(a=v_p(N)\).
If \(a=0\), powers of the indicated generators realize every
elementary addition modulo \(p^u\). These generate the special
linear group over the local ring by elimination. Consequently the
fixed vectors in \(L/p^uL\) are exactly the kernel of \(\mathcal U\)
there. If \(a\ge u\) every vector is fixed and \(N\mathcal D\)
vanishes there.

Suppose \(0<a<u\). A lift \(x\in L\otimes\Z_p\) of a fixed vector
satisfies \(D_{ij}x\in p^{u-a}(L\otimes\Z_p)\) for all pairs.
Conversely these conditions give invariance modulo \(p^u\) under
all additions with parameter in \(p^a\Z_p\), by the same polynomial
factorization. To include the diagonals, restrict to
the one-parameter torus with entries \(z,z^{-1}\) in positions
\(i,j\) and ones elsewhere. Write its action as \(\sum_b z^b P_b\)
with integral matrices, a finite Laurent polynomial. Comparing
coefficients in the multiplication law in two independent variables
makes the \(P_b\) orthogonal idempotents summing to one.
Differentiation at one gives
\[
 \sum_b bP_b=[D_{ij},D_{ji}].
\]
Indeed the commutator of the two opposite additions with parameters
\(v,w\) modulo \((v^2,w^2)\) is the indicated torus at \(1+vw\).
It follows that \(bP_bx\) is divisible by \(p^{u-a}\) for every \(b\).
For \(z\in1+p^a\Z_p\) and nonzero \(b\), one has
\(v_p(z^b-1)\ge a+v_p(b)\). This follows by taking powers prime
to \(p\), then repeated \(p\)-th powers by the binomial theorem,
and allowing inversion. Thus the torus fixes \(x\) modulo \(p^u\).
A matrix congruent to one modulo \(p^a\) has unit pivots throughout
elimination, and every off-diagonal elimination parameter is in
\(p^a\Z_p\). Its remaining diagonal of determinant one is a product
of these tori at parameters in \(1+p^a\Z_p\). This proves the
converse for the entire principal subgroup. Hence the finite
fixed space is the kernel of \(N\mathcal D\) when \(p\mid N\).

Taking inverse limits identifies the integral local fixed spaces
with the respective kernels over \(\Z_p\). They are the scalar
extensions of \(L^\Gamma\) by finite generation of the row module
as in Corollary~\ref{coho}. In the exact sequence there, dividing
the finite kernel by the reductions of integral fixed vectors
removes precisely the zero Smith columns. Each nonzero factor of
valuation \(e\) gives a cyclic factor of order \(p^{\min(e,u)}\).
For large \(u\) these groups stabilize by inclusion. The only primes
that can contribute divide \(N\prod_i A_i\). Combining the primary
factors in divisibility order proves the formula without any
simultaneous choice of Smith bases.
\end{proof}

For \(L=(\Z^2)^{\otimes8}\) the multiplicities in the two lists are
\[
 \begin{array}{c|rrrr}
 \text{Smith factor}&1&2&6&12\\ \hline
 \mathcal U&213&21&7&1\\
 \mathcal D&192&50&0&0
 \end{array}
\]
with no other nonzero factors.
For example, at \(N=6\) the resulting group has 192 factors of order
six and 50 of order twelve. The lists can be reproduced by the
integer calculation in \texttt{levels12.py}. Index the words by
subsets of the eight slots occupied by the second letter. For
\(\mathcal U\) stack the strict subset incidence matrix and its
transpose. For \(\mathcal D\) keep only inclusions of codimension one
and their transposes. This also gives an independent check on the
primary formulas in Corollary~\ref{group12}. The two integer matrices
grow with the representation dimension. In higher rank the
determination of their entries in Smith form by a short rule in
the highest weights remains a separate question.

\subsection{A common determinant}
For \(a\ge0\) put \(K_0=\GL_2(R)\), \(K_0^1=\SL_2(R)\) at level zero and keep the previous notation at positive levels. Take a closed subgroup \(\Delta\subseteq\det K_a\). In a product of \(s\) copies of \(K_a\), let \(\mathcal G_a(\Delta)\) consist of the tuples with all determinants equal to a common \(\delta\in\Delta\). Its generators are the isolated copies of \(K_a^1\) and the simultaneous diagonals \(\operatorname{diag}(\delta,1)\), by dividing by the latter.

\begin{proposition}[A simultaneous test]\label{simultaneous}
Let \(d_i\ge0\), \(\sum_i d_i=2m>0\), and consider
\[
 T=\left(\bigotimes_i T_{d_i}\right)\otimes\delta^{-m}
 \qquad\text{under }\mathcal G_a(\Delta).
\]
Its loss is at least \(a\). For \(h\ge1\), let \(e\) be the exponent of the image of \(\Delta\) modulo \(p^{a+h}\), and put
\[
 (L,B)=
 \begin{cases}
 ((p-1)p^{h-1},p^h-1)&a=0,\\
 (p^h,p^h-1)&a\ge1 .
 \end{cases}
\]
The loss reaches \(a+h\) if and only if one can choose an integer \(k_i\) in every factor with
\[
 \begin{aligned}
 &2k_i=d_i\quad\text{or}\quad
 (B\le k_i<d_i/2,\quad L\mid d_i-2k_i),\\
 &2k_j<d_j\text{ for some }j,\qquad
 e\mid \sum_i k_i-m .
 \end{aligned}
\]
The target is \(\bigotimes_i\PP_{d_i}\) with the twist.
\end{proposition}
\begin{proof}
The isolated subgroups give the stated target by Proposition~\ref{product}. On it the simultaneous determinant cancels with the twist. It is proper since some \(d_i>0\), which also gives the bound \(a\) at positive depth. Note that \(e\mid L\) by powering, using reduction modulo \(p\) at level zero.

Take a witness for the required precision. First suppose its reduction has a nonzero word coefficient with at least one noncentral count. Let \(k_i\) initially denote the number of first letters in the chosen word in factor \(i\). Fixing all other letters gives a slice in that factor subject to the isolated tests. In each noncentral factor at level zero, the bounds following Lemma~\ref{conjugate} and \eqref{gap} apply. At positive level, Lemmas~\ref{linear} and \ref{bier} and the commutator apply to the indicated content. Hence \(\min(k_i,d_i-k_i)\ge B\) and \(L\mid d_i-2k_i\) in each noncentral factor. The simultaneous diagonal test on the coefficient gives the final congruence. Replacing \(k_i\) by the smaller count preserves that congruence since \(e\mid L\).

If only the all-central content occurs modulo \(p\), some slice in some factor must lie outside the reduced pairing lattice. Indeed membership in every such slice condition means membership in the tensor product of the pairing lattices modulo \(p\), by extending a basis in each factor. At level zero the divided equations already rule out such a slice. At positive depth the central component of the slice satisfies both ordinary equations modulo \(p^h\), since they separate by content. Lemma~\ref{central} gives \(d_j/2\ge2p^h-1\) in the offending factor. Take \(k_j=d_j/2-p^h\) and central counts elsewhere, which satisfy all the conditions.

Conversely choose alternating products in the central factors. In each other factor at level zero use Lemma~\ref{unitlift} with \(l=(d_i-2k_i)/L\), appending \(k_i-B\) alternating pairs. At a positive level use the word sum with counts \(B,B+d_i-2k_i\) and append the same number of pairs. By the proof of Theorem~\ref{A} and the diagonal calculation, each factor transforms modulo \(p^{a+h}\) by the determinant to the power \(k_i\). In each noncentral factor there is a noncentral unit coefficient. The tensor product therefore supplies a witness after applying the final congruence.
\end{proof}

\begin{corollary}[Different depths with one determinant]\label{diffdepth}
Replace the depths in Proposition~\ref{simultaneous} by arbitrary \(a_i\ge0\), and assume \(\Delta\subseteq\bigcap_i\det K_{a_i}\). Fix \(t\ge1\). Let \(e\) be the exponent of \(\Delta\) modulo \(p^t\). For each \(a_i<t\) set \(h_i=t-a_i\) and use the pair \(L_i,B_i\) of that proposition at \(a_i,h_i\). The loss reaches \(t\) exactly when its displayed test holds with \(L_i,B_i\) in the corresponding slots. In a slot with \(a_i\ge t\), allow every \(0\le k_i\le d_i/2\) instead. At least one strict inequality \(2k_j<d_j\) and the simultaneous determinant condition are still required.
\end{corollary}
\begin{proof}
Every factor has the same integral special linear invariants as before. In each active slot the proof on the slice applies at the individual precision \(a_i+h_i=t\), with \(e\mid L_i\). Inactive slots are trivial modulo \(p^t\), and if any occurs then \(e=1\). Thus a noncentral unit coefficient gives the required counts as before. If every unit coefficient is central in all factors, take a slice outside its pairing lattice as in the proposition. An active offending slot gives the same shift by \(p^{h_i}\). In an inactive offending slot \(d_i>0\) and one can take \(k_i=0\). Conversely take the factors of the previous construction in the active slots. Use a single word of the desired content in each inactive one. Their tensor has a noncentral unit coefficient and is fixed to the stated precision.
\end{proof}

For equal depths the test needs only a linear scan of the degrees. Write \(l_i=(d_i-2k_i)/L\). A central choice gives \(l_i=0\). The determinant condition is exactly that \((L/e)\sum_i l_i\) is even. If \(L\) is odd this is automatic since \(\sum_i d_i\) is even. Every odd degree must then be at least \(2B+L\), and if all degrees are even at least one must reach \(2B+2L\). When \(L\) is even all degrees must be even. If \(L/e\) is even one degree reaching \(2B+L\) suffices and is necessary. Otherwise one degree must reach \(2B+2L\), or two distinct degrees must reach \(2B+L\). Indeed in this last case the least positive even sum of admissible \(l_i\) is two whenever any positive even sum is possible.

For example, in two factors with \(d_1=d_2=4\), \(p=2\), \(a=1\) and \(\Delta=R^\times\), the choice \(k_1=k_2=1\) gives loss at least two. It is exactly two by the special linear bound. Each single determinant-corrected factor has loss one under its own full principal group. Common determinants therefore cannot be replaced by independent ones in a sharp calculation.

\subsection{Relations between determinant characters}

Let \(s\) run through finitely many factors with unramified
rings \(\mathcal O_s\), degrees \(l_s\), Frobenius maps
\(\sigma_s\), residue sizes \(q_s=p^{l_s}\), profiles
\(d_{si}\ge0\) and depths \(a_s\ge0\). Extend coefficients
to a common finite unramified ring \(\mathcal O'\).
Put \(D_s=\mathcal O_s^\times\) at depth zero and
\(D_s=1+p^{a_s}\mathcal O_s\) otherwise. Let \(\Delta\)
be any closed subgroup of \(\prod_s D_s\), with continuous
character \(\chi:\Delta\to(\mathcal O')^\times\).
Take the tensor product of the uncorrected profiles twisted
by \(\chi\) of the determinant tuple, on the group generated
by the isolated special groups of depths \(a_s\) and all
tuples of diagonals \(\operatorname{diag}(z_s,1)\) for
\(z\in\Delta\). Write \(\Delta_1\) for the subgroup congruent
to one modulo \(p\), and \(\Delta_0\) for the tuples of
Teichm\"uller units in \(\Delta\).

For fixed \(h\ge1\) take the summands and multipliers of
Theorem~\ref{tails12} for the special actions. Factors with
\(h\le a_s\) contribute their full dimensions and are omitted
in the character products. For active factors put
\(P_s=p^{h-\max(a_s,1)}\) and define
\[
 \lambda_s(z_s)=\prod_i
       \sigma_s^i(z_s)^{(d_{si}+P_s m_{si})/2}.
\]
The exponents are integers by the index rule. At depth zero
count both terminal bit values in \(J\), always recording the
wrap parity even at two. A branch with terminal indices in
\(\{0,2p-2\}\) and bit \(\epsilon_s\) has exponent
\[
 b_s=\frac{\sum_i p^i d_{si}+P_s(q_s-1)\epsilon_s}{2}.
\]

\begin{corollary}[Smith counts with linked determinants]\label{joint12}
To count the valuations at least \(h\), sum the products of
the above contributions, retaining exactly the tuples and
terminal branches passing both tests
\[
 \begin{aligned}
 \chi(z)\prod_{s:\,a_s<h}\lambda_s(z_s)&\equiv1\bmod p^h
                    &&(z\in\Delta_1),\\
 \chi(z)\prod_{s:\,a_s=0} z_s^{b_s}&=1
                    &&(z\in\Delta_0).
 \end{aligned}
\]
The infinite multiplicity is \(\prod_{s,i}c(d_{si})\) if all
degrees are even and
\(\chi(z)\prod_{s,i}\sigma_s^i(z_s)^{d_{si}/2}=1\) on \(\Delta\),
and is zero otherwise.
\end{corollary}
\begin{proof}
The two subgroups multiply to \(\Delta\). Indeed taking powers
\(p^r\) with \(r\to\infty\) divisible by every \(l_s\) gives
the Teichm\"uller part of each tuple in the limit, which belongs
to \(\Delta\) by closure. The images modulo \(p\) of the isolated
special invariants at precision \(h\) tensor together by
Proposition~\ref{product}. Each word appearing in these images
has weight in block \(si\) congruent to \(P_s m_{si}\bmod 2P_s\)
by Lemma~\ref{principal12} or, at depth zero and \(h=1\),
by ordinary parity. Its first letter count agrees with the
exponent of \(\lambda_s\) modulo \(P_s\). On principal units
in \(D_s\), \(P_s\)-th powers are one modulo \(p^h\). Looking
at a unit coefficient forces the first test.

We check that the principal eigencharacter can be kept throughout
the lifts. At positive depth this follows from the pure weight
construction of Lemma~\ref{principal12}. At depth zero, modify
the \(W_j\) in the proof of Theorem~\ref{tails12} by imposing
the eigencharacter \(\lambda_s\) on all principal diagonal
units, reduced modulo \(p^j\), in addition to the first
principal special group. These conditions are preserved by
the integral special group, since conjugating a principal
diagonal by such a matrix changes it by a principal special
matrix. The same exact sequences hold because the character
is fixed through the levels. At level \(j\le h\) the reduced
index \(m_{si}(j)=R_{j-1}(n_{si})\) satisfies
\[
 p^{j-1}m_{si}(j)\equiv P_s m_{si}\pmod{2p^{j-1}} .
\]
Indeed when the level \(j\) uses the full rule, both sides
agree with \(n_{si}+2\) modulo \(2p^{j-1}\), including when
\(n_{si}=2(p^k-1)\) with \(j-1\le k<h-1\). After an early
stop both sides vanish. Consequently the pure weight lifts
for every \(U_j\) already have the required principal character
to precision \(j\). All special modules \(U_j\) are unchanged.
The cohomology argument of Theorem~\ref{tails12} therefore
lifts the finite special invariants with this extra requirement.
If all final indices vanish the pairing lift gives the same
conclusion directly. Tensoring proves sufficiency on \(\Delta_1\)
once the first test holds.

On roots of unity, the sum of the special weights with coefficients
\(p^i\) before the common \(P_s\)-twist is congruent to
\((q_s-1)\epsilon_s\bmod 2(q_s-1)\) by the transmission
calculation of Lemma~\ref{finite12}. This identity holds also
at two since it concerns integer weights before halving.
The exponent on the diagonal is half the weighted degree plus
half the weighted special weight after twisting. This proves
integrality of \(b_s\) on every accepted terminal list and
gives the second test. Since \(\Delta_0\) has order prime to
\(p\), averaging with the twist preserves the accepted reductions
and both earlier requirements. The infinite count follows from
the independent pairings and their actual determinant character.
\end{proof}

In the preceding two-factor example at \(h=2\), each isolated
special group has reduction dimension four. In degree four the
indices two and four have multiplicities two and one. Their
reduced indices zero and one contribute two dimensions each.
The common corrected character retains both equal-parity choices,
hence eight dimensions, while independent corrections retain
four. Exactly four dimensions lift integrally in either case.

\subsection{Block formulas and an entry recurrence}\label{compressproof13}
We first give a symmetric power formula. We use complete and
monomial symmetric functions as in \cite[Chapter I, Sections 2
and 4]{mac13}. Our use of the Cauchy identity is to recover the
dimension of a particular space of reductions, which can be
strictly smaller than a kernel computed solely over the residue
field.

For one block of \(b\) positions, let \(\mathcal L_b\) consist of
the partitions of \(b\) into at most \(n\) parts. Pad them with zeros
to length \(n\). Let \(C_{\lambda\mu}\) count \(n\) by \(n\)
nonnegative integer matrices of row sums \(\lambda\) and column
sums \(\mu\). Define rational numbers \(c_\lambda\) by
\[
 \sum_{\lambda\in\mathcal L_b} c_\lambda C_{\lambda\mu}
     =\frac{b!}{\prod_i\mu_i!}\qquad(\mu\in\mathcal L_b).
\]
For \(\lambda\) let \(H_\lambda\) permute the positions within
consecutive subblocks of lengths \(\lambda_i\). With
\(W=R^n\) and \(L=W^{\otimes b}\), put
\[
 L_\lambda=L^{H_\lambda}
  \simeq\bigotimes_{i=1}^n\operatorname{Sym}^{\lambda_i}W
 \quad (b<p).
\]
Indeed the map from invariants to coinvariants is then inverted by
averaging. For an auxiliary finite free \(R\)-module \(E\), the
group of permutations of the \(b\) slots acts trivially on \(E\).
We use the same action on each copy of the target of a stack.

\begin{lemma}[A dimension identity for liftable reductions]\label{sym13}
The matrix \(C\) is invertible over \(\Q\).
Suppose \(1\le b<p\) and \(\Phi\) is a stack of endomorphisms on
\(L\otimes E\) commuting with every permutation of the \(b\) slots.
For every \(h\ge0\),
\[
 B_h(\Phi)=\sum_{\lambda\in\mathcal L_b}
   c_\lambda B_h(\Phi|_{L_\lambda\otimes E}).
\]
The same identity holds for each individual Smith multiplicity.
\end{lemma}
\begin{proof}
For variables \(x_1,\ldots,x_n\) write \(h_j(x)\) for the sum of
all monomials of degree \(j\), \(h_\lambda=\prod_i h_{\lambda_i}\),
and \(m_\mu\) for the distinct monomial orbit sum of exponent
\(\mu\). The coefficient of \(m_\mu\) in \(h_\lambda\) is
\(C_{\lambda\mu}\). To see nonsingularity directly, in two
alphabets use
\[
 \prod_{i,j}(1-x_i y_j)^{-1}
 =\exp\left(\sum_{a\ge1}\frac{p_a(x)p_a(y)}a\right),
 \qquad p_a(x)=\sum_i x_i^a .
\]
In bidegree \((b,b)\) the matrix of the left side in monomial
bases is \(C\). The right side is a sum of outer products of
coefficient vectors of products of power sums with strictly
positive rational coefficients. They span by the fundamental
theorem of symmetric polynomials and Newton's identities over
\(\Q\). This proves positive definiteness. The equations for
\(c_\lambda\) therefore express \(h_1^b=\sum_\lambda c_\lambda
h_\lambda\) in \(n\) variables.

Write \(P_\lambda\) for the average of \(H_\lambda\) and
\(\overline P_\lambda\) for its conjugacy average in the symmetric
group on the \(b\) positions. On \(L\otimes_R\Q_p\) we claim
\[
 1=\sum_\lambda c_\lambda\overline P_\lambda .
\]
For an arbitrary \(n\) by \(n\) matrix \(g\), the
trace against \(g^{\otimes b}\) of the left side is
\((\operatorname{tr}g)^b\) and on each averaged term the trace is
\(h_\lambda\) of the eigenvalues. This follows on diagonal matrices
by the monomial basis, then on all matrices by conjugation and
polynomial identity. Let \(D\) be the difference of the two sides.
It commutes with every permutation. Between two basis words an
entry of \(g^{\otimes b}\) is a monomial in the entries of \(g\).
Two pairs of words give the same monomial exactly when one pair is
carried to the other by a simultaneous position permutation, since
the counts of all ordered pairs of letters specify the orbit.
Each coefficient of \(\operatorname{tr}(Dg^{\otimes b})=0\)
is thus the corresponding orbit size times the common transposed
entry of \(D\). In characteristic zero this forces \(D=0\).

For \(h>0\), let \(X\) be the image modulo \(p\) of
\(\{x:\Phi x\equiv0\bmod p^h\}\), and for \(h=0\) use the entire
reduction. Then \(\dim_{\F_p}X=B_h(\Phi)\) by diagonalization.
The space is invariant under all slot permutations. To use the
characteristic-zero trace identity as an equality of integers
we lift this subspace. Start with a projection onto \(X\) over
\(\F_p\), and average its conjugates. They all have image in \(X\)
and restrict to its identity, so the result is still a projection.
Lift its matrix arbitrarily and again average over the permutations,
possible since \(p\nmid b!\). The resulting \(A\) commutes with the
permutations and is idempotent modulo \(p\). Iterate
\(A\mapsto3A^2-2A^3\). The change is divisible by \(A^2-A\)
and the new defect by \((A^2-A)^2\) as polynomial identities.
Completeness gives an equivariant idempotent lifting the projection.
Its image \(\widetilde X\) is a free direct summand reducing to \(X\).
Only equivariance is needed of this lift.

Take traces on \(\widetilde X\) after inverting \(p\) in the claimed
identity tensored with \(1_E\). Conjugate terms have equal trace.
The trace of \(P_\lambda\) is the rank of its image, which reduces
to \(P_\lambda X\) since it is a direct summand. Moreover
\(P_\lambda X\) is exactly the reduction space of the restricted
stack. In one direction average a lift solving the congruences,
using commutation, and in the other use the inclusion of fixed
vectors. This proves the formula over the integers after clearing
the rational denominators. Taking differences of successive terms
and then their eventual values proves the last assertion.
\end{proof}

There is a genuine small-prime obstruction. At \(n=2,b=p=3\)
the polynomial identity is \(h_1^3=2h_2 h_1-h_3\). On three
slots use the sum of all six permutations as the test. Modulo
three it has rank two, one on each mixed content, since a word
there maps to twice its orbit sum. On the subspace fixed by the
first swap it still has rank two, using words whose first two
letters agree. On the fully symmetric subspace it is zero.
The proposed identity would thus give \(2=2\cdot2-0\) for the
ranks, an impossibility. In particular the restriction on block
size has mathematical content.

We give the space bound separately. The rank computation below
is a form of the diagonal weighting method of Mulmuley
\cite{mul13}. The determinant recurrence is the division-free
method of Berkowitz \cite{ber13}. Compare also
\cite{els13} on hypotheses relating eigenvalues to local Smith
forms. We will only need a determinantal rank test over the
residue field, followed by an integral lift of a unit minor.
In particular we never infer Smith valuations from the ordinary
eigenvalues of an unmodified test.

\begin{lemma}[An entry recurrence at a finite precision]\label{rec13}
Suppose that any specified entry of an \(m\) by \(l\) matrix
over \(\Z/p^h\Z\) can be requested. The number of Smith columns
of valuation at least \(h\), including zero columns, can be
computed using additional bit space polynomial in
\(1+h,\log(2p),\log(2+m+l)\). The entry requests can be made
one at a time.
\end{lemma}
\begin{proof}
Write \(D=2+m+l\). For \(h=0\) return \(l\). For \(h>0\)
write \(A\) for the current matrix and \(A_0\) for its reduction.
With \(D_s(x)=\operatorname{diag}(x,x^2,\ldots,x^s)\), form the
following polynomial by coefficient queries over \(\F_p\):
\[
 \det(1+z D_m(x) A_0 D_l(x) A_0^{\mathsf t}).
\]
Its degree in \(z\) is the rank \(r\) of \(A_0\). Indeed, by
principal minors and Cauchy--Binet the coefficient of \(z^j\) is
\[
 \sum_{|I|=|J|=j}
 x^{\sum_{i\in I}i+\sum_{k\in J}k}\det(A_0[I,J])^2 .
\]
Above rank all terms vanish. At rank, any independent row basis
and independent column basis give a nonsingular joint minor by
a rank factorization. Among the row bases there is a unique one
of least sum of indices. Scanning from the start, include every
row that increases the rank. Its \(i\)-th index is at most that
of any other basis in increasing order, since the prefix ending
there in the other basis already has rank at least \(i\).
The same holds for columns. Thus the least power of \(x\) with
nonzero contribution at rank occurs just once. This also works
in characteristic two. Ranks of prefixes supply the indices of
these two bases on demand without storing either list.

For clarity, a coefficient query for a determinant of size at most
\(D\) with these polynomial entries requires only polynomial
space in \(\log D\) and the storage of a scalar. For a matrix
\(M=\left(\begin{smallmatrix}a&b\\ c&H\end{smallmatrix}\right)\)
isolating the first index, formal expansion gives
\[
 \det(1-yM)=\det(1-yH)
 \left(1-ay-\sum_{j\ge0}bH^jc\,y^{j+2}\right).
\]
Use this for all trailing principal submatrices, multiplying their
scalar series factors by balanced interval subdivision and
discarding terms above the required degree in \(y\). The signed
top coefficient gives the determinant. Compute entries of
\(H^j\) by splitting \(j\) into two nearly equal integers and
summing over the intermediate index, with \(j=0,1\) supplied
directly. Products of polynomials use coefficient convolution,
looping over indices sequentially. The necessary degrees in
\(y,z,x\) are bounded respectively by \(D,D,2D^2\), since an
entry has \(x\)-degree at most \(2D\) and \(z\)-degree at most
one. Each recursion has depth \(O(\log D)\) and stores at each
step only counters, indices and a bounded number of scalars.
Entry sums in the displayed weighted product can likewise be
evaluated one term at a time. This also computes ordinary
determinants modulo \(p^h\) without division. All scans for a
largest nonzero coefficient store only their current indices.

Let \(U\) be the square unit minor lifted from the selected row
and column sets to \(A\). After the corresponding reordering,
write the other blocks as \(V,W,Z\) in reading order. Unit
elimination splits off \(r\) unit factors and leaves
\(Z-WU^{-1}V\), which is zero modulo \(p\). Return recursively
the tail at \(h-1\) for the \((m-r)\) by \((l-r)\) matrix
\[
 (Z-WU^{-1}V)/p\bmod p^{h-1}.
\]
For any requested entry of the numerator, border \(U\) with the
specified row and column, in that order with the new indices
last, and divide its determinant by \(\det U\) modulo \(p^h\).
Use the empty determinant one at rank zero. Division by \(p\)
of the resulting residue is now well defined at the lower
precision. Empty rows leave all remaining columns zero and
empty columns give count zero. Every index query for a selected
or omitted row or column can be recomputed by prefix ranks on
the previous matrix. Thus each of at most \(h\) nested entry
procedures contributes only polynomial space in
\(\log D,h,\log(2p)\). Recomputations can increase time but
require no table of entries. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{compress13}]
Use blocks of size \(b\) and one final shorter block if needed.
Apply Lemma~\ref{sym13} successively, using the actual size of
each block in its coefficients. Every other block retains its
permutation action on the restricted stack. The coefficient
for a tuple of partitions is the product of its coefficients.
There are at most \((b+1)^n\) choices per block. Each symmetric
power occurring there has rank at most \((b+1)^{n-1}\), by choosing
all but the last multiplicity of a monomial. This proves both
size bounds.

For fixed \(n\) the systems for the coefficients have polynomial
size in \(b\), as do their integer bit lengths. One can enumerate
all tables in at most \((b+1)^{n^2}\) trials per entry, and use
exact rational elimination, whose reduced intermediate sizes
are polynomial by the minor formulas and the determinant bound.
For \(\mathcal U\) of Proposition~\ref{levels12} an addition acts
on the monomial basis by substituting a sum of two variables.
On the tensor product take the corresponding Kronecker product
and subtract one. For \(\mathcal D\) use instead the sum of
one-factor derivatives. These descriptions require no original
word matrix. The number of tests is \(n(n-1)\). The entries can
be computed to precision \(h\) by the binomial theorem and the
product rule. To compute a tail use ordinary elimination over
\(\Z/p^h\Z\), successively pivoting on units and dividing the
remaining matrix by \(p\) when all its entries are divisible by
\(p\), lowering the precision by one. The remaining source size
after \(h\) layers is the tail. The total bit cost for fixed \(n\)
is at most
\[
 (b+1)^{O_n(t)}\operatorname{poly}_n(d,1+h,\log(2p)).
\]
For the rational summation one may take a common denominator
from the determinants of the coefficient systems, multiplied over
blocks. This proves the stated complexity bounds.

For the second assertion use blocks of size \(q\). At odd primes
split a pair by the projections onto the two signs of a swap.
The ranks are \((n^2+n)/2\) and \((n^2-n)/2\). At two let \(r\)
be a three-cycle, \(\tau\) a transposition on the same three
slots and \(P=(1+r+r^2)/3\). Its image has rank \((n^3+2n)/3\)
by orbit counting. On \(Q=\ker P\) put \(F=Q^{\tau=1}\). Then
\[
 Q=F\oplus rF .
\]
Indeed \((r-r^2)^2=-3\) on \(Q\), so for \(x\in Q\) one can set
\(v=(r-r^2)^{-1}(1-\tau)x\). Conjugation by \(\tau\) negates
\(r-r^2\), whence \(v\in F\) and \(x-rv\in F\).
Applying \(1-\tau\) gives uniqueness. Each summand has rank
\((n^3-n)/3\). They are preserved by the tests and the two
restrictions are identified by \(r\).

Expand the direct sums across the \(k\) blocks. Permuting blocks
identifies restrictions with the same number \(j\) of choices of
the second type. Take their Smith lists with multiplicities
\(\binom kj(q-1)^j\) for \(0\le j\le k\), leaving the last
\(d-qk\) slots untouched. This proves the second assertion.
\smallskip\noindent\emph{The entry recurrence.}

Apply Lemma~\ref{rec13} with \(l=n^d\) and \(m=sl\).
For \(\mathcal U\) a word entry is a product of one-slot entries
minus the identity entry. For \(\mathcal D\) it is a sum over
one changed letter. Both need polynomial space in the parameters
of the assertion. To see when to stop, let
\(H=2+\lfloor\log_p(d+n)\rfloor\).
The stack of level-\(p\) additions has Smith valuations one
higher than \(\mathcal D\) on the finite entries, by the
linearization in Proposition~\ref{levels12}. Its largest finite
valuation is less than \(H\) by Theorem~\ref{rankn}, since for
\(P=p^{H-1}>d+n\) the degree criterion fails. The level-one and
level-\(p\) stacks have the same rational kernel, and a vector
passing level one passes level \(p\) to the same precision by
powering the additions. Hence the level-one loss is also less
than \(H\). Therefore \(B_H\) gives the infinite multiplicity of
either stack and consecutive differences yield all finite
multiplicities. The same cutoff and the first assertion prove
the polynomial-time conclusion for the complete local lists
when \(p/d\) is bounded below, returning multiplicities in binary.
\end{proof}

\subsection{Cutting the cycle in rank two}\label{traceproof14}
Use the notation of Theorem~\ref{tails12} here, including the two
actions. First count residual fixed dimensions on tensor powers
of planes. In a single position start at zero and process \(u\)
letters by the table of Corollary~\ref{letters12}. Whenever
\(2p-1\) occurs reset to \(p-1\) and count one emission without
acting on the next position yet. Let \(L(u,v)\) count paths with
exactly \(v\) emissions ending at zero or \(2p-2\). Repeated
outputs are distinct choices. Thus \(L(0,0)=1\).

\begin{lemma}[Cyclic counts from a single position]\label{traffic14}
Take nonnegative integers \(\mathbf b=(b_0,\ldots,b_{l-1})\)
of sum at most \(D\). Put
\[
 \mathsf{P}(b)_{uv}=L(b+u,v)\qquad(0\le u,v\le D).
\]
For the special action the residual fixed dimension on these
tensor powers is
\[
             \operatorname{tr}\big(\mathsf{P}(b_0)\cdots \mathsf{P}(b_{l-1})\big).
\]
For the corrected action at odd \(p\) with every \(b_i\) even
insert the diagonal matrix \(\operatorname{diag}({\bf1}_{2\mid v})\)
after the last factor. Equivalently one may weight the last
column index by \(Z^v\) modulo \(Z^2-1\) and retain its constant
coefficient. At two no modification is needed.
\end{lemma}
\begin{proof}
Fix the order of inputs, resolving each cascade before the next
input. The table and its proof compute the entire residual fixed
dimension, including the terminal branches contributing integral
directions. Each letter raises its index by at most one before a
possible reset, which subtracts \(p\). If \(t_i\) counts the
emissions out of position \(i\), summing the inequalities for the
final nonnegative indices gives
\[
        (p-1)\sum_i t_i\le\sum_i b_i.
\]
Thus no path is lost at the cutoff. Each path supplies a tuple
of local paths in the trace expansion, receiving \(t_{i-1}\)
letters in addition to the \(b_i\) original ones and emitting
\(t_i\) letters. Subscripts here are cyclic. The crossings of
the cut contribute the parity of \(t_{l-1}\).

Conversely, take local paths from a nonzero trace term, marking
each repeated choice. Use the specified input order and consume
the next local transition at each visit to a position. Before
a transition at position \(i\) the number of letters received,
including the one awaiting that transition, is at most
\(b_i+t_{i-1}\). Indeed the emissions already made upstream
belong to its prescribed path, by induction. Thus no transition
is missing. The procedure terminates since the lists are finite.
Any unused suffixes must have lengths \(r_i\) equal to the numbers
of unused emissions immediately upstream, as all original inputs
have been processed. Hence \(r_i\le r_{i-1}\) cyclically.
Positive lengths would force every unused transition to emit.
The last one would then leave the index \(p-1\), which is neither
zero nor \(2p-2\). This contradicts the terminal test, including
for a cycle of length one. Thus the reconstruction is unique
and uses every transition.
\end{proof}

Without the terminal condition this proof would fail. At \(p=2\)
take one position, two initial letters, the path \(0,1,2\) and
a proposed extra incoming letter. Its last transition can emit
from \(2\) and reset to \(1\). The counts balance with one
incoming and one outgoing letter although the actual two initial
steps do not emit.

\begin{proof}[Proof of Theorem~\ref{ptrace14}]
Define integers \(e_{mj}\) by
\[
 C_m(X)=\sum_{j=0}^{m}e_{mj}(X+X^{-1})^j.
\]
They exist by the recursion
\(D_{i+1}=(X+X^{-1})D_i-D_{i-1}\) and vanish unless
\(m\equiv j\bmod2\). These are identities in the split
Grothendieck group of tilting modules, where only direct sums
give additive relations. Indeed tensor powers of the plane
decompose by the coefficients \(A_d(n)\). Their triangular
matrix has ones on the diagonal and inversion gives exactly
the displayed coefficients. Thus fixed dimensions after twisting
by the residue embeddings can be evaluated linearly, even though
they need not respect short exact sequences. For even indices
the determinant correction respects this identity. Special
equivariant maps between the corrected algebraic representations
are general linear equivariant over the algebraic closure, since
scalars act trivially and every invertible matrix there is a
scalar times a special matrix.

At depth zero and \(h\ge1\), let \(t=h-1\) and form
\[
 M_i=\sum_{\substack{0\le k\le d_i\\ R_t(k)\ {\rm accepted}}}
 A_{d_i}(k)\sum_{j=0}^{R_t(k)}e_{R_t(k),j}\, \mathsf{P}(j).
\]
Apply the trace rule with \(M_i\) in place of \(\mathsf{P}(b_i)\),
keeping the final diagonal in the odd corrected case. For the
corrected dyadic case compute the product restricted to even
reduced indices in every factor, and if \(t\ge2\) add the product
restricted to odd reduced indices in every factor, before taking
the trace. Expansion gives precisely Theorem~\ref{tails12},
since \(j\le d_i\). For positive depth that theorem requires
only products of local sums using \(C_{R_t(k)}(1)\) with the
indicated parities, where now \(t=h-a\) for \(h>a\).

Tabulate \(L\) for \(u\le2D\) by keeping the current index,
emission count and length. None exceeds \(2D\), regardless of
\(p\). Each count has \(O(1+D)\) bits by the branching bound three.
The signed digit expressions for \(C_m(X)\) have at most \(m+1\)
summands. The character recurrence gives polynomial bit sizes
for the \(e_{mj}\), since the sum of absolute coefficients at
degree \(i\) in that recurrence is at most \(2^i\).
The multiplicities \(A_{d_i}(k)\) are bounded by \(2^{d_i}\)
and computed by triangular subtraction on Laurent coefficients.
Even taking the absolute values of all local terms, each matrix
product has entries of bit size \(O(l(1+D+\log(2+D)))\).
The number of additions and multiplications is polynomial in
\(1+D,l\). All tests involving \(p\) take polynomial time in
\(\log(2p)\) and these parameters.

The tails are constant through \(h=a\). Once \(p^t>D+1\),
only the early stops in \(R_t\) are possible, all with reduced
index zero, and the retained list is independent of further
increases in \(t\). Consecutive differences therefore suffice
in \(O(1+\log(2+D))\) tests above \(a\), with the initial
constant interval handled by its endpoints. This also handles
\(D=0\). For a single embedding the addition stack gives the
special calculation at zero depth by generation. At depth one
the elementary stack and the full special subgroup have the
same tails as in Corollary~\ref{group12}. Its finite exponents
are one higher than those of the derivative stack by
Proposition~\ref{levels12} and its proof. This proves the last
assertion.
\end{proof}

\subsection{A residual integral at prescribed precision}\label{lawproof14}
Let \(k=\F_p,\ G=\SL_{n,k}\), and continue with the natural tensor
of degree \(d\) over \(R\), with reduction \(M=(k^n)^{\otimes d}\).
For a stack \(\Phi\) write \(J_h\subset M\) for the reductions
of integral vectors solving the equations modulo \(p^h\).
Its dimension is \(B_h(\Phi)\) by the Smith criterion. Use the
following finite subgroup schemes \(H\) of \(G\), where \(g^{[Q]}\)
means entrywise exponentiation and \(1_n\) is the identity matrix:
\[
 \begin{array}{c|c|l}
 &Q&H\\ \hline
 \mathcal D&p^h&g^{[Q]}=1_n\\
 \mathcal U&p^{h-1}&g^{[pQ]}=g^{[Q]} .
 \end{array}
\]
These equations are imposed on matrices over all commutative
\(k\)-algebras. In the first case \(H\) is a Frobenius kernel.
In the second it is a disjoint union of translates of that
kernel of parameter \(Q\) by \(G(k)\). Indeed each entry satisfies
\(\prod_{u\in k}(g_{ij}-u)^Q=0\), and the Chinese remainder
decomposition leaves precisely the constant matrices of
determinant one as centers of the components. At the identity
choose coordinates \(t\) consisting of the entries of \(g-1_n\)
except the bottom right one. Its coefficient in the determinant
is a unit in the completed local ring, so the remaining entry
is a power series in these \(m=n^2-1\) coordinates over \(R\).
On the residual identity component the coordinate ring is
\(k[t_1,\ldots,t_m]/(t_1^Q,\ldots,t_m^Q)\). The missing equation
holds automatically by the \(Q\)-power map. Thus the full
coordinate ring \(C=k[H]\) has dimension \(a_h\).

For any finite-dimensional \(H\)-module \(X\), the notation
\(g x\) means its action on \(x\in X\) evaluated at the universal
matrix, with values in \(X\otimes C\). The subspace \(X^H\)
is specified by \(g x=x\otimes1\). A functional \(\Lambda:C\to k\)
acts by applying \(\Lambda\) on the \(C\) factor. We call it an
integral if it is invariant under both translations, as identities
with coefficients in \(C\).

\begin{lemma}[Two bounds on liftable directions]\label{volume14}
For the above \(H\) there is an integral \(\Lambda\) for which
the pairing \((f,g)\mapsto\Lambda(fg)\) on \(C\) is perfect and
\[
                       \Lambda M\subseteq J_h\subseteq M^H.
\]
In particular the two bounds agree on the right regular
representation \(C\) and on every direct summand of sums of it.
\end{lemma}
\begin{proof}
For the upper bound in the derivative case write the action of
an elementary root as \(\sum_{j\ge0}z^j C_j\) and \(D=C_1\).
Then \(jC_j=C_{j-1}D\) as in Proposition~\ref{levels12}.
If \(D x\equiv0\bmod p^h\), the reduction is killed by every
\(C_j\) with \(1\le j<Q\), since \(v_p(j)<h\). Further, the
commutators of opposite derivatives are the diagonal differences.
On a word of content \(w\) they act by \(w_i-w_j\).
Every word with nonzero residual coefficient therefore has all
content differences divisible by \(Q\). The diagonal subgroup
of the kernel acts trivially on it by the determinant relation.
Each matrix in the identity component admits triangular
elimination with principal pivots units and with off-diagonal
parameters of \(Q\)-th power zero. Indeed its image after the
\(Q\)-power map is the identity, so every operation reduces
to the corresponding one on the identity. This proves invariance
on that component. In the addition case the equations imply
those for parameter \(p\) by powering, hence the derivative
equations modulo \(p^{h-1}\) by the integral factorization in
Proposition~\ref{levels12}. For \(h=1\) the component is trivial.
In addition the residual vector is fixed by \(G(k)\) by elementary
generation. This proves the upper bound.

For the lower bound take the formal matrix \(g(t)\) at the identity
over \(R\). Choose an invariant volume form on the special linear
group whose expression there is \(u(t)\,dt_1\cdots dt_m\) with
\(u(0)=1\). Explicitly, take the determinant of the coefficients
of \(g^{-1}dg\) in a basis of trace-zero matrices, adjusting the
constant sign. Left translation preserves this form. Right
translation acts on these coefficients by conjugation of
determinant one. Indeed conjugation has determinant one on all
matrices and is trivial on the quotient by the trace-zero
submodule, as the trace map is onto even when \(p\mid n\).
Define the integral operator over \(R\)
\[
 P_Q(x)=[t_1^{Q-1}\cdots t_m^{Q-1}]\,u(t)\,g(t)x.
\]
For a vector field \(X=\sum_j f_j(t)\partial_j\) induced by
left translation in an elementary direction, invariance of the
volume gives \(\sum_j\partial_j(uf_j)=0\). This is the first-order
term in the change of variables \(t_j\mapsto t_j+\epsilon f_j\),
\(\epsilon^2=0\). Applying the derivative in that direction
to the output of \(P_Q\) thus extracts the indicated coefficient
of \(\sum_j\partial_j(uf_jg(t)x)\). Each summand contributes a
multiple of \(Q\). The same calculation holds for right translation.

Let \(\lambda\) be the residual top coefficient functional with
density \(u\) on the identity component. To verify its translation
invariance, apply the same argument to polynomials \(f\) on the
ambient matrix space of any bounded degree, acted on by
\(x:f(Y)\mapsto f(Yx)\). The upper-bound calculation for the
kernel still applies. Monomials give a torus weight basis, and
the additive coefficient identity holds for every polynomial
representation. Hence \(\lambda_t f(Yg(t))\) is invariant under
\(Y\mapsto Yx\) for every \(x\) in the component. Setting
\(Y=1_n\) gives left invariance on all functions, since coordinate
polynomials restrict surjectively. For the other side use
\(x:f(Y)\mapsto f(x^{-1}Y)\) and extract against \(f(g(t)Y)\).
The derivative on \(Y\) uses right translation of \(g(t)\) with
opposite sign, and monomial weights are negated. Thus right
invariance follows as well. This verifies invariance over
nonreduced rings without inferring it merely from the vanishing
of first derivatives in characteristic \(p\).

The pairing defined by \(\lambda\) is perfect. Complementary
monomials give a permutation matrix without the density and
multiplication by \(u\) is invertible. Any left invariant functional
is proportional to \(\lambda\). Indeed write it as
\(f\mapsto\lambda(af)\). Invariance and the perfect pairing,
also after scalar extension, force \(a\) invariant under all
left translations, hence constant by evaluation at the identity.
Conjugation by an element of \(G(k)\) preserves \(\lambda\).
It preserves its invariant line and acts trivially on the top
monomial, where \(\lambda\) takes value one. For the latter
assertion terms of higher degree vanish and the linear substitution
acts by its determinant to power \(Q-1\), as seen on diagonal
matrices, swaps and elementary additions. The determinant is
one by the trace calculation above.

For \(\mathcal D\) take \(\Lambda=\lambda\).
For \(\mathcal U\) choose lifts \(\hat a\in\SL_n(R)\) for
\(a\in G(k)\) by elementary generation. Use
\(\sum_a \hat a P_Q\) over \(R\), which reduces to the action
of the functional \(\Lambda\) obtained by summing the left
translates of \(\lambda\). This is invariant on both sides
by translation on the component and conjugation invariance.
The product pairing is perfect on the direct product of the
coordinate rings of the components. Each \(P_Q(x)\) is fixed
modulo \(p^h\) by the first principal special subgroup. For
elementary additions of parameter in \(pR\) this follows from
the integral factorization and the derivative divisibility by
\(Q=p^{h-1}\). For a diagonal of determinant one congruent to
the identity the content differences on a coefficient of
valuation \(v<h-1\) are multiples of \(p^{h-1-v}\), by
commutators. The binomial theorem gives fixation modulo \(p^h\),
also for coefficients with \(v\ge h-1\). Elimination reduces
the subgroup to these two types. Thus left multiplication by
an element of \(\SL_n(R)\) merely permutes the summands modulo
\(p^h\), as two lifts differ on the right by a principal element.
This proves the lower inclusion for both stacks.

On \(C\) with right translation, \(\Lambda C\) consists of
all constants by invariance and nonvanishing of the functional.
These are precisely the invariants by evaluation at the identity.
Both functors respect direct sums, which proves the last claim.
\end{proof}

\begin{lemma}[An explicit regular part]\label{reg14}
Let \(z=z_h\). For \(z\mid d\), both \(\dim\Lambda M\) and
\(\dim M^H\) differ from \(n^d z/a_h\) by at most
\[
          n^d(1-n^{-2b})^{\lfloor d/b\rfloor}.
\]
For \(z\nmid d\) both dimensions vanish.
\end{lemma}
\begin{proof}
The scalar subgroup scheme of \(H\) is \(\mu_z\). The defining
relations on a scalar are the determinant relation and
\(x^Q=1\) in the derivative case or \(x^{Q(p-1)}=1\) in the
addition case. Its representations split by degrees modulo
\(z\) even when \(p\mid z\), by comparing coefficients of the
basis \(1,x,\ldots,x^{z-1}\) in the coaction. The natural
module has degree one. This proves the vanishing assertion.
Write \(\mathcal R_j\) here for the part of the regular module of central
degree \(j\bmod z\). It is an \(H\)-submodule by centrality.

We record two elementary facts. First \(C\) is projective, that
is, surjections onto it split. On dualizing a surjection it
suffices to extend maps into \(C^\vee\). The pairing of
Lemma~\ref{volume14} identifies \(C^\vee\) with \(C\).
An equivariant map into \(C\) amounts to an arbitrary linear
functional on the domain by evaluation at the identity. Its
inverse construction sends \(v\) to \(g\mapsto f(gv)\)
for the chosen functional \(f\), which proves extension.
In particular every \(\mathcal R_j\) is projective. Second, for \(X\)
of pure central degree \(i\), one has
\[
                 \mathcal R_j\otimes X\simeq \mathcal R_{j+i}^{\oplus\dim X}.
\]
On \(X\)-valued functions the map is \(F(g)\mapsto gF(g)\),
which intertwines the diagonal action with right translation
only and is inverted pointwise by \(g^{-1}\). These are
identities of coactions, not just evaluations at rational points.
Using \(X=k^n\) shows that every \(\mathcal R_j\) has dimension
\(a_h/z\).

We next obtain \(\mathcal R_0\) as a summand of \(n^b\) copies of
\((k^n)^{\otimes b}\). The algebra \(C\) is spanned by
monomials of degree at most \(n^2(p^h-1)\), since each matrix
entry satisfies a monic one-variable relation of degree
at most \(p^h\). Retain those of degree \(e\equiv0\bmod z\)
to span \(\mathcal R_0\). Such monomials can all be represented by
homogeneous polynomials of degree \(b\) on \(H\).
For \(\mathcal D\), multiply by a power \(0\le j<n\) of
\(g_{11}^{Q}=1\) so that \(e+jQ\equiv0\bmod n\), then pad
by powers of the determinant. For \(\mathcal U\), first
multiply by \(\det(g)^Q=1\). Every term then contains some
entry to at least the \(Q\)-th power. Replace this power
by the \(pQ\)-th power repeatedly, increasing the degree
by \(Q(p-1)\) each time, until divisible by \(n\).
The gcd condition makes fewer than \(n\) replacements sufficient.
The increase before final determinant padding is bounded by
\(nQ+nQ(p-1)\le 2np^h\) in this case, so \(b\) suffices.
Every degree-\(b\) monomial is a matrix coefficient of the tensor
power. For each choice of row indices the coefficient map
from that tensor power is equivariant for right translation.
Using all \(n^b\) rows yields the claimed split surjection.

Write \(N=n^b\) and let \(Y\) be a complement of \(\mathcal R_0\)
in these \(N\) copies, of dimension \(N^2-a_h/z\).
Put \(d=wb+r\), \(0\le r<b\). Expand
\[
          M^{\oplus N^w}\simeq(\mathcal R_0\oplus Y)^{\otimes w}
                           \otimes(\F_p^n)^{\otimes r}.
\]
If \(z\mid d\), every term containing \(\mathcal R_0\) is a direct
sum of copies of \(\mathcal R_0\) by the tensor identity. Each such
copy contributes exactly one to either dimension, hence
the fraction \(z/a_h\). The fraction of total dimension
remaining is \((1-a_h/(zN^2))^w\le(1-N^{-2})^w\).
On this part both proportions lie in \([0,1]\). Dividing
by the multiplicity \(N^w\) proves the estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{law14}]
The two lemmas and \(1-x\le e^{-x}\) prove the finite bound.
The infinite entries have fraction tending to zero. Indeed
for every fixed \(h\) this fraction is bounded by \(B_h/n^d\),
with limsup at most \(n/a_h\), which tends to zero as \(h\)
grows. Thus the main terms are the limits of the positive
tails after replacing infinite entries by zero, along the
specified progression. They decrease to zero and, together
with tail one at zero, define a probability law.

For a uniform estimate on the positive tails after replacement
write \(q=p^{h-1}\). A necessary condition for either stack on
each word of nonzero residual coefficient is that all its letter
counts are equal modulo \(q\), by the derivative and commutator
argument in Lemma~\ref{volume14}. There are at most \(n\)
possible common residues \(u\), since \(nu\equiv d\bmod q\).
Thus the dimension fraction is bounded by the probability of
this condition on a word formed by independent uniform letters.

For any prescribed residues of the first \(n-1\) counts, Fourier
inversion on the product of the cyclic groups of order \(q\)
bounds their probability by
\[
 q^{1-n}\sum_{j_1,\ldots,j_{n-1}\bmod q}
 \left|\frac{1+\sum_i \exp(2\pi\mathrm i j_i/q)}{n}\right|^d.
\]
Indeed each letter contributes the same Fourier factor and the
remaining phase has modulus one. Use representatives of least
absolute value. Subtracting the squared modulus of the factor
from one gives \(n^{-2}\) times the sum of squared distances
over unordered pairs of the \(n\) unit complex numbers. Retaining
only pairs with the initial one and using
\(\sin(\pi |j|/q)\ge2|j|/q\) bounds the summand above by
\(\exp(-8d\sum_i j_i^2/(n^2q^2))\). Summing separately and
bounding each positive Gaussian sum by its integral from zero
gives the following bound including all possible common residues:
\[
           n\left(q^{-1}+n\sqrt{\pi/(8d)}\right)^{n-1}.
\]
For a nonzero tail after replacement we have
\(h<2+\lfloor\log_p(d+n)\rfloor\) by the cutoff in the proof
of Theorem~\ref{compress13}, hence \(q\le d+n\le(n+1)d\).
The resulting uniform bound \(O_n(p^{-(h-1)(n-1)/2})\)
is summable even after multiplication by \(h^s\) for each
\(s>0\), or by \(e^{\theta h}\) for the indicated \(\theta\).
Every positive point mass is bounded by its tail and converges
by subtraction, so dominated convergence proves both assertions.
\end{proof}

\subsection{An exact calculation in dimension three at two}\label{threeproof14}
\begin{proof}[Proof of Proposition~\ref{three14}]
Set \(k=\F_2\), \(\Gamma=\SL_3(k)\), \(W=k^3\),
\(X_d=W^{\otimes d}\). The equality with the first tail follows
from elementary generation. For a finite group, call the sum
of all nonprojective indecomposable summands of a module its
core, following \cite{bs14}. Its isomorphism class is well defined
by Krull--Schmidt. We prove the following polynomial bound:
\[
 \dim\operatorname{core}_{\Gamma}(X_d)
     \le 21\cdot 8^2\left(d+\binom{d+3}{2}\right).
\]

Let \(P\) be the upper unitriangular subgroup, of order eight
and index \(21\), and \(A\) the stabilizer of the third basis
vector in \(P\), generated by the elementary addition in position
\((1,2)\). The orbit consists of the four vectors with third
coordinate one. These span \(W\) with their sum as the only
relation, so there is an exact sequence of \(P\)-modules
\[
          0\longrightarrow k\longrightarrow k[P/A]
             \longrightarrow W\longrightarrow 0.
\]
On \(A\) the plane of the first two coordinates is regular,
so \(X_d|_A\) is a trivial line plus a free module. Here the
regular tensor identity of Lemma~\ref{reg14} applies to ordinary
finite groups too. Tensor the sequence with \(X_{d-1}\) for
\(d\ge1\). The middle term is induced from \(X_{d-1}|_A\)
via \(g\otimes v\mapsto gA\otimes gv\). Its cohomology in
each positive degree has dimension one by Shapiro's lemma
\cite[Section 6.3]{wei14}. Indeed the regular module is injective
by the evaluation argument of Lemma~\ref{reg14}, and the trivial
module of a group of order two has one-dimensional cohomology in
every degree by the resolution with repeated multiplication by
one plus the generator. Thus the long exact sequence gives,
with \(h_j(X)=\dim H^j(P,X)\),
\[
 h_j(X_d)\le1+h_{j+1}(X_{d-1})\quad(j\ge1),\qquad
 h_1(X_d)\le d+h_{d+1}(k).
\]
The center of \(P\) consists of the additions in position
\((1,3)\). The quotient of \(P\) by its center is a product of two groups
of order two. The Lyndon--Hochschild--Serre spectral sequence
\cite[Theorem 6.8.2]{wei14} for this central extension with
trivial coefficients has dimension \(i+1\) at \((i,j)\) on
page two. In fact the quotient acts trivially on the
one-dimensional center cohomology and tensoring the two
resolutions just described gives rank \(i+1\) in degree \(i\),
with zero coboundaries against \(k\). Summing the diagonal gives
\(h_{d+1}(k)\le\binom{d+3}{2}\).

To see that this bounds the core itself, put
\(Y=\operatorname{core}_P(X_d)\). Every nonzero \(P\)-module
has invariants. Take first the kernel of the central generator
minus one, nonzero by square-zero nilpotence, then take successive
kernels for the two commuting generators of the quotient.
Consequently \(Y\) embeds in \(I=(kP)^{\oplus\dim Y^P}\) by
extending an isomorphism on invariants into this injective
module. Any nonzero kernel would meet \(Y^P\). For \(Z=I/Y\),
the long exact sequence gives \(\dim Z^P=h_1(Y)=h_1(X_d)\).
The same embedding argument gives \(\dim Z\le8\dim Z^P\).
If \(I\) had more than \(\dim Z\) free generators, some
nonzero scalar combination would map to zero in \(Z\), giving
a copy of \(kP\) in \(Y\) that splits by injectivity.
This contradicts the definition of \(Y\). Thus
\(\dim Y\le8\dim Z\). Finally \(X_d\) splits off the induction
of its restriction to \(P\). A section of \(g\otimes v\mapsto gv\)
is \(v\mapsto\sum_{gP}g\otimes g^{-1}v\), since the index is
odd. Induction preserves projectives by freeness. Krull--Schmidt
therefore gives the asserted bound.

To turn this argument into an algorithm, decompose the regular
\(k\Gamma\)-module once into indecomposable projectives by
exhaustive search in constant dimension. Every indecomposable
projective occurs there by splitting a free surjection.
Tensoring a projective with \(W\) again gives a projective
by the regular tensor identity. Precompute the resulting
multiplicity matrix. Start with \(X_0=k\) and retain at each
step only the core matrices and binary multiplicities of the
fixed projective types. Tensor the core with \(W\), then remove
a projective type \(E\) whenever the new module \(X\) admits maps
\(E\to X\to E\) with invertible composite. It suffices to test
pairs of elements of linear bases of the two equivariant Hom
spaces. Indeed every endomorphism of \(E\) is either invertible
or nilpotent by the stable kernel and image decomposition.
The nonunits are closed under addition, since an invertible
sum of two would after normalization express one as a sum
of two nonunits, impossible for one minus a nilpotent.
Thus a splitting forces some basis pair to work. Keep the
kernel of the second map as complement. Repetition leaves
exactly the core. All matrix sizes and numbers of removals
per step are polynomial by the bound just proved, and all
multiplicities have \(O(1+d)\) bits. Add the fixed dimensions
of the projective types with these multiplicities to that of
the final core, computed by elimination. This proves the claim.
\end{proof}

\subsection{Uniformity as the precision increases}\label{movingproof15}
Work over an algebraic closure \(\Bbbk\) of \(\F_p\), which does
not affect the ranks of linear maps or the invariant dimensions
of finite group schemes. Set \(G=\SL_{n,\Bbbk}\),
\(W=\Bbbk^n\), \(M_s=W^{\otimes s}\), \(l=n-1\) and
\(\nu=n(n-1)/2\), so \(m=2\nu+l\).
Write \(G[q]\) for the kernel of entrywise \(q\)-th powering,
where \(q\) is a power of \(p\), allowing \(q=1\).

We recall the representation-theoretic inputs to specify the
scope of the argument. We use the standard highest weight
theory and good filtration theorem for reductive groups
\cite[Parts I and II, especially II.2 and II.4]{jant15}.
For a partition \(\lambda\) of \(s\) with at most \(n\) parts
we append zeros to length \(n\) and denote by
\(\nabla(\lambda)\) the induced polynomial module, restricted
to \(G\). Its formal character is the Schur polynomial.
Its dual is a Weyl module with highest weight
\(-w_0\lambda\), where \(w_0\) reverses the coordinates.
Weights on the special linear torus are understood modulo
a common shift. The natural module is induced and the tensor
product of modules with good filtrations has a good filtration.
Thus \(M_s\) has a filtration with sections \(\nabla(\lambda)\)
of the same multiplicities \(f_\lambda\) as in characteristic
zero. Indeed one may compare \(\GL_n\)-characters before
restriction. The polynomial character identities and dimension
formula \cite[Chapter I]{mac13} give, with \(x_i=\lambda_i+n-i\),
\[
 D_\lambda=\dim\nabla(\lambda)
 =\prod_{i<j}\frac{x_i-x_j}{j-i},\qquad
 f_\lambda=\frac{s!\prod_{i<j}(x_i-x_j)}{\prod_i x_i!}.
\]
For the latter identity multiply the character of \(M_s\) by the
alternant of \((n-1,\ldots,0)\), then extract the monomial of
exponents \(x_i\). The result is the determinant of reciprocal
factorials times \(s!\), with negative factorial arguments
contributing zero. Multiplying each row \(i\) by \(x_i!\)
leaves a determinant of monic falling factorials of descending
degrees, giving the numerator above.

\begin{lemma}[Values determining a pairing]\label{pbw15}
Put \(w_\lambda=\lambda_1-\lambda_n\).
For arbitrary partitions of possibly different degrees,
the dimension
\[
 d_q(\lambda,\mu)
 =\dim\big(\nabla(\lambda)\otimes\nabla(\mu)\big)^{G[q]}
\]
is zero unless \(\lambda+w_0\mu\) is divisible by \(q\) in the
weight lattice of \(G\). It is bounded above by
\[
 (1+\lfloor n^2w_\lambda/q\rfloor)^{\nu}
 (1+\lfloor n^2w_\mu/q\rfloor)^{\nu}.
\]
If \(\max(w_\lambda,w_\mu)<q/(2n^2)\), it is exactly
\(\mathbf1_{\lambda+w_0\mu=0}\) in the same weight lattice.
\end{lemma}
\begin{proof}
The invariants are pairings of the two dual Weyl modules.
Use a highest vector of weight \(-w_0\lambda\) in the first
and a lowest vector of weight \(-\mu\) in the second.
Ordered products of negative root divided powers on the first,
and of positive ones on the second, span these modules.
This is the divided-power triangular decomposition for a
highest weight Weyl module. Equivalently the products are the
coefficient vectors obtained by acting on the chosen vector
by an ordered product of root subgroups, one parameter per
root. These vectors span by the dense triangular cell and
generation by the extremal vector.

We explain why only products with \emph{all} exponents multiples
of \(q\) are needed to record a pairing. Denote the lower
unitriangular group by \(U_-\) and its intersection with \(G[q]\)
by \(U_-[q]\). Distributions at the identity are finite linear
combinations of coefficient extractions in the root parameters.
Multiplication is dual to group multiplication. In these
coordinates \(U_-[q]\) is cut out by the \(q\)-th powers
of the parameters, since the ordered product and its inverse
coordinate change are polynomial over \(\F_p\). The span of
products \(AB\), with \(A\) a distribution on \(U_-[q]\)
of augmentation zero (vanishing on constants) and \(B\) any
distribution on \(U_-\), contains every coefficient extraction
whose multi-index has a component not divisible by \(q\).
Indeed in the pairing with polynomials the annihilator of
these products consists of functions invariant under left
translation by \(U_-[q]\): all nonconstant coefficients of the
translating variable vanish as polynomials in the second
variable. At any point \(y\), the translate \(U_-[q]y\)
is the fibre of \(q\)-th powering through \(y\).
In root coordinates \(t\) this fibre is cut out by
\((t_j-t_j(y))^q\). Invariance means that the polynomial on
every such fibre is constant. Applying this to one coordinate
at a time shows that it lies in the polynomial ring in the
\(t_j^q\). Indeed the coefficients of powers \(1,\ldots,q-1\)
in an increment in any one variable must vanish, and for an
exponent \(aq+r\) with \(0<r<q\) the coefficient of the
increment of order \(r\) is one times the remaining monomial
in that variable. No other exponent contributes that same
monomial. The converse follows from the fibre description.
Duality here can be taken separately at each weighted degree,
giving each root coordinate the height of its root. The spaces
are then finite dimensional and group multiplication respects
this grading by diagonal conjugation. This proves the assertion
about the span, with homogeneous \(A\) and \(B\). The argument
for the upper unitriangular group is identical.

The height of a weight below the highest weight is the sum
of simple-root coefficients of the difference. Use height
above the lowest weight on the second module. Moving a
positive-degree \(A\) as above to the other argument by
invariance replaces it by the distribution induced by
inversion. This is still homogeneous of that positive degree.
It moves the second vector towards its lowest weight, while
removing \(A\) on the first side lowers the first height by
the same amount. The analogous reduction applies from the
other side. Induction on the sum of heights proves that the
pairing is determined by its values on the two lists with
all exponents divisible by \(q\).

Every weight coordinate of the dual polynomial module lies
between \(-\lambda_1\) and \(-\lambda_n\), by the weights of
the Schur character or the convex hull of the Weyl orbit.
Its height from either extreme is at most \(n^2w_\lambda\)
by summing the successive partial sums of coordinate
differences. This bounds the number of products on each list
as asserted. On those products the torus kernel sees just the
two original extremal weights. A pairing requires their sum
to vanish modulo \(q\), which is equivalent to the stated
condition. This uses characters of the diagonalizable group
scheme, also when \(p\mid n\). If both widths are below
\(q/(2n^2)\), each list has just one item and the successive
coordinate differences in the congruence have absolute value
less than \(q\), forcing equality in the weight lattice.
In that case there is a nonzero pairing coming from the
canonical map of a Weyl module to the induced module of the
same highest weight. This proves the last assertion.
\end{proof}

\begin{lemma}[An estimate for tableau multiplicities]\label{gauss15}
For \(s\ge1\) one has
\[
 \frac{f_\lambda}{n^s}
 \le C_n s^{-m/2}D_\lambda\exp(-c_n w_\lambda^2/s)
 \le C'_n s^{-(\nu+l)/2}\exp(-c'_n w_\lambda^2/s).
\]
If \(w_\lambda\le A\sqrt s\) for a fixed \(A>0\), the first
bound has a reverse bound \(f_\lambda/n^s\ge c_{n,A}s^{-m/2}D_\lambda\).
\end{lemma}
\begin{proof}
Set \(s'=s+\nu\). The ratio \(f_\lambda/(D_\lambda n^s)\)
is the multinomial probability of \(x\) in \(s'\) independent
uniform trials with \(n\) outcomes, multiplied by
\(n^{\nu}\prod_{i<j}(j-i)s!/s'!\asymp_n s^{-\nu}\).
If all \(x_i\ge s'/(2n)\), Stirling's inequalities bound
the probability above and below by constants times
\[
 (s')^{-l/2}\exp\left(-s'\sum_i y_i\log(ny_i)\right),
 \qquad y_i=x_i/s'.
\]
The sum is comparable to \(\sum_i(y_i-1/n)^2\) by Taylor's
formula on this compact interval and cancellation of the linear
terms. The squared deviation in the numerator is comparable
to \((w_\lambda+n-1)^2\), using the range of the \(x_i\).
Otherwise the entropy sum has positive minimum on the closed
exceptional part of the simplex, and the multinomial probability
is at most its exponential factor by the multinomial theorem
with probabilities \(y_i\). Reducing the exponent constant
absorbs any polynomial cost. In the range for the lower bound
only finitely many small \(s\) can be exceptional and their
ratios are positive. Finally \(D_\lambda\ll_n (1+w_\lambda)^{\nu}\),
which gives the second upper bound by reducing the exponent
constant again.
\end{proof}

\begin{proof}[First bound of Theorem~\ref{moving15}]
Write \(q=q_\Phi\). The case \(d=1\) follows directly since a
single letter is moved with unit coefficient. For \(d\ge2\) put
\(s=\lfloor d/2\rfloor,\ t=d-s\). The group of Lemma~\ref{volume14}
contains \(G[q]\). Taking invariants is left exact, so the two
filtrations of \(M_s,M_t\) give
\[
 B_h(\Phi)-B_\infty\le
 \sum_{\lambda\vdash s,\ \mu\vdash t}
 f_\lambda f_\mu
 \left(d_q(\lambda,\mu)-\mathbf1_{\lambda+w_0\mu=0}\right).
\]
Only partitions of length at most \(n\) occur. The subtracted
sum is exactly the characteristic-zero kernel dimension by
complete reducibility and duality for the two tensor powers,
since both stacks there test \(\SL_n\)-invariance.
Lemma~\ref{pbw15} removes all pairs with both widths small.
For each remaining pair the two estimates of the preceding
lemmas, divided by \(n^d\), give the bound
\[
 C_n d^{-(\nu+l)}
 (1+\sqrt d/q)^{2\nu}
 \exp\big(-c_n(q^2+w_\lambda^2+w_\mu^2)/d\big).
\]
Indeed the factors involving the widths divided by \(\sqrt d\)
are absorbed by half of the Gaussian decay, and at least one
width is at least \(q/(2n^2)\).

The \(l\) adjacent differences determine a partition of given
size. Their sum is its width. For each first list, the second
list has all its entries prescribed modulo \(q\) by the weight
congruence. Summing the Gaussian for each first coordinate
costs \(O_n(\sqrt d)\), and for the second in a prescribed
residue it costs \(O_n(1+\sqrt d/q)\), by comparison with an
integral. Consequently the normalized sum is at most
\[
 C_n d^{-m/2}(1+\sqrt d/q)^m\exp(-c_n q^2/d).
\]
Writing the prefactor as \(q^{-m}(1+q/\sqrt d)^m\) and absorbing
the polynomial proves the first bound.
\end{proof}

\begin{lemma}[A regular summand at quadratic degree]\label{mix15}
Let \(H\) be the finite scheme of Lemma~\ref{volume14} after
extension of scalars. Write \(z=z_h\), and \(\mathcal R_j\) for
the central part of degree \(j\bmod z\) of \(\Bbbk[H]\) as in
Lemma~\ref{reg14}. There is an integer \(L\asymp_n P^2\)
for which \(M_L|_H\) has a direct summand consisting of copies
of \(\mathcal R_L\) occupying at least \(c_n P^{-l}\) of its
dimension.
\end{lemma}
\begin{proof}
We use the Steinberg module
\(\mathrm{St}_h=\nabla((P-1)(n-1,n-2,\ldots,0))|_G\),
of dimension \(P^{\nu}\) by the dimension formula.
We use its simplicity, tensor product formula and projectivity
over \(G[P]\) from \cite[II.3 and Proposition II.10.2]{jant15}.
We explain also the projectivity required for the addition case.
Here \(H\) is the extension of the constant group
\(\Gamma=\SL_n(\F_p)\) by \(G[P/p]\), with the indicated
constant matrices providing a section. We use
\[
 \mathrm{St}_h\simeq\mathrm{St}_{h-1}
       \otimes\mathrm{St}_1^{(h-1)},\qquad \mathrm{St}_0=\Bbbk,
\]
where the superscript denotes Frobenius twist.
The last factor is inflated from the projective Steinberg
module of \(\Gamma\).

For completeness one can check the finite-group projectivity as
follows. Restrict \(\mathrm{St}_1\) to the first Frobenius kernel
of the lower unitriangular group. Its distribution algebra is
local with nilpotent augmentation ideal by the positive height
grading in Lemma~\ref{pbw15}. The distribution algebra of \(G[p]\)
is free over it, by the triangular cell at the identity with all
local parameters truncated at \(p\). Hence the restriction is
free, and is of rank one by dimension. The product of divided
powers of exponent \(p-1\) for all the lower roots, in a fixed
order, is the nonzero top extraction in the root coordinates.
It acts nontrivially by freeness. Its weight shift is the
difference between the lowest and highest weights, since the
sum of positive roots is twice the half-sum of positive roots.
It therefore acts nontrivially on a highest vector. The sum of
the elements of the lower unitriangular subgroup of \(\Gamma\)
acts on that vector by this same operator up to sign. Indeed
summing each root parameter over \(\F_p\) kills the constant
and all powers except positive multiples of \(p-1\), and a
larger total height is impossible. This norm being nonzero,
the map from the group algebra of that Sylow subgroup sending
one to the vector is injective. Every nonzero left ideal meets
the invariant line spanned by the norm, since a finite \(p\)-group
has nonzero invariants on any nonzero module in characteristic
\(p\) (induct on the group using a central element of order \(p\)).
Dimensions give freeness. Inducing back and splitting by coset
averaging with the prime-to-\(p\) index gives projectivity
over \(\Gamma\). Now
\(\operatorname{Hom}_H(\mathrm{St}_h,-)\) is obtained by first
applying \(\operatorname{Hom}_{G[P/p]}(\mathrm{St}_{h-1},-)\),
with the natural quotient action, then
\(\operatorname{Hom}_{\Gamma}(\mathrm{St}_1,-)\).
Both are exact. This covers \(h=1\) as well.
Projectives over \(H\) are injective, since the regular module
is both by Lemmas~\ref{volume14} and~\ref{reg14} and is a
projective generator by the perfect invariant pairing.
More explicitly the pairing identifies the dual of the regular
comodule, the free rank-one module for the dual Hopf algebra
up to inversion, with the regular comodule.

Choose \(s\asymp_n P^2\) at least \((P-1)\nu\) and congruent
to \((P-1)\nu\) modulo \(n\). Adding a common shift to the
partition for \(\mathrm{St}_h\) realizes it at degree \(s\)
without changing its restriction to \(G\). Lemma~\ref{gauss15}
gives at least \(c_n n^s P^{-m+\nu}\) occurrences as filtration
sections. All are direct summands together upon restriction to
\(H\). In fact at each such section projectivity splits the
quotient onto it, and the direct sum of sections so obtained
splits in the ambient module by injectivity. Their dimension
fraction is at least \(c_n P^{-l}\).

For the remaining block put \(b=(n^2+2n)P\). The degree-\(b\)
homogeneous part \(Y_b\) of the polynomial ring on the matrix
entries maps onto \(\mathcal R_0\) by restriction, by the
homogenization in Lemma~\ref{reg14}. For the right translation
action its formal character is the degree-\(b\) part of
\(\prod_i(1-X_i)^{-n}\). By the Cauchy identity it is the sum
of the characters of \(\nabla(\lambda)\) with multiplicities
\(D_\lambda\), for \(\lambda\vdash b\) of length at most \(n\).
This equality suffices in the group of composition factors.
Indeed the highest weights make the characters of distinct
simple polynomial modules linearly independent.

Take \(t\asymp_n P^2\) divisible by \(n\) and at least \(b\).
Pad these partitions by \((t-b)/n\) in every part. Their widths
are \(O_n(P)\), and padding changes neither the dimensions nor
the restrictions to \(H\). Thus in the group of composition
factors, with the order given by nonnegative simple
multiplicities, Lemma~\ref{gauss15} gives
\[
     [M_t|_H]\ \ge\ J[Y_b|_H]\ \ge\ J[\mathcal R_0],
 \qquad J=\lfloor c_n n^t P^{-m}\rfloor
       \gg_n n^t P^{-m}.
\]
Here one may choose \(t\) a fixed multiple of \(nP^2\)
large enough. The estimate in Lemma~\ref{gauss15} holds
uniformly with \(A=1\) once \(t\ge b^2\), and the lower
bound before rounding is then \(c_{n,1} n^t t^{-m/2}\);
enlarging the multiple if necessary makes this at least two
for every \(P\ge2\).

Tensoring with \(\mathrm{St}_h\) takes this last comparison
to a direct summand assertion. The tensor product with any
module is projective here by tensor-Hom adjunction and exactness
of tensoring over a field. Thus all short exact sequences split
after this operation. Applying it along composition series
shows that \(\mathrm{St}_h\otimes M_t\) contains at least \(J\)
copies of \(\mathrm{St}_h\otimes\mathcal R_0\) as summands.
By the regular tensor identity each such copy is a sum of
\(P^{\nu}\) copies of \(\mathcal R_s\). Since
\(a_h\asymp_n P^m\) for both schemes and \(z\le n\),
their total dimension fraction in
\(\mathrm{St}_h\otimes M_t\) is bounded below by a positive
constant depending only on \(n\). Taking \(L=s+t\) and using
\(t\equiv0\bmod z\) proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{moving15}]
For \(z_h\mid d\) use \(\lfloor d/L\rfloor\) disjoint blocks
of the lemma, with any remaining letters left unchanged.
Any term in the expanded direct sum that uses one regular
central summand is a sum of copies of \(\mathcal R_0\) by
the regular tensor identity. On these copies the two bounds
in Lemma~\ref{volume14} agree. On the complement we lose at
most its dimension fraction, bounded by
\[
  (1-c_nP^{-l})^{\lfloor d/L\rfloor}
    \le C_n\exp(-c'_n d/P^{l+2}).
\]
When \(z_h\nmid d\) both terms compared vanish by
Theorem~\ref{law14}. This gives the second assertion and
relative convergence, since the positive main term is
\(\gg_n P^{-m}\).

Let \(X_d\) denote the sampled valuation after the replacement
in the statement. Its positive tails are
\((B_h-B_\infty)/n^d\). If the central condition fails once
it fails for every larger \(h\), because \(z_h\mid z_{h+1}\).
Otherwise the limiting tails are comparable to \(p^{-mh}\)
at fixed \(n,p\). For \(y=e^\theta>1\) use
\[
 \mathbb E(y^{X_d})=1+(1-y^{-1})
    \sum_{h\ge1} y^h\,\Pr(X_d\ge h).
\]
The first bound gives a summable majorant when \(y<p^m\),
and positivity and convergence of each fixed tail imply
divergence when \(y\ge p^m\). At equality the first bound,
summed up to \(\log_p d\) and then with the Gaussian factor
on the remaining terms, gives \(O_{n,p}(\log(2d))\).
For the reverse inequality take
\(1\le h\le(\log_p d)/(2(n+1))\). The second bound is then
exponentially small in \(\sqrt d\). Also
\(B_\infty/n^d=O_n(d^{-m/2})\), since only a rectangular
partition contributes and the dimension of its induced
module is one, by Lemma~\ref{gauss15}. Both errors are
uniformly \(o(p^{-mh})\) in this range. Each term contributes
a positive constant at least for sufficiently large \(d\),
which proves the lower bound.
\end{proof}

\subsection{Multiplicity at the first degree}\label{edgeproof15}
\begin{proof}[Proof of Theorem~\ref{edge15}]
Take the space of reductions modulo \(p\) of integral \(x\)
with all \(D_{ij}x\equiv0\bmod P\). Its dimension is \(B_h\) by
Smith form. The equations split by content as in the proof of
Theorem~\ref{rankn}. In an unbalanced content with a primitive
solution that proof gives \(d=ns+PC\), \(s\ge P-1\), \(C>0\).
Here \(P(C-\beta)\equiv0\bmod n\), so \(C\ge \beta\). Equality holds and
\(s=P-1\). The possible contents are therefore
\[
 k_i=P-1+P c_i,\qquad c_i\ge0,\quad \sum_i c_i=\beta,
\]
except for the balanced composition if \(\beta=n\).

For every pair of letters with one count minimal and the other
larger, restrict to any slice in these letters. Inserting the
less frequent letter has Bier diagonal entries \(P-|A|\) by
Lemma~\ref{bier}. Only \(A=\varnothing\) has entry divisible
by \(P\). Thus modulo \(p\) the coefficients on this slice are
constant, since the corresponding source basis vector is the
sum of all words on the slice. These swaps suffice for all
rearrangements. Indeed for two occurrences of letters on the
same side of the partition into minimal and larger counts, use
a third occurrence from the opposite side. The transposition
of the first two marked occurrences is a product of three
swaps, each involving the third one. All counts are positive.
Hence the space in each such content has dimension at most
one. The word sum \(Z_k\) in the proof of Theorem~\ref{rankn}
attains it.

By the same theorem's balanced argument a contribution beyond
the integral kernel in a balanced content needs \(d/n\ge2P-1\).
This leaves only \(\beta=n\). Now write \(t=2P-1\), let all counts
be \(t\), and take a solution \(x\) as above. Modulo \(p\) the
only possibly nonzero positive divided images are at order
\(P\), since \(sD_{ij}^{(s)}x=D_{ij}^{(s-1)}D_{ij}x\) and
\(1\le s\le t\) for a nonzero image. Moreover each integral
\(D_{ij}^{(P)}x\) still solves all ordinary tests modulo \(P\).
Indeed the reverse test follows from the commutator calculation
in Lemma~\ref{central} on each slice. For any other test the
commutator with the divided operator is zero or
\(\pm D_{ij}^{(P-1)}D_{uv}\) for some off-diagonal pair
\((u,v)\), by commuting through the ordinary power and dividing
by \(P!\) over the fraction field. Thus by the unbalanced case,
over \(\F_p\),
\[
 D_{ij}^{(P)}\bar x=c_{ij}Z_{k+P(\mathbf e_i-\mathbf e_j)}.
\]
The kernel of this list of scalars is exactly the reduction
of the integral kernel by Lemma~\ref{balanced}.

We compare these scalars. Acting on a word sum by
\(D_{ij}^{(P)}\) multiplies the resulting sum by
\(\binom{k_i+P}{P}\) if \(k_j\ge P\), by counting preimages.
We use \(\binom{aP-1}{P}\equiv a-1\bmod p\), by extracting the
coefficient of \(X^P\) in \((1+X)^{P-1}(1+X^P)^{a-1}\).
First \(c_{ij}=c_{ji}\). Indeed on these letters write
\(U(S),L(T)\) for the upper and lower elementary matrices, with
\(i\) first. Extract \(S^PT^P\) on \(\bar x\) in the formal identity
\[
 U(S)L(T)=L(T/w)\operatorname{diag}(w,w^{-1})U(S/w),\qquad
 w=1+ST.
\]
On the right the upper orders strictly between zero and \(P\)
vanish. At upper order zero the diagonal acts trivially and
no positive lower order can give equal exponents. At upper
order \(P\) only lower order \(P\) and constant terms of the
powers of \(w\) contribute. The two opposite compositions
therefore agree. Each returns to the original content with
factor \(\binom{2P-1}{P}\equiv1\), giving the equality.

For distinct \(i,j,k'\), commuting the orders \(P\) for
\((i,j),(i,k')\) gives \(3c_{ij}=3c_{ik'}\), using
\(\binom{4P-1}P\). Thus all scalars coincide if \(p\ne3\).
For \(p=3\), disjoint pairs likewise have equal scalars by
\(\binom{3P-1}P\equiv2\). When \(n\ge5\), two intersecting
edges have a common disjoint edge. The case \(n=2\) has one
edge and \(n=3\) is excluded by \(\gcd(n,P)=1\).
For \(n=4\) there are three values, one per pair of disjoint
edges. They satisfy one more relation. Indeed write
\(U_{ij}(S)=1+S e_{ij}\) with \(e_{ij}\) a matrix unit.
Extracting \(S^PT^P\) on \(\bar x\) from
\[
 U_{ij}(S)U_{jk'}(T)
  =U_{jk'}(T)U_{ik'}(ST)U_{ij}(S)
\]
gives \(2c_{jk'}=c_{ij}+c_{ik'}\). On the right, again, the
inner orders strictly between zero and \(P\) vanish, and after
order \(P\) the destination \(j\) has count \(P-1\). This
bounds the exceptional dimension by two.

Finally the balanced word sum \(Z_k\) gives the common value
\(2\) modulo \(p\). For \(p=2\) this vanishes, so there is an
integral invariant \(y\equiv Z_k\bmod2\) by the kernel
description above. Then \((Z_k-y)/2\) solves the ordinary
tests modulo \(P\), as \(D_{ij} Z_k\) has coefficient \(2P\).
Its divided images have unit coefficient because
\[
 \binom{3P-1}{P}=2\prod_{s=1}^{P-1}\frac{2P+s}{s}
\]
has valuation one. Thus in every characteristic the balanced
contribution beyond the integral kernel is at least one.
Counting the weak compositions of \(\beta\) into \(n\) parts
gives the stated bounds.

We identify what is at stake in the exceptional case. Assume
\(n=4,\ p=3,\ \beta=4\). Let \(\Sigma\) be the symmetric group
on \(4t\) positions and let \(Y\) be the permutation module
on words of balanced content over \(\F_3\). Let \(S\) be the
reduction of the integral kernel there. Then \(S\) is the
Specht module of the rectangle \(\lambda=(t,t,t,t)\). Indeed
a word records the row containing each position in a row
tabloid. The alternating products of Lemma~\ref{balanced}
are column alternations of such tabloids and conversely every
column alternation belongs to that kernel.

Here
\[
          \dim H^1(\Sigma,S)=1.
\]
We use the published classification of Donkin and Geranios
\cite[Theorem 0.1, Proposition 0.2 and Theorem 12.30(iv)
in the linked preprint]{dg15}. Extending scalars to an
algebraic closure preserves these dimensions by the finite
cochain complex in each degree. In their notation use ambient
rank at least \(4t\). All four valuations of \(t+1\) and all
four highest base-three digit positions of \(t\) equal \(h\),
so the first pair is already non-James (the valuation must
exceed the next digit position for a James pair). For the exceptional
quadruple, the first two entries are \((3P-1)-P\) with both
free parameters zero and second-row digit one at position \(h\).
The third
is \(P-1+P\), and the fourth is \((P-1)+P\) with remainder
strictly less than \(P\). The one-row tail satisfies the
James condition vacuously. These are exactly the four tests in
that case of the classification.

The module \(Y\) is induced from the trivial module of the
stabilizer \(\Sigma_t^4\). Thus \(H^1(\Sigma,Y)=0\) by Shapiro's
lemma, since the stabilizer is generated by involutions.
The invariants of \(Y\) form the word-sum line, disjoint
from \(S\) by the order-\(P\) calculation. The invariant
sequence for \(0\to S\to Y\to Y/S\to0\) gives
\(\dim(Y/S)^\Sigma=2\).

Every balanced liftable reduction belongs to this last space
after passing to the quotient. Indeed all its positive divided
images are symmetric, so each permutation difference belongs
to \(S\) by Lemma~\ref{balanced}. Conversely, if \(\bar x+S\)
is fixed by \(\Sigma\), then \(D_{ij}\bar x\) is a scalar
multiple of the corresponding word sum. Applying
\(D_{ij}^{(P-1)}\) kills this image by
\(D_{ij}^{(P-1)}D_{ij}=P D_{ij}^{(P)}\), while on the word sum
it has coefficient \(\binom{3P-1}{P-1}\equiv1\bmod3\).
Hence \(D_{ij}\bar x=0\). At \(h=1\) this suffices for
liftability, giving \(\epsilon=1\). For \(h>1\), the condition
\(\epsilon=1\) is equivalent to the existence of a lift
modulo \(3^h\) solving all derivative equations for a class
mapping to a generator of \(H^1(\Sigma,S)\). The cohomology
calculation by itself gives no such lift.
\end{proof}

\subsection{Approximating both tails up to quadratic scale}\label{quadproof16}
We continue over \(\Bbbk\) with \(G,W,M_j,l,\nu\) as in
Section~\ref{movingproof15}, and \(H\) the order-\(a_h\) group
scheme used in Lemma~\ref{volume14}. Specifically \(l=n-1\),
\(\nu=n(n-1)/2\), \(m=2\nu+l\), and \(M_j=W^{\otimes j}\).
Use the normal chain
\[
 H_0=1,\qquad H_i=G[p^i]\ (1\le i<h),\qquad H_h=H.
\]
For \(\mathcal D\) the last term is \(G[P]\), and for
\(\mathcal U\) the last quotient is the constant group
\(\SL_n(\F_p)\). In either case the quotient at step \(i\) is
identified by the \(p^{i-1}\)-power map with \(G[p]\) or with
this constant group. For the two successive kernels this
follows also from the truncated coordinate rings in
Section~\ref{lawproof14}. On the identity component the \(m\)
independent parameters pull back to their \(p^{i-1}\)-th powers,
and the larger ring is free over the image by the monomial basis.
For the constant quotient use the components in that section.

A filtration below is a finite increasing sequence of submodules
from zero to the whole module. Its successive quotients are
called its sections. When measuring the fraction provided by
a list of sections, we sum their dimensions with multiplicities
and divide by the whole dimension. This convention uses ordinary
integer dimensions, also when some of them vanish in the coefficient
field.

We use the standard tilting module theorem for rational
\(G\)-modules \cite[II.E, especially II.E.6]{jant15}. A tilting module admits
both a good filtration and one by Weyl modules. Such modules
are closed under direct summands and tensor products. Each
dominant weight \(\eta\) labels a unique indecomposable tilting
module \(T(\eta)\) with highest weight \(\eta\), of multiplicity
one, and all its weights are at most \(\eta\) in the root order.
Here \(\xi\le\eta\) means that \(\eta-\xi\) is a sum of simple
roots with nonnegative integral coefficients. Write
\(\operatorname{ht}\) for the sum of these coefficients.

\begin{lemma}[A single Frobenius layer]\label{layer16}
For \(1\le i\le h\) there is \(s_i\asymp_n p^{2i}\)
such that \(M_{s_i}\) admits a filtration by rational
\(G\)-modules with a fraction at least \(c_n\) of sections
of the form
\[
                L\otimes T^{(i-1)},
\]
where \(L,T\) are rational \(G\)-modules and \(T\) is projective
on both \(G[p]\) and \(\SL_n(\F_p)\). If \(X\) is any rational
\(G\)-module projective on \(H_{i-1}\), then its tensor product
with each such section is projective on \(H_i\).
\end{lemma}
\begin{proof}
We first construct a collection \(\mathcal A\) of simple
modules of one polynomial degree \(b\asymp_n p\). We require
two properties. In the space \(Y_b\) of homogeneous polynomials
on the \(n^2\) matrix entries with right translation as in
Lemma~\ref{mix15}, composition factors in \(\mathcal A\)
must have total dimension \(\gg_n p^m\). Second, for some
\(K\ll_n1\), any tensor product of \(K\) members of
\(\mathcal A\) must have a rational direct summand of fraction
\(\gg_n1\) projective on the two groups in the statement.

For bounded primes, say \(p\le 4n\), use just
\(\mathrm{St}_1\), with \(K=1\), \(b=(p-1)\nu\).
The Cauchy character formula of Lemma~\ref{mix15} gives
at least \(p^\nu\) occurrences in \(Y_b\) from the partition
\((p-1)(n-1,\ldots,0)\). Thus their dimension is at least
\(p^{2\nu}\gg_n p^m\), and projectivity follows from
Lemma~\ref{mix15}.

For \(p>4n\), take \(b=\lfloor p/2\rfloor\) and use the modules
\(\nabla(\lambda)\) for partitions of \(b\) with adjacent
differences at least \(\delta_n p\), for a fixed sufficiently
small \(\delta_n>0\). It suffices here and below to take
\(p\) sufficiently large depending only on \(n\), since we
can use the preceding construction for the finitely many
remaining primes. There are \(\gg_n p^l\) such partitions.
Indeed take the first \(l\) coordinates of \(\lambda/b\)
in a small box about those of the decreasing positive vector
proportional to \((n,n-1,\ldots,1)\) with sum one. The last
coordinate is forced, and all the gaps stay bounded below.
Each module has dimension \(\asymp_n p^\nu\) by the dimension
formula. It is simple and tilting, since
\(\lambda_1-\lambda_n+n-1<p\) places the weight in the lowest
alcove by the linkage principle \cite[II.6]{jant15}.
In particular the Weyl and induced modules coincide. The Cauchy
character formula gives total dimension at least
\(\sum_{\lambda}D_\lambda^2\gg_n p^{2\nu+l}\) as required.

Fix \(K\) with \(K\delta_n\ge 4\), and put \(\Lambda\)
equal to the sum of the highest weights of the \(K\) factors.
We claim that a fixed positive fraction of the tensor dimension
is carried by weights \(\xi\) with
\(\operatorname{ht}(\Lambda-\xi)\le p\). Indeed for a single
factor and heights below \(\delta_n p\), the multiplicities
at \(\lambda-\beta\) are exactly the coefficients of
\(e^{-\beta}\) in
\[
                  \prod_{\gamma>0}(1-e^{-\gamma})^{-1},
\]
the product over positive roots in formal characters.
In the Weyl character formula the nonidentity terms of the
numerator start above this range. To see it, set
\(\rho=(n-1,n-2,\ldots,0)\). In the difference between
\(\lambda+\rho\) and a nontrivial permutation of it, every
partial sum is nonnegative and at least one is greater than
\(\delta_n p\) because of the gaps. These partial sums are the
simple root coefficients. Choosing the exponent of every
positive root between zero and
\(\lfloor p/(2Kn\nu)\rfloor\) therefore accounts for
\(\gg_n p^\nu\) dimensions at heights at most \(p/(2K)\).
Multiplying the counts proves the claim.

Decompose the tilting tensor product into indecomposables.
Every summand \(T(\eta)\) meeting these weight spaces has
\(\xi\le\eta\le\Lambda\), so that
\(\operatorname{ht}(\Lambda-\eta)\le p\).
Each adjacent difference can drop by at most two per simple
root subtracted, hence each is at least \(4p-2p\).
In particular \(\eta-(p-1)\rho\) is dominant. Then
\[
        T(\eta)\quad\text{is a summand of}\quad
        \mathrm{St}_1\otimes T(\eta-(p-1)\rho),
\]
by the highest weight line of this tilting product.
It is projective on both groups, by Lemma~\ref{mix15}
and tensor-Hom adjunction. Taking all these summands proves
the second property. This argument only uses dimensions near
the highest weights of simple modules in the lowest alcove.
It needs no estimates on individual tilting characters elsewhere.

We now carry the two properties to layer \(i\).
Let \(q=p^{i-1}\), \(e=q-1+qb\). Multiplication gives a rational
\(G\)-injection
\[
          Y_{q-1}\otimes Y_b^{(i-1)}
               \ \hookrightarrow\ Y_e .
\]
On monomial bases it adds the first exponent vector to \(q\)
times the second. The former is recovered by taking residues
coordinatewise. We use the linear map sending each monomial
basis element of the twisted factor to its \(q\)-th power.
Equivariance follows from the power map on matrix entries.
Every simple composition factor \(L_0\) of \(Y_{q-1}\) has highest
weight represented by a partition of \(q-1\), so all adjacent
differences are less than \(q\). Thus for \(A\in\mathcal A\)
the module \(L_0\otimes A^{(i-1)}\) is simple by the Steinberg
tensor product theorem \cite[II.3]{jant15}. This includes
\(q=1\), when \(L_0\) is trivial. Tensoring composition series
and refining shows that these factors in \(Y_e\) have total
dimension
\[
        \gg_n p^m\dim Y_{q-1}
     =  p^m\binom{q-1+m}{m}
     \gg_n (pq)^m .
\]
Simplicity ensures that these factors survive any change of
composition series.

Take \(s\equiv e\bmod n\) of size comparable with \((pq)^2\),
large enough that \(s\ge e^2\). Pad the partitions of \(e\)
by a common shift of \((s-e)/n\). Their dimensions are unchanged
and their widths are at most \(\sqrt s\). Comparing good
filtration multiplicities of \(M_s\) with the Cauchy character
of \(Y_e\) as in Lemma~\ref{mix15}, using Lemma~\ref{gauss15},
gives in the order on composition factors
\[
        [M_s]\ \ge\ J_i[Y_e],\qquad
        J_i\gg_n n^s(pq)^{-m}.
\]
Enlarge the fixed multiple in \(s\) so that the lower bound
\(c_{n,1} n^s s^{-m/2}\) before rounding is at least two.
Thus a fraction \(\gg_n1\) of the composition series by
dimension has the required simple form.

Filter \(M_{s_i}\) with \(s_i=Ks\) using the product of these
\(K\) composition series. A fraction \(\gg_n1\) has that form
in every factor, since \(K\) depends at most on \(n\) and
dimensions multiply. Collect all the \(L_0\)'s in a product
\(L\) and refine the other product by its rational direct sum
from the second property, twisted \(i-1\) times. This gives
the asserted filtration, with \(T\) the projective part before
twisting.

Finally \(X\otimes L\) is projective on \(H_{i-1}\) by
tensor-Hom adjunction. The functor on \(H_i\)-modules \(Y\)
given by \(\operatorname{Hom}_{H_{i-1}}(X\otimes L,Y)\)
is exact, with a natural \(H_i/H_{i-1}\)-action by conjugation.
Taking homomorphisms into this space from the projective module \(T\)
of the quotient is exact by construction. The composite is
\(\operatorname{Hom}_{H_i}(X\otimes L\otimes
T^{(i-1)},Y)\) by inflation and adjunction.
This proves projectivity at the next step.
\end{proof}

\begin{lemma}[A regular part at all layers]\label{layers16}
With \(\mathcal R_j\) as in Lemma~\ref{mix15}, there exists an
integer \(L_*\asymp_n P^2\) such that \(M_{L_*}|_H\) contains
a direct sum of copies of \(\mathcal R_{L_*}\) of dimension
at least \(c_n n^{L_*}\).
\end{lemma}
\begin{proof}
At stage \(i\) take
\(b_i=\lceil A_n(h-i+1)\rceil\) copies of \(M_{s_i}\).
Choose \(A_n\ge1\) so large that
\(\sum_{j\ge1}\exp(-c_n A_n j)\le1/2\), where \(0<c_n\le1\)
is the lower-bound constant of Lemma~\ref{layer16}.
Use the tensor product filtration obtained by first filtering
one factor, then filtering each of the resulting sections
using the next factor, and so on. Each section at the end is
a tensor product of rational modules, with no claim
that this product is itself simple. All intermediate submodules
are \(G\)-stable by construction.

Weight each section of a single filtration by its fraction of the
dimension. The fractions of the tensor product sections form the
product probability measure, since the dimensions multiply.
At stage \(i\) the probability that no factor has the form of
Lemma~\ref{layer16} is at most
\[
 (1-c_n)^{b_i}\le\exp(-c_n A_n(h-i+1)).
\]
By the union bound at least half the full dimension occurs in
sections having one such factor at every stage. Each of these
sections is projective on \(H\). To see this, order one selected
factor per stage from \(1\) through \(h\) and apply the last
assertion of Lemma~\ref{layer16} successively, starting with
the trivial representation of \(H_0\). Tensoring with the
remaining factors preserves projectivity. Upon restricting the
whole filtration to \(H\), these sections split simultaneously
as a direct summand. Indeed each projective quotient lifts to a
submodule disjoint from all earlier stages of the filtration,
and the direct sum of the lifts is injective as in
Lemma~\ref{mix15}. We have therefore obtained a projective
summand \(X\) of fraction at least \(1/2\) in degree
\[
 D_*=\sum_{i=1}^h b_i s_i\asymp_n P^2,
 \qquad
 \sum_{i=1}^h (h-i+1)p^{2i}
 \le P^2\sum_{j\ge0}(j+1)4^{-j}.
\]

Use the comparison from the last part of Lemma~\ref{mix15}
with \(t\asymp_n P^2\) divisible by \(n\). It gives
\([M_t|_H]\ge J[\mathcal R_0]\) with
\(J\gg_n n^t P^{-m}\). Tensoring with \(X\) turns this
composition-factor inequality into a split inclusion by
projectivity, just as for the Steinberg module there. The
central degree of \(X\) is \(D_*\). Hence each
\(X\otimes\mathcal R_0\) gives \(\dim X\) copies of
\(\mathcal R_{D_*}\) by Lemma~\ref{reg14}. They occupy a
fraction at least
\[
           \frac{\dim X}{n^{D_*}}\frac{J}{n^t}\frac{a_h}{z_h}
           \gg_n 1
\]
of the dimension in degree \(L_*=D_*+t\), since
\(a_h\asymp_n P^m\), \(z_h\le n\) and \(z_h\mid t\).
\end{proof}

\begin{lemma}[An auxiliary module on the remaining letters]\label{smooth16}
For every finite-dimensional \(H\)-module \(X\) and \(D\ge2\),
\[
 \dim(X\otimes M_D)^H
 \le C_n \dim X\, n^D D^{-m/2}(1+\sqrt D/P)^m .
\]
For \(X=\Bbbk\), subtracting the dimension of the rational
kernel from the left side permits a further factor
\(\exp(-c_n P^2/D)\) on the right.
\end{lemma}
\begin{proof}
Put \(s=\lfloor D/2\rfloor\), \(t=D-s\). As in the proof
of Theorem~\ref{moving15}, use the two induced filtrations.
For \(\lambda\vdash s,\ \mu\vdash t\) bound the contribution
per pair of sections by the dimension of the space of
\(H\)-maps
\[
       f:\nabla(\lambda)^\vee\otimes\nabla(\mu)^\vee\to X.
\]
We give a bound that uses the constant subgroup as well as the
infinitesimal kernel in the case of \(\mathcal U\).
Put \(q=q_\Phi\) and let \(r=P\) for \(\mathcal D\),
\(r=q(p-1)\) for \(\mathcal U\). The intersection of \(H\)
with the diagonal torus is its \(r\)-torsion subgroup scheme.
Indeed in the second case taking \(q\)-th powers must give
entries in \(\F_p^\times\). Thus \(r\ge P/2\).
For a weight \(\chi\) write \(X_\chi\) for the weight space on
this subgroup, with index read modulo \(r\) in the weight lattice.

Choose highest and lowest vectors \(v,w\) in the respective
dual modules as in Lemma~\ref{pbw15}. Set
\(\chi_0=-w_0\lambda-\mu\). Let \(g(u)\) be an ordered product
of root subgroups, all negative roots followed by all positive
roots, one parameter \(u_a\) per root \(\gamma_a\).
Consider the vector polynomial
\[
                 F(u)=f(g(u)v\otimes g(u)w).
\]
It determines \(f\). In fact \(g(u)\) times the diagonal torus
fills a dense open cell, on which the extra right torus simply
acts by the character \(\chi_0\). The orbit of
\(([v],[w])\) is parametrized by pairs of opposite flags
via the equivariant maps sending flags to these extremal
lines. Such flag pairs are dense among all pairs. Explicitly
opposition means that each initial subspace in the first flag
is complementary to the subspace of complementary dimension
in the second. This is open and the simultaneous adapted basis,
rescaled to determinant one, gives transitivity there.
Consequently a map vanishing on the diagonal orbit vanishes
on all pairs of translates, which span by extremal generation.

Put \(W_0=w_\lambda+w_\mu\). The total degree of \(F\) is
at most \(2\nu W_0\). Each root parameter can raise one
weight coordinate only by the width in its factor, since
every weight lies in the convex hull of the permutations of
the highest weight. The product in the two factors adds these
bounds. The coefficient of \(u^b\), for a vector of nonnegative
exponents \(b=(b_a)\), must belong to
\(X_{\chi_0+\sum_a b_a\gamma_a}\), by conjugating \(g(u)\)
with the torus subgroup scheme.

Suppose \(F\ne0\), and let \(j\) be its least total degree.
Every exponent in its initial homogeneous part is a multiple
of \(q\). To prove this, introduce variables \(y_a\) with
\(y_a^q=0\), so that \(g(y)\in G[q]\). Near the identity
factor
\[
              g(y)g(u)=g(u')\,t',\qquad
              u'=u+y+\text{terms of degree at least two},
\]
with \(t'\) diagonal and constant term one. This is the
triangular cell in formal coordinates, with the displayed
linear term obtained from the root tangent vectors. Equivariance
gives \(\chi_0(t')F(u')=g(y)F(u)\) in these series. This
argument uses only the action of \(H\) on \(X\). At total
degree \(j\), the initial part is therefore invariant under
\(u\mapsto u+y\). For one variable a nonmultiple of \(q\)
has a nonzero base-\(p\) digit at some position \(a\) with
\(p^a<q\). Its binomial coefficient of order \(p^a\) is
nonzero modulo \(p\), by expanding via the base-\(p\) digits.
Distinct monomials contributing at this order in that
variable cannot cancel. Applying this to every variable proves
the assertion, which is vacuous for \(q=1\).

In the addition case we also have \(pj\le2\nu W_0\).
For every \(a\in\F_p^{2\nu}\), the element \(g(a)\) belongs
to the constant group in \(H\). Factoring
\(g(a)^{-1}g(a+u)\) in the triangular cell at the identity
and using equivariance gives order at least \(j\) at \(a\).
Use the full-grid case of the multiplicity bound of
\cite{dkss16}. For clarity, a nonzero scalar component of
\(F\) has a unique expansion
\[
       \sum_b R_b(u)\prod_a(u_a^p-u_a)^{b_a},
       \qquad \deg_{u_a}R_b<p\quad\text{for all }a.
\]
These products times the reduced monomials form a basis
triangular in total degree with distinct leading monomials.
For the least \(|b|=\sum_a b_a\) with nonzero \(R_b\), some
grid point has \(R_b\ne0\) by univariate interpolation in
succession. At that point the terms of this least order have
distinct initial monomials, so the order equals \(|b|\).
Thus \(|b|\ge j\) and the total degree is at least \(pj\).

Combining the initial term and degree tests in both cases,
the coefficients indexed by \(b=q\alpha\) with
\(P|\alpha|\le2\nu W_0\) determine the map. Indeed the
difference of two maps with equal such coefficients cannot
have a nonzero initial part. We obtain the bound
\[
 \dim\operatorname{Hom}_H
   (\nabla(\lambda)^\vee\otimes\nabla(\mu)^\vee,X)
 \le \sum_{P|\alpha|\le 2\nu W_0}
          \dim X_{\chi_0+q\sum_a\alpha_a\gamma_a}.
\]
For \(X=\Bbbk\) and \(W_0<P/(4\nu)\), only the constant term
is possible. It requires \(\chi_0=0\) in the weight lattice,
since the adjacent differences have absolute value at most
\(W_0<r\) and must be divisible by \(r\). Hence these pairs
give no positive contribution after the subtraction in the
proof of Theorem~\ref{moving15}.

For each index \(\alpha\), Lemma~\ref{gauss15} bounds
\(n^{-D} f_\lambda f_\mu\) on the indicated range by
\[
 C_n D^{-(\nu+l)}
   \exp\big(-c_n(w_\lambda^2+w_\mu^2+P^2|\alpha|^2)/D\big).
\]
For the subtracted estimate retain also
\(\exp(-c'_nP^2/D)\), since \(W_0\ge P/(4\nu)\) there.
For each fixed weight residue of \(X\) and each \(\lambda\),
all adjacent differences of \(\mu\) are prescribed modulo
\(r\) by the weight condition. Sum the first \(l\) differences
at cost \(O_n(D^{l/2})\) and the second \(l\) at cost
\(O_n((1+\sqrt D/P)^l)\), since \(r\ge P/2\).
Summing over the \(2\nu\) nonnegative coordinates of
\(\alpha\) costs \(O_n((1+\sqrt D/P)^{2\nu})\), again by
Gaussian comparison. Finally sum the weight dimensions of
\(X\), which give \(\dim X\) by diagonalizability, including
when \(p\) divides \(r\). This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quad16}]
For the bound on the finite tail the degree-one case follows
as in Theorem~\ref{moving15}. For \(d\ge2\), apply the subtracted
estimate in Lemma~\ref{smooth16} with \(D=d\) to the invariant
upper bound of Lemma~\ref{volume14}, absorbing
\((1+P/\sqrt d)^m\) into the exponential as before.

For the relative estimate only \(z_h\mid d\) needs proof by
Theorem~\ref{law14}.
Reserve \(D=\lfloor d/2\rfloor\) letters until the end.
In the remaining letters split off
\(\lfloor(d-D)/L_*\rfloor\) disjoint blocks of
Lemma~\ref{layers16} and expand their direct sums.
Every summand using at least one regular central part becomes
a sum of copies of \(\mathcal R_0\) after tensoring with the
reserved letters and all unused positions. This follows by
the regular tensor identity, since the final central degree is
zero. On these copies both bounds of Lemma~\ref{volume14}
agree with \(z_h/a_h\) times the dimension.

Write \(X\) for the sum of the other summands before adding the
reserved letters, including all unblocked positions of the
first \(d-D\) letters. By the dimension fraction of
Lemma~\ref{layers16},
\[
 \dim X/n^{d-D}
 \le(1-c_n)^{\lfloor(d-D)/L_*\rfloor}
 \le C_n\exp(-c'_n d/(P^2)).
\]
On \(X\otimes M_D\) both bounds of Lemma~\ref{volume14}
are between zero and the invariant dimension for
\(H\). By Lemma~\ref{smooth16} the latter
is at most \(C_n P^{-m}\dim X\,n^D\), as
\(D\ge2\) and \(D\gg P^2\). The proposed main term
on this summand is also bounded by this expression.
Combining the bounds proves the inequality. We have used only
the dimensions of the upper and lower spaces, both additive
on \(H\)-direct sums. No compatibility of the integral lifts
with a chosen decomposition over \(\Bbbk\) is needed.

At fixed \(n\), on the nonzero central classes the main term
is uniformly comparable to \(P^{-m}\). Indeed
\(\alpha_{\mathcal U}=\prod_{i=2}^n(1-p^{-i})\) lies between
\(\prod_{i=2}^n(1-2^{-i})>0\) and one, while \(1\le z_h\le n\).
Subtracting the infinite valuations removes
\(B_\infty/n^d=O_n(d^{-m/2})\) by Lemma~\ref{gauss15} as in
Theorem~\ref{moving15}. This is \(o(P^{-m})\) in the stated
range.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{critical16}]
Write \(J=\lfloor\frac12\log_p d\rfloor\). For \(1\le h\le J\)
multiply the estimate of Theorem~\ref{quad16} by \(P^m\)
and remove the rational kernel. It gives
\[
 P^m\Pr(X_d\ge h)
    = z_h/\alpha_\Phi+
 O_n\big(\exp(-c_n d/P^2)+(P/\sqrt d)^m\big).
\]
The errors sum to \(O_n(1)\), since
\(d/P^2\ge p^{2(J-h)}\). For \(h>J\) the first estimate of
Theorem~\ref{quad16} gives
\(P^m\Pr(X_d\ge h)\ll_n\exp(-c_n P^2/d)\),
whose sum is also bounded. Since \(z_h=z_\infty\) except
for \(O_n(1)\) values of \(h\) and \(\alpha_\Phi\asymp_n1\), the exponential moment identity
in Theorem~\ref{moving15} gives the claimed leading coefficient.

For \(s>m\) multiply the same bounds by \(p^{(s-m)h}\).
The geometric sum up to \(J\) and the Gaussian tail beyond
\(J\) are both \(O_{n,p,s}(p^{(s-m)J})\).
At \(h=J-A\), for a sufficiently large fixed integer \(A\),
the displayed error is at most half the main term and \(h\)
is positive for large \(d\). This single tail contributes
\(\gg_{n,p,s}p^{(s-m)J}\) to the moment. Finally
\(p^J\asymp_p\sqrt d\), as required.
\end{proof}

\subsection{A norm from a three-cycle}\label{normproof16}
\begin{proof}[Proof of Proposition~\ref{norm16}]
Let \(x\) represent the extra column, so the scalars \(c_{ij}\)
of the proof of Theorem~\ref{edge15} are not all equal. The
three values on opposite edge pairs sum to zero, hence over
\(\F_3\) they are pairwise distinct. Put \(r_{ij}\) equal to
the signed interchange of two basis vectors sending one to the
other and the other to the negative of the first. It has
determinant one. On balanced tensors \(r_{ij}Z=-Z\), since
\(t\) is odd. Also
\[
               r_{ij}\bar x=\bar x-c_{ij}\bar Z .
\]
Indeed \(\bar x-(c_{ij}/2)\bar Z\) has all its positive divided
images in the two directions zero. For \(\bar Z\) this follows
outside order \(P\) from the same derivative test, and at order
\(P\) its coefficient is two. The difference is therefore
fixed by both elementary subgroups and by their product
giving \(r_{ij}\).

For any three distinct letters \(i,j,k\) let \(\sigma\) be
the product of the plain interchanges \((ij)(jk)\). On balanced
words it acts exactly as \(r_{ij}r_{jk}\), since the two signs
cancel. Thus \((\sigma-1)\bar x=(c_{jk}-c_{ij})\bar Z\).
The coefficient is nonzero. Negate \(x\) if needed so it is one.
Then
\[
                  y=(Z-(\sigma-1)x)/3
\]
is integral, solves the ordinary equations one digit lower
by relabeling, and satisfies \(N_\sigma y=Z\) since
\(N_\sigma(\sigma-1)=0\). Here one can always take integer
coordinates for \(x\) by choosing representatives modulo
\(3^h\).

Finally suppose the order-\(P\) images of \(x\) are all
symmetric modulo nine, and write their coefficients as
\(a_{ij}\bmod9\). Commuting the divided operators with the
same destination as in Theorem~\ref{edge15} now yields
\[
              \binom{4P-1}{P}(a_{ij}-a_{ik})=0\pmod9 .
\]
The binomial equals
\(3\prod_{s=1}^{P-1}(3P+s)/s\), of valuation one because
\(v_3(s)<h\) for all these indices. Thus \(c_{ij}=c_{ik}\),
a contradiction. This last argument concerns only symmetric
images modulo nine. The original symmetry modulo three is
insufficient to apply it.

To prove the exact test, the preceding three-cycle calculation
shows that an extra column yields a solution of the derivative
equations with \((\sigma-1)x\equiv Z\bmod3\) for the chosen
cycle, after a possible sign change. Conversely this congruence
forces an extra column. The word sum is fixed by \(\sigma\) and
the integral kernel is fixed as well, since the permutation
matrix has determinant one. Their reductions exhaust the
balanced solutions if \(\epsilon=0\) by Theorem~\ref{edge15}.
Each orbit has size three because every letter occurs.
On each orbit \((\sigma-1)x_0\equiv Z\bmod3\), and the fixed
vectors modulo three are exactly the constant triples.
Thus all solutions to the cycle congruence are
\[
                x=x_0+N_\sigma z+3u,\qquad z\in A_0,\quad u\in A .
\]
For a given \(z\), a suitable \(u\) exists precisely when
\(\mathcal D(x_0+N_\sigma z)\) belongs to
\(3\mathcal D A+3^h B=3L_{h-1}\). This is the claimed linear
system. Changing \(z\) by \(3A_0\) has no effect there.
\end{proof}

\subsection{Binomial differences for a single plane}\label{transproof17}
We first turn the signed digits of a tilting character into a
difference of two Weyl coefficients. The resulting identity
telescopes under iteration and leaves just one calculation with
the finite group.

\begin{lemma}[Extraction at a prime power]\label{extract17}
For a finite integral combination \(F\) of \(C_n\) write
\(b_j(F)=[X^j](X-X^{-1})F\) for \(j\ge1\), so that
\(F=\sum_{j\ge1} b_j(F) D_{j-1}\). Let \(E_R\) for \(R=p^t\)
send \(C_n\) to \(C_{R_t(n)}\), or to zero if the index is
rejected, without a parity test. Then
\[
 b_1(E_R F)=b_1(F),\qquad
 b_k(E_R F)=\sum_{i\ge0}
 \big(b_{(k+1+2i)R-1}(F)-b_{(k+1+2i)R+1}(F)\big)
 \quad(k\ge2).
\]
\end{lemma}
\begin{proof}
Call the positive indices \(j\) of the terms \(D_{j-1}\) in
the digit formula for \(C_n\) its signed indices, counted with
multiplicity. They include \(1\) exactly when
\(n+1=2p^j-1\), \(j\ge0\), and then once. Indeed a leading
digit \(c\) at place \(j\) gives minimum at least
\((c-1)p^j+1\), with equality only if all lower digits are
\(p-1\) and are subtracted. The rule \(E_p\) preserves this
test, and \(E_R=E_p^t\) by the index rule. This proves the
first assertion.

For \(j\ge3\) compare \(b_{jp-1}(F)\) and \(b_{jp+1}(F)\).
When \(p\) is odd, a final digit one contributes equally to
both through a signed upper index \(j\). Only final digit
\(p-1\) can then contribute to the difference. Write
\(n+1=p(m+1)+p-1\) for this digit with nonzero upper part.
Each signed upper index \(i\) in \(C_m\) gives the two
indices \(pi\pm(p-1)\) in \(C_n\). The difference therefore
counts upper indices \(j-1\) minus upper indices \(j+1\).
The same calculation holds at two, where the single nonzero
digit gives upper indices \(j-1,j\) in the first count and
\(j,j+1\) in the second. A single-digit index never reaches
the two indices being compared. Thus
\[
 b_{jp-1}(F)-b_{jp+1}(F)
     = b_{j-1}(E_p F)-b_{j+1}(E_p F).
\]
Repeated application with \(j,pj,\ldots,p^{t-1}j\) gives the
same formula with \(R\) replacing \(p\). Summing it at
\(j=k+1+2i\) proves the result, including \(R=1\).
\end{proof}

\begin{lemma}[One residual functional]\label{residue17}
Let \(L_\epsilon\), for \(\epsilon=1,-1\), be the linear
functional on characters whose value on each \(C_m\) counts
the terminal branches for one position in the rule for \(J\),
giving each transmission of \(v\) the factor \(\epsilon^v\).
Then, as formal power series,
\[
 \sum_{k\ge1} L_\epsilon(D_{k-1})t^{k-1}
 =1+\frac{t^{2p-2}(1-t^2)}{1-t^{2p}}
  \left(\frac{1}{(1-\epsilon t^{p-1})(1-\epsilon t^{p+1})}-1\right).
\]
\end{lemma}
\begin{proof}
Use the transition matrix \(T\) of Corollary~\ref{letters12}
for one position, weighting a carry by \(\epsilon\). Include
its immediate return, so an output \(2p-1\) goes to \(p\)
via \(p-1\). Use rows for the current state. The terminal
column \(e\) has ones at \(0,2p-2\) and zeros elsewhere.
The value on \((X+X^{-1})^j\) is \((T^j e)_0\). To justify
the sign also for odd input degree, consider the expansion into
\(C_m\) separately at each stage. Splitting and merging are
algebraic decompositions until a factor returns across the cut.
For odd \(p\), the action of \(\operatorname{diag}(z,1)\)
on a weight \(w\) at total degree \(j\) has exponent \((j+w)/2\).
Returning a factor of index \(v\) changes this by \((p-1)v/2\)
modulo \(p-1\), as in Lemma~\ref{finite12}. Thus the two
parity counts on terminal lines are intrinsic for even \(j\),
and for odd \(j\) no branch terminates in an accepting state
by parity. At two only \(\epsilon=1\) is needed below.
For the formal identity with \(\epsilon=-1\) at two, each
transmission of \(v\) reduces the degree modulo two by \(v\),
so the total sign on an accepting branch is \((-1)^j\)
independently of the order. This proves the evaluation in
all cases.

By the recurrence for \(D_j\) the desired series is \(g_0\)
where \(g=((1+t^2)I-tT)^{-1}e\). Put \(r=p-1\) and
\(x_i=g_{r+i}\) for \(0\le i\le r\). The rows at \(r\)
through \(2r\) give
\[
 x_i=(t^i+t^{-i})x_0\quad(1\le i\le r),\qquad
 1=t(t^{r+1}+t^{-r-1})x_0-\epsilon t x_1 .
\]
Indeed the first row gives \(x_1\), the next uses \(2x_0\)
in place of \(x_0\), and the interior rows thereafter use
the ordinary two-neighbor recurrence. The last row includes
the return to \(r+1\). For \(r=1\) this last row reads
\((1+t^2)x_1-2t x_0-\epsilon t x_1=1\), giving the same identity.
It follows that
\[
 x_0=\frac{t^{p-1}}{(1-\epsilon t^{p-1})(1-\epsilon t^{p+1})}.
\]
On the initial segment \(0\le i<r\) use the homogeneous
recurrence with boundary values \(g_{-1}=t^{-1}\) and
\(g_r=x_0\). Solving with \(t^i,t^{-i}\) gives
\[
 g_0=\frac{1-t^{2r}+t^r(1-t^2)x_0}{1-t^{2r+2}}.
\]
Substitution proves the identity.
\end{proof}

\begin{proof}[Exact formula in Theorem~\ref{transition17}]
Take \(F=(X+X^{-1})^d\), so that \(b_1(F)=B_\infty\) and
\(b_{j-1}(F)-b_{j+1}(F)=\Delta_d(j)\) for \(j\ge2\).
At positive depth Theorem~\ref{tails12} evaluates \(E_P F\)
at \(X=1\). When the parity test requires even reduced indices,
discard its odd part first, since \(C_m\) is supported in
the parity of \(m\). Each \(D_{k-1}\) contributes \(k\),
restricted to odd \(k\) if the filter applies. The term for
\(k=1\) is exactly \(B_\infty\). By Lemma~\ref{extract17}
the coefficient of \(\Delta_d(jP)\), grouped by \(j\), is
\[
 \sum_{\substack{k\ge2,\ i\ge0\\j=k+1+2i}}k,
\]
with the same filter. Set \(r=i+1\) and count the \(k\)
solutions of \(u+v=k-1\) in nonnegative integers. This gives
the stated triples, with \(u+v\) even if required.

At depth zero apply \(L_1\) to \(E_Q F\) for the special
action, or the average of \(L_1,L_{-1}\) for the corrected
odd-prime action. At two use \(L_1\) and discard the odd part
when required, all by Theorem~\ref{tails12}. The \(k=1\) term
again gives \(B_\infty\). Before any filter, the coefficient
of \(\Delta_d(jQ)\) supplied by \(L_\epsilon\) is the
coefficient of \(t^{j-2}\) in
\[
 \frac{\sum_{k\ge2} L_\epsilon(D_{k-1})t^{k-1}}{1-t^2}
 =\sum_{\substack{r\ge1,\ u,v\ge0\\u+v>0}}
   \epsilon^{u+v} t^{2rp-2+(p-1)u+(p+1)v}
\]
by the two lemmas. Thus \(jQ=P\lambda\). Averaging the signs
keeps precisely \(u+v\) even. At two the restriction to odd
\(k\) likewise keeps even \(j\), equivalent to even \(u+v\).
In both depth cases the parity of \(d\) enters through
\(\Delta_d\), proving the formula.
\end{proof}

\begin{proof}[Uniform estimate and positivity in Theorem~\ref{transition17}]
Write \(K(x)=(x^2-1)e^{-x^2/2}\). For integers \(j\ge0\)
of the parity of \(d\), with \(y=j/\sqrt d\), we claim
\[
 2^{-d}\Delta_d(j)=4\sqrt{2/\pi}\,d^{-3/2}K(y)
                      +O(d^{-5/2} e^{-c y^2}).
\]
For \(j\le d/2\) use the exact identity
\[
 \Delta_d(j)=w_d(j)\frac{4(j^2-d-2)}{(d+2)^2-j^2}.
\]
On this interval the rational factor differs from
\(4(y^2-1)/d\) by \(O((1+y^4)/d^2)\). Stirling's formula gives
\[
 2^{-d}w_d(j)=\sqrt{\frac{2}{\pi d}}\,
   \frac{\exp(-d I(j/d))}{\sqrt{1-j^2/d^2}}\,(1+O(d^{-1})),
\]
where
\[
 I(u)=\tfrac12((1+u)\log(1+u)+(1-u)\log(1-u)).
\]
Since \(I''(u)=1/(1-u^2)\), the difference \(I(u)-u^2/2\)
lies between zero and \(C u^4\) for \(0\le u\le1/2\).
Consequently the exponential differs from \(e^{-y^2/2}\)
by at most \(C e^{-y^2/2}y^4/d\). Multiplication and absorption
of polynomial factors prove the claim here. For \(j>d/2\)
the binomial terms are exponentially small in \(d\) up to
\(j=d+2\), beyond which they vanish. This follows, for
example, by bounding each probability at \(j'\ge j-2\) by
\(e^{-t j'}(\cosh t)^d\) at a sufficiently small fixed \(t>0\).
Shrinking \(c\) handles both this range and the Gaussian term.

Set \(x=P/\sqrt d\). In the exact formula the sum of the errors
after multiplication by \(P^3\) is at most
\[
 C d^{-1} x^3\sum_{\lambda\in\mathcal L}e^{-c(\lambda x)^2}
       \ll d^{-1}e^{-c'x^2}.
\]
Indeed \(\lambda\ge (r+u+v)/2\) and there are \(O(k^2)\)
triples of sum \(k\ge1\). Comparison with a Gaussian integral
for \(x\le1\) and a geometric sum for \(x\ge1\) proves the bound.
The same comparison gives continuity of each profile on
\((0,\infty)\) and \(\Psi_{\mathcal L}(x)=O(e^{-c x^2})\)
for \(x\ge1\).

For the two special stacks the parity test on \(P\lambda\)
is independent of \(h\ge2\). For \(\mathcal D\) at odd primes
it prescribes \(u+v\equiv d\bmod 2\). In the other cases it
only requires even \(d\). To see positivity on the stated
progressions, fix \(x>0\) and take \(h\to\infty\) with \(d\)
of the specified parity nearest to \(p^{2h}/x^2\).
Monotonicity of finite Smith tails in \(h\) and the estimate
just proved give
\[
              \Psi(x)\ge p^{-3}\Psi(px).
\]
For \(x\ge1\) every summand is strictly positive and the
multiset is nonempty. Iteration proves positivity everywhere.
For \(0<x<1\) use Theorem~\ref{quad16} along the same sequence.
The infinite fraction is \(O(d^{-3/2})\) by the Catalan
formula. We obtain
\[
           \Psi(x)=A+O(x^3+e^{-c/x^2}),
           \qquad A=z_\infty/\alpha_\Phi.
\]
This proves the remaining assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{period17}]
Write \(F_h=p^{3h}\Pr(X_d\ge h)\). Uniformly for \(h\ge2\),
Theorem~\ref{transition17} gives
\[
         F_h=\Psi(p^{h-t})+O(d^{-1}e^{-c p^{2(h-t)}}).
\]
At \(h=1\), Theorem~\ref{quad16} and the estimate of \(\Psi\)
at zero give
\(F_1=\Psi(p^{1-t})+(z_1-z_\infty)/\alpha_\Phi+O_p(d^{-3/2})\)
as \(d\to\infty\). In particular the change in the central
order at two for \(\mathcal U\) affects the constant term.

At the critical exponent the total error on summing over \(h\)
is \(O_p(d^{-1}\log(2d))\). A formula for the periodic term is
\[
\begin{aligned}
 C(t)=1+(1-p^{-3})\Big(&\frac{z_1-z_\infty}{\alpha_\Phi}-At
       +\sum_{j\le0}(\Psi(p^{j-t})-A)
       +\sum_{j>0}\Psi(p^{j-t})\Big).
\end{aligned}
\]
Both series converge locally uniformly by the two endpoint
bounds. Shifting \(t\) by one reindexes them with one boundary
term \(A\), proving periodicity. At \(t=\tfrac12\log_p d\)
the added sum for \(j\le0\) is \(O_p(d^{-3/2})\). The first
formula follows from the moment identity in the proof of
Theorem~\ref{moving15}.

For \(s>3\) use the same identity, now multiplying the \(h\)-th
term \(F_h\) by \(p^{(s-3)(h-t)}\) after normalization.
The weighted errors sum to \(O_{p,s}(d^{-1})\) for \(h\ge2\)
by the geometric and Gaussian bounds. The \(h=1\) correction,
the initial constant and the extension to \(j\le0\) cost
\(O_{p,s}(d^{-(s-3)/2})\). Local uniform convergence, positivity
and periodicity follow directly.

Finally write \(z=s+2\pi\mathrm i k/\log p\) for \(k\in\Z\).
Integrating the periodic series against \(e^{-2\pi\mathrm i kt}\)
on \([0,1]\), substitute \(x=p^{j-t}\) on each interval.
The Fourier coefficient is
\[
 \frac{4(1-p^{-s})\sqrt{2/\pi}}{\log p}\,
    (z-1)2^{z/2-1}\Gamma(z/2)
       \sum_{\lambda\in\mathcal L}\lambda^{-z}.
\]
Indeed the Mellin integral of \(K(x)\) at \(z\) is the gamma
factor displayed, by integrating the two Gaussian powers.
Absolute convergence follows from
\(\sum_{\lambda\in\mathcal L}\lambda^{-s}<\infty\) since the
triples of sum \(k'\) number \(O((k')^2)\). The prefactor
never vanishes. For \(s>3\) the series in this coefficient is the Fourier
coefficient of the positive measure with masses \(\lambda^{-s}\)
at \(\log_p\lambda\bmod1\), with multiplicities. To treat \(s=3\)
we give the limiting argument, since the masses then have
divergent sum.

Write \(\eta=s-3>0\). In the leading function of the second
formula, subtract
\[
       (1-p^{-3-\eta})\frac{A}{\eta\log p}.
\]
The remainder tends uniformly on \([0,1]\) to \(C(t)\) plus a
constant. Indeed on \(j\le0\) split off the value \(A\) of
\(\Psi\) at zero. The other terms converge uniformly by the
two endpoint estimates. For the constant part use
\[
 \sum_{j\le0}p^{\eta(j-t)}
 =\frac{p^{-\eta t}}{1-p^{-\eta}}
 =\frac{1}{\eta\log p}+\frac12-t+O_p(\eta).
\]
Consequently every nonzero Fourier mode at the critical
exponent is the limit of the corresponding supercritical one.

For \(L\ge1\) the number of elements of \(\mathcal L\) up to \(L\)
with multiplicity is
\[
                    c_0 L^3+O_p(L^2),\qquad c_0>0.
\]
In fact the parity restriction selects a nonempty union of residue
classes of triples modulo two in a dilated tetrahedron in the
nonnegative octant. The three coefficients of the linear form
are fixed positive rationals. Cubes of side two meeting a face
lie in a bounded-width neighborhood of volume \(O_p(L^2)\).
The exclusions \(r=0\) and \(u=v=0\) also cost \(O_p(L^2)\).
This proves the estimate, with either endpoint convention.

Use \(\theta\in[0,1)\) as coordinate on the circle. For \(m\ge0\)
let \(\nu_m\) put masses \(\lambda^{-3}\) at
\(\theta=\log_p\lambda-m\) for \(p^m\le\lambda<p^{m+1}\).
These shells exhaust the list because \(\lambda>1\).
With \(B=3c_0\log p\), partial summation gives, uniformly for
\(0\le v\le1\),
\[
  \nu_m([0,v))=Bv+O_p(p^{-m}).
\]
Indeed integrate \(y^{-3}\) against the counting function from
\(p^m\) to \(p^{m+v}\). The two endpoint errors are \(O_p(p^{-m})\)
and the integrated error is bounded by a constant times
\(\int_{p^m}^\infty y^{-2}\,dy\). Integrating by parts once more,
for any continuously differentiable \(f\) on \([0,1]\),
\[
 \left|\int f(d\nu_m-B\,d\theta)\right|
 \ll_p p^{-m}\left(\|f\|_\infty+\int_0^1|f'(\theta)|\,d\theta\right).
\]

Define on continuously differentiable periodic functions the
continuous linear functional
\[
 \mathcal T(f)=\sum_{m\ge0}\int f(d\nu_m-B\,d\theta)
             +B\int_0^1(1/2-\theta)f(\theta)\,d\theta .
\]
For \(k\ne0\), put \(f_k(\theta)=e^{-2\pi\mathrm i k\theta}\).
The limit as \(\eta\downarrow0\) of the Dirichlet series in
the Fourier coefficient is \(\mathcal T(f_k)\). To see this,
write the series as
\[
 \sum_{m\ge0}p^{-\eta m}\int p^{-\eta\theta} f_k(\theta)\,d\nu_m.
\]
In the part with \(d\nu_m-B\,d\theta\) use the preceding bound
and dominated convergence. The part with \(B\,d\theta\) is
\(B/(\eta\log p+2\pi\mathrm i k)\) by the geometric series.
Its limit equals the last integral in \(\mathcal T(f_k)\).
The gamma prefactor has a finite nonzero limit. Thus if a
nonzero Fourier mode of \(C\) vanishes, so does the corresponding
mode of \(\mathcal T\).

We finish both cases together. If one of the two periodic
functions had a smaller positive period, it would have a period
\(1/q\) for an integer \(q\ge2\). Indeed an irrational period
would imply constancy by continuity and a rational one gives
this conclusion about periods by B\'ezout's identity. Its
Fourier coefficients would vanish for \(q\nmid k\). The
same would hold for the corresponding measure above or for
\(\mathcal T\). Thus the functional in question would be
invariant under translation by \(1/q\), first on trigonometric
polynomials, then on all continuously differentiable periodic
functions by simultaneous uniform approximation of a function
and its derivative by their Fej\'er sums.

Test with smooth periodic bumps of height one centered at a
phase \(\theta_0\), decreasing to zero off that phase with
shrinking support and total variation at most two. For the
finite measure the limiting value is its mass at \(\theta_0\).
For \(\mathcal T\) it is \(\sum_m\nu_m(\{\theta_0\})\), by
the summable bound independent of bump width and convergence
within each shell. In both cases the limit is positive at any
phase \(\log_p\lambda\bmod1\) and zero at its translate by
\(1/q\). Indeed all \(\lambda\) are rational, whereas
\(p^{1/q}\) is irrational by Eisenstein's criterion.
This contradicts translation invariance and proves that both
least positive periods equal one. Every phase is approached
by the indicated degrees, by rounding \(p^{2(j+t_0)}\) to that
parity for fixed \(t_0\) and \(j\to\infty\).
\end{proof}

\subsection{Valuations near the critical exponent}\label{crossover18}
Use either stack \(\Phi\) of Theorem~\ref{quad16}. Keep \(n\)
fixed, let \(m=n^2-1\), assume \(z_\infty\mid d\), and put
\[
 t=\tfrac12\log_p d,\quad J=\lfloor t\rfloor,\quad
 r=p^{-m},\quad A=z_\infty/\alpha_\Phi,\quad B=(1-r)A.
\]
We take \(t\ge1\). For complex \(u\) define the entire functions
\[
 M_d(u)=\mathbb E\big[p^{m X_d}e^{uX_d/t}\big],\qquad
 L(u)=\int_0^1e^{uy}\,dy=
 \begin{cases}(e^u-1)/u&u\ne0,\\1&u=0.\end{cases}
\]
Here \(X_d\) includes the infinite entries with value reset to
zero, as in Corollary~\ref{critical16}. Thus \(M_d\) is a finite
exponential sum.

\begin{proposition}[The critical window in all ranks]\label{window18}
Uniformly in \(p\), one has
\[
 \sum_{j\ge0}\left|p^{mj}\Pr(X_d=j)-B\mathbf1_{1\le j\le J}\right|
       \ll_n 1,\qquad
 M_d(u)=BtL(u)+O_{n,R}(1)\quad (|u|\le R).
\]
Here \(R\) is any fixed positive real number.
For real \(|u|\le R\), give a value \(j\) probability proportional
to \(p^{mj}e^{uj/t}\Pr(X_d=j)\). In this probability law
the distribution function of \(X_d/t\) differs by
\(O_{n,R}(1/t)\), uniformly on the real line, from that of
the probability density \(e^{uy}/L(u)\) on \([0,1]\).
In particular at \(u=0\) the limiting distribution is uniform.
\end{proposition}
\begin{proof}
Write \(F_h=p^{mh}\Pr(X_d\ge h)\) for \(h\ge1\).
The estimates in the proof of Corollary~\ref{critical16} give
\[
 \sum_{1\le h\le J}|F_h-A|\ll_n1,\qquad
 F_{J+k}\ll_n\exp(-c_n 4^{k-1})\quad(k\ge1).
\]
For the second estimate use \(p^{2(J+k-t)}\ge4^{k-1}\).
The exceptional central orders among \(h\le J\) affect only
\(O_n(1)\) terms and are bounded in terms of \(n\).
The identity \(p^{mj}\Pr(X_d=j)=F_j-rF_{j+1}\) for \(j\ge1\)
gives the first assertion, accounting separately for the endpoint
\(j=J\) and for the mass at zero, which costs at most one.
The total error remains \(O_{n,R}(1)\) when each absolute
difference is multiplied by \(e^{Rj/t}\). Indeed for \(j>J\)
the preceding tail bound absorbs \(e^{R(1+j-J)}\).
Thus for a partial sum through any nonnegative integer \(l\)
the weighted count is
\[
 B\sum_{j=1}^{\min(l,J)}e^{uj/t}+O_{n,R}(1)
   = Bt\int_0^{\min(l/t,1)} e^{uy}\,dy+O_{n,R}(1).
\]
The integral comparison uses the derivative bound \(Re^R\) on
the unit interval and at most one incomplete interval.
Take the full sum for the moment estimate. For real \(u\) the
integral \(L(u)\) is bounded below by \(e^{-R}\), and \(B\)
is bounded above and away from zero in terms of \(n\).
Dividing the two estimates proves the distribution bound for
large \(t\), and the bounded remaining range follows by increasing
the constant. Rounding down an argument to the nearest grid
point changes the integral by \(O_R(1/t)\).
\end{proof}

\begin{corollary}[Second term and complex zeros]\label{zeros18}
Let \(k\) be any fixed nonzero integer and put \(u_k=2\pi\mathrm i k\).
For all sufficiently large \(t\), \(M_d\) has exactly one zero
\(u_{d,k}\), counted with multiplicity, in \(|u-u_k|<1\).
It satisfies \(u_{d,k}=u_k+O_{n,k}(t^{-1})\), uniformly in the prime.
For \(n=2\) and fixed \(p\), fix the allowed parity and put
\(D_*=(z_1-z_\infty)/\alpha_\Phi\). With the critical function
\(C\) of Corollary~\ref{period17}, uniformly on \(|u|\le R\),
\[
 \begin{split}
 M_d(u)={}&BtL(u)+e^u C(t)\\
          &+(e^u-1)\big((1+r)A/2-1-(1-r)D_*\big)
            +O_{p,R}(t^{-1}).
 \end{split}
\]
In particular
\[
                 u_{d,k}=u_k-\frac{u_k C(t)}{Bt}+O_{p,k}(t^{-2}).
\]
The first displacement coefficient, as a function of the
logarithmic phase, has least positive period one.
\end{corollary}
\begin{proof}
On the indicated unit circle about \(u_k\), \(L\) has positive
minimum modulus, and its only zero in the disk is simple at
\(u_k\). Apply Rouch\'e's theorem and Proposition~\ref{window18}
with \(R>|u_k|+1\). On the closed disk the continuous extension
of \(L(u)/(u-u_k)\) has positive minimum modulus, giving the
distance bound. This argument by itself has constants
depending on \(k\). We treat varying \(k\) below by retaining
the exact geometric sum.

For the second assertion let \(\theta=t-J\) and put
\[
 S(\theta)=\sum_{j\in\Z}
       \big(\Psi(p^{j-\theta})-A\mathbf1_{j\le0}\big).
\]
By the endpoint bounds in the proof of Theorem~\ref{transition17}
the summands decay as \(O_p(p^{3j})\) for \(j\le0\) and as
\(O_p(\exp(-c p^{2(j-1)}))\) for \(j>0\), uniformly in \(\theta\).
In particular their absolute first moments are bounded.
Using \(F_h\) as in the proof of Proposition~\ref{window18},
telescoping each possible value of \(X_d\) gives
\[
 M_d(u)=1+(1-re^{-u/t})\sum_{h\ge1}e^{uh/t}F_h.
\]
Substitute the estimate for \(F_h\) in the proof of
Corollary~\ref{period17}. For \(h\ge2\) the accumulated error is
\(O_{p,R}((1+t)/d)\), by separating \(h\le J\) from the
Gaussian tail. The exceptional first term contributes
\(e^{u/t}D_*=D_*+O_{p,R}(t^{-1})\) in addition to its profile.
Subtract \(A\) from the profile on \(h\le J\) and write \(j=h-J\).
In the remaining sum replace each weight \(e^{uh/t}\) by \(e^u\).
For \(j\le0\) the error per weight is
\(O_R((1+|j|)/t)\) since \(h\ge1\). For \(j>0\) allow an
additional factor \(e^{Rj}\), still absorbed by the Gaussian.
Extending the lower limit to \(-\infty\) after this replacement
costs \(O_{p,R}(p^{-3J})\). Thus
\[
 \sum_{h\ge1}e^{uh/t}F_h
   = A\sum_{h=1}^J e^{uh/t}+D_*+e^u S(\theta)+O_{p,R}(t^{-1}).
\]
The trapezoidal rule on the mesh \(1/t\), with second derivative
bounded by \(R^2e^R\), gives
\[
 \sum_{h=1}^J e^{uh/t}
      =tL(u)+(e^u-1)/2-\theta e^u+O_R(t^{-1}).
\]
Indeed the missing interval at the right endpoint has length
\(\theta/t\). Now use
\(C(t)=1+(1-r)(D_*+S(\theta)-A\theta)\)
and \(1-re^{-u/t}=1-r+ru/t+O_R(t^{-2})\).
The cross term is \(rA(e^u-1)\) because \(uL(u)=e^u-1\).
The remaining bounded terms are
\[
 1+(1-r)\left[D_*+e^u(S(\theta)-A\theta)
                           +\tfrac12 A(e^u-1)\right].
\]
Combining these expressions gives the asserted expansion,
including at zero. Finally \(L'(u_k)=1/u_k\) and \(e^{u_k}=1\).
Inserting the distance bound in the expansion and using Taylor's
formula gives the zero displacement. Corollary~\ref{period17}
proves the assertion about the period since \(u_k/B\ne0\).
\end{proof}

\subsection{A growing range of complex zeros}\label{complex19}
The estimates behind Proposition~\ref{window18} control two
ends of the distribution separately. This allows the index of
a zero to grow with \(t\). It also gives an explicit first
correction in arbitrary rank when consecutive prime powers
lie on opposite sides of, and far from, \(\sqrt d\).

Keep the notation and the condition \(z_\infty\mid d\) of
Section~\ref{crossover18}. For all ranks put
\[
 \theta=t-J,\qquad
 \delta_h=(z_h-z_\infty)/\alpha_\Phi,\qquad
 \delta_{\rm cen}(v)=\sum_{h\ge1}\delta_h e^{hv},\qquad
 \gamma_d=M_d(0)-Bt .
\]
Here \(v\) is a complex variable and \(\delta_{\rm cen}\) is an exponential
polynomial, since \(\delta_h=0\) for \(h>1+v_p(n)\). In
particular \(\gamma_d=O_n(1)\) by Corollary~\ref{critical16}.
Use \(u_k=2\pi\mathrm i k\) for every \(k\in\Z\), including zero.

\begin{proposition}[Location and displacement in every rank]\label{band19}
There are constants \(\beta_n>0\) and \(t_n\ge1\), independent
of \(p\), such that for \(t\ge t_n\) and
\(0<|k|\le \beta_n t\) there is exactly one zero \(u_{d,k}\) of
\(M_d\) in \(|u-u_k|<1\), and this zero is simple.
Every zero with \(|u|\le 2\pi \beta_n t-1\) is of this form. Uniformly,
\[
 \left|u_{d,k}-u_k\right|\ll_n |k|/t,\qquad
 u_{d,k}=u_k-\frac{\gamma_d u_k}{Bt}
                    +O_n\big((|k|/t)^2\big).
\]
For a more precise approximation, the proof constructs functions
\(\chi_d\) holomorphic and uniformly bounded on a fixed
neighborhood of \(|v|\le 2\pi \beta_n\). With \(w_k=u_k/t\),
\[
 u_{d,k}=u_k+\chi_d(w_k)
    +\frac{\chi'_d(w_k)\chi_d(w_k)}t
    +O_n\big(|k|/t^3\big).
\]
In addition, for \(p>n\) and all \(t\ge t_n\),
\[
 \gamma_d=1-B\theta+
 O_n\!\left(p^{-m\theta}+
              \exp\big(-c_n p^{2(1-\theta)}\big)\right)
\]
for some \(c_n>0\). Thus the last estimate gives a vanishing
absolute error whenever \(p^\theta\) and \(p^{1-\theta}\)
both tend to infinity, with no restriction on their relative rates.
\end{proposition}
\begin{proof}
Put \(F_h=p^{mh}\Pr(X_d\ge h)\) for \(h\ge1\). Increase \(t_n\) so that
all the possibly nonzero \(\delta_h\) occur at \(h\le J\).
Subtract the main terms at the low levels and form
\[
 \xi_{d,h}=F_h-A\mathbf1_{h\le J}-\delta_h,\qquad
 \mathcal S_d(v)=\sum_{h\ge1} \xi_{d,h} e^{(h-t)v}.
\]
The sum terminates because there are only finitely many entries and we have reset infinite valuations to zero. The two estimates of Theorem~\ref{quad16}
and the rational kernel bound in its proof imply
\[
 |\xi_{d,h}|\ll_n
 \begin{cases}
 p^{-m(t-h)}+\exp(-c_n p^{2(t-h)}) & h\le J,\\
 \exp(-c_n p^{2(h-t)}) & h>J .
 \end{cases}
\]
For example, in the first line multiplying the removed fraction
\(O_n(d^{-m/2})\) by \(p^{mh}\) gives exactly the first error.
In particular, for \(\delta=(\log 2)/2\),
\[
 \sum_{h\ge1} |\xi_{d,h}|\exp(\delta |h-t|)\ll_n1
\]
by comparison with a geometric series and two doubly exponential
series, using \(p\ge2\). This gives a uniform bound for \(\mathcal S_d\)
on \(|v|\le\delta\). At \(v=0\) summing the bounds from each
endpoint gives
\[
 |\mathcal S_d(0)|\ll_n p^{-m\theta}+\exp(-c'_n p^{2(1-\theta)}).
\]
Here the low-level exponential is absorbed by the geometric
bound, and on the other side successive arguments of the
exponential grow by factors at least four. The exact identity
\[
 \gamma_d=1+(1-r)\big(\delta_{\rm cen}(0)+\mathcal S_d(0)-A\theta\big)
\]
follows by summing \(F_h\), and \(\delta_{\rm cen}=0\) when \(p>n\).
This proves the last assertion.

Put \(g(v)=(1-e^{-v})/(1-re^{-v})\). Define
\[
 \begin{split}
 Q_d^+(v)&=A e^{-\theta v}+(1-e^{-v})\mathcal S_d(v),\\
 Q_d^-(v)&=A-g(v)-(1-e^{-v})\delta_{\rm cen}(v).
 \end{split}
\]
With \(v=u/t\), summation by parts as in Corollary~\ref{zeros18}
and the geometric sum from \(1\) to \(J\) give the exact formula
\[
             g(v)M_d(u)=e^u Q_d^+(v)-Q_d^-(v).
\]
Indeed \((1-e^{-v})\sum_{h=1}^J e^{hv}=e^{Jv}-1\) and
\(Jv=u-\theta v\). On a sufficiently small disk about zero,
both \(Q_d^+\) and \(Q_d^-\) are \(A+O_n(|v|)\), uniformly by
the preceding bounds, since \(r\le1/8\) and \(\delta_{\rm cen}\) has
bounded coefficients and degree in \(e^v\) in terms of \(n\).
As \(A\asymp_n1\), define there
\[
 \chi_d(v)=\log\!\big(Q_d^-(v)/Q_d^+(v)\big),\qquad \chi_d(0)=0
\]
using the analytic branch near one. Differentiating the two
functions at zero gives \(\chi'_d(0)=-\gamma_d/B\). On a smaller
fixed disk we have \(|\chi_d|\le1/2\) and both first and
second derivatives are \(O_n(1)\) by Cauchy's estimates.

Choose \(\beta_n\) small and \(t_n\) large so that for all the
indicated \(k\), including zero, \(|u-u_k|\le1\) implies
\(u/t\) lies in this smaller disk. In it, zeros of \(gM_d\)
are determined by
\[
                     u-u_k=\chi_d(u/t)
\]
for some integer \(k\), by exponentiation and the nonvanishing
of \(Q_d^+,Q_d^-\). For any root in a given unit disk this integer
must equal its index, since the centers are \(2\pi\) apart.
Rouch\'e's theorem applied to \(u-u_k-\chi_d(u/t)\) on that
circle gives one simple zero. Exponentiation preserves its
multiplicity since the derivative of the exponential at zero
is one. For \(k=0\) it is the simple zero of \(g\) at zero,
and \(M_d(0)>0\). There are no other zeros of \(g\) on this
scale. Conversely, a zero in \(|u|\le 2\pi \beta_n t-1\) must lie
within \(1/2\) of one of the stated centers by the same
equation.

Write \(a_k=u_{d,k}-u_k\). The uniform derivative bound gives
\(|a_k|\ll_n (|k|+|a_k|)/t\), proving the location estimate.
Taylor expansion at zero now gives the first displacement,
since \(|k|\ge1\). Expanding at \(w_k\) instead gives
\[
 a_k=\chi_d(w_k)+\chi'_d(w_k)a_k/t+O_n(|a_k|^2/t^2).
\]
First this bounds \(a_k-\chi_d(w_k)\) by \(O_n(|k|/t^2)\).
Substitution gives the stated remainder since
\(|k|^2/t^4\ll_n |k|/t^3\).
\end{proof}

\begin{corollary}[A periodic displacement on the whole range]\label{bandplane19}
For \(n=2\), fix the parity as in Corollary~\ref{period17}.
One may replace \(\chi_d\) in the last zero approximation of
Proposition~\ref{band19} by a function \(\chi_\theta\)
depending only on the prime, stack, parity and \(\theta\bmod1\),
without increasing the order of the remainder. This function
is continuous and one-periodic in \(\theta\), analytic in \(v\)
on a fixed neighborhood of zero, and
\[
                \chi_\theta'(0)=-C(\theta)/B .
\]
In particular, for a fixed prime as \(t\to\infty\) with
\(k/t\to\xi\), \(|k|\le \beta_2 t,\ k\ne0\), and
\(\theta\to\theta_0\bmod1\), one has
\[
            u_{d,k}-u_k\longrightarrow
                         \chi_{\theta_0}(2\pi\mathrm i\xi).
\]
When \(\xi\ne0\), the function
\(\theta\mapsto\chi_\theta(2\pi\mathrm i\xi)\) has least
positive period one. All assertions hold after one common
reduction of \(\beta_2\), independent of the prime.
\end{corollary}
\begin{proof}
Define
\[
 \mathcal S_\theta(v)=\sum_{j\in\Z}
    \big(\Psi(p^{j-\theta})-A\mathbf1_{j\le0}\big)e^{(j-\theta)v}.
\]
The estimates at both ends in Theorem~\ref{transition17} have
absolute constants, by Theorem~\ref{quad16} and the Gaussian
comparison. Thus the series converges uniformly on
\(0\le\theta\le1,\ |v|\le\delta\), for \(\delta\) as in the
preceding proof. Define \(\chi_\theta\) by replacing \(\mathcal S_d\)
by \(\mathcal S_\theta\) in that proof. Reindexing gives
\(\mathcal S_{\theta+1}=\mathcal S_\theta+A e^{-\theta v}\), so
\(A e^{-\theta v}+(1-e^{-v})\mathcal S_\theta(v)\) is periodic, as
is the logarithm selected near one. The derivative follows
from the formula for \(C\) in Corollary~\ref{period17} since
in rank two only \(\delta_1\) can be nonzero.

We control the error uniformly on a disk in the variable \(v\). For \(h\ge2\) the difference between
\(F_h\) and \(\Psi(p^{h-t})\) is
\(O(d^{-1}\exp(-c p^{2(h-t)}))\) by Theorem~\ref{transition17}.
The same holds for \(h=1\) unless the stack is \(\mathcal U\)
at two, when the error after including \(\delta_1\) is
\(O(d^{-3/2})\) by Corollary~\ref{period17} and its proof.
The sum of these errors weighted by \(e^{(h-t)v}\) is
\(O((1+t)d^{-1} e^{\delta t})\). For the missing terms
\(h\le0\) the error is \(O(d^{-3/2} e^{\delta t})\), by
\(\Psi(x)-A=O(x^3)\) at zero. As \(d=p^{2t}\), this proves
\[
          \sup_{|v|\le\delta}|\mathcal S_d(v)-\mathcal S_\theta(v)|
                 \ll (1+t)e^{-(2\log2-\delta)t}.
\]
On a smaller common disk the same estimate holds for the
logarithms and, by Cauchy's estimate on a further smaller disk,
their first derivatives. This exponential error is absorbed by
\(O(|k|/t^3)\) throughout the stated range. The last limit
follows from continuity.

It remains to exclude a smaller period at a nonzero limiting
frequency. Write \(\tau=2\pi\xi\), with \(0<|\tau|<1\), and
denote the periodic denominator in the logarithm by
\[
 H_\theta(v)=A e^{-\theta v}+(1-e^{-v})\mathcal S_\theta(v).
\]
Since the numerator is independent of \(\theta\) and nonzero,
every period of the logarithm is a period of this denominator.
For \(\Re v>0\) sufficiently small the geometric sum gives
\[
 H_\theta(v)=(1-e^{-v})\sum_{j\in\Z}
       \Psi(p^{j-\theta})e^{(j-\theta)v}.
\]
Take \(v=\varepsilon+\mathrm i\tau\). As in the proof of
Corollary~\ref{period17}, the Fourier coefficient of index
\(k\) equals \(\sum_{\lambda\in\mathcal L}\lambda^{-z}\)
times the nonzero factor
\[
 \frac{4(1-e^{-v})\sqrt{2/\pi}}{\log p}
      (z-1)2^{z/2-1}\Gamma(z/2),\qquad
 z=3+(v+2\pi\mathrm i k)/\log p .
\]
The factor remains nonzero when \(\varepsilon\downarrow0\).

Use the shell measures \(\nu_\ell\) of that proof, writing
\(b_*=3c_0\log p\) for their limiting total mass and \(x\)
for the phase variable. The limiting Dirichlet series, in
the sense of this approach from the right, is the value at
\(f(x)=e^{-2\pi\mathrm i kx}\) of the functional
\[
 \begin{split}
 \mathcal T_\tau(f)
  ={}&\sum_{\ell\ge0} e^{-\mathrm i\tau\ell}
        \int_0^1 e^{-\mathrm i\tau x} f(x)
                      (d\nu_\ell-b_*\,dx)\\
    &+\frac{b_*}{1-e^{-\mathrm i\tau}}
              \int_0^1 e^{-\mathrm i\tau x} f(x)\,dx .
 \end{split}
\]
Indeed, before passage to the limit replace \(\mathrm i\tau\)
by \(v\) throughout and sum the uniform part geometrically.
For the other part the shell estimate applies also to the
nonperiodic test function \(e^{-vx}f(x)\) on \([0,1]\).
Thus the series is dominated by a constant times
\(\sum_{\ell\ge0}p^{-\ell}\) for bounded sup norm and total
variation of the continuously differentiable test functions.
By the same Fourier approximation argument, a period smaller
than one would force \(\mathcal T_\tau\) to be invariant under
translation by \(1/q\) for some integer \(q\ge2\).

Here the masses can be complex, so we check that at least one
phase retains nonzero mass uniformly in the prime. Take
\(\lambda_0=\min\mathcal L\), which lies in \([5/2,4]\)
by considering \(r=1\) and \(u+v=1\) or \(2\) in the triple
definition. At \(x_0=\log_p\lambda_0\bmod1\), the limiting
value on shrinking bumps of height one and bounded variation
is
\[
 e^{-\mathrm i\tau\log_p\lambda_0}
   \sum_{a\ge0} e^{-\mathrm i\tau a} w_a,\qquad
 w_a=\frac{\operatorname{mult}_{\mathcal L}(\lambda_0p^a)}
                {(\lambda_0p^a)^3}.
\]
This follows by dominated convergence over the shells as
before. The multiplicity at \(y\) is \(O(y^2)\) with an absolute
constant, since two entries of a triple determine the third
and are bounded by \(2y\). Hence \(w_0\ge1/64\) and
\(\sum_{a\ge0} a w_a\ll\sum_{a\ge0}a2^{-a}\ll1\).
The inner sum differs from \(\sum_a w_a\) by \(O(|\tau|)\),
so is nonzero for all sufficiently small \(|\tau|\), uniformly.
At the translated phase the limiting value vanishes by the
irrationality of \(p^{1/q}\). This is a contradiction. Decrease
\(\beta_2\) once more to put \(2\pi\beta_2\) in this range.
\end{proof}

\begin{corollary}[Approach to the two endpoints]\label{boundary19}
For every fixed rank allow \(p\) to vary, and let \(t\to\infty\).
Let \(u\) be real with \(|u|\to\infty\) and \(|u|=o(t)\).
Under the tilted law of Proposition~\ref{window18}, put
\[
 Y_d=
 \begin{cases}
     u(1-X_d/t)&u>0,\\
     |u| X_d/t&u<0 .
 \end{cases}
\]
Then \(Y_d\) converges in distribution to the exponential law
of mean one, with uniform distribution function error
\(O_n(|u|/t+e^{-|u|})\).
\end{corollary}
\begin{proof}
Let \(a=|u|/t\). In Proposition~\ref{window18} replace the
critical masses by \(B\) on \(1\le j\le J\) and zero elsewhere.
For \(u<0\), weighting by \(e^{-aj}\) costs \(O_n(1)\) total
absolute error directly from that proposition. For \(u>0\)
divide all weights by \(e^{aJ}\) first. The error on \(j\le J\)
is again bounded, and the remaining sum is bounded by
\(\sum_{k\ge1}O_n(e^k\exp(-c_n4^{k-1}))\) for \(a\le1\).
In each case the total approximating mass is \(\asymp_n1/a\)
by the geometric sum, since \(aJ\to\infty\). Normalizing thus
changes each event probability by \(O_n(a)\).

For the approximating law put \(i=j-1\) when \(u<0\), and
\(i=J-j\) when \(u>0\). The probabilities are proportional
to \(e^{-ai}\) for \(0\le i<J\). If \(E\) is exponential of
mean one, this is exactly the law of \(\lfloor E/a\rfloor\)
conditioned on \(E<aJ\). Dropping the conditioning costs at
most \(e^{-aJ}\le e^a e^{-|u|}\) in any event. In either case
\(Y_d\) equals \(ai\) plus an offset between zero and \(a\),
so without conditioning its distance from \(E\) in this
coupling is at most \(a\). The bounded density of \(E\) gives
the remaining distribution function estimate.
\end{proof}

\subsection{The transition for unequal degrees}\label{vector17}
There is also a transition law for any fixed number of embeddings.
Here the prime is fixed. The profiles need not be expressed through
a single multiset.

Use Theorem~\ref{tails12} and fix \(p,l,a\), the choice of action,
and the parities of all \(d_i\), which must be even for the corrected
action. Put \(D=\sum_i d_i\). Take \(h\ge3\) and
\(R=p^{h-\mathbf1_{a=0}}\). Define a multilinear functional
\(\mathcal F\) on \(l\) character rings by its values on tuples
of \(C_{m_i}\). At \(a=0\) take \(J(\mathbf m)\), at \(a>0\)
take \(\prod_i C_{m_i}(1)\). In the corrected action give value
zero unless all \(m_i\) are even, allowing also all odd at two
if \(a\le1\). These prescriptions are independent of \(h\)
in the indicated range. For \(\mathbf k\) with all \(k_i\ge1\)
write
\[
 U_{\mathbf k}=\mathcal F(D_{k_0-1},\ldots,D_{k_{l-1}-1}).
\]
This definition uses linear extension in the character basis,
so the numbers may be signed.

The allowable indices at position \(i\) are \(k=1\) for even
\(d_i\), and all \(k\ge2\) satisfying \(R(k+1)\equiv d_i\bmod 2\).
Thus at two every degree must be even for the list to be nonempty.
Use \(K(y)=(y^2-1)e^{-y^2/2}\) as above and define
\[
 H_1(x)=2\sqrt{2/\pi},\qquad
 H_k(x)=4\sqrt{2/\pi}\sum_{b\ge0}K((k+1+2b)x)\quad(k\ge2).
\]
The sum below is over allowable tuples other than \(\mathbf1\).

\begin{proposition}[Several embeddings]\label{multitrans17}
The series
\[
          H(\mathbf x)=\sum_{\mathbf k\ne\mathbf1}
                 U_{\mathbf k}\prod_i H_{k_i}(x_i)
\]
converges absolutely and locally uniformly on the positive orthant.
For \(d_i\ge1,\ x_i=R/\sqrt{d_i}\ge\epsilon>0\) one has
\[
 \frac{B_{a+h}-B_\infty}{2^D}\prod_i d_i^{3/2}
 =H(\mathbf x)+O_{p,l,\epsilon}\left(\sum_i d_i^{-1}\right).
\]
The profile is strictly positive throughout the orthant except
when some \(d_i\) is odd at two, or when \(p\) is odd, \(a=0\)
and \(D\) is odd. In these exceptions it vanishes identically.
\end{proposition}
\begin{proof}
Set \(F_i=(X+X^{-1})^{d_i}\). Theorem~\ref{tails12} gives
\(B_{a+h}=\mathcal F(E_R F_0,\ldots,E_R F_{l-1})\).
By Lemma~\ref{extract17} the coefficient of \(D_{k-1}\) in
\(E_R F_i\) is zero outside the allowable list. On the list
it is \(c(d_i)\) for \(k=1\), and
\(\sum_{b\ge0}\Delta_{d_i}((k+1+2b)R)\) for \(k\ge2\).
The all-one tuple gives \(B_\infty\), with this contribution
understood to be zero when absent.

After normalization by \(d_i^{3/2}2^{-d_i}\), each coefficient
is
\[
 H_k(x_i)+O_\epsilon\big(d_i^{-1}e^{-c_\epsilon k^2}\big)
\]
by Stirling's formula at \(k=1\) and the estimate for
\(\Delta_d\) above for \(k\ge2\). The \(H_k\) satisfy the same
bound without \(d_i^{-1}\). Further,
\(\lvert U_{\mathbf k}\rvert\le C^{\sum_i k_i}\) for an
absolute \(C\). Indeed \(D_{k-1}\) expressed in powers of
\(X+X^{-1}\) has sum of absolute coefficients at most \(2^k\)
by its recurrence, and the functional on a tuple of tensor
powers is bounded by their total dimension, by nonnegative
tilting multiplicities and the finite fixed-space calculation.
These bounds give convergence and permit multiplication of the
approximations with the stated total error.

We justify positivity despite the signs. First fix an allowable
tuple \(\mathbf k\ne\mathbf1\) minimal in the coordinatewise
order among those having nonzero \(U_{\mathbf k}\).
For this test only, set \(d_i=0\) at \(k_i=1\) and
\(d_i=R(k_i+1)-2\) otherwise. Each chosen coefficient is then
one, and every larger index in its position has coefficient
zero. The exact expansion above now gives
\(U_{\mathbf k}=B_{a+h}-B_\infty>0\), since the difference
is nonnegative and the chosen value is nonzero.

For any \(\mathbf x>0\), let \(h\to\infty\), choosing \(d_i\)
of the required parity nearest to \((R/x_i)^2\). Comparing
successive tails at these same degrees gives
\(H(\mathbf x)\ge H(p\mathbf x)\). If the support is nonempty,
then \(H(y\mathbf x)>0\) for all sufficiently large \(y\).
Indeed minimize
\[
             E(\mathbf k)=\sum_{i:k_i\ge2}(k_i+1)^2 x_i^2
\]
on the support. Only finitely many indices lie below any given
bound, and all minimizers are coordinatewise minimal. Their
contributions are positive for large \(y\) and each is asymptotic
to a positive constant times
\(y^{2\#\{i:k_i\ge2\}}e^{-y^2 E(\mathbf k)/2}\), by the first
term of each Gaussian sum. To bound the rest, for \(y\ge1\)
use
\[
 |H_k(y x_i)|\ll_{\mathbf x}
       y^2(k+1)^2 e^{-y^2(k+1)^2 x_i^2/2}\qquad(k\ge2).
\]
Factor out the exponential with the next larger energy at
\(y^2-1\) and sum the remaining Gaussian at \(y=1\) using the
exponential bound on \(U_{\mathbf k}\). This proves dominance,
also if there are no other terms. Iterating the tail inequality
now proves positivity.

It remains to check nonemptiness. The two exceptions follow
from the index lists at two and the action of \(-1\) in the
finite special group at odd primes. For positive depth and special action,
\(U_{\mathbf k}=\prod_i k_i\) by evaluation at one. Outside
the exceptions this gives nonempty support. For the corrected
action take a single \(k_i=3\) and all other entries one.
Every \(C_m\) in the expansion of an even character has even
index, so this tuple passes the filter and gives value three.

At depth zero take residual tensor powers of degrees \(b_i\)
of the prescribed parities, taking all \(b_i\) even at two.
We show that \(\mathcal F\) on these powers sometimes exceeds
\(\prod_i c(b_i)\). This implies nonempty support by expansion
in the \(D_{k-1}\), since all resulting indices are allowable.
Let \(\Gamma\) be the finite special or general group over
\(\F_{p^l}\) modulo its scalar matrices. The chosen tensor
product descends to \(\Gamma\) by the total parity in the
special case and the determinant correction in the general
case. Add pairs of letters in position zero. Each added pair
gives a four-dimensional faithful representation \(Y\)
of \(\Gamma\), since the action is conjugation on endomorphisms
of a plane. It contains a trivial line.

For completeness, a finite direct sum of copies of
\(Y^{\otimes b}\) for some \(b\) contains a regular summand. Matrix coefficients of \(Y\) separate the points of
\(\Gamma\), hence their products and constants span all functions
by interpolation on a finite set. The trivial line permits
padding each product to one common degree \(b\). The coefficient
maps then give a surjection from finitely many copies of
\(Y^{\otimes b}\) onto the regular module. It splits by
projectivity. Tensor the resulting split
surjection with the original nonzero module and any remaining
power of \(Y\). The regular tensor identity gives a fixed
dimension fraction bounded below by a positive constant, even
after dividing out the number of copies. In contrast, the
fraction given by the product of the Catalan numbers tends to
zero as \(b_0\to\infty\). Thus strict excess occurs. This
completes the proof.
\end{proof}

\section{Elliptic curves and their powers}\label{arith}
\subsection{The cycle lattice}
Let \(X=\prod_i E_i^{m_i}\) be as in Corollary~\ref{E}. For two copies of one curve write
\[
 \Delta^\circ=[\Delta]-[E_i\times\{0\}]-[\{0\}\times E_i].
\]
Each class is defined over the ground field. The K\"unneth formula over \(\Z_p\) applies without torsion terms since the cohomology of every elliptic curve is free. The degree-zero part is \(R\), and the degree-two part after twisting by one is generated by the point class. The remaining part is \(\HH^1_{\mathrm{\acute et}}(E_{i,\bar k},R)\simeq(T_pE_i)^\vee\). In a summand of degree \(2c\) pick \(t\) slots of degree two and \(d_i\) slots of degree one for each curve. With \(D'=\sum_i d_i=2(c-t)\), the summand after twist is
\[
 \left(\bigotimes_i (T_pE_i)^{\otimes d_i}\right)
 \otimes R(-D'/2).
\]
Indeed the alternating Weil pairing identifies the dual with the Tate module twisted by \(-1\), and the common determinant is cyclotomic. Under any isolated special linear action the last twist is trivial. A slot of degree one counts once both in the degree and in the complementary degree \(2M-2c\). Thus \(d_i\le D_i\) as used in Corollary~\ref{E}.

The class of \(\Delta^\circ\) is the degree-\((1,1)\) component of the diagonal. To check the normalization, pairing the diagonal against two degree-one classes gives their cup pairing on the curve. A symplectic basis has pairing matrix with off-diagonal entries \(1,-1\), so the inverse tensor is the alternating pair up to sign. This check over the integral lattice rules out a factor of two. Products of these corrected diagonals and the prescribed point classes give the basis of Lemma~\ref{pair} on every all-even summand, with signs from ordering the degree-one factors. Summands having an odd \(d_i\) have zero invariant lattice as soon as the action contains two isolated nontrivial opposite unipotents in that factor.

\begin{proof}[Proof of Theorem~\ref{D}]
Fix a Tate basis. The absolute group of the torsion field is the inverse image of \(K_a\) under the original representation, so its image equals \(K_a\) by hypothesis. Serre's open image theorem \cite{serre} supplies such a depth for each \(p\). In the one-curve case every \(d_1\) is even, and each positive degree-one count gives exactly \(W_{d_1}\). The largest possible \(d_1\) is \(D\), attained by choosing \(D\) degree-one slots and \(c-D/2\) degree-two slots. The remaining number of degree-zero slots is \(m-c-D/2\ge0\). The thresholds of Theorem~\ref{B} imply that \(\gamma_{p,a}(d)\) is nondecreasing through the positive even degrees. The direct sum statement of Proposition~\ref{product} proves the exact loss, with zero when every slot is Tate of degree zero or two. The cycle calculation above identifies the target. This proves Theorem~\ref{D}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{E}]
For one curve use \cite{serre}. For several curves the finite-index assertion follows from \cite[Theorem 1.1]{lom}, since the curves are geometrically pairwise non-isogenous and none has CM. Denote the joint image by \(G\) and the group with common determinant by \(\mathcal G\). For each \(i,p\) consider the subgroup \(U_i(R)\) in \(\mathcal G\) supported in that one adelic slot, acting as \(U(t)\). Its intersection with \(G\) has index \(p^e\le J\). Indeed its cosets inject into \(\mathcal G/G\), and a closed subgroup of finite index in \(R\) is \(p^eR\) for some \(e\ge0\). We do not assume that an orbit size divides \(J\). Instead take the normal subgroup \(P\subset\mathcal G\) given by the copy of \(K_1^1\) supported in the same slot. It is pro-\(p\), since reduction between successive principal levels has elementary abelian kernel. The group \(PG\) is a subgroup and
\[
 [P:P\cap G]=[PG:G]\mid J .
\]
This index is a power of \(p\), hence at most \(p^{v_p(J)}\). Applying the coset injection to \(U_i(pR)\subset P\) gives \(e\le1+v_p(J)\). Both bounds hold also for \(L_i(R)\).

Every element of the absolute group of \(k\) has its \(b\)-th power fixing the normal closure of \(F\). Taking lifts of these unipotents and raising them to the \(b\)-th power therefore leaves the isolated parameters \(p^{A_p}R\) available in each direction over \(F\). This argument works even when \(F/k\) is not normal. The common determinant of each isolated element is one as required. The integral lattice fixed by all these tests is generated by the displayed cycles, so the larger Galois group has exactly the same target. Its loss is at most the loss for the tests. Apply Theorems~\ref{A} and \ref{C} for each positive \(d_i\), and Proposition~\ref{product} on the blocks and their direct sum. For \(p>J\) prime to \(b\), \(A_p=0\), and for \(3(p-1)>\max_i m_i\) all these unit tests have zero loss. This proves Corollary~\ref{E}.
\end{proof}

\begin{corollary}[Uniformity in families of growing rank]\label{rankbase7}
In Corollary~\ref{E}, suppose that the normal closure of \(F/k\)
contains a fixed finite Galois extension \(K/k\) with group \(G_0\)
and is multiquadratic over \(K\). Then one may use
\(b=2\exp(G_0)\), independently of the number of quadratic generators.
This includes regular wreath products with elementary abelian base.

In particular, let \(A/\Q\) be given by \(y^2=x^3+x+2\).
For every \(t\ge1\) there is a family of degree \(2^t\)
multiquadratic fields \(F\) with
\[
 A(F)_{\tor}=A(\Q)_{\tor},\qquad \rk A(F)\ge \rk A(\Q)+t.
\]
The number of distinct fields in this family of absolute discriminant
at most \(X\) is asymptotic to
\(\kappa_t X^{1/2^t}(\log X)^{t-1}\) for some \(\kappa_t>0\).
On every fixed power of \(A\) the bound in Corollary~\ref{E}
uses \(b=2\) for all these fields and all \(t\).
\end{corollary}
\begin{proof}
Raising any element of the Galois group of the normal closure
to \(\exp(G_0)\) puts it in a kernel of exponent dividing two.
The curve \(A\) is non-CM since its \(j\)-invariant \(432/7\)
is nonintegral. It remains to construct and count the fields.

Fix \(t\). By Northcott's theorem and the bounded difference
between the canonical height and half the logarithmic height
of the \(x\)-coordinate, only finitely many torsion points on
\(A\) have degree at most \(2^t\). Let \(B\) be a finite Galois
extension containing their coordinates. Use the integral quartic
\[
 H(u,v)=v(u+4v)(u^2-4uv+32v^2).
\]
Take integer pairs in a fixed narrow open sector in the positive
quadrant whose closure away from zero stays inside that quadrant.
Choose this sector disjoint from its translates by nonidentity
rational linear automorphisms of \(H\). This is possible since
the projective group acts faithfully on four distinct roots,
the only scalar automorphisms are \(\pm1\), and a generic ray
has trivial stabilizer. Require \((u,v)\equiv(1,1)\bmod 4\)
and \((u,v)\equiv(0,1)\bmod\ell\) for every odd prime
\(\ell\) ramified in \(B\) or dividing the discriminant of \(H\).
Then \(H\equiv1\bmod4\) and the odd primes just listed do
not divide \(H\), since \(H(0,1)=128\).

Choose \(t\) such pairs with values \(d_i>1\) whose product
is squarefree. Put \(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_t})\).
The supports are disjoint and nonempty, giving degree \(2^t\).
Each quadratic subfield ramifies at a prime unramified in \(B\),
so \(F\cap B=\Q\) and torsion is unchanged. For each pair,
\[
 x=\frac{u}{4v},\qquad y=\frac{\sqrt{H(u,v)}}{8v^2}
\]
gives a point of \(A\). It cannot be torsion because its
\(y\)-coordinate is irrational. The points have distinct nontrivial
quadratic characters, which proves the rank inequality.

Here are details of the count. Write \(Z=X^{1/2^{t-1}}\).
By the conductor--discriminant formula the discriminant is
\((\prod_i d_i)^{2^{t-1}}\), since each \(d_i\) occurs in
half the characters and all nonempty products are fundamental discriminants.
For a fixed modulus and a fixed residue pair the number of
points in the sector with \(1<H\le T\) is
\(cT^{1/2}+O(T^{1/4}+1)\), with \(c>0\) the area for
\(0<H\le1\) divided by the squared modulus. Indeed this region
is bounded with piecewise smooth boundary and scales by \(T^{1/4}\).
For \(t\) such lists, counting ordered tuples of product at most
\(Z\) gives a main term
\[
 \frac{\prod_i c_i}{2^{t-1}(t-1)!}\,
 Z^{1/2}(\log Z)^{t-1}.
\]
To see this, the weighted sum of \(H^{-1/2}\) up to \(T\)
on one list is \((c/2)\log T+O(1)\) by partial summation.
Convolving successively with the remaining lists integrates
the preceding logarithmic power, with error
\(O(Z^{1/2}(1+\log Z)^{t-2})\) for \(t\ge2\).
At the first convolution the summed one-list error is
\(O(Z^{1/2})\) by the same point count.
Thus excluding prime squares from the product up to any fixed
cutoff multiplies the initial constant by the corresponding local
densities. Every factor is positive by \(H(0,1)=128\) at odd
primes and the prescribed classes at two. At unrestricted primes
the factor is \(1-O_t(\ell^{-2})\) by simplicity of the projective
roots and independence of the pairs.

On a shell \(Y^4<H\le2Y^4\) the coordinates
are \(O(Y)\). For primes \(\ell>L\) outside the fixed list,
a square dividing \(H\) either divides a single factor or comes
from \(\ell\mid u,v\). In both cases \(\ell\ll Y\).
The latter pairs number \(O(Y^2/\ell^2)\) per prime.
For each linear factor a square costs \(O(Y^2/\ell^2+Y)\)
pairs, and the quadratic factor satisfies the same bound by
fixing \(v\) prime to \(\ell\) and lifting at most two simple
roots. Summing over primes gives \(O(Y^2/L)+o(Y^2)\).
For two shells \(Y\le Y'\), a shared prime \(L<\ell\le Y\)
costs \(O(Y^2(Y')^2/\ell^2)\) by the single divisibility counts.
Each first value has boundedly many prime factors above \(Y\)
as \(Y\to\infty\), each costing
\(O((Y')^2/\ell+Y')\) on the second shell.
These estimates pass to the product count by summing over
dyadic value shells. Indeed the sum of \(\prod_i Y_i^2\)
for \(\prod_i Y_i^4\le Z\) is
\(O_t(Z^{1/2}(1+\log Z)^{t-1})\) by grouping the shell
indices by their sum. Shells with any one scale bounded
contribute lower order. Letting \(L\) tend to infinity therefore
gives the full positive product.

By Stewart and Xiao \cite[Lemma 2.4]{sxquartic}, the pairs
with \(0<H\le T\) whose value has more than one rational
automorphism orbit of representations number
\(O(T^{1/2-\delta})\) for some \(\delta>0\).
Their contribution is negligible by the same shell bound.
Each remaining value occurs only once in our sector. The minimal
nontrivial quadratic subfield discriminants under divisibility
recover the unordered generators. Dividing the ordered main term
by \(t!\) and substituting for \(Z\) proves the assertion.
\end{proof}

\begin{corollary}[Simultaneous torsion fields]\label{jointfield}
Let \(E_i,X,c\) be as in Corollary~\ref{E}. Suppose the joint \(p\)-adic image over \(k\) contains \(\mathcal G_a(\det K_a)\). For \(a\ge1\) put \(F_a=k(E_i[p^a]:1\le i\le s)\), and put \(F_0=k\). Over \(F_a\) the exact loss on the indicated cohomology is the maximum of the losses in Proposition~\ref{simultaneous} over all assignments
\[
 0\le d_i\le m_i,\qquad
 0\le 2c-\sum_i d_i\le2\sum_i(m_i-d_i),\qquad
 \sum_i d_i\ \text{even},
\]
taking loss zero for \(\sum_i d_i=0\). The image hypothesis holds at every sufficiently large depth for each fixed \(p\).
\end{corollary}
\begin{proof}
The joint image over the torsion field is the intersection with the principal subgroup in every factor. Equality with the common determinant group follows from the hypothesis and the Weil pairing. The finite-index result used in Corollary~\ref{E} gives the last assertion by openness. The displayed constraints say exactly that the required number of degree-two factors can be chosen among the unused positions. Apply the K\"unneth description and the direct sum formula. The test is finite, since any noncentral choice requires \(p^h-1<d_i/2\) for some \(i\).
\end{proof}

\subsection{Transfer to an elliptic projector}
\begin{corollary}[Projection to the elliptic summand]\label{projected}
Let \(X/k\) be a smooth projective threefold over a number field
\(k\) and \(E/k\) a non-CM elliptic curve. Assume there are algebraic
correspondences over \(k\) with integer coefficients inducing
equivariant maps
\[
\begin{aligned}
 i:\HH^1_{\mathrm{\acute et}}(E_{\bar k},R)(-1)
    &\longrightarrow \HH^3_{\mathrm{\acute et}}(X_{\bar k},R),\\
 j:\HH^3_{\mathrm{\acute et}}(X_{\bar k},R)
    &\longrightarrow \HH^1_{\mathrm{\acute et}}(E_{\bar k},R)(-1)
\end{aligned}
\]
with \(ji=N\operatorname{id}\) for a nonzero integer \(N\) prime to \(p\).
Thus \(ij/N\) is an integral projector over \(R=\Z_p\), and
its image is the projected summand. For \(r\ge1\) the tensor product
of these summands in degree \(6r\) on \(X^{2r}\), twisted by \(3r\),
has exact loss \(\gamma_{p,a}(2r)\) over \(k(E[p^a])\) under the image hypothesis of Theorem~\ref{D}. The integral target is generated by the images of pairing cycles (with coefficients in \(R\)).
\end{corollary}
\begin{proof}
For examples of the rational elliptic-projector construction see the public manuscript \cite{xv}. The explicit hypotheses here suffice without any assertion that the required integral maps exist for every such threefold. The two splitting correspondences, with inverse involving \(1/N\), identify the projected lattice with
\(\HH^1_{\mathrm{\acute et}}(E_{\bar k},R)^{\otimes 2r}(r)\),
since the shift on each degree-three factor is \(-1\). By the Weil pairing this is \(W_{2r}\) as a Galois lattice. The identification and its inverse preserve every congruence. Theorem~\ref{B} and the cycle calculation give the result. Inverting the exact denominator of a rational cohomological projector alone would not supply these integral inverse correspondences.
\end{proof}

\subsection{Integral Hodge classes in the same decomposition}
\begin{proposition}[The Hodge realization]\label{hodge}
Fix an embedding \(k\hookrightarrow\mathbb C\) and \(X\) as in Corollary~\ref{E}. The same lists of products, using noncrossing pairings within each block and all allowed degree assignments, form a \(\Z\)-basis of the integral Hodge classes of degree \(2c\) on \(X(\mathbb C)\).
\end{proposition}
\begin{proof}
We include the argument to identify the comparison lattice, in the non-CM part of the setting of \cite[Theorem 3.1]{lh}. Work on rational first homology. The smallest rational algebraic subgroup containing the Hodge circle on the direct sum of one copy of each block lies in \(\prod_i\SL_2\) by the polarizations. The identity component contains the circle, since it is connected, so the minimal subgroup is connected. In each factor the projection has full Lie algebra. Indeed, in a real basis the circle is the rotation group, and the trace-zero matrices decompose under conjugation into its one-dimensional Lie algebra and the two-dimensional irreducible real space of symmetric trace-zero matrices. A proper projected Lie algebra would consist only of the rotation direction. As it is defined over \(\Q\), this would give a nonscalar rational endomorphism commuting with the circle. Clearing denominators makes it a holomorphic endomorphism of the elliptic curve, algebraic by the equivalence for complex elliptic curves, contradicting the absence of CM.

A Lie subalgebra projecting onto each of these simple factors is the whole product unless two factors are identified by a Lie algebra isomorphism. To see this, induct on the number of factors. If the projection dropping the last factor is full, the kernel in the last factor is an ideal there. A nonzero ideal gives the whole last factor, and zero kernel gives the graph of a surjection from the preceding product. Its commuting ideal images force this map to factor through a single factor. If the projection is proper, induction already gives such a pair.

Any identification over \(\Q\) makes the two standard rational modules isomorphic. Explicitly, transport the usual \(\mathfrak{sl}_2\) triple to the second representation. The image of the diagonal generator has trace zero and eigenvalues \(1,-1\), since its adjoint action has eigenvalues \(0,2,-2\). Take a rational vector of eigenvalue one and its image under the lowering operator. The commutator relation shows that the latter is nonzero and is sent back by the raising operator. This gives the required basis. The isomorphism intertwines infinitesimal Hodge circles and hence the circles themselves. After scaling it induces an isogeny, excluded by geometric non-isogeny (isogenies of complex elliptic curves defined over \(\bar k\) descend to \(\bar k\), since a finite kernel consists of algebraic torsion points and the quotient is determined up to isomorphism by its \(j\)-invariant). The connected group is therefore the full product.

On a summand of weight zero after twisting, the Hodge tensors are precisely the vectors fixed by this circle, hence rationally by the product group. Lemma~\ref{pair} works over \(\Q\) and its unit minors give saturation over \(\Z\), also for tensor products by taking tensor bases. The degree assignment and diagonal normalization used above hold integrally in Betti cohomology, proving the assertion.
\end{proof}

\subsection{A saturated elliptic summand at primes of the index}\label{saturproof15}
\begin{proof}[Proof of Theorem~\ref{satur15}]
Choose bases in which \(i\) has diagonal entries \(p^u,p^v\).
The image of \(G_F\) on \(V_E\) is \(K_a\), because the action
is dual to that on the Tate module and inverse transpose
preserves this subgroup. The action on \(L\) is conjugated
by the diagonal matrix of \(i\). Thus \(U(p^{a-\delta})\)
and \(L(p^{a+\delta})\) occur, writing \(L(t)\) for the
lower addition as before. Integrality forces \(\delta\le a\).
The conjugated group is generated topologically by these
two elements and the diagonals with both entries in \(1+p^aR\),
by conjugating the triangular factorization for \(K_a\).
The twist acts by the inverse \(r\)-th power of the
determinant, since \(\det V_E=R(-1)\).
Lemma~\ref{pair} gives the invariant lattice in the chosen
basis of \(L\). Under \(i\), every alternating two-tensor
picks up exactly the determinant \(p^{u+v}\), up to a unit
from the trivialization. The noncrossing basis on both sides
therefore proves the asserted equality and rank. If
\(\delta>0\), the map \(p^{-u}i\) has a one-dimensional kernel
modulo \(p\) stable under \(G_k\), excluding residual
irreducibility.

We prove the precision assertion. The case \(\delta=0\) is
Theorem~\ref{B}, equivalently the stated thresholds. Assume henceforth \(\delta>0\). The baseline
\(a\) is witnessed by the tensor of first basis vectors, which
is fixed by the upper additions and passes the other tests to
at least precision \(a\). Fix \(h\ge1\) and put
\[
 b_0=\max(1,a-\delta),\quad A=p^{a+h-b_0},
 \quad B=p^{(h-\delta)_+},\quad q=q_{p,a}(h).
\]
Then \(A\ge q\ge B\), with \(B\mid q\).
For the upper bound, any successful vector modulo \(p^{a+h}\)
also passes the upper test at depth \(b_0\), by powering when
the original depth is zero. Lemma~\ref{linear} therefore gives
divisibility of deletion by \(A\) and insertion by \(B\).
These conditions and the diagonal tests separate by weight.
Choose a weight component outside the invariant lattice
modulo \(p\) by Lemma~\ref{smith}. At weight \(k\ne r\)
the diagonal test gives \(q\mid(r-k)\) by \eqref{units}.
If \(k<r\), insertion gives \(k+1\ge B\) by Lemma~\ref{bier}.
If \(k>r\), deletion gives \(2r-k+1\ge A\) by exchanging
the letters. Both imply \(r\ge B-1+q\).
At weight \(r\), choose \(j\ge1\) with \(E^{(j)}x\) primitive
as in Lemma~\ref{central}, now writing \(E,F\) for deletion
and insertion. Its proof gives \(A\mid j\) and
\(F E^{(j)}x\equiv0\bmod B\), since \(B\mid A\).
Consequently \(r-j+1\ge B\), again sufficient.

Conversely set \(r_0=B-1+q\). In degree \(2r_0\) use
Lemma~\ref{highest} with its power equal to \(B\), as
\(2r_0-(B-1)+1=B+2q\) is divisible by \(B\).
The tensor at weight \(B-1\) is fixed by every upper addition,
including the unit one. Its insertion is divisible by \(B\),
so the lower additions pass modulo \(p^{a+h}\).
The exponent on a diagonal ratio is \(q\), giving precisely
the required divisibility by \eqref{units}. Append \(r-r_0\)
alternating pairs for any \(r\ge r_0\). The resulting primitive
off-central tensor proves sharpness.
\end{proof}

\begin{corollary}[Odd cohomology and specified algebraic classes]\label{oddcycle15}
Let \(X/k\) be smooth projective and \(b\ge0\). Let an algebraic
correspondence over \(k\) with integral coefficients induce
a rationally injective map from \(V_E\) to
\[
 H_X=\HH^{2b+1}_{\mathrm{\acute et}}(X_{\bar k},R)(b)/
                       (\text{torsion}).
\]
Take \(L\) to be the intersection in \(H_X\otimes\Q_p\)
of \(H_X\) with the rational image. Then Theorem~\ref{satur15}
gives the exact loss on the saturated tensor summand
\(L^{\otimes 2r}(r)\), and the quotient of its invariants by the
specified products of images of corrected diagonals is
\[
  (R/p^{r(u+v)}R)^{\binom{2r}{r}/(r+1)}.
\]
If an integral reverse map composes to multiplication by
\(N\ne0\), then \(v\le v_p(N)\).
\end{corollary}
\begin{proof}
The lattice \(L\) is Galois stable and primitive in \(H_X\),
so it splits as an \(R\)-module. Taking tensor powers preserves
this primitivity. We work on this tensor lattice, in degree
\(2r(2b+1)\) with total twist \(r(2b+1)\), and use the external
products of the given correspondence to transport the classes.
In the torsion-free K\"unneth decomposition this is the
indicated tensor component. If other cohomology groups have
torsion, the assertion is made on the displayed tensor lattice
of free quotients. The two invariant lattices and the stated
quotient follow from Theorem~\ref{satur15}. In Smith coordinates
a reverse integral map must send the second lattice basis vector
to \(N p^{-v}\) times the corresponding source vector,
proving the bound.
\end{proof}

For example if the map is multiplication by \(p\) on
\(V_E\), then \(u=v=1\). The precision is unchanged while
the specified products lose \(2r\) powers of \(p\) in the
invariant lattice. This happens already on \(E\) using \(p\)
times the identity correspondence. The full set of algebraic
classes contains the ordinary corrected diagonal products.
This example rules out using the index of a particular choice
of correspondences as the obstruction to integral algebraicity.

\subsection{Permutation of elliptic factors and integral transfer}\label{weilarith20}
The regular action on coordinate divisors used in
\cite[Theorem~5.2]{catg20} gives a rational comparison of
potential classes with classes over the base. We first record
what the same construction preserves integrally. We then consider
the entire cohomology of powers of the restriction of scalars.
Here the main issue is the contribution of stabilizers divisible
by the prime, both to the precision and to the distribution of
elementary divisors.

For a smooth projective \(Y/k\) with torsion-free geometric
\(R\)-cohomology put
\(T^i(Y)=\HH^{2i}_{\mathrm{\acute et}}(Y_{\bar k},R(i))\).
For a finite extension \(L/k\) write
\(\mathcal A_L^i(Y)\) for the \(R\)-span of classes of
codimension \(i\) cycles defined over \(L\). For \(j\ge1\)
use
\[
 \mathcal E^i_{L,j}(Y)=
 \frac{(T^i(Y)/p^jT^i(Y))^{G_L}}
      {\operatorname{im}(\mathcal A_L^i(Y)\to T^i(Y)/p^jT^i(Y))}.
\]
At \(j=\infty\) use integral coefficients throughout, with
\(p^\infty T=0\). For a lattice \(M\) with group action by
\(\Gamma\), write \(B_j(M,\Gamma)\) for the number of Smith
valuations at least \(j\) in its difference stack, including
infinite valuations. Equivalently it is the dimension over
\(\F_p\) of the image of \((M/p^jM)^\Gamma\) in \(M/pM\),
by the Smith criterion. This convention includes \(j=\infty\).

\begin{proposition}[Integral comparison at every precision]\label{induce20}
Let \(L/k\) be a finite extension of number fields of degree \(J\),
let \(E/L\) be any elliptic curve, and put
\(X=\operatorname{Res}_{L/k}E\). For every \(Y\) as above and
\(0\le i\le\dim Y\) there is a common split injection
\[
        \mathcal E^i_{L,j}(Y)
         \ \lhook\joinrel\longrightarrow\
        \mathcal E^{i+1}_{k,j}(X\times Y)
       \qquad(1\le j\le\infty)
\]
compatible with reduction. On the summand spanned by the
coordinate origin divisors tensored with \(T^i(Y)\), the difference
stack over \(k\) has the Smith list over \(L\) of \(T^i(Y)\)
together with \((J-1)\operatorname{rank}_R T^i(Y)\) entries of
valuation zero. This includes the primes dividing \(J\).
\end{proposition}
\begin{proof}
Over \(\bar k\) the factors of \(X\) are indexed by the embeddings
of \(L\), identified with \(G_k/G_L\). Denote the identity
embedding by \(o\). For each index \(s\) let \(u_s\) be the
pullback of the origin class and set
\(u_s^\vee=\prod_{t\ne s}u_t\). The classes indexed by \(o\)
are defined by cycles over \(L\). Indeed over \(L\) one has the
distinguished factor and the product of the remaining factors,
coming from the diagonal component and its complement in
\(\operatorname{Spec}(L\otimes_k L)\). The second product of
origin classes is the pullback of the origin of that complement.
The integral pairing \(\int_X u_s^\vee u_t=\mathbf1_{s=t}\)
gives a split permutation summand.

For \(v\) invariant over \(L\) at the specified precision send
it to
\[
       \sum_{gG_L\in G_k/G_L} u_{go}\times gv .
\]
Projection back takes cup product with the pullback of \(u_o^\vee\)
and integrates over \(X\). This returns \(v\) over \(L\). Conversely
on the stated summand every invariant is obtained this way since
its component at \(go\) is determined by its component at \(o\).
On classes of cycles the forward map is the class of the
pushforward along the finite base change from \(L\) to \(k\)
of the exterior product with \(u_o\). The reverse map is an
intersection and pushforward over \(L\). Thus both maps pass
to the indicated quotients without dividing by \(J\).
The same formulas commute with reduction. Before quotienting
by cycles they give equal \(B_j\) on the two sides of the
summand comparison for every \(j\ge1\), including infinity.
Comparing the ranks supplies the remaining entries.
\end{proof}

We now suppose \(L/k\) is Galois with group \(\Pi\) of order
\(J\), \(E\) is defined over \(k\), \(X=\operatorname{Res}_{L/k}E_L\),
and the image of \(G_L\) on \(T_pE\) is \(K_a\), \(a\ge1\).
This holds, for instance, for the extension in Theorem~\ref{D}.
For \(b\ge1\) put \(N=bJ\). In codimension \(0<c<N\) define
\[
       T=T^c(X^b),\qquad r=\min(c,N-c),\qquad
       D=2r,\qquad e=v_p(\gcd(J,2c)).
\]
Let \(\mathcal C\) be the \(R\)-span of the transfers from \(L\)
to \(k\) of products of point classes and corrected diagonals
on the \(N\) elliptic factors of \(X^b_L\).

\begin{proposition}[Loss and cycle denominators]\label{lossres20}
With these hypotheses we have
\[
 p^e T^{G_k}\subseteq\mathcal C\subseteq
      \mathcal A^c_k(X^b)\subseteq T^{G_k},
 \qquad
 \eta(T,G_k)\le\gamma_{p,a}(D)+e .
\]
In particular all integral Tate classes are generated by these
transfers when \(p\nmid\gcd(J,2c)\). If \(p\mid J\) and
\(p\nmid 2c\), then
\[
                     \eta(T,G_k)=\gamma_{p,a}(D).
\]
\end{proposition}
\begin{proof}
The factors of \(X^b_L\) form a disjoint union of \(b\) regular
\(\Pi\)-sets. A K\"unneth summand is labelled by a function
\(\omega\) on these factors with values \(0,1,2\) of sum \(2c\).
Write \(d=d(\omega)\) for the number of ones. Then \(d\) is
even and \(0\le d\le D\), and the corresponding lattice
\(M_\omega\) over \(L\) is \(W_d\) by Theorem~\ref{D}, with
\(W_0=R\) trivial. The signed permutations on degree-one
factors are included in the actual action. Put \(S_\omega\)
equal to the stabilizer in \(\Pi\), of order \(s\).
Its action on the factors is free, so \(s\) divides both \(J\)
and the sum \(2c\) of the labels. Denote its inverse image in
\(G_k\) by \(\Gamma_\omega\).

The orbit summand has invariants at every precision identified
with \(M_\omega^{\Gamma_\omega}\) at that precision by the same
coset formula as in Proposition~\ref{induce20}, using
\(G_k/\Gamma_\omega\). In particular the positive and infinite
Smith counts and the loss agree with those for this one
stabilizer. If an integral invariant has component \(y\)
at \(\omega\), this component is a combination of the indicated
cycle classes over \(L\) by the cycle calculation of
Theorem~\ref{D}. Transferring this combination gives exactly
\(s\) times the orbit invariant, by grouping the \(J\)
translates into cosets. Since \(s\mid\gcd(J,2c)\), multiplying
by \(p^e/s\in R\) gives the asserted inclusion.

If \(x\in M_\omega\) is fixed modulo \(p^j\) by
\(\Gamma_\omega\), it agrees with some \(y\in M_\omega^{G_L}\)
modulo \(p^{(j-\gamma_{p,a}(D))_+}\), by Theorem~\ref{B}
and monotonicity. For \(j>\gamma_{p,a}(D)+v_p(s)\) the sum
of the \(s\) translates of \(y\) differs from \(sx\) by a
multiple of \(p^{j-\gamma_{p,a}(D)}\). Dividing the sum by
\(s\) thus gives an integral invariant congruent to \(x\)
modulo \(p^{j-\gamma_{p,a}(D)-v_p(s)}\). For smaller \(j\)
the claimed loss is automatic. Taking the maximum over
orbits gives the bound.

For the equality, \(p\mid J,\ p\nmid2c\) makes \(p\) odd,
\(e=0\) and \(0<D<N\). It suffices to find a subset of \(D\)
factors with trivial stabilizer. Place ones there and all
remaining labels equal to zero if \(c\le N/2\), two otherwise.
The chosen orbit then recovers the full loss of \(W_D\).
We prove the subset assertion even for one regular orbit.
Taking complements if needed put \(k_0=\min(D,N-D)\).
For \(k_0=1\) freeness suffices, and for \(k_0=2\) take a point
and its translate by an element of order \(p\). No element can
swap them since it would have to be this translate and square
to the identity on that point.

For \(3\le k_0\le N/2\) a nontrivial stabilizer contains a
subgroup of prime order \(\ell\mid k_0\). For any one such
subgroup the proportion of fixed subsets is
\[
                 \binom{N/\ell}{k_0/\ell}\Big/\binom N{k_0}.
\]
This decreases as \(k_0\) increases by steps of \(\ell\)
up to \(N/2\). Indeed the ratio of successive numerator
terms is \((N-k_0)/(k_0+\ell)\), whereas the denominator
ratio is \(\prod_{i=1}^\ell(N-k_0-i+1)/(k_0+i)\),
at least as large by pairing the first numerator with the
last denominator. For \(\ell=2\) the proportion is therefore
at most \(3/((N-1)(N-3))\) from \(k_0=4\), with \(N\ge8\).
For odd \(\ell\) it is at most
\((N/\ell)/\binom N\ell\le 2/((N-1)(N-2))\).
Both bounds are strictly below \(1/(N-1)\).
Distinct prime-order subgroups intersect trivially, giving
at most \(J-1\le N-1\) choices. The union bound supplies
a subset with trivial stabilizer. This proves equality.
\end{proof}

\begin{corollary}[Exact transfer exponent at odd primes]\label{indexres20}
Let \(f\) be the least integer \(u\ge0\) for which
\(p^u T^{G_k}\subseteq\mathcal C\). Then
\[
       v_p(\gcd(J,c))\ \le\ f\ \le\ v_p(\gcd(J,2c)).
\]
In particular \(f=v_p(\gcd(J,c))\) for odd \(p\) and also for
\(p=2\) if \(v_2(J)\le v_2(c)\). When \(p=2\), \(J\) is even
and \(c\) is odd one has \(f=1\). In each case the lower bound
used for equality is already attained on classes algebraic over
\(k\).
\end{corollary}
\begin{proof}
The upper bound is Proposition~\ref{lossres20}. Write
\(u_0=v_p(\gcd(J,c))\) and take a subgroup of \(\Pi\) of
order \(p^{u_0}\), using a Sylow subgroup and a series of its
subgroups with successive indices \(p\). Choose \(c\) factors
forming a union of its orbits. Label them two and the others
zero. The distinguished summand has rank one generated by the
product of origin classes, and its stabilizer has order \(s\)
divisible by \(p^{u_0}\). Its action on this generator is trivial.
Thus the orbit invariant with coefficient one is integral,
and the projection of every transfer to this component has
coefficient in \(sR\). Indeed the contribution from each source
component in the orbit is a sum of \(s\) equal translates, and
all other components give zero. The orbit sum of the corresponding
coordinate subvarieties is itself a cycle over \(k\), by finite
Galois descent with each distinct subvariety taken once.
This proves the lower bound.

In the remaining asserted dyadic case take an involution of
\(\Pi\). Label one pair of its factors by ones, another
\((c-1)/2\) pairs by twos, and all remaining pairs by zeros.
There are enough factors since \(c+1\le N\). The stabilizer
has order two, since its order divides the number of ones.
The \(G_L\)-invariant lattice on this component has rank one
generated by the corrected diagonal on the pair, times the
specified point classes. The swap fixes the corrected diagonal
also as an algebraic cycle. The orbit sum therefore descends
over \(k\), and the same projection argument forces every
transfer coefficient to be even. This proves \(f=1\).
\end{proof}

The exponent for transfers measures a genuine integral restriction
on one particular construction of cycles. The witnesses in this
proof have algebraic representatives over the ground field
independently of the divisibility of their transfer coefficients.

\subsection{An arithmetic transition with varying extension degree}
The cohomology in Proposition~\ref{lossres20} presents two
sources of variation. The number of degree-one slots fluctuates,
and their labellings can have nontrivial stabilizer. For the
Smith distribution, even when \(e>0\), both effects can be
controlled with constants independent of the extension degree.

\begin{lemma}[Random degree assignments]\label{free20}
Use the labellings \(\omega\) in Proposition~\ref{lossres20}
with probability \(2^{d(\omega)}/\binom{2N}{2c}\) each.
Then
\[
     \mu:=\mathbb E d=\frac{4c(N-c)}{2N-1},\qquad
     r\le\mu\le 2r,\qquad
     \operatorname{Var} d\ll r.
\]
There is an absolute \(\kappa>0\) such that, for \(r\ge10\),
\[
  \Pr(|d-\mu|\ge\mu/2)
       +N^5\Pr(S_\omega\ne1)\ll e^{-\kappa r}.
\]
\end{lemma}
\begin{proof}
Choose \(2c\) sites uniformly among \(N\) pairs of sites.
Each label counts the sites chosen in that pair. This gives
the stated measure and \(d\) counts pairs with exactly one
site chosen. Each pair contributes
\(2(2c)(2N-2c)/(2N(2N-1))\) in expectation. This proves
the mean formula and its bounds.

Complementing the chosen set preserves \(d\) and its
stabilizer, so use \(2r\) sites from now on. Expose them
one at a time without replacement. Two possible choices at
a given step have completions in bijection by interchanging
those sites, with \(d\) changing by at most two. The conditional
expectation martingale thus has increments of absolute value
at most two. An increment \(Y\) has conditional exponential
moment at \(s\) at most \(\cosh(2s)\le e^{2s^2}\), by convexity
on \([-2,2]\) and conditional mean zero. Iteration followed by
Markov's inequality at \(s=u/(8r)\) and its negative gives
\(\Pr(|d-\mu|\ge u)\le2e^{-u^2/(16r)}\) for \(u>0\).
Integration gives the variance estimate.

Fix \(g\ne1\) of order \(q\) in \(\Pi\). It acts on the
factors in \(N/q\) cycles of length \(q\). First suppose
\(N\le100r\). Select sites independently with probability
\(z=r/N\) and condition on the total being \(2r\).
This event has probability at least \(1/(2N+1)\) since
\(2r\) is a binomial mode. Before conditioning the three
label probabilities are \((1-z)^2,2z(1-z),z^2\), each at most
\(\rho=(99/100)^2\). A cycle is constant with probability at most
\(\rho^{q-1}\), independently between cycles. Thus the conditional
probability that \(g\) fixes the labelling is bounded by
\((2N+1)\rho^{N/2}\), allowing all the stated polynomial factors
and the union over \(g\).

If \(N>100r\), a fixed labelling has at most \(2r/q\)
nonzero cycles. If \(q>2r\) it is impossible. Otherwise
the count of underlying site choices is at most
\[
       4^r\sum_{0\le j\le 2r/q}\binom{N/q}{j}2^j
        \le 4^r(2r+1)(\exp(1)N/r)^{2r/q}.
\]
Indeed each nonzero cycle has two choices of label and the
number of choices within singleton pairs is at most \(2^{2r}\).
For the inequality use \(\binom{N/q}j\le(\exp(1)N/(qj))^j\)
and monotonicity of \((2\exp(1)N/(qu))^u\) on \(0<u\le2r/q\).
Divide by \(\binom{2N}{2r}\ge(N/r)^{2r}\).
The resulting bound is \((2r+1)(4\exp(1)r/N)^r\).
Even after multiplication by \(N^6\) this decreases exponentially
in \(r\) uniformly over \(N>100r,\ r\ge10\), by taking
\(N=100r\) in the bound with exponent \(6-r\) on \(N\).
This covers the union and finishes the proof.
\end{proof}

Let \(h\ge1,\ P=p^h\). For the corrected action of
Theorem~\ref{transition17} at positive depth and even degree
denote the profile by \(\Psi_{p,a,h}^{\rm ev}\).
Thus the multiset uses \(Q=0\), with \(u+v\) even except
when \(p=2,\ a=1,\ h\ge2\), in which case all sums are allowed.
In particular there are only two possible profiles.

\begin{proposition}[Transition on powers of restrictions of scalars]\label{weiltrans20}
In the setting of Proposition~\ref{lossres20}, uniformly as
\(r\to\infty\), one has
\[
 \frac{J P^3}{\binom{2N}{2c}}
       \big(B_{a+h}(T,G_k)-B_\infty(T,G_k)\big)
       =\Psi_{p,a,h}^{\rm ev}(P/\sqrt\mu)+O(r^{-1}).
\]
The constant is absolute. In particular \(p,a,h,J,b\) may all
vary, including when \(p\mid J\). Also
\[
 \frac{J B_\infty(T,G_k)}{\binom{2N}{2c}}
       =\frac{2^{3/2}}{\sqrt\pi}\mu^{-3/2}+O(r^{-5/2}).
\]
\end{proposition}
\begin{proof}
For \(j\ge1\), including infinity, put
\(f_j(d)=2^{-d}B_j(W_d,K_a)\). On each orbit with trivial
stabilizer, the comparison in Proposition~\ref{lossres20}
shows that the Smith count equals that for one copy of
\(W_d\). The other orbits contribute at most their total rank,
and each \(f_j\) lies in \([0,1]\). Therefore
\[
 \left|\frac{J B_j(T,G_k)}{\binom{2N}{2c}}-\mathbb E f_j(d)\right|
       \le (J+1)\Pr(S_\omega\ne1).
\]
This use of the orbit argument is valid for positive precision.
It would fail at \(j=0\), when all columns are counted.

For \(P\le2rJ\), multiply this comparison at \(a+h\) and
infinity by \(P^3\) and subtract. The combined error is
\(O(\exp(-\kappa' r))\) for an absolute \(\kappa'>0\), by
\((J+1)(2rJ)^3\le16r^3 N^4\)
and Lemma~\ref{free20}, absorbing the remaining polynomial
in \(r\) by decreasing the exponent. If \(P>2rJ\), the difference
\(B_{a+h}(T,G_k)-B_\infty(T,G_k)\)
vanishes by Proposition~\ref{lossres20}. Indeed for any
positive level \(s\) attained beyond \(a\) on \(W_{2r}\)
we have \(p^s\le 2r\) by Theorem~\ref{B}, and \(p^e\le J\).
The profile in that range is \(O(e^{-c_0 r})\) for an absolute
\(c_0>0\) by the Gaussian bound in Theorem~\ref{transition17}.

Write \(\Psi=\Psi_{p,a,h}^{\rm ev}\). By the binomial
transition and its proof, on \(d>0\)
\[
     P^3(f_{a+h}(d)-f_\infty(d))
            =\Psi(P/\sqrt d)+O(d^{-1}).
\]
The left side vanishes for \(d=0\), and the profiles and
their first two derivatives under \(x\,d/dx\) are uniformly
bounded for all \(x>0\). Indeed each differentiated series
is still bounded by a constant times
\(x^3\sum_{j\ge1} j^2 e^{-c_1(jx)^2}\), by absorbing the
extra polynomial factors into the Gaussian. This also justifies
differentiation on compact intervals. In particular the
left side in the last display stays bounded even outside
\([\mu/2,3\mu/2]\). Its expected contribution there is
exponentially small by Lemma~\ref{free20}.

On this interval the first two ordinary derivatives of
\(s\mapsto\Psi(P/\sqrt s)\) are \(O(\mu^{-1})\) and
\(O(\mu^{-2})\). Taylor expansion about \(\mu\) gives the
claimed result, since the linear term has mean zero over the
full range, the removed part is exponentially small by
\(0\le d\le2r\), and the quadratic error costs
\(O(\operatorname{Var}(d)/\mu^2)=O(r^{-1})\).

For infinity the Catalan count of Lemma~\ref{pair} and
Stirling's estimate give
\(f_\infty(d)=2^{3/2}d^{-3/2}/\sqrt\pi+O(d^{-5/2})\)
for positive even \(d\). Repeat the expansion on the same
interval with the second derivative \(O(\mu^{-7/2})\),
using \(f_\infty\le1\) elsewhere. The variance now contributes
\(O(r^{-5/2})\), proving the last assertion.
\end{proof}

For example fix a non-CM elliptic curve over a number field and
an odd prime. For all sufficiently large \(a\), take
\(L=k(E[p^a])\). The image is \(K_a\) over \(L\), and
\(p\mid J\) since the image over \(k\) already contains
\(K_{a-1}\) by the open image theorem \cite{serre}. In all
interior codimensions prime to \(p\) the exact loss holds
over \(k\) itself and the invariant lattice is generated by
algebraic transfers. The distribution result applies also in
the other codimensions as \(r\) grows.

\subsection{Descent through cyclic and dihedral groups}\label{polygonsec20}
Retain the hypotheses and notation of Proposition~\ref{lossres20}.
In particular \(L/k\) is Galois, the elliptic curve is defined
over \(k\), and the image over \(L\) is precisely \(K_a\)
with \(a\ge1\). We distinguish three lattices
\[
  \mathcal C\ \subseteq\ \mathcal A^c_k(X^b)\
               \subseteq\ T^{G_k}.
\]
In fact \(\mathcal C\) includes the transfers of \emph{all}
codimension \(c\) cycle classes over \(L\). To see this, put
\(T_L=T^{G_L}\). By the calculation at the start of
Section~\ref{arith}, \(T_L=\mathcal A_L^c(X^b)\) has an
\(R\)-basis of products of point classes and corrected diagonals.
The transfer on classes is the norm
\(\mathrm N_\Pi=\sum_{\sigma\in\Pi}\sigma\), since geometric
base change of pushforward from \(L\) sums the translates.
Consequently \(\mathcal C=\mathrm N_\Pi T_L\). Descending
cycles through intermediate fields may give strictly more.

For a label \(\omega\), let \(S=S_\omega\) and put
\(A_\omega=M_\omega^{G_L}\). For a subgroup \(H\le S\)
write \(\mathrm N_H=\sum_{\sigma\in H}\sigma\) on this
lattice. For \(y\in A_\omega^S\), denote by \([y]_\Pi\)
the sum of its translates over \(\Pi/S\), placing \(y\) in
the component \(\omega\) first. The inverse to this orbit
construction is projection to \(\omega\). On the orbit in
question the lattice of transfers corresponds precisely to
\(\mathrm N_S A_\omega\). Indeed, transferring a vector supported
at \(\omega\) gives the indicated norm at that component.
A vector supported at another label in the orbit can first
be translated to \(\omega\) without changing its norm under
\(\Pi\). Other orbits contribute zero. In particular
\[
 T^{G_k}/\mathcal C \simeq
     \bigoplus_{\omega\ {\rm modulo}\ \Pi}
               A_\omega^S/\mathrm N_S A_\omega ,
\]
where each summand uses its own stabilizer. If \(H\) is a
Sylow \(p\)-subgroup of \(S\) and \(p^j y=\mathrm N_H z\)
with \(z\in A_\omega\), then
\[
       \mathrm N_S z=[S:H]p^j y.
\]
This follows by grouping the norm by left cosets and using
\(S\)-invariance of \(y\). The index is a unit in \(R\),
and normality of \(H\) is unnecessary.

\begin{proposition}[Algebraicity by polygonal orderings]\label{polygon20}
If for every label \(\omega\) a Sylow \(p\)-subgroup of
\(S_\omega\) is cyclic or dihedral, then
\[
                     \mathcal A^c_k(X^b)=T^{G_k}.
\]
Here dihedral includes the Klein four group. The hypothesis
holds in particular if \(v_p(\gcd(J,2c))\le1\), and also
if \(p=2\) and \(v_2(\gcd(J,2c))\le2\).
\end{proposition}
\begin{proof}
Fix a component and a Sylow subgroup \(H\) as above. The
action on the \(d\) slots labelled one is free. Suppose
first that \(d>0\). Order those slots at the vertices of a
regular polygon, using residues modulo \(d\). For a cyclic
group of order \(m\) use rotation by \(d/m\) positions.
For a dihedral group of order \(2m\), \(m\ge2\), write
\(d=2mk_0\), and use the rotation by \(2k_0\) positions
and the reflection \(i\mapsto1-i\). The rotation has order
\(m\) and is inverted by the reflection. Every reflection
in the resulting group has odd offset and fixes no vertex
because \(d\) is even. Nonidentity rotations also have no
fixed vertex. Thus these models are free actions on \(d\)
vertices. They can be identified with the given \(H\)-action
by matching orbit representatives and extending equivariantly.
For \(d=2\) just take the two vertices with their unique
matching.

With this ordering, take the noncrossing perfect matchings
of the one-slots. Their products of corrected diagonals,
multiplied by the product of the prescribed point classes
on the two-slots, give an integral basis of \(A_\omega\)
by Lemma~\ref{pair} and the cycle calculation. For \(d=0\)
the same statement uses the unique empty matching. The
basis consists of actual cycle classes. Under the chosen
action they are permuted without signs, because each
corrected diagonal is symmetric as a cycle and the ordering
preserves noncrossing under rotations and reflections.
In tensor coordinates each product can differ from the
corresponding oriented tensor by a sign. Using the cycles
themselves accounts for this choice and the signs from
permuting odd cohomological degrees.

The invariant submodule of a permutation basis is freely
spanned by the sums over distinct elements of its orbits.
Each such sum has a representative over the fixed field
\(L^H\). Indeed use the same products as cycles, expanded
as sums of coordinate and diagonal subvarieties. The factors
in each product occupy disjoint slots. The sum over distinct
matchings is \(H\)-invariant as a cycle over \(L\), so the
coefficients are constant on each orbit of irreducible
components. The sum of the distinct components in that
orbit descends with multiplicity one by finite Galois
descent, since the extension is separable. This argument
avoids averaging by \(|H|\).

Now \(y\in A_\omega^S\) lies in \(A_\omega^H\), hence is
an \(R\)-linear combination of these cycle classes over
\(L^H\), supported in cohomology at \(\omega\). Push them
forward to \(k\). The sum over \(\Pi/H\) equals
\([S:H][y]_\Pi\), so \([y]_\Pi\) is in the cycle lattice
over \(k\). Sum over the label orbits. Finally \(|S|\)
divides \(\gcd(J,2c)\) and every group of order four is cyclic
or a Klein four group, giving the stated sufficient conditions.
\end{proof}

\begin{proposition}[Two criteria for the transfer exponent at two]\label{dyadnorm20}
Let \(p=2\), \(1\le u=v_2(c)<v_2(J)\), and \(m=2^{u+1}\).
Use \(f\) from Corollary~\ref{indexres20}, so the exponent
of \(T^{G_k}/\mathcal C\) is \(2^f\).
\begin{enumerate}
\item If every subgroup of \(\Pi\) of order \(m\) is cyclic,
then \(f=u\).
\item Suppose some subgroup \(H\le\Pi\) of order \(m\) has an
index-two subgroup \(U\) and an involution \(z\in H\setminus U\).
Then \(f=u+1\). The lower bound is witnessed by a cycle over
\(k\).
\end{enumerate}
\end{proposition}
\begin{proof}
Corollary~\ref{indexres20} gives \(u\le f\le u+1\).
For the first criterion it suffices to treat a stabilizer \(S\)
with \(v_2(|S|)=u+1\), since otherwise its norm applied to an
invariant already gives a unit times a divisor of \(2^u\)
times the invariant. Its Sylow subgroup \(H\) is cyclic of
order \(m\). If \(t\) is the number of slots labelled two,
then \(m\mid t\) by freeness. Thus \(d/2=c-t\) has valuation
\(u\) and in particular \(d>0\). Order the one-slots as for
the cyclic group in Proposition~\ref{polygon20}.

No noncrossing perfect matching is fixed by \(H\). Indeed,
since \(m\ge4\), a generating rotation sends a diameter to
a distinct diameter, crossing it. A fixed matching could
therefore contain no diameter. A rotation preserving an
unordered edge would have to interchange its ends unless it
were the identity. An interchange by a rotation requires
a diameter. Hence every edge of a fixed matching would have
an orbit of length \(m\), contradicting \(m\nmid d/2\).
For each matching the stabilizer in \(H\) is thus proper
and has order dividing \(2^u\). Its norm sum from a single
basis element equals this stabilizer order times the orbit
sum. It follows that \(2^u A_\omega^H\subseteq\mathrm N_H
A_\omega\). The coset calculation above now gives
\(2^u A_\omega^S\subseteq\mathrm N_S A_\omega\) on every
orbit, proving the first assertion.

For the second criterion label one regular \(H\)-orbit by
ones, \(c-m/2\) more slots in whole \(H\)-orbits by twos,
and the others by zeros. This is possible since
\(c\equiv m/2\bmod m\), \(m\mid N\) and \(0<c<N\), so both
\(c\) and \(N-c\) are at least \(m/2\). The stabilizer contains
\(H\) and its order divides the number \(m\) of one-slots
by freeness, hence \(S=H\). Identify the one-slots with \(H\)
under left translation. Pair \(x\) with \(xz\), taking
each unordered pair once. Left translation preserves this
matching. Write \(y\) for the product of its corrected
diagonals and the prescribed point classes. The product
is invariant as a cycle under \(H\), so its distinct
translates give a cycle over \(k\) with class \([y]_\Pi\).

We construct an integral \(H\)-invariant functional on
\(A_\omega\) taking a unit value on \(y\). Choose an ordering
of the one-slots and use the tensor identification with
\(W_m\), fixing a basis of the determinant twist and the
point factors. With \(e_1,e_2\) the two letters of a Tate
basis, take the coefficient of the word having \(e_1\) on
\(U\) and \(e_2\) on its complement. Denote the restriction of
this coefficient to \(A_\omega\) by \(\ell\).
Every edge of the chosen matching joins opposite cosets
because \(z\notin U\). The alternating pair on each edge
therefore contributes a unit, with precisely one choice of
term giving the specified word. Thus \(\ell(y)=\pm1\).

To check invariance, a lift of an element of \(H\) acts on
the one-slots by the common determinant-corrected linear
action and a signed permutation of the tensor positions.
The linear action fixes every pairing product, since each
alternating pair contributes one determinant. The sign
of the permutation is positive. In fact \(H\) is noncyclic,
since in a cyclic group of order \(m\ge4\) the unique
involution belongs to the index-two subgroup. Each element
of \(H\) therefore has order dividing \(m/2\). Left translation
has an even number of cycles of the same length and is even.
The two cosets of \(U\) are either preserved or interchanged.
On a pairing tensor the coefficients of the chosen word and
its complement are both zero if some edge has equal letters,
and otherwise differ by \((-1)^{m/2}=1\). The equality
extends to \(A_\omega\) by the pairing basis. This proves
that \(\ell\) is \(H\)-invariant. In particular
\(\ell(\mathrm N_H A_\omega)\subseteq mR\). Projection to
\(\omega\) now shows that \(2^u[y]_\Pi\) cannot be a transfer
even from an arbitrary cycle over \(L\). This proves \(f=u+1\).
\end{proof}

\begin{corollary}[Codimension twice an odd integer]\label{klein20}
Let \(p=2\), \(c\equiv2\bmod4\), \(4\mid J\).
Every integral Tate class in \(T\) is in the \(\Z_2\)-span
of cycle classes over \(k\). The quotient by transfers
from \(L\) has exponent four if \(\Pi\) contains a Klein
four subgroup, and exponent two otherwise.
\end{corollary}
\begin{proof}
Here \(v_2(\gcd(J,2c))=2\), so Proposition~\ref{polygon20}
applies. A Klein four group has an involution outside each
of its subgroups of index two. In its absence every subgroup
of order four is cyclic. Apply Proposition~\ref{dyadnorm20}
with \(u=1\).
\end{proof}

These conclusions concern the image of the cycle class map
with \(R\)-coefficients. They do not assert equality of cycles
modulo rational equivalence or integral generation at all
primes simultaneously. In Corollary~\ref{klein20} the quotient
by transfers can have exponent four even though the quotient
by classes of cycles over \(k\) is zero.

\begin{proposition}[The first quaternionic range]\label{quat20}
Let \(p=2\), \(v_2(c)=2<v_2(J)\) and
\(\min(c,N-c)<12\). The transfer exponent \(2^f\) is eight
if \(\Pi\) contains a subgroup of order eight admitting the
second criterion of Proposition~\ref{dyadnorm20}, and four
otherwise. In particular it is four for the quaternion group
of order eight in this range.
\end{proposition}
\begin{proof}
The second criterion already proves the first alternative.
Among the groups of order eight only the cyclic and quaternion
groups fail that criterion. Indeed if all nonidentity elements
are involutions, the group is elementary abelian. Otherwise
a noncyclic group has a cyclic subgroup of order four. An
involution outside it suffices. In its absence, writing \(i\)
for a generator and \(j\) for any element outside, we have
\(j^2=i^2\). The two generators cannot commute, since then
\(ij\) would be an outside involution. Thus conjugation by
\(j\) inverts \(i\), giving the quaternion group.

Work on any label with stabilizer \(S\). As in the proof of
Proposition~\ref{dyadnorm20}, the bound four holds if
\(v_2(|S|)\le2\) or if its Sylow subgroup of order eight is
cyclic. In the remaining case write \(H\) for a quaternion
Sylow subgroup. It acts freely on the slots. If \(d\) slots
have label one and \(t\) have label two, then \(8\mid t\)
and \(d/2=c-t\equiv4\bmod8\). Since
\(d/2\le\min(c,N-c)<12\), we have \(d=8\), a single regular
orbit of \(H\).

Identify the eight slots with \(i^a j^b\) in lexicographic
order of \(0\le a<4,\ 0\le b<2\), beginning with slot zero.
All left translations are even permutations. Over the rational
numbers the pairing products lie in the kernel of the operator
sending a four-subset to the sum of its three-subsets. Indeed,
use the two letters indexed by bits zero and one, and record
the positions of the ones. Changing a single one to zero and
summing kills an alternating pair, hence each product. This
integer operator \(D_0\) is surjective over \(\Q\). With \(U_0\)
the transpose inclusion operator increasing subset size by one,
\[
        D_0 U_0-U_0 D_0=2\,\mathrm{id}
                \qquad\text{on three-subsets},
\]
where the same symbols are used on adjacent levels. The
off-diagonal entries cancel and the diagonal is \(5-3\).
Taking inner products proves injectivity of \(U_0\) there.
The rank assertion persists over \(\Q_2\). On \(H\)-invariants
surjectivity persists by averaging in characteristic zero.
The orbit counts in the two degrees are
\((70+6+6\cdot2)/8=11\) and \(56/8=7\): the involution
fixes six four-subsets, each order-four element fixes two,
and only the identity fixes an odd subset. Hence the invariant
pairing space has dimension at most four.

Use the coefficients of the four words
\[
 01010011,\quad01001011,\quad01000111,\quad00100111
\]
on the norms of the four pairing products
\[
 01|23|45|67,\quad01|23|47|56,\quad
 01|27|34|56,\quad03|12|47|56.
\]
Orient the pairs as written, absorbing a possible overall sign
into each generator. The resulting matrix, with words as rows,
is
\[
 M_0=\begin{pmatrix}
 0&2&-2&-4\\0&0&2&0\\-4&2&-2&0\\0&-2&2&0
 \end{pmatrix}.
\]
For clarity the entry at word \(w\) and matching \(P\) is
\(\sum_{g\in H}\prod_{(a,b)\in P}(w_{ga}-w_{gb})\).
The slot multiplication is
\((a,b)(c',d')=(a+(-1)^b c'+2bd',b+d')\) modulo \(4,2\)
in the two coordinates. These formulas give the displayed
integers by eight summands per entry. We have
\(\det M_0=64\) and
\[
             4M_0^{-1}=\begin{pmatrix}
0&0&-1&-1\\
0&2&0&-2\\
0&2&0&0\\
-1&0&0&-1
             \end{pmatrix}.
\]
The norms therefore span the invariant space over \(\Q_2\)
and the four coefficients separate it. For any integral fixed
vector \(y\) these coefficients are integral, so the inverse
matrix shows that \(4y\) is an integral combination of norms.
Applying the coset calculation with odd index \([S:H]\)
gives the same bound on this label orbit. The lower bound
four follows from Corollary~\ref{indexres20}.
\end{proof}

\subsection{An exact test for every finite permutation group in the regular construction}
\label{classification21}
We give a finite decision criterion for the transfer exponent,
including the undecided cases of Proposition~\ref{dyadnorm20}.
Its input consists of a multiplication table for \(\Pi\) and
the integers \(b,c\). It does not require the matrix of any
Galois element on the Tate module. It is exponential in general.
A separate test will concern descent by orbit sums of cycles.

Let \(F\) be a finite group acting freely on \(d\) positions,
\(d\) even, by \(d/|F|\) copies of its regular action. Allow
\(d=0\). Let \(P_d\) be the pairing lattice of
Lemma~\ref{pair} over \(\Z_2\), with the action on tensor
positions multiplied by the permutation sign. The convention
includes \(P_0=\Z_2\). On a label with this stabilizer this
is the actual action, since the common linear action with
determinant correction fixes pairings. Use the noncrossing
basis in any ordering and let \(Z(F,d)\) be the following
integer matrix. Its rows are all words \(w\) with \(d/2\)
ones and \(d/2\) zeros. Its columns are noncrossing matchings
\(P\), and its entries are
\[
 Z(F,d)_{w,P}=\sum_{g\in F}\operatorname{sgn}(g)
          \prod_{(i,j)\in P}(w_{gi}-w_{gj}),\qquad i<j .
\]
For an empty matching the product is one. Write \(\nu(F,d)\)
for the largest 2-adic valuation of a nonzero Smith entry,
or zero for rank zero.

\begin{lemma}[Norm and splitting test]\label{normsplit21}
The exponent of \(P_d^F/\mathrm N_F P_d\) is \(2^{\nu(F,d)}\).
For \(v=v_2(|F|)>0\), one has \(\nu(F,d)=v\) exactly when
\(P_d\) contains the trivial \(\Z_2 F\)-lattice as a direct
summand. Both assertions are independent of the ordering of
the positions.
\end{lemma}
\begin{proof}
The columns are the word coordinates of the norm on the
pairing basis, up to a fixed choice of signs. Its image has
saturation \(P_d^F\) in the word lattice. Indeed the pairing
lattice is saturated by Lemma~\ref{pair}, taking fixed vectors
preserves saturation, and multiplication by \(|F|\) on these
vectors factors through the norm. This proves the Smith rule.

Take a basis for \(P_d^F\), a direct summand as a module over
\(\Z_2\), in which the image of the norm has generators
\(2^{a_i}y_i\), \(0\le a_i\le v\). If \(a_i=v\), let
\(\lambda\) pick out that coordinate on \(P_d^F\). The map
\(x\mapsto\lambda(\mathrm N_F x)/|F|\) is integral, invariant
and takes value one on \(y_i\). Conversely any equivariant
projection onto a trivial summand sends the norm image into
\(|F|\Z_2\), proving necessity. The action for another ordering
is conjugate by transport of positions.
\end{proof}

\begin{proposition}[Only the critical subgroups are needed]\label{critical21}
Suppose \(1\le u=v_2(c)<v_2(J)\) and put \(m=2^{u+1}\).
Perform the following tests.
\begin{enumerate}
\item For every subgroup \(H\le\Pi\) of order \(m\) and
every odd \(q\ge1\) with \(qm\le D\) and \(qm<N\), test
whether \(\nu(H,qm)=u+1\). One copy of each isomorphism
type suffices.
\item If \(2c=N\), also test whether \(\nu(\Pi,N)=u+1\).
\end{enumerate}
Then \(f=u+1\) if any test is positive and \(f=u\) otherwise.
Combined with Corollary~\ref{indexres20} this determines the
exponent for every finite group and every allowed \(b,c\).
\end{proposition}
\begin{proof}
First assume all tests are negative. By the orbit description
in Section~\ref{polygonsec20} it suffices to bound each label
quotient by \(2^u\). This is immediate if \(v_2(|S|)\le u\).
Otherwise a Sylow subgroup \(H\) of \(S\) has order \(m\),
since \(|S|\mid2c\). The number \(t\) of twos is divisible by
\(m\), so \(d=2(c-t)\) is an odd multiple of \(m\).
When \(d<N\), apply the test for \(H\) and the odd-index
coset argument of Section~\ref{polygonsec20}. For \(d=N\)
all labels are one, so \(2c=N\) and \(S=\Pi\), precisely the
second test. The lower bound \(u\) always holds.

Conversely the second test uses an actual orbit. To realize a
positive first test we must realize the subgroup itself as a
stabilizer. Write \(n=N/m\). There are \(n\) orbits of \(H\)
on the slots. We claim there is a union of \(q\) of them
whose stabilizer is exactly \(H\). Any larger stabilizer
contains a subgroup \(B\) minimal strictly above \(H\).
Its index \(l=[B:H]\) divides \(n\) and \(q\), hence is
odd and at least three. Distinct such \(B\) meet in \(H\).
Their number is at most \((J/m-1)/2\le(n-1)/2\), by counting
cosets outside \(H\). For any one of them the fraction of
choices fixed is
\[
              \binom{n/l}{q/l}\big/\binom nq .
\]
In fact each \(B\)-orbit consists of \(l\) orbits of \(H\),
whether or not \(H\) is normal. Both \(q,n-q\) are positive
multiples of \(l\). By the binomial comparison in the proof
of Proposition~\ref{lossres20}, valid for any integer step
\(l\), this fraction is at most
\((n/l)/\binom nl\le2/((n-1)(n-2))\).
When any such \(B\) is possible we have \(n\ge6\), so the
union of these events has probability less than one.
This proves the claim.

Give the chosen slots label one. Assign label two to a union
of \((c-qm/2)/m\) further \(H\)-orbits, an integer since \(q\)
is odd and \(c\equiv m/2\bmod m\). It lies between zero and
\(n-q\) since \(qm\le D\). Use zero elsewhere. The stabilizer
is exactly \(H\) by construction. Its norm quotient therefore
attains \(2^{u+1}\) by Lemma~\ref{normsplit21}.
\end{proof}

For fixed \(\Pi,c\) the answer is thus constant once \(bJ>2c\).

\subsection{Descent by orbit sums and the first failures}
\label{orbitsec21}
Write \(B(F,d)\subseteq P_d^F\) for the lattice generated by
sums over distinct translates of a perfect matching, using
the cycle signs. All matchings, including crossing ones, are
allowed. For tensor computations, orient every pair in increasing
order. The sign of a product relative to the cycle class
accounts for putting the resulting sequence of positions into
the ambient order. One can equivalently use the signed action
on one oriented product and sum over cosets of its matching
stabilizer. The action of that stabilizer on the product
is trivial, since the permutation sign cancels the reversals
of the individual edges. Modulo two all signs can be omitted.
Let
\[
   \delta(F,d)=\dim_{\F_2}P_d^F/(B(F,d)+2P_d^F).
\]
These tests concern a specific class of cycles. Relative traces
from proper subgroups and the distinction between lattices and
their reductions are standard in the theory of permutation
modules, see \cite[Section~2.3]{lass21}. In the present problem
the images of the matching orbits can fail to be saturated even
on a free set of positions.

\begin{proposition}[Testing integral orbit generation]\label{orbitgen21}
For a label \(\omega\) with \(d\) ones and stabilizer \(S\),
the quotient of the Tate lattice on its orbit by the classes
of orbit sums of products of points and corrected diagonals is
\(P_d^S/B(S,d)\). This is a finite 2-group requiring exactly
\(\delta(S,d)\) generators. In particular, if \(\delta(S,d)=0\)
on every label orbit then all integral Tate classes descend
algebraically. For a Sylow two-subgroup \(H\le S\) the former
quotient embeds into \(P_d^H/B(H,d)\).
\end{proposition}
\begin{proof}
The orbit inverse from Section~\ref{polygonsec20} identifies
the lattice of orbit sums exactly as stated: above the chosen
label the distinct matchings in one global orbit form precisely
one \(S\)-orbit. Each such sum descends as a cycle by the
argument of Proposition~\ref{polygon20}. The lattice contains
\(\mathrm N_S P_d\), since the norm of a matching is its
distinct orbit sum times its stabilizer order. Thus the quotient
is finite, killed by \(|S|\), and its minimum number of generators
is its dimension modulo two. On restriction an \(S\)-orbit
splits into \(H\)-orbits, and relative trace to \(S\) of an
\(H\)-orbit sum is an integral multiple of the corresponding
\(S\)-orbit sum. The composite on the quotient multiplies by
the odd index \([S:H]\), proving injectivity.
\end{proof}

\begin{proposition}[Free actions on at most sixteen slots]\label{sixteen21}
Suppose \(F\) is a two-group acting freely on \(d\le16\)
positions, with \(d\) even. Then \(\delta(F,d)=0\) unless
\(|F|=d=16\). In that case \(P_d^F/B(F,d)\) is elementary
abelian of rank \(\delta\) given below. In the table \(z\)
is the order of the center, \(i\) the number of involutions,
\(a_0\) the exponent, and \(s_0\) the number of distinct squares
in \(F\), including the identity. The column \(\kappa\) is one
if some index-two subgroup omits an involution, zero otherwise.
The column \(\rho\) is the rational invariant dimension.
\[
\begin{array}{rrrr|r|rr}
 z&i&a_0&s_0&\kappa&\rho&\delta\\ \hline
16&3&8&4&1&105&0\\
16&1&16&8&0&95&0\\
2&5&8&4&1&114&0\\
4&3&8&4&1&105&0\\
2&9&8&4&1&130&0\\
2&1&8&4&0&98&0\\
16&7&4&2&1&123&2\\
16&3&4&4&0&107&2\\
4&7&4&3&1&123&1\\
4&3&4&3&0&107&2\\
4&11&4&2&1&139&0\\
4&3&4&2&1&107&2\\
4&7&4&2&1&123&0\\
16&15&2&1&1&155&6
\end{array}
\]
Moreover \(\nu(F,16)=3+\kappa\) for \(|F|=16\).
\end{proposition}
\begin{proof}
We detail the finite enumeration, including the rank and
divisibility checks. For \(d=0\) the empty matching gives the
assertion. Otherwise \(|F|\) divides \(d\). Groups of order at
most four, cyclic groups and dihedral groups are covered by
the polygon argument. For order eight use \(d=8,16\).
For order sixteen use \(d=16\).

\emph{Group enumeration.}
Use the five groups of order eight, namely \(C_8\),
\(C_4\times C_2\), \(C_2^3\), the dihedral group of order
eight, and \(Q_8\). Here \(C_j\) denotes a cyclic group of order
\(j\). To see exhaustiveness, a noncyclic group of exponent
four has an index-two cyclic subgroup. An outside involution
acts trivially or by inversion, and its absence gives \(Q_8\)
as in Proposition~\ref{quat20}. Exponent two gives the
elementary abelian group. For each such group \(B_0\), run
over permutations \(\alpha\) fixing the identity, retaining
multiplication-preserving ones. For every \(t\in B_0\) with
\(\alpha(t)=t\) and \(\alpha^2(x)t=tx\) for all \(x\), form
the table
\[
       (x,e)(y,f)=
         (x\alpha^e(y)t^{ef},\, e+f\bmod 2)
         \qquad (e,f\in\{0,1\}).
\]
This is the extension by a letter acting by \(\alpha\) and
squaring to \(t\). For associativity one moves \(t\) across
the third input by \(tx=\alpha^2(x)t\), using also
\(\alpha(t)=t\). Translations are bijective. Conversely every
group of order sixteen has a subgroup of index two, and any
outside element gives exactly these data. Keep one table per
isomorphism type by extending a partial bijection starting at
the identity: try all unused images of the first unmapped
element with the same order and centralizer size, close under
products, and reject conflicts or failures of injectivity.
At a full assignment require the entire multiplication table
to be preserved. This gives the fourteen rows displayed,
identified uniquely by the first four columns. The test for
\(\kappa\) uses all subsets of eight elements containing the
identity and closed under multiplication.

\emph{Ranks.}
Set \(h=d/2\) and let \(o(g)\) be the order of \(g\).
The rational dimension is
\[
 \rho=\frac1{|F|}\sum_{g\in F}(-1)^{d-d/o(g)}
 \left(\binom{d/o(g)}{h/o(g)}
             -\binom{d/o(g)}{(h-1)/o(g)}\right)
\]
with nonintegral lower indices giving zero. Indeed, deletion
from \(h\)-subsets to \((h-1)\)-subsets is surjective in
characteristic zero by Lemma~\ref{bier} and its kernel has
the pairing dimension, hence equals the pairing space by
Lemma~\ref{pair}. Both permutation actions are multiplied by
the permutation sign. Counting fixed subsets gives the formula.
Since \(P_d^F\) is saturated in the word lattice, the binary
rank of the orbit columns is \(\rho-\delta\).

Here are full recurrences for reproducing the binary rank.
Use the free action on copies of \(F\). Number the slots
from zero. For each nonidentity subgroup \(U\le F\), enumerate
all its invariant matchings recursively. On a remaining set
\(S_0\) take the least slot \(i\) and each possible partner
\(j\ne i\). Let \(O\) be the set of distinct \(U\)-translates
of \(\{i,j\}\). Keep this choice precisely when its endpoints
occupy \(2|O|\) positions. Remove them all, recurse and adjoin
\(O\) to each result. The empty input gives the empty matching.
This lists exactly the invariant matchings since the edge at
\(i\) forces every edge of its orbit. Subgroups are enumerated
as for \(\kappa\), taking all possible subgroup orders.
Add the noncrossing matchings, obtained by pairing the first
slot with each possible partner leaving even intervals on
either side and recursing independently there. These suffice
for the remaining columns: a matching with trivial stabilizer
has orbit sum equal to its norm, and all norms are generated
by those of the noncrossing basis, each a multiple of the
corresponding orbit sum.

For each listed matching \(P\), take the binary vector given
by the polynomial
\[
    \sum_{Q\in F P}\prod_{\{i,j\}\in Q}
                            (x^{2^i}+x^{2^j})\quad\text{over }\F_2 ,
\]
where the sum uses distinct matchings. The exponent records
exactly the bit mask of a word. Reduce each column by adding
the previously stored column of the same highest exponent
until zero or a new highest exponent occurs. In the latter case
store the reduced column under that exponent. Their number
gives the rank. For \(Q_8,C_4\times C_2,C_2^3\), respectively,
the ranks at \(d=8\) are \(4,5,7\), and at \(d=16\) they are
\(192,208,240\), equal to \(\rho\) in each case. For order
sixteen the differences from \(\rho\) are given in the last
column. Restricting to an index-two subgroup in that case
makes every invariant an orbit combination there. Its relative
trace lies in \(B(F,d)\), hence the quotient is killed by two.

\emph{Norm test.}
For \(\kappa=1\) the pairing and coefficient functional of
Proposition~\ref{dyadnorm20} give the maximal exponent, and
for the cyclic group the rotation argument gives the upper
bound three. In the cyclic case a noncrossing matching with
stabilizer of order eight exists: pair consecutive positions
around the polygon starting at position zero. The basis is
permuted, so its distinct orbit sum has order eight modulo
norms. For the three remaining rows use the matrix \(Z(F,16)\).
Their translations are even, so one row per orbit of words
suffices, the discarded rows being duplicates. There are
\(\binom{16}8-\binom{16}7=1430\) columns. Work modulo \(32\).
While there is an odd entry, move it to the first position,
multiply its row by its inverse, clear that column by row
subtractions and discard this row and column. When no odd
entries remain, divide the remaining matrix and the modulus
by two and repeat. Each odd pivot splits off a unit summand.
Dividing increases the original valuation for the next pivots
by one. The counts for valuations \(0,1,2,3,4\) are
\[
\begin{array}{rrrr|rrrrr}
 z&i&a_0&s_0&0&1&2&3&4\\\hline
2&1&8&4&84&8&2&4&0\\
16&3&4&4&77&20&5&5&0\\
4&3&4&3&77&20&5&5&0
\end{array}
\]
Each sum equals \(\rho\), so no nonzero Smith entry is
unaccounted for. Lemma~\ref{normsplit21} proves the claim.
\end{proof}

\begin{corollary}[A subgroup rule in a full range]\label{smallall21}
Suppose \(r=\min(c,N-c)<12\). In the remaining dyadic range
\(1\le u=v_2(c)<v_2(J)\), one has \(f=u+1\) exactly when
\(\Pi\) has a subgroup of order \(2^{u+1}\) with an involution
outside some subgroup of index two. Otherwise \(f=u\).

All integral Tate classes in this range are algebraic over \(k\)
at two if \(v_2(\gcd(J,2c))\le3\), or if every subgroup of
order sixteen in \(\Pi\) has \(\delta(F,16)=0\).
In all cases the quotient by classes over \(k\) is killed by two.
On an orbit with Sylow subgroup \(F\) of order sixteen,
the image of that orbit in this quotient has binary dimension
at most \(\delta(F,16)\).
\end{corollary}
\begin{proof}
Since \(2^{u+1}\mid N\) and \(2^u\mid c\), we have
\(2^u\mid r\), hence \(u\le3\). The cases \(u=1,2\)
follow from Corollary~\ref{klein20} and Proposition~\ref{quat20}.
For \(u=3\), \(r=8\), so \(d\le16\). A subgroup satisfying
the involution condition gives the upper exponent by
Proposition~\ref{dyadnorm20}. In its absence any stabilizer
with Sylow subgroup of order sixteen must have \(d=16\),
and the norm bound for that subgroup is eight by
Proposition~\ref{sixteen21}. Passing to the stabilizer costs
only an odd index. All smaller Sylow subgroups give the same
upper bound by their order, proving \(f=3\).

For descent, every Sylow two-subgroup of a label stabilizer
acts freely on the one-slots. Since \(d\le22\), its order
is at most four when \(d>16\). For \(0<d\le16\) use
Propositions~\ref{orbitgen21} and~\ref{sixteen21}. When
\(d=0\) the point product already descends on taking the
distinct translates. Summing over label orbits proves the
assertions, as orbit combinations are algebraic.
\end{proof}

For example with \(\Pi=C_2^4\), \(b=1\) and \(c=8\), the
all-one label alone has a quotient of rank six over \(\F_2\)
by matching orbit sums. For all other labels the Sylow subgroup
has order at most eight. Thus six is the exact dimension of
the defect of this construction for the entire degree. The next subsection constructs
all six missing classes.

\subsection{Saturated kernels and the six elementary abelian classes}
\label{kernelproof22}

We now allow any non-CM elliptic curve over a number field,
with no principal-image assumption over the splitting field.
In fact the calculation on a label with \(d=2h\) one-slots
uses only the pairing lattice \(P_d\), with the permutation
sign on tensor positions, from Section~\ref{classification21}.
Over any finite extension the image contains some principal
congruence subgroup by \cite{serre}. The integral invariants
on the one-slots are exactly \(P_d\): over the fraction field
the two opposite unipotent lines act through their full
algebraic groups by polynomial continuation, and the integral
pairing lattice is saturated by Lemma~\ref{pair}. The
determinant correction makes the pairings fixed by the
whole linear group. Thus only permutation descent remains.

Let \(F\) be a group permuting the one-slots. Write
\(B_{\rm ab}(F,d)\) for the sublattice of \(P_d^F\) generated
by projections of distinct orbit sums of classes of
\(h\)-dimensional abelian subvarieties of \(E^d\), allowing
translates. More precisely sum the geometric subvarieties
over their distinct translates by the permutation action
before taking classes. Translations by points do not affect
a cohomology class, so allowing cosets, or their Galois
orbits, adds only integer multiples of these generators.
The projected class of a product of ordinary diagonals is
the corresponding matching class. Consequently
\(B(F,d)\subseteq B_{\rm ab}(F,d)\).
The idea of using saturated determinants of abelian quotients
occurs over finite fields in \cite[Lemma~5.1]{catgdet22}.
Here the permutation action makes it possible to construct
each kernel with integral coordinate equations.

\begin{lemma}[Complementary minors]\label{minors22}
Let \(U\subseteq\Q^d\) be an \(h\)-plane stable under
\(F\) and let \(M\) have as rows a basis of \(U\cap\Z^d\).
There is an \(F\)-stable abelian subvariety whose projected
class has coordinates, up to a common sign,
\[
  (-1)^{\sum_{j\in S}j}\det M_S\det M_{S^c},
           \qquad S\subseteq\{0,\ldots,d-1\},\quad |S|=h ,
\]
where \(M_S\) selects the columns in \(S\) in increasing order.
Here coordinates mean coefficients of words with the first
basis letter exactly in \(S\). Every stable abelian subvariety
of dimension \(h\) is obtained by such a kernel.
When the group acts by Galois permutations, the projection
itself is represented by a cycle over the fixed field.
\end{lemma}
\begin{proof}
Primitivity extends the rows to an integral unimodular matrix.
Thus \(M:E^d\to E^h\) is a projection in new integral
coordinates and its kernel is connected. A permutation
preserving \(U\) changes the row basis by a unimodular
matrix and preserves this kernel as a subvariety. The class
is the pullback of the origin class. In a symplectic basis,
pulling back the \(h\) first letters and then the \(h\) second
letters gives two exterior expansions. Terms with exactly
one letter in each slot require complementary subsets.
Interleaving the two terms has sign
\((-1)^{\sum_{j\in S}j-h(h-1)/2}\), proving the formula.

Conversely let \(C\) be such a subvariety and consider the
coordinate maps \(C\to E\). Choose \(h\) coordinates giving
a map \(C\to E^h\) of full tangent rank. This is an isogeny,
so after composing a quasi-inverse with the inclusion into
\(E^d\) and clearing denominators we obtain an integral
matrix of rank \(h\), since \(\operatorname{End}_{\bar k}E=\Z\).
The space of rational row relations is the desired \(U\):
its primitive kernel contains \(C\) and is connected of
dimension \(h\). Stability is inherited from \(C\).

For projection apply the exterior product over all slots of
the degree-one correspondence
\(\Delta-[0]\times E-E\times[0]\).
Its action is the identity on first cohomology and zero on
degrees zero and two. Its expansion is permutation-invariant
as a cycle, so descends integrally by the component argument
of Proposition~\ref{polygon20}. Acting on the descended kernel
gives the required projected class. Exterior multiplication by
the point classes on two-slots and whole curves on zero-slots
works in exactly the same way, since the stabilizer preserves
both sets.
\end{proof}

To compute modulo a prime, any row basis of the saturated
local lattice suffices. The resulting vector changes by the
square of a unit. In particular at two it is unchanged.

\begin{proposition}[The defect after all abelian subvarieties]\label{abelian22}
Let \(F\) act regularly on sixteen positions and use
\(\Z_2\)-coefficients. Number the rows of
Proposition~\ref{sixteen21} from one to fourteen in their
displayed order. Then
\[
 P_{16}^F/B_{\rm ab}(F,16)\simeq
 \begin{cases}
 (\Z/2\Z)^2 & \text{rows }7,8,10,12,\\
 0 &\text{all other rows}.
 \end{cases}
\]
In particular six explicit kernels give a basis of the
quotient by matching sums for \(F=C_2^4\).
\end{proposition}
\begin{proof}
The quotient by matching sums is killed by two.
A subvariety with a proper stabilizer contributes zero to
that quotient: for the stabilizer the matching sums already
span by Proposition~\ref{sixteen21}, and their relative traces
lie in \(B(F,16)\). Thus it suffices to treat stable planes
in Lemma~\ref{minors22}, testing membership modulo two.
Only the six rows with positive defect need consideration.

For \(F=C_2^4\) index slots by the four-bit words for
\(0,\ldots,15\). For a row label \(a\) put
\(w_a(x)=(-1)^{a\cdot x}\), using the binary dot product.
Each set below prescribes the span of eight such rows, with
individual indices in hexadecimal notation:
\[
\begin{array}{ccc}
\mathtt{0123458a}&\mathtt{0145678e}&\mathtt{0345678e}\\
\mathtt{0168cdef}&\mathtt{0368cdef}&\mathtt{0278abcd}.
\end{array}
\]
The rows are orthogonal and translations act by signs. In
particular each plane is stable. Saturate before taking minors:
reducing the original Walsh vectors directly gives just one
line. The six projected columns have \(1760\) nonzero binary
entries each and raise the binary rank of the matching sums
successively from \(149\) to \(155\). The recurrences for
this calculation and the remaining rows are given below.

\emph{The five remaining groups.}
Use the normal form \(z^e a^u b^v\), indexed by
\(e+2u+8v\), with \(0\le e,v<2,\ 0\le u<4\).
The element \(z\) is a central involution and \(a^4=1\).
Specify the multiplication by
\[
\begin{array}{c|cc}
\text{row}& bab^{-1}& b^2\\\hline
7&a&1\\
8&a&z\\
9&za&1\\
10&za&z\\
12&a^{-1}&a^2
\end{array}
\]
These are the index-two constructions in the enumeration
above with the specified action and square. Their centers,
involutions, exponents and squares identify the indicated
rows. Use left translation on functions on \(F\).
For row nine take the joint span of the translates of the
following four functions, where signs denote \(1,-1\):
\[
\begin{array}{l}
\mathtt{+-00-+0000-+00+-}\\
\mathtt{+-+-+-+-00000000}\\
\mathtt{++++++++00000000}\\
\mathtt{++00--00--00++00}.
\end{array}
\]
Row elimination gives dimension eight. The projected column
has weight \(1760\) and raises the rank from \(122\) to \(123\).

\emph{Exhaustion for the other four groups.}
Start with the rational summands of linear characters. Enumerate
all homomorphisms \(t:F\to\Z/4\Z\) up to negation, retaining
the real and imaginary parts of \(\mathrm i^{t(x)}\) and
discarding the zero rows. Equivalently, enumerate the values
on \(z,a,b\), with \(t(z)\) even, checking the displayed
relations. Each resulting block is one irreducible rational
summand, since the nonreal pairs are conjugate and of order
four. They occur once by character orthogonality and span
the whole regular space for the abelian rows seven and eight.
For the two other rows they span the functions factoring
through the abelianization.

For rows ten and twelve the center is \(\langle z,a^2\rangle\).
For each choice \(\alpha,\beta\in\{0,1\}\) consider the function
\(x\) on this center given by
\(x(z^e a^{2j})=(-1)^{\alpha e+\beta j}\), extended by
zero. Take
\[
        x,\quad ax,\quad bx,\quad abx
\]
for the four rows of the corresponding block. They have
disjoint supports, and the four blocks are the rational
central eigenspaces. For row twelve the commutator subgroup
is generated by \(a^2\), so only the blocks with \(\beta=1\)
remain. For row ten it is generated by \(z\), so only the
blocks with \(\alpha=1\) remain. In all these remaining blocks
\(a,b\) anticommute as operators. In row twelve, and in row
ten with \(\beta=1\), both square to \(-1\).
Those blocks are irreducible over \(\Q\): the operator
\(r+s a+t b+w ab\) multiplied by \(r-s a-t b-w ab\) is
the sum of the four squares, so any nonzero vector generates
four independent vectors.

In row ten the remaining block with \((\alpha,\beta)=(1,0)\)
has \(a^2=1,\ b^2=-1\) as operators. Any stable subspace
is the sum of its two \(a\)-eigenspaces interchanged by \(b\).
Besides zero and the full block one must therefore allow
exactly the planes
\[
   \langle y,by\rangle,\qquad
   y=(1+a)(u x+v bx),\qquad (u:v)\in\mathbb P^1(\Q).
\]
The two vectors \((1+a)x,(1+a)bx\) span the positive
eigenspace by their independent supports. All subspaces
split across central eigenspaces by the sign projectors,
and split across the inequivalent linear-character blocks
by the corresponding character projectors over \(\Q(\mathrm i)\)
and conjugation. Thus the list exhausts the possibilities.

Take primitive integral \(u,v\). All rows in a selected basis
are mutually orthogonal. Indeed this follows from character
orthogonality, disjoint coset supports and the two different
\(a\)-eigenvalues for \(y,by\). The squared lengths for the
linear and central blocks are among \(16,8,4\). For \(y,by\)
they are \(8(u^2+v^2)\) of valuation at most four: if both
are odd the sum of squares is two modulo four.
Consequently any integral local vector in the selected
rational span has coefficients in \(2^{-4}\Z_2\) in this
basis, by taking inner products. If the basis changes by
multiples of \(32\), the same coefficients give an integral
vector with the same reduction modulo two in the new
span, and conversely. This proves equality of the reduced
saturated lattices. Scaling the projective pair by a dyadic
unit has no effect. It suffices to use
\[
   (1,t),\quad 0\le t<32,\qquad
   (t,1),\quad 0\le t<32,\quad t\text{ even}.
\]
The valuation argument applies equally after normalizing
by a unit in \(\Z_2\).

\emph{Exact rank recurrences.}
For rows seven, eight, ten and twelve enumerate all subsets
of whole blocks of total dimension eight. In row ten also
take subsets of dimension six omitting the split block and
adjoin each of the displayed \(48\) planes. For every list
of rows above, including rows nine and fourteen, process
vectors in sequence. Against each earlier pivot row \(r\)
with odd entry \(r_j\) at its pivot replace the current vector
\(v\) by \(r_jv-v_jr\). Skip a zero vector. Divide any
remaining vector by the largest common power of two and
choose its first odd coordinate as pivot. This gives eight
rows independent modulo two by triangularity. Their span
is therefore saturated over \(\Z_2\), so their reductions
compute the required local basis.

Initialize \(\mathcal W=\{\varnothing\}\) and for each reduced
row \(v\) replace \(\mathcal W\) by the symmetric difference
over \(i\) with \(v_i=1\) of the sets
\[
 \{S\cup\{i\}: S\in\mathcal W,\ i\notin S\}.
\]
Exterior multiplication in characteristic two proves that
the final set records precisely the odd maximal minors.
Append to the matching computation in
Proposition~\ref{sixteen21} the binary column supported on
\(S\in\mathcal W\) with \(S^c\in\mathcal W\), and use the
same highest-exponent elimination. Equal reduced row spaces
may be processed just once by using binary reduced row echelon
form. The counts are
\[
\begin{array}{c|rr|rr}
\text{row}&\text{lists}&\text{reduced spaces}&
 \text{initial rank}&\text{final rank}\\\hline
7&646&62&121&121\\
8&150&27&105&105\\
9&1&1&122&123\\
10&798&20&105&105\\
12&142&14&105&105\\
14&6&6&149&155
\end{array}
\]
The two rows reaching full rank need only the displayed
witnesses. For the four exhaustive rows the unchanged
rank proves that no abelian subvariety orbit adds a class
modulo matching sums, since that quotient is already
annihilated by two. This proves the proposition.
\end{proof}

\begin{corollary}[Descent for arbitrary powers in low codimension]\label{low22}
Let \(E/k\) be non-CM over a number field. Let \(L/k\)
be finite Galois with group \(\Pi\), let \(b\ge1\),
\(X=\operatorname{Res}_{L/k}E_L\), \(N=b|\Pi|\) and
\(r=\min(c,N-c)\) for \(0<c<N\). Suppose \(r<12\) and
\(\Pi\) has no subgroup isomorphic to rows \(7,8,10,12\)
of Proposition~\ref{sixteen21}, or simply suppose \(r<8\).
Then the class map
\[
 \operatorname{CH}^c(X^b)\otimes\Z_2
      \longrightarrow
 \HH_{\mathrm{\acute et}}^{2c}((X^b)_{\bar k},\Z_2(c))^{G_k}
\]
is surjective. In particular the conclusion holds for
every multiquadratic extension in this range.
For an odd prime \(p\) the same assertion with \(\Z_p\)
holds if \(r<9\), or if \(r<12\) and \(\Pi\) contains
no subgroup \(C_3^2\).
\end{corollary}
\begin{proof}
On each label orbit take a Sylow subgroup \(F\) of the
stabilizer at the coefficient prime. The one-slots form
a free \(F\)-set of even size \(d\le2r\). For \(d=0\)
the product of point classes descends. At two the possibilities
for \(d<16\) are covered by Proposition~\ref{sixteen21}.
For \(d=16\) apply that proposition and
Proposition~\ref{abelian22}. For \(16<d\le22\) the order
of \(F\) divides \(d\), hence is at most four. At an odd
prime, a noncyclic Sylow subgroup requires \(2p^2\mid d\),
leaving only \(d=18\), \(p=3\), \(F=C_3^2\) in the indicated
range. This case is excluded by hypothesis. Cyclic and
dihedral cases follow by the proof of Proposition~\ref{polygon20},
which only needs the pairing description of the invariant
lattice. The same applies to the finite matching calculations.
For each Sylow subgroup all required classes therefore have
representatives over \(L^F\). By Lemma~\ref{minors22} we
may first project to the chosen label. Transfer to \(k\)
then multiplies the orbit class by the index of \(F\) in
the stabilizer, a unit. This gives every integral invariant.
\end{proof}

In particular, if \(\Pi=C_2^4\) and \(b=1\), all classes in
all codimensions descend algebraically at every prime.
For \(c=8\) exactly six additional generators modulo the
matching sums are necessary at two, and the six kernels above
suffice. In contrast, in rows \(7,8,10,12\) with the same
\(b,c\), even allowing arbitrary sums of Galois orbits of
translates of abelian subvarieties leaves a quotient
\((\Z/2\Z)^2\) at two. Indeed all other labels are already
generated by matching sums, and each projected abelian class
can be realized modulo these other labels by the unprojected
orbit sum. Matching sums themselves are combinations of
such orbit sums by expanding the corrected diagonals.
This does not exclude generation by more general cycles.

The same proof works for a finite separable \(L/k\) with
Galois closure \(L'/k\) and \(\Pi\) replaced by
\(\operatorname{Gal}(L'/k)\), provided \(N=b[L:k]\)
and \(p\nmid[L':L]\). Indeed a Sylow \(p\)-subgroup acts
freely on the embedding set, since every slot stabilizer has
order \([L':L]\). All preceding calculations on nonempty
one-slots therefore apply. In the Galois case the same
surjectivity holds after every finite extension of the ground
field: the action on the slots restricts to a free action
of a subgroup of \(\Pi\), and the no-subgroup conditions
are inherited. The construction even yields the classes
by projected orbit sums of kernels and matching products
over each such extension.

\subsection{Three regular orbits of order eight}

\begin{proposition}[Matching generation on twenty-four slots]\label{match24d23}
If a two-group \(F\) acts freely on twenty-four positions then
\(B(F,24)=P_{24}^F\) over \(\Z_2\). For \(F=Q_8\) every
invariant multiplied by four is a norm.
\end{proposition}
\begin{proof}
Only \(C_2^3,C_4\times C_2,Q_8\) remain after the polygon
argument. With \(i\) involutions the dimension formula of
Proposition~\ref{sixteen21} gives
\[
 \rho=(208012+924i+20(7-i))/8.
\]
We give a finite rank certificate by specifying a submatrix
of the binary matching matrix. Only a lower bound on the
rank of this submatrix is needed. Each column sums over
\emph{distinct} translates of a matching by \(F\), even
when that matching is obtained using a smaller group.

Number the slots from zero through \(23\), and group elements
from zero through seven. For \(C_2^3\), elements \(1,2,4\)
act respectively by adding twelve modulo twenty-four, reversing
the list of slots and exchanging adjacent pairs \(2j,2j+1\).
Use binary addition without carries for the group law.
For the other two cases write the slot as \(6u+v\),
\(0\le u<4,\ 0\le v<6\). Element \(1\) adds one to \(u\)
modulo four. Element \(4\) exchanges adjacent pairs of \(v\),
and in the quaternion case also replaces \(u\) by
\(2(v\bmod 2)-u\) modulo four using the old \(v\).
Element \(4e+j\) means the action of \(4\) to the power \(e\)
followed by that of \(1\) to the power \(j\), \(0\le j<4\).
In the last case \(4\) squares to element \(2\) and conjugates
\(1\) to its inverse. The formulas give free actions, by
inspection of the change in each coordinate.

Let \(K\) consist of elements zero through three. Generate all
noncrossing matchings by scanning the slots, either opening
a pair or closing the last open pair, never closing an empty
stack and requiring it empty at the end. The group \(K\)
preserves this set. Keep the lexicographically least list of
partners per \(K\)-orbit. For each such representative select
one row, the largest binary word marking the earlier endpoint
of each pair among its \(K\)-translates, slot zero most
significant. These rows are distinct since the stack rule
recovers a noncrossing matching from its opening positions.

First use all the kept representatives as columns. Next use
all \(F\)-stable matchings, by the edge recursion of
Proposition~\ref{sixteen21}. The remaining batches use
order-four subgroups in the following order. Parentheses
denote ordered Klein generators and angle brackets a cyclic
generator, using the element numbers above.
\[
\begin{array}{c|l}
 C_2^3 &(1,4),(2,4),(3,4),(2,5),(3,5),(1,6)\\
 C_4\times C_2 &\langle5\rangle,(2,4)\\
 Q_8 &\langle4\rangle,\langle5\rangle
\end{array}
\]
For each such subgroup act first on a reference list of
twenty-four slots by adding six for a cyclic generator, or
adding twelve and reversing for the ordered Klein generators.
Match this list equivariantly with the actual slots by
repeatedly pairing the least unused slots on both sides and
extending to their orbits. This works because both actions
are free. Among noncrossing matchings on the reference list
keep only the least partner list per subgroup orbit with
nontrivial stabilizer. Transport them to the actual slots.
This gives \(472\) columns per cyclic batch and \(1354\) per
Klein batch.

For each distinct translated matching toggle each selected
word obtained by taking exactly one endpoint per pair.
Reduce the resulting column by binary addition against stored
columns with the same highest set bit, storing a nonzero
remainder at a vacant pivot. This gives the following counts.
The first two batches show column counts and cumulative ranks,
the last column gives cumulative ranks after successive
subgroup batches.
\[
\begin{array}{c|rr|rr|l}
 &\#K\text{-orbits}&\text{rank}&\#\text{stable}&\text{rank}
 &\text{further ranks}\\ \hline
 C_2^3&52696&26464&511&26570&
 \begin{array}{l}26688,26759,26799,\\26801,26808,26810\end{array}\\
 C_4\times C_2&52244&26240&99&26274&26280,26358\\
 Q_8&52244&26114&25&26116&26127,26132
\end{array}
\]
The final ranks equal \(\rho\) for \(i=7,3,1\), respectively.
Saturation and reduction modulo two as in
Proposition~\ref{sixteen21} now prove integral generation.

In the quaternion case a matching with proper stabilizer
has orbit sum equal to a norm after multiplication by the
stabilizer order, which divides four. For a stable matching
its partner involution commutes with \(F\). It induces an
involution, possibly the identity, on three regular orbits.
One orbit is fixed as a set and supports a stable matching on
eight slots. Four times that factor is a norm by the matrix
\(M_0\) in Proposition~\ref{quat20}. The product on the other
two orbits is invariant. Multiplying a norm by this product
again gives a norm by equivariance of exterior product.
\end{proof}

\begin{corollary}[Extended range and localization]\label{range23}
The subgroup rule and descent bounds in
Corollary~\ref{smallall21} hold for \(r<16\). In
Corollary~\ref{low22} the bounds \(r<12\) can both be
replaced by \(r<16\). In particular, for multiquadratic
extensions this gives integral algebraicity at every prime
for \(r<16\). For arbitrary \(r\) in the multiquadratic case,
only label orbits with \(d\ge32\), \(8\mid d\), can contribute
to the cokernel. On such a label let \(2^s\) be the order
of the stabilizer. Its image in the cokernel is killed by
\(2^{\max(0,s-2)}\).
\end{corollary}
\begin{proof}
For \(22<d<32\) a Sylow two-subgroup acting freely has
order at most four except at \(d=24\), now covered by
Proposition~\ref{match24d23}. This proves the dyadic descent
bounds by the same transfer as before. At odd primes the
only possible noncyclic obstruction still has \(p=3\),
\(d=18\), since \(2p^2\mid d\). For a multiquadratic group
odd primes never obstruct descent, and a dyadic stabilizer
of order at most four never does either. For larger order
restrict to a subgroup of order four and transfer back to
multiply by the index \(2^{s-2}\). This proves the stated
annihilator.

For the subgroup rule \(2^u\mid r\) still forces \(u\le3\).
For \(u=3\) one still has \(r=8\), and \(u=1\) is covered
by Corollary~\ref{klein20}. For \(u=2\) the only additional
critical size is \(d=24\). In the absence of the indicated
involution every critical Sylow subgroup of order eight is
cyclic or quaternion by Proposition~\ref{quat20}. In the
cyclic case use the cyclic norm bound and in the quaternion
case use Proposition~\ref{match24d23}. The odd-index argument
also covers the all-one label if \(2c=N\). Thus the bound
four persists. The converse and lower bound are unchanged.
\end{proof}

\subsection{Intersections on stable kernels and three classes of curves}

Work in the four exceptional regular actions of
Proposition~\ref{abelian22}. All classes in this subsection
are projected to the sixteen one-slots. We distinguish an
ordinary intersection from a divided power in cohomology.
The latter is integral but need not be represented by a
cycle over the ground field.

Let \(U\subseteq\Q^{16}\) be a stable space of equations of
dimension \(t\le8\). Write \(R\) for a row basis matrix of
\(U_{\Z}=U\cap\Z^{16}\), let \(A\) be the connected kernel
of \(R\), and put
\[
 M=\Z^{16}/U_{\Z},\qquad M_2=M\otimes\Z_2,\qquad h=8-t.
\]
We identify rows with coordinate vectors. Let
\(\mathcal S_U=((M_2\otimes_{\Z_2}M_2)^{\rm swap})^F\),
where swap exchanges the tensor factors. Elements are
invariant symmetric matrices in quotient coordinates.
For \(B\in\mathcal S_U\) denote the corresponding divisor
class on \(A\) by \(D_B\). In a basis of \(M\), writing
\(x_j,y_j\) for the two elliptic letters of its \(j\)-th
factor, this is \(\sum_{ij}B_{ij}x_i\wedge y_j\), with the
Tate twist understood. Indeed restriction of degree-one
classes to \(A\) is quotient by the equations in each
letter, as follows by completing \(R\) to a unimodular
matrix. Point classes and corrected diagonals give the
diagonal and symmetric off-diagonal matrices, respectively,
up to signs. They exhaust the geometric divisor lattice
in cohomology by the pairing description in degree two.

\begin{proposition}[Two tests on the four residual actions]\label{divisors23}
Adjoining the pushforwards of
\(D_{B_1}\cdots D_{B_h}\) for every \(U\) and every
\(B_j\in\mathcal S_U\) to \(B(F,16)\) leaves the quotient
\((\Z/2\Z)^2\) unchanged in each of the four rows.
The same holds upon allowing translated supports and relative
traces of such products from proper stabilizers.

Instead adjoin all pushforwards of the individual cohomology
classes \(D_B^h/h!\). In the order \(7,8,10,12\) the resulting
quotient dimensions over \(\F_2\) are \(2,0,1,2\), respectively.
\end{proposition}
\begin{proof}
Translations act trivially in cohomology. Proper stabilizers
contribute only matching sums by the relative trace argument
of Proposition~\ref{abelian22}. It therefore suffices to work
with the stated stable spaces and invariant matrices.
Choose a symmetric lift \(\widetilde B\) to the full lattice,
using any splitting as modules. For a word with first letters
in \(S\), \(|S|=8\), the binary coordinate of the projected
pushforward of \(D_B^h/h!\) is
\[
 p_S(B)=\det
 \begin{pmatrix}
  \widetilde B_{S,S^c} & (R_S)^{\mathsf T}\\
  R_{S^c} &0
 \end{pmatrix}\pmod 2 .
\]
Indeed the expansion of the power in the two sets of letters
gives minors of order \(h\), each occurring \(h!\) times
with its exterior sign. This proves integrality prior to
reduction. By the projection formula multiply the lifted
divided class by the two exterior products of the equations,
one for each letter. Laplace expansion in the final \(t\)
rows and columns gives precisely the displayed determinant
modulo two. Terms involving an additional equation in either
letter vanish, proving independence of the splitting.
For \(h=0\) take the unit, recovering Lemma~\ref{minors22}.

Here are the exact finite recursions. Use the block list of
Proposition~\ref{abelian22}, permitting every total dimension
at most eight, and at most six before adjoining a split
plane in row ten. The same \(48\) parameters still suffice
even for the invariant matrices. To see this put
\(y_0=(1+a)x,\ y_1=(1+a)bx\) in the split block.
The four vectors \(y_0,y_1,by_0,by_1\) are orthogonal of
squared length eight. Changing the second parameter in
\((1,v)\) by \(32\lambda\), \(\lambda\in\Z_2\), is induced
by the shear \(y_0\mapsto y_0+32\lambda y_1\) and the same
shear on the \(b\)-images, fixing the orthogonal complement
of this block. It commutes with \(a,b\) by the eigenspace
description and \(b^2=-1\). In coordinate axes it differs
from the identity by a multiple of four, by orthogonal
projection. Its inverse has the same property. Exchange
the two indices in the other chart. These automorphisms
identify the saturated equations and the invariant tensor
lattices on the quotients, inducing identical reductions
in the ambient space.

Use the first-odd-pivot saturation of
Proposition~\ref{abelian22} on the equations. The standard
axes of nonpivot columns give a quotient basis because the
pivot minor is odd. Project each coordinate axis into this
basis by eliminating the pivots. Clearing each odd denominator
uniformly is harmless. If \(m_j\) is the resulting image of
axis \(j\), form the sixteen matrices
\[
 \sum_{g\in F}
 \big(m_{g0}m_{gj}^{\mathsf T}+m_{gj}m_{g0}^{\mathsf T}\big),
 \qquad 0\le j<16,
\]
where \(g0,gj\) denote the permuted indices. They span the
rational invariants, since averaging is surjective over
\(\Q_2\) and every ordered pair is a translate of one with
first index zero. Saturate the flattened matrices by the
same pivot rule. Indeed the invariant lattice is the full
intersection of that rational span with the integral
matrices. Lift on the nonpivot axes and reduce modulo two.
Process each pair of reduced spaces of equations and lifted
matrices once, using binary reduced row echelon form.

For each pair let \(B_1,\ldots,B_m\) be a reduced basis of
the lifted matrices. For each subset \(I\subseteq\{1,\ldots,m\}\)
take the column \(p(\sum_{i\in I} B_i)\) on one eight-subset
per \(F\)-orbit. The columns are invariant modulo two, so
these coordinates suffice. For the ordinary product test
replace those columns by
\[
   \sum_{J\subseteq I} p\Big(\sum_{j\in J} B_j\Big),
          \qquad |I|=h.
\]
Indeed each determinant has degree \(h\) in the matrix
entries, so this extracts the coefficient using every index
once. Over the integers that coefficient in a divided power
is the ordinary product. A repeated factor gives zero
modulo two because its square is divisible by two. Thus
multilinearity gives the complete ordinary test.

Start both eliminations separately with the matching span.
It suffices to include matchings fixed by each involution
in turn and the noncrossing matchings. Any nontrivial
stabilizer contains an involution. A trivial stabilizer
gives a norm, and norms of a basis are multiples of the
corresponding orbit sums. Use the edge recursion and binary
pivots of Proposition~\ref{sixteen21}. The column headed
\(q\) sums \(2^m\) over distinct pairs. The last three
columns give the initial, ordinary and divided ranks.
\[
\begin{array}{c|rrr|r|rrr}
 \text{row}&\#S/F&\text{lists}&\text{pairs}&q&
 \text{initial}&\text{ordinary}&\text{divided}\\ \hline
 7 &838&2371&334&76656&121&121&121\\
 8 &822&587&176&17184&105&105&107\\
 10&822&3599&133&11704&105&105&106\\
 12&822&583&87&8860&105&105&105
\end{array}
\]
The original quotients have exponent two, so these binary
computations determine the asserted quotients.
\end{proof}

There is a geometric sufficient condition for attaining the
three gains. Use the slot numbering in the proof of
Proposition~\ref{abelian22}. In row eight use the two equations
\[
 (1,1,0,0,-1,-1,0,0),\qquad(0,0,1,1,0,0,-1,-1),
\]
each repeated twice by concatenation to give length sixteen.
In row ten add the all-one equation. Saturate in each case.
The following lists specify three lifted symmetric matrices
modulo two, each line of eight hexadecimal numbers followed
by the next giving the sixteen rows, least significant bit
in column zero.
\[
\begin{array}{c|l}
 8 &\mathtt{0000\ 8848\ 0000\ 1112\ 03b8\ 47f0\ 0ce2\ 2ef0}\\
   &\mathtt{8338\ 07b0\ 0ee0\ 1cc2\ 0808\ 4080\ 2020\ 0102}\\
 8 &\mathtt{0000\ 8848\ 0000\ 1112\ 0f78\ 4b30\ 0fd2\ 2dc0}\\
   &\mathtt{8ff8\ 0b70\ 0dd0\ 1ff2\ 0808\ 4080\ 2020\ 0102}\\
 10&\mathtt{0000\ b748\ 0000\ 1de2\ 0000\ b748\ 956a\ 8888}\\
   &\mathtt{2d6a\ 5622\ 776a\ 5988\ 1e6a\ 6522\ 2e00\ 00e2}
\end{array}
\]
The preceding saturation and determinant tests on just these
equations verify membership in the reduced lifted spaces and
give successive ranks \(106,107\) in row eight and \(106\)
in row ten, starting from \(105\) in each row.

\begin{corollary}[A sufficient condition using curves]\label{curves23}
Let the regular permutation action be the Galois action on
the factors over the ground field. In row eight, it suffices
for integral descent on the all-one label that the two
indicated matrices be realized modulo two by classes of
one-cycles over the ground field on \(A^\vee\), of dimension
fourteen. In row ten the analogous condition on the
thirteen-dimensional dual for the indicated matrix leaves
at most one binary direction.
\end{corollary}
\begin{proof}
Use the product principal polarization on the ambient
variety. Dualizing the inclusion of \(A\) gives a smooth
quotient onto \(A^\vee\) whose kernel has coordinate lattice
\(U_{\Z}\) on first homology. In particular the first
homology of the quotient uses \(M\) in each elliptic letter.
The matrix \(B\) now encodes the one-cycle class
\(\sum B_{ij}a_i\wedge b_j\) in second homology, using the
two homology letters \(a_i,b_i\) and the cycle twist.
This convention is independent of the choice of elliptic
symplectic basis by symmetry of \(B\).

Take the \(h\)-th divided Pontryagin power of the proposed
cycle, which exists integrally by \cite{mp23}. Explicitly
for an integral curve push its symmetric power forward under
addition. The map from the ordered product has generic degree
\(h!\), giving the divided class in torsion-free homology.
Extend to sums with integer coefficients by the binomial
formula, including signs. Coefficients in \(\Z_2\) can be
replaced by integers modulo two for this test. In homology
addition induces exterior product, as follows on an elliptic
product by the primitive coproduct on degree-one cohomology
and duality. Pulling back along the quotient adds the top
exterior class of the fiber in each letter, as is seen in
unimodular split coordinates. Passing to cohomology by
duality complements the slots in each letter. Hence the
projected class has the same binary determinant as above,
possibly interchanging \(S,S^c\), which leaves the determinant
unchanged by symmetry. All operations descend, including
projection by Lemma~\ref{minors22}. The three rank gains
therefore apply to actual cycles under the stated hypotheses.
\end{proof}
The hypotheses are on algebraic representatives of curve
classes. The invariant symmetric matrices alone do not
establish them. The tests do not address arbitrary products
of distinct divided powers.

\subsection{A single parity test on each dual quotient}

Retain exactly the two spaces of equations used in
Corollary~\ref{curves23}. In each row write \(Y=A^\vee\)
and \(I=\mathcal S_U\). We view \(I\) in second homology with
the cycle twist. This is the full invariant lattice for curves:
over the splitting field the pairing description gives the
symmetric matrices, and descent takes their \(F\)-invariants.
For \(H\le F\) let \(I_H\) denote the same lattice with only
\(H\)-invariance imposed. Let \(L_{\rm ell}\subset I\)
be spanned over \(\Z_2\) by orbit sums of translates of
elliptic subvarieties in \(Y\).

\begin{proposition}[One obstruction for each quotient]\label{curveindex24}
In both rows \(I/L_{\rm ell}\simeq\Z/2\Z\).
Every relative trace from \(I_H\) for \(H<F\) is in
\(L_{\rm ell}\). Each displayed matrix of
Corollary~\ref{curves23} represents the nonzero coset
in its row. In particular the two requirements in row eight
are equivalent, and either is equivalent to surjectivity of
the integral dyadic cycle map for one-cycles on \(Y\).

In each row this surjectivity is equivalent to the existence
of a geometrically integral curve defined over a finite
extension of odd degree with class outside \(L_{\rm ell}\). Its geometric
normalization must have genus at least eight in row eight
and at least seven in row ten.
\end{proposition}
\begin{proof}
We first give the lattice test. Use the quotient basis of
Proposition~\ref{divisors23}, writing coordinates as rows
and the right operator for the action of \(g\) as \(T_g\),
so the row for \(m_i\) is taken to the row for \(m_{gi}\).
The omitted axes are \(0,2\) and \(0,2,4\), respectively.
Normalize projection to be the identity on the remaining
axes. Here the common multiplier in odd-pivot elimination
is a sign. For a primitive row \(v\) in the quotient lattice,
the class of the corresponding elliptic subvariety is
\(v^{\mathsf T}v\) by exterior multiplication on homology.
Every such subvariety is obtained this way since \(E\)
has endomorphism ring \(\Z\). The line stabilizer acts by
a sign character. Conversely whenever a subgroup \(H\)
acts by signs on \(v\), the sum
\[
 \sum_{gH\in F/H}(vT_g)^{\mathsf T}(vT_g)
\]
is an integral multiple of the corresponding orbit sum.
Translations do not affect this calculation. All orbit sums
of the unshifted subvarieties descend as cycles by taking
their distinct geometric components.

Here and below each sum over cosets uses one representative
per coset. Enumerate every \(H\) by starting with the identity
and adjoining one element at a time, closing under products
and discarding duplicate sets. For each \(H\) use the trivial
sign and the signs with kernel each subgroup of index two
in \(H\). For a sign \(\chi\) saturate the rows of
\(\sum_{g\in H}\chi(g)T_g\) by the odd-pivot rule of
Proposition~\ref{abelian22}. This is the entire local sign
lattice by rational averaging. Use as \(v\) each resulting
basis row and each sum of two distinct basis rows. Polarizing
the square shows that these suffice for every vector of
that sign, including vectors with dyadic coefficients.
The rows are integral here, so the resulting columns lie in
\(L_{\rm ell}\). This also proves the reverse inclusion for
the lattice they span.

Flatten the matrices and pivot first on odd entries and
then on entries of valuation one, with no saturation.
Explicitly, in phase \(e=0,1\) scan columns in order.
For the first remaining row \(x\) with pivot \(x_k\)
of valuation \(e\), remove it and replace each other row
\(y\) by
\((x_k/2^e)y-(y_k/2^e)x\).
The first multiplier is a unit and previous pivot
coordinates vanish. The recorded valuations therefore give
the elementary divisors through valuation one. To test
proper traces it suffices by transitivity to use the three
index-two subgroups in each row. Compute \(I_H\) by
saturating the \(H\)-sums of the symmetric elementary
matrices, then add the translate of each basis matrix by one
outside element. The following ranks in the last two columns
are binary, for traces alone and traces together with the
elliptic columns.
\[
\begin{array}{c|r|r|rr|rr}
 \text{row}&\operatorname{rank} I&\#\text{columns}&
 e=0&e=1&\text{traces}&\text{together}\\ \hline
 8&9&452&8&1&7&8\\
 10&8&383&7&1&6&7
\end{array}
\]
The rank of \(I\) comes from saturating the full group sums.
The elementary divisors exhaust it, and \(I\) is saturated
in the ambient matrices. Thus \(2I\subset L_{\rm ell}\),
and the binary trace check gives actual containment.

For precision, reduce the saturated basis of \(I\) modulo
two, encode matrix position \((i,j)\) as bit \(ri+j\)
in dimension \(r=\dim Y\), indexing from zero, and use
highest-bit reduced echelon form with rows in increasing
integer order. The three displayed matrices after deleting
omitted axes have basis masks \(6,7\) and \(3\), respectively,
with the first basis row in the units bit. Each separately
raises the binary elliptic rank by one. Hence a representative
of any one of them suffices in its row. A cycle with that
reduction has nonzero coset because \(2I\subset L_{\rm ell}\).
Conversely surjectivity gives every reduction, with ordinary
integer coefficients sufficient modulo two.

We detail the dimension obstruction. Enumerate all binary
basis masks in \(I\) and retain only those increasing the
elliptic rank. Binary elimination on the corresponding
symmetric matrices gives the following counts.
\[
\begin{array}{c|rrrrr}
 \text{row}\backslash\text{matrix rank}&6&7&8&10&12\\\hline
 8&0&0&128&0&128\\
 10&32&32&0&64&0
\end{array}
\]
The dimension of any abelian subvariety supporting the class
up to translation bounds its binary rank from above. Indeed
both tensor factors then lie in its coordinate sublattice.

For the remaining possibility of dimension six in row ten
we specify the extra check. Rational coordinate subspaces of
\(Y\) identify equivariantly with subspaces of \(U^\perp\)
in \(\Q^{16}\), by orthogonal projection before passing to
the quotient. Enumerate the stable six-planes by the block
description of Proposition~\ref{abelian22}, retaining those
orthogonal to every equation. Use whole blocks or four
dimensions of whole blocks and a plane from the split block
when available. The same \(48\) parameters suffice: the
equivariant shears of Proposition~\ref{divisors23} fix \(U\),
preserve its orthogonal complement and induce the identity
modulo two on the quotient. For each selected list project
its rows to \(M\), and form the \(F\)-sums of their squares
and pairwise symmetrized tensors. Saturate in the full
matrix lattice. This computes exactly the integral invariant
matrices supported on that rational subspace, since the
squares and symmetrized tensors span rationally before
averaging. Among \(200\) lists none increases the binary
elliptic rank. For comparison the same check on eight-planes
in row eight gives \(16\) successes in \(75\) lists.

Finally any cycle over the ground field is a combination
of geometric component orbits. If the stabilizer of one
component maps into a proper subgroup of \(F\), its orbit
class is a multiple of a proper trace, hence contributes
nothing. For a component with stabilizer mapping onto \(F\)
the class itself belongs to \(I\), and an orbit of even size
contributes nothing. An odd orbit with nonzero class modulo
\(L_{\rm ell}\) has class fixed by \(F\), and its field of definition is an
odd-degree extension. Conversely any odd-degree extension
still maps onto the two-group \(F\). Taking the trace of a
class outside \(L_{\rm ell}\) over such an extension
multiplies it by an odd integer, so yields surjectivity.

The abelian subvariety generated by the differences of
points on this geometric curve is stable under \(F\).
Indeed the curve is defined over that odd-degree extension
and the action on all abelian subvarieties factors through
\(F\), by the coordinate description in Lemma~\ref{minors22}.
The generated subvariety contains a translate of the curve.
It is the image of the Jacobian of the normalization by the
universal property of the Jacobian, so its dimension is at
most the geometric genus. The dimension obstruction just
proved gives both bounds.
\end{proof}

\begin{corollary}[Smaller supports for the parity test]\label{curvesmall24}
In rows eight and ten it suffices for the corresponding
conclusion of Corollary~\ref{curves23} to have integral
dyadic algebraicity of invariant one-cycle classes on one
specific abelian subvariety of \(Y\) of dimension eight
and seven, respectively. These are the minimum support
dimensions for invariant matrices outside \(L_{\rm ell}\).
\end{corollary}
\begin{proof}
The following strings are rows in \(U^\perp\), with signs
denoting units \(1,-1\). Use the three common rows
\[
\begin{array}{l}
\mathtt{++++++++--------}\\
\mathtt{++00--00--00++00}\\
\mathtt{00++00--00--00++}
\end{array}
\]
and add the indicated column of rows.
\[
\begin{array}{c|c}
8&10\\\hline
\mathtt{++++++++++++++++}&\mathtt{+-00+-0000000000}\\
\mathtt{+-+-+-+-00000000}&\mathtt{00+-00+-00000000}\\
\mathtt{00000000+-+-+-+-}&\mathtt{00000000+-00+-00}\\
\mathtt{+-00-+0000-+00+-}&\mathtt{0000000000+-00+-}\\
\mathtt{00+-00-++-00-+00}&
\end{array}
\]
Direct row reduction after adjoining all translates gives
ranks eight and seven, already attained by the displayed
rows. Thus the images in \(M\) span stable spaces.
Take their saturated lattices, giving abelian subvarieties
over the ground field by completing primitive bases to
coordinate systems. The supported-matrix test in
Proposition~\ref{curveindex24} gives rank five in each case
and raises the ambient binary elliptic rank by one.
A supported integral matrix is a class on the subvariety
because the saturated inclusion splits as a map of free
modules. Pushforward of an algebraic representative therefore
suffices. Minimality follows from the same proposition.
This does not establish algebraicity on the smaller supports.
\end{proof}

\begin{proposition}[Explicit primitive polarization classes]\label{polar24}
On the smaller supports of Corollary~\ref{curvesmall24}
there are invariant geometric polarizations with divisor
classes \(\theta_8,\theta_{10}\), the subscripts indicating
the rows. The first is principal. In the respective rows
it suffices to represent the following single integral
class by a one-cycle over the ground field with dyadic
coefficients:
\[
                  \frac{\theta_8^7}{7!},\qquad
                  \frac{\theta_{10}^6}{32\cdot6!}.
\]
Both are primitive. The powers are taken in cohomology.
\end{proposition}
\begin{proof}
Let \(n=8,7\) respectively and let \(X_0\) have the projected
rows of Corollary~\ref{curvesmall24} in the quotient basis,
first the three common rows and then the indicated additional
rows. In each case put \(B_0=X_0^{\mathsf T} C X_0/8\),
where the matrices \(C\) in the two rows are
\[
 \operatorname{diag}(1,1,1,1,2,2,2,2),\qquad
 I_3\oplus
 \begin{pmatrix}
 4&-2&0&-2\\-2&4&-2&0\\0&-2&4&2\\-2&0&2&4
 \end{pmatrix}.
\]
Both are positive definite. In the second matrix the final
block minus four times the identity squares to \(8I_4\).
Their determinants are \(16,64\). Here are direct checks,
using the matrices \(T_g\) and the binary elliptic pivots
of Proposition~\ref{curveindex24}. Compute the numerator
entry \(i,j\) by the sum of
\((X_0)_{ai} C_{ab}(X_0)_{bj}\) over \(a,b\).
It is divisible by eight, and by sixteen on the diagonal.
The tests \(T_g^{\mathsf T}B_0T_g=B_0\) hold for the generators
\(z,a,b\). Appending the flattened reduction raises the
elliptic rank to nine and eight, respectively. 

Here is a short integral certificate for both indices. Use
the original slot numbers, starting at zero and omitting the
axes specified in Proposition~\ref{curveindex24}. Normalize
the quotient projection to be the identity on the remaining
axes. Let \(J\) be the following list of columns and let
\(A_0=(X_0)_{*,J}\). The determinant in each row can be
checked by expansion in these columns.
\[
\begin{array}{c|l|r}
 \text{row}&J&\det A_0\\ \hline
 8&(1,3,4,5,8,9,10,12)&-1024\\
 10&(1,3,8,9,10,11,12)&256
\end{array}
\]
Write \(e_j\) for column \(j\) of the identity of size \(n\),
now numbered from one. Set \(S_0=A_0^{-1}X_0\). Besides its
identity columns at \(J\), its columns are as follows, as can
be checked by multiplying each entry of the table by \(A_0\).
\[
\begin{array}{c|l|c|l}
\multicolumn{2}{c|}{\text{row }8}&\multicolumn{2}{c}{\text{row }10}\\
\text{slot}&\text{column}&\text{slot}&\text{column}\\ \hline
6&e_3&5&e_1\\
7&e_1-e_2+e_4&6&e_1-e_2\\
11&-e_2-e_3+e_4-e_5+e_6+e_7&7&e_1\\
13&e_1-2e_2-e_3+e_4-e_5+e_6+e_8&13&-e_3+e_4+e_7\\
14&e_5-e_7+e_8&14&e_4-e_6+e_7\\
15&e_1-e_2+e_6-e_7+e_8&15&e_4-e_5+e_7
\end{array}
\]
Thus \(S_0\) is integral and projects isomorphically onto
the coordinates \(J\) on its row lattice. Its rows form a
basis of the saturation, and \(X_0=A_0 S_0\) gives index
\(u_0=|\det A_0|\). The supported tensor in this basis is
\[
 B_*=A_0^{\mathsf T} C A_0/8,\qquad
 B_0=S_0^{\mathsf T}B_* S_0,\qquad
 \det B_*=\frac{u_0^2\det C}{8^n}=
 \begin{cases}
  1&\text{in row }8,\\
  2&\text{in row }10 .
 \end{cases}
\]
It is integral as the principal submatrix of \(B_0\) at
\(J\), and positive definite by the formula for \(B_*\).
These determinants
also prove primitivity, since a common prime factor of
all entries would contribute its \(n\)-th power.

Put \(e=\det B_*\). The matrix \(e B_*^{-1}\) is integral
and positive definite on the dual coordinates and defines
an invariant geometric polarization on the support.
Indeed integral symmetric matrices are divisor classes on
the geometric elliptic product by the degree-two description
above. Positive definiteness gives ampleness: diagonalize
over the rationals by congruence and clear denominators,
so pullback by an isogeny is an ample diagonal class.
The determinant-one case has an integral inverse, giving
a principal polarization. Invariance follows by dualizing
the invariant tensor. No descent of a representing line
bundle is assumed. Under duality the divided
\((n-1)\)-st power of its divisor class is represented by
the adjugate matrix, by the complementary-minor expansion.
This matrix is \(e^{n-2}B_*\). Thus the two stated classes
correspond exactly to \(B_*\), and pushforward gives \(B_0\).
The rank check and Proposition~\ref{curveindex24} conclude
the proof.
\end{proof}

The use of a minimal polarization class is related to
\cite{bgf24}. The integral Tate result there over a separable
closure does not supply the ground-field representatives
required here.

\subsection{Growing defects detected on sixteen-slot quotients}

For a finite elementary abelian two-group \(F\) acting
regularly write \(d=|F|\) and put
\[
 \mathcal D(F)=P_d^F/(B(F,d)+2P_d^F).
\]
Thus this space measures the failure of a specific collection
of cycles. We will find large subspaces of it already
represented by algebraic cycles.

\begin{lemma}[The regular sixteen-slot representation]\label{action24}
For a four-dimensional binary vector space \(K\) the natural
action of \(\GL(K)\) on \(\mathcal D(K)\) identifies this
space equivariantly with \(\bigwedge^2 K\).
\end{lemma}
\begin{proof}
Linear changes of slot labels normalize translation and
preserve the matching lattice. Use the six kernels in
Proposition~\ref{abelian22}, in the order printed across
each row and then down. They give a binary basis by that
proposition. Map them to the vectors with masks
\[
                 32,\quad48,\quad52,\quad56,\quad62,\quad47
\]
in the exterior basis indexed by \(01,02,03,12,13,23\),
starting with the least significant bit. Binary elimination
gives rank six. We detail the finite equivariance check.

Start with the \(149\) binary matching pivots from
Proposition~\ref{sixteen21} tagged by zero. Insert the six
kernel columns with tags \(1,2,4,8,16,32\), performing each
binary column addition on the tag as well. The \(155\)
pivots now read off the coordinates modulo matching sums.
For each ordered pair \(a\ne b\) from zero through three
apply the permutation \(T:e_a\mapsto e_a+e_b\), fixing
the other coordinate vectors, to the slots of each kernel
column. Compute by permuting its eight saturated binary rows
before the complementary-minor recursion. Reducing the result
against the tagged pivots, starting with zero tag, gives
columns \(L_i\), \(0\le i<6\), of the transformed action.
For example for \((a,b)=(0,1)\) they have masks
\(1,2,7,8,25,41\). With \(X_i\) the six proposed masks,
the twelve tests
\[
   \sum_{i=0}^5
   \mathbf 1\left\{
    \bigoplus_{j:\,(L_i)_j=1} X_j
          \ne (\bigwedge^2 T)X_i\right\}
\]
give zero in every case. Here \(\bigoplus\) means binary
addition, and the exterior matrix entries are the two-row
minors of \(T\). This verifies the assertion since those
elementary additions generate the binary linear group by
elimination.
\end{proof}

\begin{proposition}[An algebraic lower bound in every rank]\label{support24}
Let \(F=\F_2^m\), \(m\ge4\), act regularly. The image of
\(B_{\rm ab}(F,2^m)\) in \(\mathcal D(F)\) has dimension
at least
\[
        b_m=6\binom m4+10\binom m5+4\binom m6 .
\]
In particular at least forty independent binary directions
beyond matching sums occur for thirty-two slots, and all
forty have algebraic representatives over the ground field.
\end{proposition}
\begin{proof}
\emph{Restriction of words.}
For each surjection \(q:F\to\F_2^4\) write \(H=\ker q\).
From a binary word column retain just its coefficients on
words constant on the fibers of \(q\), reading the result
as a column on sixteen slots. On a matching orbit sum only
\(H\)-stable matchings contribute, since a nontrivial orbit
of \(H\) has even size and the tested words are fixed.
An edge within a fiber gives zero. Otherwise an \(H\)-stable
matching induces a matching of the fibers, with the same
binary coefficient on each tested word. Summing over
translates gives a multiple of a matching orbit sum below,
since each induced matching has equally many preimages
within an orbit. Thus restriction takes matching sums to
matching sums. We need no lifting assertion for restrictions
of arbitrary invariant tensors.

\emph{Inflating a kernel.}
For every injection \(i:\F_2^4\to F\) let \(K=\im i\).
Choose one of the six kernels on \(K\) transported by \(i\).
Take its product on all cosets of \(K\), using translation
to identify them with \(K\). Independence of the chosen
representatives follows from stability under \(K\).
This is a stable abelian subvariety and its projected class
is algebraic by Lemma~\ref{minors22}. In binary coordinates
its coefficient is the product of the individual coefficients.

If \(qi\) is invertible each coset maps bijectively onto
the quotient. All coefficients in that product are then
equal by translation invariance, so the restriction is the
chosen kernel transported by \(qi\). Suppose instead that
\(J=K\cap H\ne0\). If \(|J|=16\), words constant on \(J\)
cannot be balanced on the coset. Otherwise each kernel is
tested on words constant on \(J\). We claim the result on
\(K/J\) is either zero or a projected stable abelian kernel.

Indeed let \(D\) be the saturated dyadic equation lattice in
one copy of \(K\). If some restricted coefficient is nonzero,
projection onto its first-letter slots identifies \(D\)
equivariantly with the free permutation lattice on a union
of regular \(J\)-orbits, by the odd determinant. On any
other union of the same number of such orbits the projection
is invertible modulo two exactly when it is invertible on
\(J\)-fixed lattices modulo two. In these free coordinates
a matrix of module homomorphisms has entries in \(\Z_2[J]\),
and its action on fixed orbit sums is the matrix of
augmentations. The augmentation ideal of \(\F_2[J]\) is
nilpotent, generated by commuting square-zero differences
of generators from one. Invertibility modulo this ideal is
therefore equivalent to invertibility over the binary group
algebra. Apply this to both complementary minors. The fixed
equations, read on orbits, form the saturated lattice of a
rational stable plane on \(K/J\), since taking constant
vectors commutes with intersection with the ambient lattice.
This proves the claim.

The quotient \(K/J\) has at most eight slots, so the resulting
column is a sum of matching orbit sums by
Proposition~\ref{sixteen21}. The restriction on all sixteen
slots is the product of identical copies on cosets of
\(q(K)\), since repeated factors have the same binary value.
It is itself a sum of matching orbit sums: expand the product
using an invariant list of matchings on each coset. The list
of all choices is stable under translations. Consequently
the singular case always contributes zero modulo matching
sums below.

\emph{The matrix of all restrictions.}
On the span of these constructed columns we can therefore
apply all the restrictions followed by the quotient maps
on sixteen slots. By Lemma~\ref{action24} the block in row
\(q\), column \(i\), is
\[
                  \det(qi)\,\bigwedge^2(qi)
                      \qquad\text{over }\F_2 .
\]
Its rank after stacking all blocks is a lower bound as
claimed: a combination in \(B(F,2^m)+2P_{2^m}^F\) maps
to zero. We compute the rank of the stacked matrix next.

For a full-rank \(m\)-by-four matrix \(A\) and a pair \(a\)
of its column indices define a vector
\[
  z(A,a)_{D,I}=\det A_{D,*}\,\det A_{I,a},
       \qquad |D|=4,\quad |I|=2 ,
\]
where \(D,I\) are subsets of the \(m\) coordinate indices.
By Cauchy--Binet twice the stacked matrix is the matrix of
dot products of all these vectors with each other, using
\(A=i\) on one side and \(A=q^{\mathsf T}\) on the other.
The rank is that of the dot product restricted to their
span. Indeed a surjection from the formal generator space
onto their span has injective dual.

Group the coordinates by their exact support \(D\cup I\).
The span splits as an orthogonal sum on these supports.
To prove this, setting rows outside a set \(S\) to zero
retains precisely the coordinates supported inside \(S\).
The altered matrix either still has rank four or gives the
zero vector. Thus the projection preserves the span.
Subtracting the projections onto all smaller exact supports
inductively gives the assertion. There are only three
possible support sizes, and on each fixed support of size
\(n\) the calculation reduces to \(m=n\).

For reproducibility the small rank calculation is as follows.
Enumerate every four-element pivot set in \(n\) columns.
In a four-by-\(n\) matrix put the identity in those columns,
zero to the left of each row pivot and arbitrary binary
entries in the remaining nonpivot positions to its right.
Transpose to obtain \(A\). This suffices since changing the
four basis columns multiplies the first determinant by one
and recombines the second minors invertibly. For each of
the six pairs keep the entries with \(D\cup I\) equal to
the full support. Use binary pivots to select a basis of
the vector span, then reduce its matrix of dot products.
The two ranks are distinguished in the final columns.
\[
\begin{array}{c|r|r|r|r}
 n &\# A&\#(D,I)&\text{span}&\text{dot product}\\\hline
 4&1&6&6&6\\
 5&31&20&15&10\\
 6&651&15&9&4
\end{array}
\]
Summing over the \(\binom mn\) supports of each size proves
the formula.
\end{proof}

\begin{corollary}[The first uncovered codimension]\label{boundary24}
In the multiquadratic setting of Corollary~\ref{range23},
let \(\Pi=\F_2^m\), \(m\ge5\), and \(r=16\). In the full
Tate lattice modulo matching orbit sums and twice the
lattice, the subspace of algebraic classes has dimension
at least
\[
     40 b\prod_{j=0}^{4}\frac{2^m-2^j}{32-2^j}.
\]
The cokernel of the actual dyadic class map is killed by
eight, and the prime-to-two assertions are unchanged.
\end{corollary}
\begin{proof}
For each rank-five subgroup choose its regular orbit in
one of the \(b\) copies of the slot set. Give that coset
label one, and give the other slots label zero for \(c=16\)
or two for \(N-c=16\). The stabilizer is precisely the
chosen subgroup. Each subgroup gives one label orbit per
copy, and distinct subgroups give different label orbits
because \(\Pi\) is abelian. The product in the formula counts
the subgroups by counting ordered independent five-tuples
and dividing by the number of bases. On each orbit the
forty directions of Proposition~\ref{support24} descend by
projection and transfer, with stabilizer index one in the
label stabilizer. Different label orbits form a direct sum
also for the matching lattice. The annihilator follows from
Corollary~\ref{range23}, since \(d\le32\) bounds the order
of a stabilizer of a nonempty one-slot set by \(32\).
This lower bound on algebraic classes beyond matchings
does not decide whether the actual cokernel vanishes.
\end{proof}

\subsection{A common principal polarization test in dimension eight}

We now give the two rows of Proposition~\ref{polar24}
the same type of sufficient test. The forms of the elliptic
power, and the descent actions on them, can differ.
For a finite Galois action on a free integral lattice \(M\)
of rank \(n\), denote by \(E(M)\) the form of \(E^n\)
obtained by using the matrices of the action as descent
automorphisms. The construction uses ordinary Galois
descent: after choosing a basis the matrices give a
cocycle because integer endomorphisms are defined over the
ground field. An invariant ample class can be obtained
by summing all translates of the product polarization.
Equivariant integral maps induce homomorphisms over the
ground field. In these conventions a one-cycle tensor
on \(E(M)\) is a symmetric form on \(M^\vee\).

\begin{proposition}[A principal lift without a factor of two]\label{glue24}
For each of the two supports in Proposition~\ref{polar24}
there is a principally polarized form of \(E^8\) over
the ground field and a homomorphism from it to the support
such that the minimal cohomology class of the principal
polarization pushes forward to the specified primitive
class. The polarization may be taken to be represented by
a line bundle over the ground field. In particular a
one-cycle representing its minimal class over any odd-degree
extension, with dyadic coefficients, suffices for the
corresponding parity test.
\end{proposition}
\begin{proof}
Let \(M\) be the saturated support lattice and put
\(D=M^\vee\) with the bilinear form of matrix \(B_*\)
from Proposition~\ref{polar24}. It is even: the embedding
of \(M\) in the ambient lattice is split over \(\Z\),
so every functional on \(M\) extends and the diagonal
test on \(B_0\) applies. In rank eight the form is
unimodular and no enlargement is required.

In rank seven the determinant is two. Write \(D^\#\)
for the dual lattice inside \(D\otimes\Q\) under the form.
The discriminant group \(D^\#/D\) has order two. In the
particular basis of Proposition~\ref{polar24}, deleting the
second row and column of \(B_*\) gives determinant three.
Thus \(B_*^{-1}e_2\) has norm \(3/2\) and represents the
nonzero coset. More generally, in any integral basis this
coset has a representative \(w\) of norm
\(3/2\) modulo \(2\Z\). Indeed the adjugate of \(B_*\)
modulo two has rank one, since its Smith factors are
six units and one two. Being symmetric of rank one it has
a nonzero diagonal entry. Take \(w=B_*^{-1}e_i\) for
such an index. Its norm is half the corresponding principal
minor of order six. An even symmetric matrix of size six
and odd determinant has determinant \(-1\bmod4\).
To see this, split off a pair with odd off-diagonal
entry over the localization at two. This plane has
determinant \(-1\bmod4\), and subtracting its orthogonal
projections leaves an even complement of odd determinant.
Repeat for three pairs, using that odd unit squares are
one modulo four. This proves the norm assertion.

Adjoin an orthogonal vector \(u\) of norm two and set
\[
       D'=(D\oplus\Z u)+\Z(w+u/2).
\]
The added vector has even norm and integral pairings,
and twice it lies in the original sum. The index is two,
so the determinant is \(2\cdot2/2^2=1\). Extend the
action trivially on \(u\). Every isometry preserves
the nonzero discriminant coset, so this extension preserves
\(D'\). The inclusion \(D\subset D'\) is primitive:
projection to the \(u\)-coordinate has image
\(\tfrac12\Z\) and kernel \(D\). In rank eight put
\(D'=D\).

Let \(B'\) be the resulting invariant positive definite
unimodular form on \(D'\). On \(E((D')^\vee)\) the
inverse form defines a principal polarization. To see
line bundle descent explicitly, a row \(v\) on the
coordinate lattice gives the pullback of
\(\mathcal O_E([0])\) by the corresponding map to \(E\).
Its class in the Picard group depends quadratically on
\(v\). Indeed its difference at \(v+w\) from the two
individual classes is the pullback of the normalized
Poincar\'e bundle by the pair, biadditive by the
theorem of the cube, and pullback by multiplication by
\(a\) scales the symmetric origin class by \(a^2\).
Thus the rule on rank-one matrices \(v^{\mathsf T}v\)
extends to an additive lift of symmetric integer matrices:
use the basis squares on the diagonal and their pairwise
differences of squares at sums off the diagonal.
Expansion of the quadratic rule shows the lift commutes
with all integral changes of basis. An invariant matrix
therefore gives an invariant line bundle class. Rigidify
at the origin. Isomorphisms preserving this rigidification
are unique because all units on the geometric abelian
variety are constant. The descent cocycle follows and
the bundle descends.

In the tensor description the minimal class has matrix
\(\operatorname{adj}((B')^{-1})=B'\). Under the homomorphism
induced by restriction \((D')^\vee\to D^\vee=M\),
pushforward is restriction of bilinear forms to \(D\).
Indeed pairing with two degree-one classes pulls back
both arguments. The restricted form is exactly \(B_*\).
Finally transfer of a representative over a finite
extension multiplies the invariant class by the degree,
invertible over \(\Z_2\) for odd degree. This proves the
claim without assuming the existence of either representative.
\end{proof}

\subsection{A pole formula for permutation actions}

There is an independent analytic count of the rational
target. In this subsection \(E/\Q\) is non-CM, \(L/\Q\)
is a finite Galois extension with nilpotent group \(\Pi\),
and \(\Omega\) is any nonempty finite \(\Pi\)-set of size
\(N\). Take \(Z\) to be the product of the restrictions of
scalars of \(E\) from \(L^H\), one for each orbit
\(\Pi/H\) of \(\Omega\). For \(g\in\Pi\), let
\(\mathcal D(g)\) be the multiset of cycle lengths on
\(\Omega\). For a bivariate polynomial \(f\), put
\[
  \Delta_c f=[x^cy^c]f-[x^{c+1}y^{c-1}]f,
\]
with negative exponents giving zero. Choose a prime \(\ell\)
and write \(U_c=\HH^{2c}_{\mathrm{\acute et}}
(Z_{\overline{\Q}},\Q_\ell(c))\). Omit a finite set \(S\)
containing \(\ell\), the primes of bad reduction of \(E\)
and the primes ramified in \(L\). For a summand \(U\)
consider
\[
 L^S(s,U)=\prod_{p\notin S}
       \det(1-p^{-s}\operatorname{Fr}_p\mid U)^{-1}
\]
with geometric Frobenius, using a fixed embedding of
coefficient fields into \(\mathbb C\). The twist gives
absolute value one to the eigenvalues. Products initially
converge absolutely for \(\operatorname{Re}s>1\).

\begin{proposition}[Pole order for any permutation set]\label{pole22}
For \(0\le c\le N\) the partial product for \(U_c\) extends
meromorphically across \(s=1\) with pole order
\[
 \dim U_c^{G_\Q}
 =\frac1{|\Pi|}\sum_{g\in\Pi}\Delta_c
   \prod_{h\in\mathcal D(g)}
       (1-(-x)^h)(1-(-y)^h).
\]
If \(N=2c\), on the single summand with every slot in
degree one the same assertion holds with the product
replaced by
\[
      \operatorname{sgn}(g\mid\Omega)
            \prod_{h\in\mathcal D(g)}(x^h+y^h).
\]
Pole order zero means a finite nonzero value.
\end{proposition}
\begin{proof}
Put \(V=\HH^1_{\mathrm{\acute et}}(E_{\overline{\Q}},\Q_\ell)\).
The first cohomology of \(Z\) is \(V\otimes\Q_\ell[\Omega]\).
Before twisting, degree \(2c\) is its exterior power. As a
representation of \(\GL(V)\times\Pi\) it splits in
characteristic zero into sums of
\(\operatorname{Sym}^{2j}V\otimes(\det V)^{c-j}\)
tensored with finite multiplicity representations \(W_j\)
of \(\Pi\), \(0\le j\le c\). This follows by taking highest
weights \((c+j,c-j)\) of polynomial representations of
degree \(2c\). It also holds on the specified stable summand.
Since \(\det V=\Q_\ell(-1)\), the normalized pieces are
\(R_j\otimes W_j\), where
\(R_j=\operatorname{Sym}^{2j}V(j)\). The image on \(V\)
over any finite extension is Zariski dense by
\cite{serre}. Hence only \(W_0^\Pi\) contributes to the
fixed space, by first taking invariants over \(L\).

For the trace on \(W_0\), each highest weight with \(j>0\)
contributes once to both indicated weights, while \(j=0\)
contributes only to the first. Taking their difference
therefore isolates \(W_0\). The generating polynomial for
the exterior traces on each cycle of length \(h\) is the
product of the determinants of \(1+xg\) and \(1+yg\) on
that cycle, giving the two factors displayed above.
In the all-one summand the permutation contributes the sign
from interchanging odd classes. The trace uses only words
constant on each cycle. The other factors are therefore
\(x^h+y^h\). Averaging proves the dimension formulas.

We verify the analytic assertion separately. We may enlarge
\(S\) to compare good factors: the omitted original Euler
factors and their reciprocals are regular and nonzero near
one by their normalization. By Brauer
induction \cite[Chapter~10]{brauer22}, write each \(W_j\)
over \(\mathbb C\) as an integral virtual sum of characters
induced from linear characters \(\chi\) of subgroups
\(H\subseteq\Pi\). By the induction formula for Euler
factors it suffices to treat \(R_j\) over \(L^H\) twisted
by the corresponding finite order Hecke character, omitting
places above \(S\). Indeed each Frobenius orbit on \(\Pi/H\)
gives the determinant at the place with that residue degree.
For \(j=0\), Hecke nonvanishing and the simple pole of the
Dedekind zeta function give order one for the trivial
character and zero otherwise. The signed total is
\(\dim W_0^\Pi\) by Frobenius reciprocity.

For \(j>0\), modularity \cite{bcdt22} and the symmetric
power theorem of Newton and Thorne
\cite[Theorem~A]{nt22} realize the normalized good factors
of \(R_j\) over \(\Q\) by a unitary cuspidal representation
of \(\GL_{2j+1}\). Every subgroup of a finite nilpotent
group can be joined to the whole group by successive normal
inclusions of prime index. Indeed any proper subgroup is
properly contained in its normalizer: use a central element
outside it, or pass to the quotient by the center and
induct if the center is contained in it. Enlarge inside the
normalizer by taking the preimage of a subgroup of prime
order in the quotient, and repeat. Thus the field \(L^H\)
is reached by successive cyclic extensions of prime degree.

Apply cyclic base change \cite[Chapter~III, Theorem~4.2]{ac22}
at each step. The good factors remain those obtained by
restricting \(R_j\), since a residue extension takes the
corresponding power of Frobenius. Cuspidality could be lost
only through a nontrivial self-twist by a character of that
cyclic step. Equality of the good factors would imply the
same self-twist of \(R_j\) over the current field by
Chebotarev density and semisimplicity. On the kernel of the
character \(R_j\) remains absolutely irreducible, since
the image on \(V\) remains Zariski dense there. The
intertwiner would be scalar by Schur's lemma, forcing the
character to be trivial. This proves persistence of
cuspidality by induction.

Twisting the result by \(\chi\) preserves unitarity and
cuspidality. Its standard \(L\)-function is holomorphic
and nonzero at one by Godement--Jacquet \cite{gj22} and
Jacquet--Shalika \cite{js22}. More precisely use the partial
Rankin--Selberg statement of \cite[Chapter~III, Section~2]{ac22}
with the other representation the trivial character of
\(\GL_1\). The ranks differ, so there is no pole on
\(\operatorname{Re}s=1\).
Thus every factor for \(j>0\) contributes zero to the
order, even for negative coefficients in the induction.
This gives the continuation and the claimed order.
\end{proof}

For \(b\) regular orbits the product in the first formula
is \(((1-(-x)^h)(1-(-y)^h))^{N/h}\), \(h=\operatorname{ord}(g)\).
For one regular orbit of \(C_2^4\) and \(c=8\) the two
orders are respectively
\[
 \frac{\binom{16}8^2-\binom{16}9\binom{16}7
                      +15\binom84^2}{16}=2177300,
 \qquad
 \frac{\binom{16}8-\binom{16}9+15\binom84}{16}=155.
\]
The first counts the entire target. The second is the
rank reached integrally on the one-slots by
Proposition~\ref{abelian22}. The pole alone cannot distinguish
the matching lattice of binary rank \(149\) from its
saturation. In particular the analytic calculation would
also miss the two elementary divisors in each exceptional
row of that proposition.

\begin{corollary}[Totally real ground fields]\label{realpole22}
Both conclusions of Proposition~\ref{pole22} hold with
\(\Q\) replaced by any totally real number field \(k\),
\(E/k\) non-CM and \(L/k\) finite Galois nilpotent,
using the absolute residue norms in the partial product.
No signature restriction on \(L\) is needed.
\end{corollary}
\begin{proof}
The algebraic calculation and the term \(j=0\) are
unchanged. For \(j>0\) choose a finite totally real Galois
extension \(F/k\) over which \(E\) is modular by
\cite[Theorem~2.1]{vir22}. For every solvable subgroup
\(J\) of \(\operatorname{Gal}(F/k)\), the curve over
\(F^J\) is modular by solvable descent, as used in
\cite[Section~3]{vir22}. To recall the descent argument,
take a series of cyclic prime steps. At one step the
upstairs representation is invariant by the Galois action
because its good traces come from the curve, by strong
multiplicity one. Cyclic descent
\cite[Chapter~III, Theorem~4.2]{ac22} gives a cuspidal
representation below, still of parallel weight two since
all archimedean places split. Its attached two-dimensional
Galois representation restricts to that of the curve
above by the good factors and Chebotarev. The latter is
absolutely irreducible by the open image theorem. The
space of intertwiners on restriction is therefore a line
on which the cyclic quotient acts by a character. Twisting
the descent by the appropriate character gives the desired
representation of the curve below. Iterate these steps.
The corresponding forms cannot have CM, since otherwise
their Galois representations become reducible over a finite
extension. Apply the Hilbert modular symmetric power theorem
\cite[Theorem~A]{hilbert22} over each such \(F^J\).

Now apply Brauer induction twice, to \(W_j\) on \(\Pi\)
as before and to the trivial character on
\(\operatorname{Gal}(F/k)\), using elementary, hence
solvable, inducing subgroups \(J\) in the second expansion.
Inflate both expansions to \(\operatorname{Gal}(LF/k)\)
and multiply them. Each tensor of two induced linear
characters is a sum of induced linear characters on
intersections of conjugated subgroups. Indeed decompose
the product of the two coset sets into diagonal orbits;
on a representative the stabilizer acts on the tensor of
the two lines by the product character. Its fixed field is
the compositum of conjugates of \(F^J\) and \(L^H\).
Starting at the first field, adjoin the steps of the cyclic
tower for the second one. Each step stays cyclic of the
same prime degree or becomes trivial, by restriction of
automorphisms. This also covers nontrivial intersections
between \(F\) and \(L\). The base changes, self-twist
exclusion and nonvanishing argument of the proposition
therefore apply to every resulting factor.
\end{proof}

\begin{corollary}[Prime means on each Frobenius class]\label{average22}
Under the hypotheses of Corollary~\ref{realpole22}, let \(U\)
be either of the two representations of Proposition~\ref{pole22}.
Let \(D\) be a conjugacy class of \(\Pi\), and write \(m_D\)
for \(\Delta_c\) applied to the corresponding polynomial
of any one element of \(D\), before averaging. For primes
\(v\) of \(k\) outside \(S\), write \(q_v\) for the absolute
norm, \(g_v\) for geometric Frobenius in \(\Pi\), and \(T_v\)
for its cohomological Frobenius on \(U\). Then
\[
 \sum_{\substack{q_v\le x,\ v\notin S\\g_v\in D}}
       \operatorname{tr}(T_v)\log q_v
     =\frac{|D|}{|\Pi|}\,m_D x+o(x).
\]
\end{corollary}
\begin{proof}
All products used in the two preceding proofs for \(U\)
also apply to \(U\otimes\eta\) for every irreducible
character \(\eta\) of \(\Pi\): tensor the multiplicity
representations by the corresponding finite representation.
The same arguments give holomorphy and nonvanishing at
every point of \(\operatorname{Re}s=1\) other than the
possible pole at one, by the Hecke nonvanishing theorem
on that line and \cite[Chapter~III, (2.2)]{ac22}. The
negative logarithmic derivative therefore has residue
\(|\Pi|^{-1}\sum_g m_{[g]}\eta(g)\) at one, where \([g]\)
is the conjugacy class of \(g\), and is regular elsewhere
on the line. Expand the indicator of \(D\) in irreducible
characters and take the same linear combination of these
derivatives. The resulting Dirichlet series is
\[
   \sum_{v\notin S}\sum_{a\ge1}
   {\bf1}_D(g_v^a)\operatorname{tr}(T_v^a)
            (\log q_v)q_v^{-as},
\]
with residue \(|D|m_D/|\Pi|\).
The traces are real, since each elliptic pair after unitary
normalization is conjugate reciprocal and the permutation
action is real. Their absolute values are at most \(\dim U\).
Add \(\dim U\) times the negative logarithmic derivative
of the partial Dedekind zeta function of \(k\). All
coefficients are now nonnegative. Apply Wiener--Ikehara to
this series and to the zeta derivative separately and subtract.
Terms with \(a\ge2\) contribute \(O_{U,k}(\sqrt x\log x)\):
there are at most \([k:\Q]\sqrt x\) prime ideals of norm
at most \(\sqrt x\), each contributing \(O_U(\log x)\).
This proves the formula.
\end{proof}

Thus the conditional means on the all-one component of
the regular \(C_2^4\) example are \(1430\) at the identity
and \(70\) at every other element, by the prime ideal
theorem for Frobenius classes. This argument supplies no
square-root error term.

\section{Conditional square-root estimates for mixed Frobenius moments}\label{viprobe23}

The character calculation in Proposition~\ref{pole22} also gives
higher moments, including correlations between different permutation
sets. Here we give an effective version of Corollary~\ref{average22}
under a separate analytic hypothesis. The estimates in this section
are conditional. None is used in the integral results.

Let \(k\) be any number field and \(L/k\) any finite Galois
extension with group \(\Pi\). Fix non-CM elliptic curves
\(E_1,\ldots,E_r\) over \(k\), pairwise geometrically nonisogenous.
Fix a prime \(\ell\) and an identification
\(\overline{\Q}_\ell\simeq\mathbb C\). For each entry \(a\) of a
finite list choose a curve \(E_{i(a)}\), a finite nonempty
\(\Pi\)-set \(\Omega_a\) and \(0\le c_a\le|\Omega_a|\).
Use the construction of Proposition~\ref{pole22} over \(k\)
with these data, taking for \(U_a\) either the full twisted
cohomology in degree \(2c_a\) or, if \(2c_a=|\Omega_a|\),
the summand of degree one in every slot. Repetitions are allowed.
Put \(U=\bigotimes_a U_a\), with the empty product the trivial line.
Exclude a finite set \(S\) of finite places containing those above \(\ell\),
all finite ramification of \(L/k\) and all bad reduction of the curves.
Write \(q_v,g_v,T_{a,v}\) for the norm, geometric Frobenius class
and geometric Frobenius on \(U_a\) at \(v\notin S\).

For \(g\in\Pi\) let \(\mathcal D_a(g)\) list its cycle lengths
on \(\Omega_a\). In the two respective cases define
\[
 P_a(g,z)=
 \begin{cases}
 [u^{2c_a}]\displaystyle\prod_{h\in\mathcal D_a(g)}
           (1-(-uz)^h)(1-(-u/z)^h),\\[3pt]
 \operatorname{sgn}(g\mid\Omega_a)
             \displaystyle\prod_{h\in\mathcal D_a(g)}(z^h+z^{-h}).
 \end{cases}
\]
Set
\[
 M(g)=\prod_{i=1}^r\left(
        ([z^0]-[z^2])\prod_{a:\ i(a)=i}P_a(g,z)\right).
\]
Thus repeated observations of the same curve are multiplied
\emph{before} coefficient extraction.

\subsection*{Analytic input and its scope}
For every irreducible complex character \(\eta\) of \(\Pi\) let
\(H_\eta\) denote \(U\) tensored with a representation of character
\(\eta\), using the chosen identification. Put
\(G_k=\operatorname{Gal}(\bar k/k)\) and \(b_\eta=\dim H_\eta^{G_k}\).
Use the following hypothesis for this finite list of representations.
The good Euler product of \(H_\eta\) can be completed by adjoining
at \(v\in S\) finite factors \(\prod_j(1-\alpha_{vj}q_v^{-s})^{-1}\)
with \(|\alpha_{vj}|\le1\), obtaining \(L_\eta(s)\). With \(Q_\eta>0\)
and a finite list of shifts \(\Re\mu_j\ge0\), put
\[
 \Lambda_\eta(s)=Q_\eta^{s/2}\prod_j\Gamma_{\R}(s+\mu_j)L_\eta(s),
 \qquad \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
Assume that
\(
 F_\eta(s)=(s(s-1))^{b_\eta}\Lambda_\eta(s)
\)
is entire of order at most one, nonzero at zero and one, with
all zeros on \(\Re s=1/2\).

This is a restricted analytic input. We specify its relation to
the statements in the December 30, 2026 version of the arithmetic
tensor curve series, without assuming their proofs have been
verified. In the geometric formulation of \cite[Theorems~1.1
and~1.2]{atcvi23} one uses \(H_\eta^\vee\), since that paper
uses arithmetic Frobenius on monodromy coinvariants. Duality
gives the geometric convention here. In particular the dual
finite character evaluated on arithmetic Frobenius gives
\(\eta(g_v)\). The representations are geometric:
elliptic cohomology is de Rham, finite representations become
trivial after finite extension, and tensor operations and direct
summands preserve the property. They have weight zero by the
twists and are semisimple by the decomposition below. The stated
completed-divisor theorem in weight zero gives the required
pole, zero and order assertions. Its archimedean shifts are
nonnegative, on writing
\(\Gamma_{\mathbb C}(s)=\Gamma_{\R}(s)\Gamma_{\R}(s+1)\).

For the finite bounds one can use the local matching of
\cite[Theorem~1.1]{atcvi23} and
\cite[Theorem~1.2]{atcviii23} with the temperedness assertion
of \cite[Theorem~1.2]{atcvii23}. In a tempered parameter
the bounded Weil part contributes eigenvalues of absolute
value one, and a monodromy block of length \(h\) contributes
the additional factor \(q_v^{-(h-1)/2}\) on the kernel for
geometric Frobenius. Taking inertia invariants preserves
the bound. Equivalently, under the stated reciprocity one can
read the zero assertion on each centered cuspidal constituent
from \cite[Theorem~1.1]{atcvii23}. Centering excludes nonzero
imaginary norm twists of the trivial character. Thus the two
zero assertions are alternatives. The analytic hypothesis above
suffices independently of any proposed construction of these
parameters.

\begin{proposition}[Class-weighted mixed moments]\label{primeprobe23}
Under this analytic hypothesis, for every complex class function
\(f\) of \(\Pi\) and \(x\ge2\),
\[
 \sum_{\substack{v\notin S\\ q_v\le x}} f(g_v)
       \prod_a\operatorname{tr}(T_{a,v})\log q_v
   =\frac{x}{|\Pi|}\sum_{g\in\Pi}f(g)M(g)
                  +O(\sqrt x\log^2(2x)).
\]
With the extra weight \(1-q_v/x\) the main term is halved
and the error is \(O(\sqrt x)\).
All implied constants may depend on the fixed data, including
the list, \(S\), \(f\) and the completions.
\end{proposition}
\begin{proof}
Write \(V_i=\HH^1_{\mathrm{\acute et}}
((E_i)_{\bar k},\Q_\ell)\). The decomposition in the proof
of Proposition~\ref{pole22} applies to each entry over \(k\),
without any condition on \(\Pi\). Over \(L\) the Zariski closure
contains \(\prod_i\SL(V_i)\) by \cite{serre,lom}, since a
finite extension preserves the open image in the common
determinant group. For each \(i\), a product of the normalized
even symmetric powers again decomposes into powers
\(\operatorname{Sym}^{2j}V_i(j)\): decompose before twisting
by highest weights and use \(\det V_i=\Q_\ell(-1)\).
Thus the action factors through a product of projective
linear groups and the finite group, with dense connected
part over \(L\). This proves semisimplicity. On the torus
\(\operatorname{diag}(z,z^{-1})\) the trace with \(g\) in the
permutation factor is exactly \(P_a(g,z)\) by the cycle
calculation. The character of the symmetric power of degree
\(2j\) is \(z^{2j}+z^{2j-2}+\cdots+z^{-2j}\), so the indicated
coefficient difference selects precisely degree zero. Its
multiplicity space carries the remaining finite action.
Consequently
\[
 b_\eta=|\Pi|^{-1}\sum_{g\in\Pi} M(g)\eta(g).
\]
This algebraic calculation is unconditional.

It suffices to prove the estimates for \(f=\eta\) by linearity.
Denote by \(A_\eta(v,m)\) the coefficient at \(q_v^{-ms}\)
in the local negative logarithmic derivative, \(m\ge1\).
For \(v\notin S\) it equals
\(\eta(g_v^m)\prod_a\operatorname{tr}(T_{a,v}^m)\log q_v\).
At every place it is \(O(\log q_v)\), by purity and the finite
local bounds. In particular the derivative series is absolutely
convergent on \(\Re s=2\).

We give the contour details to allow complex characters and
multiple zeros. Write \(\rho=1/2+i\gamma\) for the zeros of
\(F_\eta\), repeated with multiplicity. Hadamard factorization
gives
\[
 \frac{F_\eta'}{F_\eta}(s)
   =B+\sum_\rho\left(\frac{1}{s-\rho}+\frac1\rho\right),
 \qquad \sum_\rho |\rho|^{-2}<\infty
\]
for a constant \(B\). At \(s_0=2+it\) the left side is
\(O(\log(3+|t|))\) by Stirling's formula and absolute
convergence. Taking real parts, the sum of
\(\Re(1/\rho)\) converges absolutely, and hence
\[
 \sum_\rho\frac{1}{1+(t-\gamma)^2}\ll\log(3+|t|).
\]
Subtract the formula at \(s_0\) from that at \(s=\sigma+it\)
for \(1/4\le\sigma\le2\). The summands with \(|t-\gamma|>1\)
are bounded in total by the last estimate, since the difference
of reciprocals decays quadratically. For the remaining
\(O(\log(3+|t|))\) zeros retain \(1/(s-\rho)\).
After removing the gamma, conductor and pole factors this gives
\(L_\eta'/L_\eta=O(\log(3+|t|))\) on \(\sigma=1/4\).
For each large integer \(n\), heights in \([n,n+1]\) and
\([-n-1,-n]\) can be chosen at distance
\(\gg1/\log n\) from every ordinate: the intervals of this
radius about all nearby ordinates have total length below one
for a sufficiently small constant. There the derivative ratio
is \(O(\log^2 n)\) across the strip.

For \(y\ge2\) put
\[
 C_\eta(y)=\sum_{v,m} A_\eta(v,m)(y-q_v^m)_+,
 \qquad t_+=\max(t,0).
\]
Mellin inversion of the continuous triangular weight, whose
transform on \((0,1)\) is \(1/(s(s+1))\), gives the integral
of \((-L_\eta'/L_\eta)(s)y^{s+1}/(s(s+1))\) on \(\Re s=2\)
with measure \(ds/(2\pi i)\). Shift to \(\Re s=1/4\)
along the selected heights. The horizontal integrals vanish
for each fixed \(y\) by quadratic decay. We obtain
\[
 C_\eta(y)= b_\eta y^2/2
       -\sum_\rho\frac{y^{\rho+1}}{\rho(\rho+1)}
       + I_\eta(y),
\]
where \(I_\eta\) is the same integral on the new line.
The zero series is absolutely convergent and \(O(y^{3/2})\),
and \(I_\eta(y)=O(y^{5/4})\). Division by \(y\) gives the
smoothed assertion with prime powers included.

To remove the weight take the forward difference from \(x\)
to \(x+h\) divided by \(h=\sqrt x\). For \(|\gamma|\le x/h\)
bound each differenced zero term by \(O(\sqrt x/|\rho|)\)
by differentiation. Above this height use
\(O(x^{3/2}/(h|\rho|^2))\). Summing by unit intervals with
the local zero count gives \(O(\sqrt x\log^2(2x))\) in all,
since the two numerical sums through and beyond \(T=x/h\)
are \(O(\log^2(2T))\) and \(O(\log(2T)/T)\), respectively.
In the integral the corresponding kernel bound on the new line is
\[
 \ll\min\left(\frac{x^{1/4}}{1+|t|},
          \frac{x^{5/4}}{h(1+|t|)^2}\right).
\]
Splitting at \(T\) and applying the derivative ratio estimate
bounds its contribution by \(O(x^{1/4}\log^2(2x))\).
The differenced main term is \(b_\eta(x+h/2)\).

On the coefficient side the forward difference counts every
\(q_v^m\le x\) with weight one and adds only terms in
\((x,x+h]\) of weights between zero and one. Each integer
is the norm of at most \([k:\Q]\) such pairs, since it must
be a rational prime power and each place over that prime
determines \(m\). The added terms cost \(O((h+1)\log(2x))\).
For both weights the places of \(S\) cost \(O_S(\log(2x))\).
For higher powers use
\[
 \sum_{\substack{m\ge2,\ v\\q_v^m\le x}}\log q_v
 \le [k:\Q]\sum_{2\le m\le\log_2 x}
                  \sum_{p\le x^{1/m}}\log p
 \ll_k \sqrt x+x^{1/3}\log(2x)\ll_k\sqrt x .
\]
Indeed the sum of residue degrees above \(p\) is at most
\([k:\Q]\), and the primes in \((n,2n]\) divide
\(\binom{2n}{n}\le4^n\). Summing over dyadic intervals gives
the bound \(O(y)\) for the inner prime sum up to \(y\).
This proves both estimates.
\end{proof}

\begin{corollary}[Recovering the finite multiplicity characters]\label{charprobe23}
For a tuple \(\mathbf d=(d_1,\ldots,d_r)\) of nonnegative
integers let \(W_{\mathbf d}\) be the multiplicity representation
of \(\Pi\) for \(\bigotimes_i\operatorname{Sym}^{2d_i}V_i(d_i)\)
in \(U\), where \(V_i\) is as in the proof above.
Define \(C_0(t)=1,\ C_1(t)=t\) and
\(C_{b+1}(t)=tC_b(t)-C_{b-1}(t)\) for \(b\ge1\).
Let \(t_{i,v}\) be the trace on \(V_i\) divided by \(\sqrt{q_v}\).
For a conjugacy class \(D\) of \(\Pi\) and \(g\in D\) one has
\[
 \begin{split}
 &\frac{2|\Pi|}{x|D|}
 \sum_{\substack{v\notin S,\ q_v\le x\\g_v\in D}}
   (1-q_v/x)\log q_v
   \prod_a\operatorname{tr}(T_{a,v})
   \prod_i C_{2d_i}(t_{i,v})\\
 &\hspace{32mm}=\operatorname{tr}(g\mid W_{\mathbf d})
                            +O(x^{-1/2}),
 \end{split}
\]
assuming the analytic input for the lists obtained by adjoining
up to \(d_i\) copies for each \(i\) of the all-one entry on
two fixed letters of \(E_i\).
\end{corollary}
\begin{proof}
The new entry has trace \(t_{i,v}^2\), and \(C_{2d_i}\)
is an even polynomial of degree \(2d_i\). Apply the proposition
term by term with \(f={\bf1}_D\). In the coefficient formula
\(C_b(z+z^{-1})=\sum_{j=0}^b z^{b-2j}\) by the recurrence.
The coefficient difference on the product of two such even
characters is one for equal degrees and zero otherwise:
the constant coefficient is the length of the shorter
weight list, while shifting by two loses one overlap exactly
for equal lengths. This isolates the stated multiplicity.
The resulting trace is an integer by the coefficient formula,
so rounding recovers it for sufficiently large \(x\) with
the data fixed.
\end{proof}

For example take the all-one summand on a regular \(C_2^4\)
orbit in codimension eight. On any fixed nonidentity class
its Laurent polynomial is \((z^2+z^{-2})^8\).
The first two moments from the coefficient difference are
\(\binom84=70\) and \(\binom{16}8=12870\). Hence the
logarithmically weighted variance of the real traces on that
class is
\[
              7970+O(x^{-1/2}\log^2(2x)).
\]
Indeed divide the sums for one and two entries by the sum
for the empty list, using the hypothesis for all three lists
and the class indicator. The latter denominator is
\(x/16+O(\sqrt x\log^2(2x))\). The trace is real by the
reciprocal elliptic pair and the real permutation action.
All these statistics are unchanged on passing between
commensurable stable lattices. In particular even the full
sequence of such rational moments cannot detect the six
missing binary directions in Proposition~\ref{abelian22}.

\section{Computations, limitations and further questions}
The following table gives the largest Smith valuations for \(p=2\). The first two columns of values concern the two special linear tests and the final two the determinant-corrected full group.
\[
\begin{array}{c|cc|cc}
 d&S_1&S_2&K_1&K_2\\ \hline
 2&1&2&1&2\\
 4&2&3&1&2\\
 6&2&3&2&3\\
 8&2&3&2&3\\
 10&3&4&3&3\\
 14&3&4&3&4
\end{array}
\]
The numbers follow from Theorems~\ref{A} and \ref{B}. For example, degree four with \(a=1\) in Theorem~\ref{D} at two requires one extra bit in the middle cohomology of \(E^4\) under the stated image hypothesis. Restricting the certificate to \(S_1\) alone would require two.

\subsection*{Finite computations}
For unequal unramified degrees, Proposition~\ref{carry8} gives two tests. Proposition~\ref{gap9} shows they are inequivalent. Theorem~\ref{rotate9} gives a stronger necessary condition, exact in the indicated regions. Theorem~\ref{reduce10} reduces every profile with degrees at least \(2p^{h-1}-2\) to a fixed residual table. Theorem~\ref{sparse11} removes the lower bounds on all the degrees. Proposition~\ref{finite10} gives an alternative integral test. Theorem~\ref{tails12} gives all lower multiplicities for these rank-two unramified actions and Corollary~\ref{letters12} replaces the residual test by weighted carries. The direct state space grows exponentially in the number of embeddings. Theorem~\ref{ptrace14} avoids this growth by counting the transmissions at one cut. A characterization by inequalities without counting paths remains of interest. Corollary~\ref{joint12} also permits arbitrary relations among determinant characters with isolated special groups at the indicated depths. Proposition~\ref{levels12} reduces the integral cohomology calculation in every rank to two Smith lists. Theorem~\ref{compress13} gives compressed computations and a polynomial space bound. A closed rule by weights for those lists at small primes in higher rank remains open here.

\subsection*{Thresholds and geometric hypotheses}
Beyond the cases of Corollary~\ref{introsecond}, at depth zero with \(h\ge3\), closed formulas for the interior of the higher rank intervals in Propositions~\ref{unithigh} and \ref{spwindow} remain open here. The finite searches there have exponential tensor dimension, and an endpoint construction need not give the smallest possible degree. For special orthogonal groups at odd primes the depth-zero lower bound \(m(p^h-1)+(p-1)p^{h-1}\) in even degree is sharp at the first two precisions in all ranks \(n\ge3\). For \(h\ge3\) the general interval in Proposition~\ref{orthfinite} remains unresolved here outside ranks three and four. Containment of a principal symplectic subgroup cannot substitute for the special linear hypothesis in Theorem~\ref{rankn}. Theorem~\ref{D} and Corollary~\ref{jointfield} require containment of the indicated congruence groups, and Corollary~\ref{E} gives an upper bound for the actual image. Its proof does not give numerical values of the adelic index for particular curves. The cycle statement uses repeated copies of the same elliptic curve in each block. Replacing those copies by arbitrary isogenous curves changes the integral lattices. In particular the example in \cite[Section 5]{lh} cautions against inferring integral generation merely from rational isogeny.

\subsection*{Transition laws and the exceptional column}
Theorem~\ref{moving15} determines the exact exponential
moment threshold and supplies a range of varying precisions.
Theorem~\ref{quad16} extends relative convergence to
\(p^{2h}=o(d)\), uniformly in the prime. Theorem~\ref{transition17}
gives a transition law when \(p^{2h}\) is comparable with \(d\)
for both stacks in rank two. Proposition~\ref{multitrans17}
allows unequal degrees at fixed prime and fixed number of
embeddings. In rank at least three such a law remains open here. For
\(n=4\) at three, Proposition~\ref{norm16} gives necessary
conditions for the extra column of Theorem~\ref{edge15},
whose existence for \(h>1\) remains undetermined.
The two-sided limiting law
does not give an exact polynomial-time computation of all
multiplicities in higher rank at a fixed small prime.
Theorem~\ref{satur15} treats two-dimensional saturated summands.
The image hypothesis and the lattice index need verification
in each geometric application.

\subsection*{Open questions}
The following questions concern what is left undecided by
the estimates in this article.
\begin{enumerate}
\item For Proposition~\ref{lossres20}, when \(p\mid\gcd(J,2c)\),
which nontrivial stabilizers increase the loss?
Can one replace the matrix test of Proposition~\ref{critical21}
by the subgroup rule of Corollary~\ref{smallall21} without
a codimension restriction beyond Corollary~\ref{range23}?
The next quaternionic test for an odd number of regular
orbits has forty one-slots. Can either parity condition of
Proposition~\ref{curveindex24} be met, perhaps on the smaller
supports via Proposition~\ref{polar24}, or on the principal lifts of Proposition~\ref{glue24}? What other cycles
can account for the remaining directions in
Proposition~\ref{divisors23}? For elementary abelian
two-groups, does the lower bound in
Proposition~\ref{support24} exhaust the matching defect
on thirty-two regular slots? Do saturated kernels suffice
for all free actions on thirty-two slots?

\item For fixed \(n\ge3,p,\Phi\) and a fixed residue class
of \(d\) modulo \(n\) with \(z_\infty\mid d\), does
\(p^{mh}\Pr(X_d\ge h)\) have a limit depending only on
\(x\) when \(h,d\to\infty\) and \(p^h/\sqrt d\to x>0\)?
A continuous such profile would determine the bounded
correction to the critical moment and the limiting zero
displacements by the summable estimates in the proof of
Proposition~\ref{band19}. Those estimates alone do not
identify the profile at fixed \(x\).
\item In the rectangle of Proposition~\ref{norm16}, is the
linear system solvable for every \(h\ge2\), for no such \(h\),
or only for some? In particular, which of \(35\) and \(36\)
is the multiplicity at \(h=2\) in degree \(68\)?
\item At a fixed small prime, is there a polynomial-time
algorithm in \(d\) for the entire Smith list in each fixed rank
\(n\ge3\), with the multiplicities written in binary?
Can the bounds at depth zero for the higher-rank classical
groups be sharpened to exact thresholds at every precision?
\end{enumerate}

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880879}{\texttt{10.5281/zenodo.25880879}}.

The enumerations for Propositions~\ref{sixteen21}
and~\ref{abelian22} are specified in their proofs, including
the row constructions, recursions and pivot counts.
The additional calculations in
Propositions~\ref{match24d23} and~\ref{divisors23} can be run
independently with \texttt{python3 verify\_tate.py} in the
accompanying supplement using Python 3.10 or later and GNU
C++17 on Linux. Use \texttt{-{}-small} for sixteen slots or
\texttt{-{}-large} for twenty-four slots. These computations
start from the group actions and use no stored matrices.
For the two quotient tests of Proposition~\ref{curveindex24}, Corollary~\ref{curvesmall24} and Proposition~\ref{polar24}
run
\texttt{python3 tate\_curves.py}. For
Lemma~\ref{action24} and Proposition~\ref{support24} run
\texttt{python3 tate\_support.py}. Both scripts reconstruct
the input data and require assertions enabled. Keep
\texttt{gluing.py} next to the first script and install
SymPy for its final check of Proposition~\ref{glue24}.
It verifies the unimodular form, the integral action of
every group element and the exact pushforward matrix. These checks are separate from the archive
described below.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

For Corollary~\ref{zeros18}, \texttt{window18.py} reconstructs
987 discrete distributions from the binomial tails in
\texttt{vii17.py} and checks summation by parts at 3,948 rational
specializations. These identities test the finite sum before
the asymptotic approximation.

The script \texttt{checks/vii17.py} compares the binomial formula
of Theorem~\ref{transition17} with the tilting decomposition
in \texttt{tensor12.py} in \(48\,384\) cases. The eight primes
range from two to nineteen, the degrees from one to \(192\),
the depths from zero to two, and the precisions above depth
from one to seven. It also makes \(256\) comparisons with
direct Smith calculations on words through degree eight,
using \texttt{tensor15.py} and \texttt{tensors.py}.
Use Python~3.10 or later with NumPy and assertions enabled.
The same script checks the coefficient expansion in
Proposition~\ref{multitrans17} for \(334\) profiles and choices
of action and level with two embeddings. The results in
\texttt{checks/vii17.txt} test finite identities only.

The script \texttt{checks/tensor16.py} compares the coefficient
bound in Lemma~\ref{smooth16} with direct Smith calculations
for both stacks. It also tests the integer binomial factors and
the three possible edge labels in Proposition~\ref{norm16}.
Run with Python~3.10 or later and assertions enabled, using
\texttt{checks/tensor15.py} and its dependency in the same
directory. The output is in \texttt{checks/tensor16.txt}.
These finite tests do not decide the lifting problem.

The script \texttt{checks/tensor15.py} uses the word matrices
and elimination routine in \texttt{checks/tensors.py}. Run it
with Python~3.10 or later and assertions enabled. For primes
\(2,3,5\), depths \(1,2,3\), all \(0\le\delta\le a\) and
\(1\le r\le4\) it checks the maximal loss of
Theorem~\ref{satur15} by elementary elimination modulo \(p^{10}\).
It also compares direct word calculations for the two stacks with
the upper bound obtained by summing the counts in
Lemma~\ref{pbw15} before applying Gaussian estimates.
The tests cover ranks two, three and four up to degrees eight,
five and four respectively, for the same primes and
\(1\le h\le4\). They include three first-degree checks of
Theorem~\ref{edge15}. The output is in \texttt{checks/tensor15.txt}.
These tests do not establish either asymptotic estimate.

The standalone Python script \texttt{checks/tensor14.py} compares
the trace in Lemma~\ref{traffic14} with the full cascade calculation
of Corollary~\ref{letters12} on small profiles. Run it with Python~3
from the source directory. Its output is recorded in
\texttt{checks/tensor14.txt}. This finite test concerns the
residual count only. No computation is used in the distribution
or the complexity proofs.

The script \texttt{tensor13.py} checks the block computations
of Theorem~\ref{compress13} through precision four against direct
word matrices. It makes 18 comparisons for symmetric powers,
15 for the cyclic splittings and 162 further comparisons of
the weighted rank and bordered-minor recursion through precision
five. The latter use small integer matrices at two, three and
five, including deficient rank and both rectangular orientations.
The script expands the weighted coefficients by minors and
intentionally stores the small reference matrices. It tests the
identities underlying the space bound. It also checks the three
ranks at the excluded boundary of Lemma~\ref{sym13}.

The script \texttt{levels12.py} computes both integer lists of
Proposition~\ref{levels12} in degree eight using FLINT. It also
compares the formula with direct stacks at six levels in 36
tensor cases in ranks two through four and 120 symmetric power
cases in rank two. These are integer Smith calculations with no
precision cutoff.

An independent comparison in \texttt{embeddings12.py} uses both
embeddings of the unramified quadratic extension at two and three.
For \(0\le e\le d,\ d+e\le6\), depths zero through two and precisions
one through four, it compares word-basis matrices with the formulas.
At each prime 66 special or corrected cases and 192 cases with
determinant twists agree. The families overlap. These comparisons
do not test arbitrary links between factors.

The script \texttt{tensor12.py} computes the tails of
Theorem~\ref{tails12} and checks them against the following
independent calculations. For the finite group it compares
both polynomial additions on the full tensor, reducing positive
powers of the parameter to \(1,\ldots,q-1\) modulo \(T^q-T\).
In the corrected case it also tests the diagonal character.
Elementary additions generate the finite special group, and
the equations over the prime field have the same rank after
scalar extension. The tested triples \((p,l,\sum_i d_i\text{
 upper bound})\) are
\[
 (2,2,8),\ (2,3,7),\ (2,4,6),\ (3,2,8),\ (3,3,6),\ (5,2,6).
\]
There are 647 tests counting both actions when defined. For
each we compare the cyclic decomposition, the single-letter
rule and direct elimination. In the integral check for \(l=1\)
we stack the two opposite additions with parameter \(p^a\),
reciprocal diagonals and, when required, corrected general
diagonals. At odd \(p\) the units used at depth zero represent
all nontrivial residue classes and include \(1+p\). At two we
use \(-1,5\) at depths zero and one. At positive depths outside
that exception we use \(1+p^a\). These generate densely by
successive powering, and the additions and diagonals suffice
by elimination. Modulo \(p^5\) one clears unit pivots and divides
the remaining matrix by \(p\) at each step. For \(p=2,3,5\),
depths zero through two, degrees zero through eight and both
actions where defined, all 126 stacks agree at every tested
precision. The two-factor example of Corollary~\ref{joint12}
also passes direct elimination modulo four for the linked and
separate determinant tests. Larger illustrations in the output
use the formula alone. None of these checks assumes that fixed directions in
the residual representation automatically lift.

For a second check, \texttt{borel11.py} uses the two additive generators over the prime field in degree two. It imposes the two order relations, commutation and conjugation by a generator of the torus, then subtracts the dimension of coboundaries of torus-fixed vectors. For \(q=4,9,25,49\) and \(0\le x<p-1,\ x\le y\le2p-2\), all 105 profiles agree with Proposition~\ref{pairs11}. The second factor uses \(R(y)=\operatorname{Sym}^{p-1}V\otimes\operatorname{Sym}^{y-p+1}V\) when \(y\ge p\). Here \(V\) is the natural plane. For \(p+1\le y\le2p-2\) subtract the result for \(R(y-2)\), using \(R(p-1)=\operatorname{Sym}^{p-1}V\). Indeed the product is tilting and its character minus that of \(R(y-2)\) consists of the two Weyl characters of weights \(y,2p-2-y\), those of \(\mathsf T(y)\). At \(y=p\) the product itself has those two characters. This checks finite cohomology, leaving integral lifting to the proof.

For Proposition~\ref{pairs11}, \texttt{tensor11.py} solves the
cocycle equations directly over the fields of sizes \(8,16,9,27\).
It tests one tuple per cyclic orbit in \(0\le x_i\le2p-2\) with
at least one \(x_i\le p-2\). Fix the torus by averaging and use
one unknown cocycle value per nonzero square coset of the
additive parameter. Its other values follow by torus conjugation.
The program imposes the cocycle identities on these representatives
against all parameters and subtracts the rank of the coboundary
map on torus-fixed vectors. This computation uses no interpolation.
For \(p=2,3\) the module \(\mathsf T(p)\) is the product of
\(\Gamma^{p-1}\) and the plane, and at three \(\mathsf T(4)\)
is the symmetric square of \(\Gamma^2\), in each case by the
extreme line and dimension. Of 68 orbits, 56 gave dimension
zero, 11 gave dimension one and one gave dimension two. All 35
orbits satisfying the successor parity condition gave zero.

For Proposition~\ref{gap9} the program \texttt{tensor9.py} computes the
fixed spaces directly at \(p=3\), independently of the carry tests.
Keep only words of diagonal weight zero modulo eight and impose
the Weyl equation and every upper addition with parameter
\(t\in\F_9\). Dropping a letter \(f\) to \(e\) costs a factor
\(t\) in the first block and \(t^3\) in the second. Reduce the
positive exponents modulo eight to representatives \(1,\ldots,8\).
Evaluation of polynomials of degree at most eight on the nine
elements is injective. Thus the coefficient equations, with entries
in \(\F_3\), give the exact rank also after scalar extension.
For \((7,1)\) the restricted space has dimension \(56\) and the
equations have rank \(55\). For \((12,0)\) these numbers are
\(1056\) and \(924\). The resulting dimensions \(1,132\) compare
with integral ranks \(0,132\) from the independent pairing bases
of the two blocks. This detects precisely the claimed difference
at the first level.

The script \texttt{induction7.py} checks the line sums of
Theorem~\ref{weil7} in unramified quadratic rings for fifteen
cases at \(p=2,3,5\). It stores one coefficient per orbit under
permutations within the marked subset of Lemma~\ref{highest}
and its complement in each block. It tests the Weyl element
and lower additions at both basis elements of the quadratic
ring, hence the special linear generators by elimination.
In corrected cases it also tests the diagonal action at every
unit modulo \(p^h\). In odd degree the two block lengths reported
are before padding with pairs. These finite checks concern the
constructions and are not used in the lower bounds.

The script \texttt{sharp6.py} supplies the orbit elimination for Corollary~\ref{linethree}. This finite calculation is used in its proof. The separate \texttt{orth6.py} tests small orthogonal actions, contractions and content bounds to check the preceding proofs.

The accompanying \texttt{tensors.py} builds the two unipotent matrices on words directly, without using the incidence diagonalization. For the full principal group it adds the two diagonal directions. At odd primes and at depths at least two the unit \(1+p^a\) generates the group \(1+p^aR\) topologically by the valuation argument of \eqref{units}. At \(p=2,a=1\), the units \(-1,5\) generate since a sign places each unit in \(1+4R\). For lower and upper unipotents arbitrary parameters in \(p^aR\) follow by taking powers and closure. Gaussian elimination as in Section~\ref{deep}, allowing a general second diagonal entry, proves generation. A scalar acts trivially on \(W_d\), so the second diagonal direction can also be omitted.

The script performs modular elementary elimination, tracking the successive minimal valuations and checking the rank against the integral pairing count. It reports the finite ranges used. Its tests are independent of the all-degree proofs. The checks use arithmetic modulo \(p^8\) for \(p=2,3,5\), degrees one through eight with depths zero, one and two, including full principal groups at the positive depths in even degree. The \(96\) tests and three additional unequal-depth examples agree with the statements. The entries in degrees ten and fourteen are consequences of the formulas. The companion archive records the CPU execution and dependencies.

The additional script \texttt{tensors\_r4.py} checks \(108\) rank-two cases, including unit full groups and mixed depths, \(33\) cases in ranks three and four, and \(30\) tests with a common determinant by direct word matrices. It separately constructs the actual coset averages in Lemma~\ref{unitlift} for fourteen triples \((p,h,l)\) up to degree \(138\), including \(p=2,h=5\) and \(p=3,h=3\). To avoid exponential arrays it stores a word coefficient by the counts of first letters inside and outside the fixed set of Lemma~\ref{highest}. These are exact coordinates because permutations within each block fix the construction and commute with the group action. The script checks both unipotents, diagonal generators and the prescribed reduction. The output lists the parameters and indices. These finite computations are independent checks of examples.

The independent enumeration in \texttt{thresholds.py} compares the parity scan after Corollary~\ref{diffdepth} with an exhaustive search on \(51{,}512\) three-factor profiles at equal depth.

The script \texttt{tensors5.py} independently enumerates the
finite-group coefficient in Lemma~\ref{normblocks} for
\((p,n)=(2,3),(2,4),(3,3)\), checks shifted binomial coefficients
and principal additions for three primes, and computes fixed-space
dimensions for small symplectic groups in characteristic two.
The latter computation stacks the row differences for transvections
and then adds the coordinate rows of nonzero weight to measure the
dimension of the projection of the kernel. For \(\mathrm{Sp}_4(\F_2)\) this dimension in degrees one to six is \(0,0,0,0,1,1\), as a check on Corollary~\ref{spstable}. Replacing the group differences by sums of the one-slot transvection differences gives the first principal-depth test at two. The corresponding projection dimensions are \(0,0,0,0,0,4\). Indeed the rank-one infinitesimal symplectic operators span the symplectic Lie algebra, since multiplication by the form matrix identifies it with symmetric matrices and the matrices \(vv^{\rm t}\) span these even in characteristic two.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The program \texttt{geometry\_check.py} checks the ranks, saturation indices and determinants for Corollary~\ref{curvesmall24}. It also checks the principal minor used in Proposition~\ref{glue24}. The identities \texttt{oddPlane} and \texttt{evenGlue} in \texttt{RingIdentities.lean} and \texttt{DiscreteBounds.lean} verify the two parity calculations. The existence of a cycle over a field of the required degree is a separate geometric question.

\section*{Provenance}

ChatGPT and Codex assisted with literature searches, mathematical arguments, adversarial checks, computation and drafting. No independent formal verification is claimed.

\end{document}